\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\IfFileExists{newpxtext.sty}{%
  \IfFileExists{newpxmath.sty}{\usepackage{newpxtext,newpxmath}}{\usepackage{mathpazo}}%
}{\usepackage{mathpazo}}
\usepackage{microtype}
\usepackage{titling}
\pretitle{\begin{center}\LARGE\bfseries}
\posttitle{\par\end{center}}
\preauthor{\centering\large}
\postauthor{\par}
\usepackage{enumitem,booktabs,tabularx,array}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Faster Algorithms for Generalized n-Fold Integer Programming},
  pdfkeywords={integer programming, generalized n-fold integer programming, separable discrete convex optimization, parameterized algorithms}
}

\setlist{leftmargin=*,itemsep=0.4ex,parsep=0.4ex}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\sums}[2]{\Sigma_{#1}(#2)}
\newcommand{\cP}{\mathcal P}
\newcommand{\Zspan}{\operatorname{span}_{\Z}}
\newcommand{\wh}{\widehat}
\newcommand{\ang}[1]{\left\|#1\right\|_{\R/\Z}}
\newcommand{\flex}{\operatorname{flex}}
\newcommand{\sat}{\operatorname{sl}}
\newcommand{\arc}{\mathcal V}
\newcommand{\normIP}[1]{\lVert #1\rVert}
\newcommand{\smallhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\mainbound}{f(r,s)\bigl(L+n\Delta^{O(rs)}\bigr)b^{O(1)}}

\title{Faster Algorithms for\\Generalized $n$-Fold Integer Programming}
\author{Lin Chen, Zhihua Huang, Yuchen Mao, Guochuan Zhang\thanks{\{chenlin198662,12521056,maoyc,zgc\}@zju.edu.cn. Zhejiang University.}}

\date{\today}

\begin{document}

\maketitle

\begin{abstract}
We study bounded generalized $n$-fold integer programs with $r$ linking
equations, at most $s$ local equations per brick, and matrix entries of
absolute value at most $\Delta$. The blocks and their widths may vary.
We take $\Delta\ge2$ and, if either row bound is zero, use the
padded bounds $\max\{1,r\}$ and $\max\{1,s\}$ in place of $r$ and $s$.
For both signed linear and separable discrete convex objectives, we
propose deterministic algorithms using
\[
                     f(r,s)\bigl(L+n\Delta^{O(rs)}\bigr)b^{O(1)}
\]
bit operations. Here $L$ is the explicit input length and $b$ is
$\lceil\log_2(2+L)\rceil$ plus the maximum bit length of an input
integer or an oracle answer. Convex costs are given by exact value
oracles with query time $b^{O(1)}$. The exponent of $\Delta$ is
linear in the product of the two row bounds.

For linear costs, we round a relaxation over the local integer hulls.
An exchange argument limits the number of bricks needed to correct
the rounding error. A lattice search combines their changes, with
the volumes of the regions cut out by successive prices controlling
the number of branches. We group prices by these volumes and use
two endpoints to represent a group. For convex costs, we prove
proximity to a tuple of local minimizers and retain only the cheapest
marginal costs for each signed column. This gives a single binary
linear instance with the same row and coefficient bounds.
\end{abstract}

\section*{AI Statement}
The main proof route was designed by the authors, building upon the recent work on integer programming
in fixed dimension by a subset of the authors. 
The authors came up with the basic idea of
adapting the algorithmic technique for integer programming in fixed dimension to nfold integer programming,
and GPT Astra Ultra was used to turn the insights of the authors into complete mathematical
proofs. GPT and Claude were used for drafting the paper. The authors take full responsibility for the entire content, technical claims, and integrity of the paper.

\newpage

\section{Introduction}\label{intro:model}

A generalized $n$-fold integer program partitions its variables into
$n$ groups called \emph{bricks}. Each brick has its own local equations.
A further $r$ equations, the \emph{linking equations}, couple the bricks.
Without these equations, we could optimize each brick independently.
The resulting local optima, however, need not satisfy the linking
equations. We study the cost of enforcing them when both the widths of
the bricks and the coefficients of the equations can vary across bricks.

We ask how the largest matrix entry and the input length affect
the running time. Two features complicate the dependence on the entries.
First, applying an algorithm for integer programs with few rows to the
whole instance would count the local equations of every brick.
Second, encoding an objective threshold as a linking equation would
include the cost coefficients in the matrix bound. We use few-row
optimization on auxiliary systems and compare costs separately
throughout the search.

\subsection{Problem formulation and main results}\label{intro:problem}

Write $x=(x_1,\ldots,x_n)$, where brick $x_i$ has width $t_i$ and
$N=\sum_{i=1}^n t_i$ is the total number of variables. For each
$i\in\{1,\ldots,n\}$, let $A_i\in\Z^{r\times t_i}$ be the linking
block and $B_i\in\Z^{s_i\times t_i}$ the local block, with $s_i\le s$.
The constraint matrix $\mathcal A$ has the following form, with linking matrix
$\mathbf A$ consisting of its first $r$ rows.
\[
 \mathcal A=
 \begin{pmatrix}
 A_1 & A_2 & \cdots & A_n\\
 B_1 & 0   & \cdots & 0\\
 0   & B_2 & \cdots & 0\\
 \vdots & \vdots & \ddots & \vdots\\
 0   & 0   & \cdots & B_n
 \end{pmatrix},
 \qquad
 \mathbf A=\begin{pmatrix} A_1 & A_2 & \cdots & A_n \end{pmatrix}.
\]
We may assume $r,s\ge1$ by adding zero equations to empty systems. Padding the local
systems with zero equations gives exactly $s$ local rows per brick.

Given local right-hand sides $b_i\in\Z^{s_i}$ and upper bounds
$u_i\in\Z_{\ge0}^{t_i}$, define
\[
 X_i=\{x_i\in\Z^{t_i}: B_ix_i=b_i,\ 0\le x_i\le u_i\},
 \qquad Y_{\rm init}=\prod_{i=1}^n X_i .
\]
For signed cost vectors $c_i\in\Z^{t_i}$, write
$cx=\sum_{i=1}^n c_i^\top x_i$. Given $b_0\in\Z^r$, the problem is
\begin{equation}\label{intro:eq:program}
 \min\left\{cx : x\in Y_{\rm init},\quad
                       \sum_{i=1}^n A_ix_i=b_0\right\}.
\end{equation}
We write $\Delta=\max\{2,\|\mathcal A\|_\infty\}$, where the matrix
norm is the largest absolute entry. Let $L$ be the binary length of
the explicitly listed blocks and vectors, omitting structural zeros.
For an integer $a$, let $\operatorname{bits}(a)$ denote its signed
binary length. Our bit-length parameter is
\[
 b=\lceil\log_2(2+L)\rceil+
      \max\{\operatorname{bits}(a):a\text{ is an input integer}\}.
\]
The maximum includes the matrix entries, costs, bounds and right-hand
sides. We count bit operations with random access, charging for the
bits of an address. Finite integral lower bounds may be translated
to zero, and rational costs may be scaled to integers by clearing
denominators. The bounds below refer to the resulting integral input.

Throughout the paper, $f$ denotes a computable function of the
displayed parameters that may change between occurrences. Constants
in the exponents of $\Delta$, $b$ and the input length are absolute.

\begin{theorem}[Linear objectives]\label{th:main}
There is a deterministic algorithm that returns an optimal solution
of~\eqref{intro:eq:program} and its value, or reports infeasibility,
in
\begin{equation}\label{eq:det-time}
                         \mainbound
\end{equation}
bit operations.
\end{theorem}

We next extend the running time bound to separable discrete convex
objectives. Write $\varphi_i(x_i)=\sum_{j=1}^{t_i}\varphi_{ij}(x_{ij})$. We consider
\begin{equation}\label{intro:eq:convex}
 \min\bigl\{\varphi(x):x\in Y_{\rm init},\ \mathbf A x=b_0\bigr\},
 \qquad \varphi(x)=\sum_{i=1}^n\varphi_i(x_i).
\end{equation}
Each $\varphi_{ij}$ is integer valued on $\{0,\ldots,u_{ij}\}$
and has nondecreasing forward differences. We have exact value
oracles for these functions. Here $L$ counts the explicit input,
including one record per variable. In $b$ we take the maximum
bit length over all input integers and all values $\varphi_{ij}(q)$
on the given intervals. Each query costs $b^{O(1)}$ bit operations.

\begin{theorem}[Separable discrete convex objectives]\label{th:convex}
Under this oracle model, a deterministic algorithm returns an optimal
solution of~\eqref{intro:eq:convex} and its value, or reports
infeasibility, in
\[
                        \mainbound
\]
bit operations.
\end{theorem}

For fixed $s$, the exponent of $\Delta$ is linear in $r$ in
both the preprocessing and the search. For fixed $r,s,\Delta$,
both bounds are nearly linear in $L$ when the input
integers and, where applicable, the oracle answers have polylogarithmic
bit length. A single long integer can make $b$ comparable to $L$.

Theorem~\ref{th:convex} follows from Theorem~\ref{th:main} by a
reduction that preserves $r,s,\Delta$. The proposed residual search proof
has not been independently verified in full. Two distinct statements
are central to the proof. For correctness,
each restriction must preserve a representative of the \emph{same}
solution along at least one branch, even when some local right-hand
sides change. For the running time, the bound on the number of
branches must hold for \emph{every} retained child, including those
containing no solution. We make these quantifiers explicit in
Sections~\ref{finish:algorithm} and~\ref{sec:count}.

\subsection{Related work}\label{intro:related}

\paragraph{From fixed blocks to varying blocks.}
De Loera, Hemmecke, Onn, and Weismantel~\cite{dlhow} proved polynomial-time
solvability for a fixed pair of blocks repeated in every brick.
Hemmecke, Onn, and Romanchuk~\cite{hor} obtained a cubic dependence
on $n$, including for separable convex piecewise affine costs with a
fixed number of pieces. For linear costs, De Loera, Hemmecke, and
Lee~\cite{dhl} gave a strongly polynomial augmentation algorithm for
fixed blocks. Kouteck\'y, Levin, and Onn~\cite{klo} obtained strongly
polynomial fixed-parameter algorithms using Graver-best augmentation.
For varying blocks, Eisenbrand, Hunkenschr\"oder, and Klein~\cite{ehk}
used the Steinitz lemma to bound the norms of Graver basis elements
independently of the brick width. Kouteck\'y~\cite{survey} surveys
these developments.

\paragraph{Dependence on the number of variables.}
Jansen, Lassota, and Rohwedder~\cite{jlr} used color coding to solve
linear $n$-fold programs in time
$(rs\Delta)^{O(r^2s+s^2)}N\log^{O(1)}(2+N)\,\ell^2$,
where $N$ is the number of variables and $\ell$ is the maximum
bit length of an input integer. Cslovjecsek et al.~\cite{cehrw}
combined proximity to a relaxation over the local integer hulls
with multidimensional parametric search. Their strongly polynomial
algorithm uses a near-linear number of arithmetic operations in $N$
for fixed $r,s,\Delta$. We use the same relaxation for linear costs
in Section~\ref{ip:relax}.

\paragraph{Separable convex costs.}
Hemmecke, Onn, and Weismantel~\cite{how} gave a polynomial-time
oracle algorithm for fixed blocks. Hemmecke, K\"oppe, and Weismantel~\cite{hkw}
developed proximity bounds for block-structured convex minimization
using a continuous relaxation. Knop and Kouteck\'y~\cite{kk}
combined proximity and augmentation for $n$-fold scheduling models.
Eisenbrand et al.~\cite{sparse} established fixed-parameter
tractability for sparse integer programs with separable convex costs.
For generalized $n$-fold programs their explicit bound has parameter
factor $(rs\Delta)^{O(r^2s+rs^2)}$ and near-linear dependence on $N$
for fixed numerical bit lengths~\cite[Corollary~97 and the discussion
following it]{theory}. Hunkenschr\"oder, Kouteck\'y, Levin, and
Vu~\cite[Theorem~2 and the following paragraph]{hklv} achieve
$g(r+s,\Delta)N\log(2+N)\log(2+\|u\|_\infty)$ for zero lower bounds,
with a computable $g$. Indeed, the linking rows can form a chain
above the disjoint chains of local rows, giving dual treedepth at
most $r+s$. They charge one time unit for comparing two full
objective values. Theorem~\ref{th:convex} charges for bit operations
and queries individual summands.

\paragraph{The coefficient exponent.}
For bounded integer programs with few rows, Chen, Mao, and Zhang developed
algorithms for feasibility~\cite{cmzf} and linear
optimization~\cite{cmzb,cmze} using additive structure.
Building on these results, Jansen and Schumacher~\cite[Theorem~1]{js}
obtained a deterministic algorithm for both linear and separable
discrete convex objectives. We use this few-row result as a subroutine.
Their algorithm for generalized $n$-fold programs~\cite[Theorem~2]{js}
runs in time $f(r,s)\Delta^{2r(r+1)(s+1)}\operatorname{poly}(I)$,
where $I$ bounds the input length and, for oracle costs, the query time and answer
length. Under this convention our bounds give
$f(r,s)\Delta^{O(rs)}\operatorname{poly}(I)$ for both
objectives (Section~\ref{cv:finish}). For fixed $s$, their exponent is
quadratic in $r$ and the proposed exponent is linear in $r$. We allow an arbitrary computable factor $f(r,s)$.

This distinction matters for lower bounds. Under the Exponential
Time Hypothesis, Hunkenschr\"oder et al.~\cite{lower} rule out
$2^{o(rs)}\operatorname{poly}(L)$ time for $n$-fold IP even with
bounded coefficients. This constrains the full dependence on the
row counts. Rohwedder and W\k{e}grzycki~\cite[Theorem~5]{rw}
derive a stronger conditional bound for square blocks from their
Strong ILP Hypothesis. Jansen and Schumacher~\cite[Section~1]{js}
report a refutation of that hypothesis.

\paragraph{Related models.}
When all linking blocks coincide, Cslovjecsek et al.~\cite{large}
allow arbitrarily large linking coefficients by parameterizing the
block dimensions and the maximum absolute local entry. Ligthart~\cite{ligthart}
extends this approach to separable convex costs. Chen et al.~\cite{resource}
study the effect of permitting relative or additive violations of
selected rows. Here all rows must hold exactly.

Combinatorial $n$-fold programs have a single local row of ones
in each brick. Knop, Kouteck\'y, and Mnich~\cite{kkm} study the
repeated-block case.
Rohwedder~\cite[Theorem~2]{roh} and Gupta et al.~\cite{gjsz} give
algorithms for prescribed group sums without separate variable
caps. Their bounds depend on the total demand and raise the number
of bricks to a power depending on $r$. Jansen et al.~\cite[Theorem~1]{jkpt}
obtain a factor $(nr\Delta)^{O(r)}$ with logarithmic dependence
on the right-hand sides. Jansen, Ohnesorge, and
Schumacher~\cite{jos} also consider an objective term depending on
the aggregate linking vector. For linear costs with prescribed group sums, Chen, Huang, Mao,
and Zhang~\cite[Theorem~1.1]{chmz} give a deterministic
$\widetilde O_{r,\varepsilon}(L+\Delta^{3r+\varepsilon}b_c^2)$
bit bound for any fixed $\varepsilon>0$, where $b_c$ bounds the cost
bit lengths. Their Corollary~1.3 improves the deterministic exponent
to $2.99986r$ using witnessed $(\min,+)$-convolution. Their reduction
keeps the cheapest switches at distinct
copies for each displacement. Section~\ref{ip:exchange-sec} extends
this exchange argument to bricks with general local equations.

Knop et al.~\cite{high} study high-multiplicity $n$-fold IP, in
which the input lists brick types and binary multiplicities. They
prove proximity to a configuration LP for separable convex costs.
Our input lists every brick explicitly. We exploit repeated types
in Section~\ref{ip:combine} and use the configuration LP with one
copy per brick in Section~\ref{cv:near}.

\subsection{Overview of the algorithm}\label{intro:plan}

\paragraph{Reduction to a smaller instance.}
For linear objectives we replace each $X_i$ by its convex hull and keep
the linking equations. At an optimal dual price, a sparse mixture of
local minimizers gives the required linking sum in expectation.
Rounding yields an integral tuple satisfying all local constraints,
with a bounded error in the linking sum. Some optimum can be reached
from this tuple by a bounded number of local moves. For each linking
increment we keep that many distinct bricks with the cheapest moves.
Whenever a discarded move needs replacement, at least one listed
brick is still untouched. Truncating repeated columns then gives a
residual instance of length $f(r,s)\Delta^{O(rs)}b^{O(1)}$.

\paragraph{The residual search.}
For the reduced instance, fix an integer threshold $C_{\rm tar}$. We call a feasible tuple $x$
a \emph{solution} if $cx\le C_{\rm tar}$. The decision procedure
returns any such tuple or reports that none exists. Binary search
then gives the optimum, as shown in Section~\ref{finish:conclusion}.

Minimizing an adjusted cost in each brick can leave a linking equation
unsatisfied. Consider two bricks $X_1=X_2=\{0,1\}$ with $x_1+x_2=1$ and costs
$(-Q,1)$ for a large positive integer $Q$. Adding a price $Q$ per
unit of the linking sum gives the objective
\[
        -Qx_1+x_2+Q(x_1+x_2)=(Q+1)x_2 .
\]
Both $(0,0)$ and $(1,0)$ minimize this objective, but only the second
satisfies the linking equation. Distributions over minimizers describe
the entire interval of mean linking sums. In higher dimensions, a
convex hull of attainable sums can also contain lattice points that
no tuple attains. The search therefore keeps track of short integral
changes as well as mean values.

Each node of the search tree stores two Cartesian products $Y^-\subseteq Y$ of local choices.
It assigns each tuple an additive label $T$ and represents the linking
equations by an affine target $H$ in label space. The coordinates of
$T$ preserve short relations among changes in the linking sum. Their
number may exceed $r$. For a fixed solution $x$, the coverage argument
maintains a nearby \emph{witness} $y\in Y^-$ and a short lattice offset
$o$ such that
\[
                          T(y)+o\in H .
\]
A corrected product $Y^p$ contains $x$ itself. The witness, the
correction, and the residue class of $x$ are used only in the proof.
The algorithm never has to guess which bricks of $x$ differ from $y$.

The search optimizes adjusted costs over the outer product. For
$\beta\ge0$ and a row $p$ constant on $H$, we call the adjusted
objective $\beta c+pT$ a \emph{price}. Its \emph{optimality gap} at a
tuple is its value there minus its minimum over a specified set.
Computing this minimum on $Y$ requires
a single representative of each admitted local pattern to pass all
previous tests. Two residue computations suffice to enforce this
requirement, even when the costs have large binary encodings
(Theorem~\ref{upper:th:main}).

\paragraph{Recovery and price selection.}
At a fixed price, the algorithm tests how many short changes are
available in each of a finite set of directions. If a test finds too
few changes, the algorithm restricts the set of allowed changes and
repeats the tests at the same price. Such a batch stops once the
number of short sums has decreased sufficiently or the map between
label spaces has a nonzero kernel or a proper image. If the tests
instead find sufficient supply, the algorithm searches for a solution
in the original variables. Lemma~\ref{rec:recovery} gives a sufficient
condition for success on a prescribed lattice translate.

If recovery fails, we analyze a ray of prices. This yields a
batch of restrictions, a split of the target, or a certificate of a small
optimality gap in the solution's residue class. Certificates for different rays
may refer to different classes. We compare them on a common product
by temporarily fixing a few patterns and tightening some bounds.
A geometric argument then reduces the choice of prices to a finite
list. Within each cluster of similar prices, two endpoints and one
interpolation parameter suffice. The local restrictions must be valid
before the exact parameter and the new local right-hand sides are known.
The uniform estimate in Theorem~\ref{load:uniform} addresses this issue.

\paragraph{A linear exponent in $rs$.}
Two kinds of losses have to be controlled. First, restricting the
local choices introduces new equations in each brick. We group
coordinates by the size of their reduced costs and bound their
total distance from selected endpoints. Each such equation has
entries in $\{0,\pm1\}$. Scaling each row separately in the
Steinitz argument and using a mixed-radix reduction for the local
integer programs keep the contribution of the original $s$ rows
at $\Delta^{O(s)}$ even after many restrictions.

Second, a separate enumeration of all offsets for each of $O(r)$
price choices would give a quadratic exponent in $r$. We measure
the loss at a price by the fraction of the current region retained
by its cap. We group caps of comparable volume using a point common
to smaller copies of the caps. Two endpoint prices represent a group.
Including a positive multiple of the preceding price in the new
segment lets the local calculation carry a single interpolation
parameter. For each grouped choice we project the whole new
region to the preceding label space and contract it about a
contact point. The resulting set lies in the selected cap,
even on branches that preserve no solution. A normalized lattice
point count, accounting for this contraction, then bounds the
product of the numbers of choices.

Write $\mathcal S$ for the large scale of the search and $u_*$ for
the ratio used to group reduced costs. Up to factors depending only
on the row counts, their sizes are $\Delta^{O(s)}$ and
$\lceil\Delta^{1/(r+1)^2}\rceil$, respectively. The volume
calculation in Lemma~\ref{lem:psi} and Section~\ref{sec:count}
charges $\mathcal S$ only $O(r)$ times. The smaller factor can
occur $O(r^2)$ times, since
\[
 \mathcal S^{O(r)}u_*^{O(r^2)}
       \le f(r,s)\Delta^{O(rs)} .
\]
The two scales separate the cost of a change of dimension from the
cost of approximating a price in each of the current dimensions.

\paragraph{Reduction for convex objectives.}
A unit increase in a coordinate has a marginal cost that depends on
the starting value. Expanding an entire binary-encoded interval into
unit steps can therefore be expensive. Instead we minimize expected
cost over distributions on integral tuples and round the resulting
mixture. Discrete convexity implies that an optimum lies within a
bounded distance of the rounded tuple. We use this bound to merge
the marginal costs of equal signed columns and stop after a bounded
number of units per column. The linear algorithm then applies to the
resulting binary instance.

The proofs begin in Section~\ref{sec:prelim} with the residual search
bound and the algorithmic tools used throughout. Sections~\ref{sec:shrink}
and~\ref{sec:convex} derive the two theorems from that bound.
Sections~\ref{search:I}--\ref{search:X} prove it. The search
procedure is in Section~\ref{finish:algorithm}
(page~\pageref{finish:algorithm}), and Section~\ref{sec:trace}
follows a single branch. Appendix~\ref{cv:compress} gives a
convex reduction whose output length depends on $n$ only through
$b$. Appendix~\ref{finish:notation} collects the notation.

\section{The residual search problem and algorithmic tools}\label{sec:prelim}

The following bound suffices once the number of bricks and the
number of columns per brick have been reduced. The exponent on
the length has to be independent of the two row counts.

\begin{prop}[Residual search]\label{prop:search}
On an instance of~\eqref{intro:eq:program} of binary length $L$, the
search returns an optimal tuple and its value or reports infeasibility
deterministically in
\[
             f(r,s)\Delta^{O(rs)}(1+L)^{O(1)}
\]
bit operations.
\end{prop}

We defer the proof to Sections~\ref{search:I}--\ref{search:X}.
The search uses only linear objectives. Section~\ref{sec:convex}
handles the dependence of marginal costs on a variable's value
before calling the linear algorithm.

\subsection{Algorithmic tools}\label{intro:tools}

\paragraph{Integer programs with few rows.}
Jansen and Schumacher~\cite[Theorem~1]{js} consider $m$ integer
equalities with maximum absolute entry $\Delta_0\ge1$, finite
integral box bounds and binary right-hand sides. For every fixed
$0<\eta\le1$, their deterministic algorithm returns an optimum
or reports infeasibility in time
$2^{O_\eta(m\log^2(2+m))}\Delta_0^{(1+\eta)m}\operatorname{poly}(I)$.
It allows signed integral linear costs and separable discrete convex
costs given by exact value oracles. Here $I$ bounds the explicit
encoding length and, where applicable, the query time and answer
length. We set $\eta=1$, obtaining $f(m)\Delta_0^{2m}\operatorname{poly}(I)$.
We introduce bounded slack variables for inequalities.

\paragraph{Steinitz rearrangement.}
A zero-sum sequence in the unit ball of any norm in dimension $k$
has a permutation whose partial sums all have norm at most
$k$~\cite{gs}. Eisenbrand and Weismantel~\cite{steinitz} use this
form of the Steinitz lemma to prove proximity bounds for integer
programs. We apply it to integer columns and to short changes.

\paragraph{Rational polyhedra.}
For well-described rational polyhedra with known encoding bounds,
strong separation and linear optimization are polynomially
equivalent~\cite[Theorem~6.4.9]{gls}. We use exact rational duality for linear
programs over distributions on finite sets. We separate dual
inequalities indexed by tuples by optimizing over the tuples.
The separating tuples collected by the exact dual procedure give a
finite primal problem of the same value. We may take a basic
distribution or reduce its support by affine dependence.

\paragraph{Lattice computations.}
Using the Smith and Hermite normal form algorithms of Kannan
and Bachem~\cite{kb}, we compute lattice bases, solve integral
affine systems and find a basis of the integer kernel in
polynomial time. In rank $k$, the LLL algorithm gives a
basis whose product of Euclidean lengths is at most
$2^{k(k-1)/4}$ times the covolume~\cite[inequality~(1.8)]{lll}. We first clear
denominators when the coordinates are rational.
Section~\ref{core:sec:cover} gives the encoding bounds for the affine
sections used below.

\section{Reducing the number of bricks}\label{sec:shrink}

The polynomial dependence on $L$ in Proposition~\ref{prop:search}
would be costly on the full input. We first select a small set of
bricks and then restrict the columns within each selected brick.
The resulting instance has the same linking and local row bounds.

\begin{prop}[Reduction to a residual instance]\label{ip:reduction}
In $f(r,s)(L+n\Delta^{O(rs)})b^{O(1)}$ bit operations we can
certify infeasibility, return an optimum, or produce a residual
instance of binary length at most $f(r,s)\Delta^{O(rs)}b^{O(1)}$
with matrix entries bounded in absolute value by $\Delta$. The
reduction preserves feasibility and the optimum up to a known
additive constant. An optimal solution lifts to one for the input
within the same time bound.
\end{prop}

\subsection{The relaxation over the local integer hulls}\label{ip:relax}

Discard empty-width bricks after testing their equations.
A \emph{choice brick} has $X_i=\{e_1,\ldots,e_{t_i}\}$, where $e_j$ is
a unit vector. Call the other bricks \emph{general}. For positive
width, the choice condition is equivalent to $u_{ij}\ge1$
for every $j$ and all columns of $B_i$ equal to $b_i\ne0$.
Indeed, feasibility of every unit vector forces the column equalities,
and $b_i=0$ would admit the zero vector. We use the equivalent description
$\sum_jx_{ij}=1$, $0\le x_{ij}\le1$ for such bricks. Group identical
general bricks by the full tuple $(A_i,B_i,b_i,u_i,c_i)$, including
column order, and keep each choice brick in a group of its own.
A binary trie on self-delimiting records does this in
$O(L\log(2+L))$ bit operations. Equal copies use the same order for
breaking ties.

We replace each $X_i$ by $\conv X_i$, as in the proximity approach
of Cslovjecsek et al.~\cite{cehrw}. The resulting LP has a
Dantzig--Wolfe formulation~\cite{dw} with one variable for each
local assignment in each brick. Equivalently it minimizes
$\mathbb E[cx]$ over distributions on $Y_{\rm init}$ satisfying
$\mathbb E[\mathbf A x]=b_0$. This follows by taking marginals in one
direction and independent products in the other. Test first that no
$X_i$ is empty. The dual is
\begin{equation}\label{ip:dual}
 \max_{p\in\R^r}\ F(p),\qquad
 F(p)=\min_{x\in Y_{\rm init}}\{cx+p^\top(\mathbf A x-b_0)\}.
\end{equation}
If the dual is unbounded, the relaxation is infeasible. Otherwise we
seek a maximizing price $p$ and a mixture of active tuples whose mean
linking sum is $b_0$. Every component of an active tuple minimizes
$(c_i+A_i^\top p)^\top x_i$ on its own brick.

To recover the mixture, separate the inequalities $z\le cx+p^\top(\mathbf A x-b_0)$ by
minimizing independently in each group, using a common minimizer for
all its copies. Each row has $O((r+1)b)$ bits since $N\le L$.
Exact rational optimization~\cite{gls} therefore uses
$\operatorname{poly}(r,b)$ calls, query bits and additional bit
operations. Retain the actual violated rows and their tuples.
In the linear reduction we store each tuple by column-group totals
for general bricks and option indices for choice bricks. The fixed
tie order recovers the same assignments from these data, as described
in Section~\ref{ip:local}. The dual restricted to the retained rows
has the same optimum. Indeed, all
positive oracle answers are valid for the restriction and all negative
ones have their original witnesses. The same deterministic algorithm
with the same encoding bound can replay the entire transcript on the
restriction, using an explicit scan on any unqueried point. Its output
must be correct there as well. A basic solution of the restricted primal
has support at most $r+1$. Complementary slackness gives the desired
active tuples. Their weights have polynomial bit length in $r,b$
by Cramer's rule.

We next distribute the assignments among identical copies.
Let $m_i$ denote a group's multiplicity. For each group give the local
assignments in the support weights summing to $m_i$, initially by multiplying
the probabilities by $m_i$. Preserve these group totals and the $r$
aggregate linking sums. There is a reweighting with at most $r$ positive
entries in excess of one per group.

Process one group at a time, preserving
the linking sum of the processed prefix. Keep one positive assignment per
processed group as its reference point. Each extra positive assignment
gives the difference of its linking vector from the reference vector.
While these differences are dependent, change their weights along a
dependence, compensating on the reference weights within each group.
Stop at the first zero weight, delete zero weights and update references.
Only groups with extra assignments need to remain active. There are at
most $2r$ extra weights immediately after inserting a group. Basic linear
algebra suffices for each update. The weights at the end of a prefix
solve a full-column-rank system after eliminating the reference weights.
Its right-hand side is the prefix sum with the common denominator of the
original mixture, minus the integral reference contributions. Thus the
encoding lengths remain polynomial in $r,b$ by Cramer's rule. During
the $O(r)$ updates for one insertion take an integral dependence
given by minors and multiply the common denominator by the absolute
coefficient of the weight that reaches zero. This adds only
$\operatorname{poly}(r,b)$ bits. Recompute the reduced weights after
each insertion. The objective is preserved since all assignments in
one group have the same adjusted cost.

Take the integer part of each weight as a number of copies using its
assignment. A group with $k$ positive weights has at most $k-1$ unassigned
copies. Give each of them the normalized fractional remainder as a local
distribution. In total at most $r$ copies need rounding, and each group
uses at most $r+1$ original assignments before rounding.

\subsection{Rounding and proximity}\label{ip:rounding}

Set
\[
   G_0=(2s\Delta+1)^s,\qquad H_0=\Delta G_0,\qquad
   R_0=r^3 H_0,\qquad P_0=(2rR_0+1)^r .
\]
A difference of two assignments in one brick decomposes into integer
kernel vectors $g$ of $B_i$ of $\ell_1$-norm at most $G_0$, all conformal
to the difference. Here conformality means that the summands have no
coordinatewise sign cancellation. Indeed, expand the difference as
signed copies of columns and partition them into minimal zero sums.
The Steinitz rearrangement lemma \cite{steinitz} orders each such sum with
partial sums in $[-s\Delta,s\Delta]^s$. Minimality makes the partial sums
distinct up to the final return to zero, proving the bound. Every
subfamily can be applied at the starting point without leaving the box.
Also $\normIP{A_i g}_\infty\le H_0$.

\begin{lemma}\label{ip:round}
For a distribution on at most $r+1$ adjusted minimizers in a brick, with
mean linking vector $v$, there is an integral adjusted minimizer $z_i$
with $\normIP{A_i z_i-v}_\infty\le r^2H_0$.
\end{lemma}
\begin{proof}
For two such minimizers $a,a'$, write $a'-a=\sum_j g_j$ as above.
Each summand has nonnegative adjusted cost at $a$, and their total
adjusted cost is zero. Every subfamily therefore gives a minimizer.
To realize a mixture of weights $1-\lambda,\lambda$, take a vertex of
\[
    0\le y_j\le1,\qquad \sum_j y_j A_i g_j=\lambda A_i(a'-a).
\]
The constant vector $\lambda$ proves feasibility. At most $r$ entries
are fractional. Rounding them down incurs error at most $rH_0$.
For more points, merge the first two with normalized weights,
replace their mixture by the resulting integral minimizer with their
combined mass, and repeat. Each merge changes the overall mean by at
most $rH_0$ times that combined mass, hence by at most $rH_0$. There are at
most $r$ merges.
\end{proof}

The algorithm need not construct the decomposition in this proof. For an exceptional copy, minimize the adjusted objective
subject to the original local constraints and the additional box
$v-r^2H_0\mathbf 1\le A_i x\le v+r^2H_0\mathbf 1$. Round the endpoints
inwards to integers. Lemma~\ref{ip:round} guarantees that this attains the
unrestricted local minimum. A choice brick can use any supported option
since its linking diameter is at most $2\Delta$. This gives a tuple $z$ of
integral adjusted minimizers satisfying
\begin{equation}\label{ip:error}
      \normIP{b_0-\mathbf A z}_\infty\le R_0.
\end{equation}
If $\mathbf A z=b_0$, then $z$ is optimal and we are done.
A \emph{class} of general bricks consists of copies of one type
with the same starting assignment. There are at most $n$ classes.

To bound the number of changes needed to correct the linking sum,
we consider local moves. A move at brick $i$ is an integer vector $g$ satisfying
\[
   B_i g=0,\qquad z_i+g\in X_i,\qquad 0<\normIP{g}_1\le G_0 .
\]
Its linking increment is $w=A_i g$ and its cost is $c_i^\top g$.
In a choice brick every move is a switch between two unit vectors
and hence has norm two.

\begin{lemma}[Few changes]\label{ip:few}
If the instance is feasible, some optimum differs from $z$ by at most
$P_0$ moves in total, with the moves in each brick conformal to the
difference in that brick.
\end{lemma}
\begin{proof}
Choose an optimum $x$ minimizing $\normIP{x-z}_1$. Decompose $x-z$
brick by brick as above. If a nonempty subfamily has zero linking sum,
reverse it at $x$. Conformality ensures local feasibility. Its forward
cost is nonnegative because each move has nonnegative adjusted cost
at $z$ and the price terms cancel. Reversal either improves the objective
or decreases the distance among optima. Both contradict the choice of $x$.

The linking increments sum to $b_0-\mathbf A z$. If this is zero, there are no
moves. Otherwise append its negative. The enlarged sequence is a minimal
zero sum since a proper zero sum containing the appended vector would
have a nonempty zero-sum complement. All entries have norm at most $R_0$
in $\ell_\infty$ by~\eqref{ip:error}. Steinitz and the partial-sum count
in dimension $r$ give at most $P_0$ terms.
\end{proof}

\subsection{Selecting distinct bricks for each increment}\label{ip:exchange-sec}

For a choice brick a move is a switch to another option. Chen
et al.~\cite[Lemma~2.3]{chmz} retain the cheapest switches for
each displacement at distinct copies. A general brick may carry
several moves. We therefore transfer a move only to a brick
that has not yet been used.

For each nonzero $w\in[-H_0,H_0]^r\cap\Z^r$, find the minimum cost of a
move with increment $w$ in each brick that admits one. Retain up to $P_0$
\emph{distinct brick indices} with smallest such costs, breaking ties by index.
Let $S$ be the union of these lists. In particular,
\begin{equation}\label{ip:S}
                   |S|\le P_0(2H_0+1)^r .
\end{equation}

\begin{lemma}[Exchange across bricks]\label{ip:exchange}
There is an optimum fixing every brick outside $S$ at $z_i$ and using
at most $P_0$ moves in total, provided an optimum exists.
\end{lemma}
\begin{proof}
Start with Lemma~\ref{ip:few}. Take a move at an index outside $S$.
Its increment is nonzero by the zero-sum argument. Its list is full
and omits this index. At most $P_0-1$ other bricks currently carry a move.
Hence some listed brick has no move. Remove the old move, which is
permitted by conformality, and apply the listed move at this untouched
brick. The linking contribution is unchanged, and the cost cannot
increase. Moves on as yet unprocessed outside bricks remain conformal.
Every exchange reduces their total number by one. The argument never
combines two independently selected moves at a new brick.
\end{proof}

For a choice brick, we enumerate the candidate moves directly.
An option $j$ replacing the baseline option $j_i$ contributes the record
\[
    (A_i e_j-A_i e_{j_i},\ c_{ij}-c_{i j_i},\ i,\ j).
\]
Sort by increment and brick, discard all but a cheapest option per pair,
and keep the cheapest $P_0$ distinct bricks for each nonzero increment.
This generates at most one record per input option. Discarding a zero
increment is safe since the baseline is an adjusted minimizer. For choice
bricks the proof of Lemma~\ref{ip:exchange} permits retaining only the
listed alternatives and the baseline in each brick. Indeed, first
replace any alternative by a cheapest one for the same brick and
increment. Then apply the same exchange to every unlisted pair of
brick and increment, even when the brick belongs to another list.
A general brick may need several simultaneous changes. We therefore retain its local equations.

\subsection{Truncating signed columns}\label{ip:truncate}

For a retained general brick write $x_i=z_i+d_i^+-d_i^-$. Use separate
nonnegative integer variables with bounds $u_i-z_i$ and $z_i$, signed
columns $\pm(A_i,B_i)$ and signed costs $\pm c_i$. The local
right-hand side in each such brick becomes zero. Let $S_c$ denote
the retained choice bricks. Keep the listed options and the baseline
in each of them with their original linking columns and costs.
The residual linking right-hand side and objective constant are
\[
 b_{\rm res}=b_0-\mathbf A z+\sum_{i\in S_c}A_i z_i,\qquad
 c_{\rm const}=cz-\sum_{i\in S_c}c_i^\top z_i .
\]
Indeed the choice variables contribute their full values to both
residual sums, whereas the general bricks contribute only changes
from $z$. The original objective equals $c_{\rm const}$ plus the
residual objective.

We apply the grouping by signed columns of Chen, Mao, and
Zhang~\cite[Section~3]{cmzb} separately within each brick, including
the local rows in the column key. Let $D_0=P_0G_0$. For each distinct signed
column keep the cheapest $D_0$ available units, or all units if fewer exist.
A unit denotes one unit of the corresponding variable bound. Prefix
lengths in sorted cost order implement the truncation without expanding
large bounds. The solution of Lemma~\ref{ip:exchange} has total
$\ell_1$ displacement at most $D_0$. Realizing each signed column total
with cheapest units can only decrease its cost. Conversely every solution
of this truncated model maps to an original feasible point of the same
cost after the constant adjustment. Even if opposite directions are
both used, their separate bounds keep the net point in the box.

There are at most $2(2\Delta+1)^{r+s}D_0$ retained units per general brick.
Together with~\eqref{ip:S}, this gives at most $f(r,s)\Delta^{O(rs)}$
columns. The local equations are unchanged in number and the entries
are bounded by $\Delta$. The residual right-hand sides have bit length
$O(b+\log(2+|S|)+\log(2+R_0))$ per entry. This proves the size bound.
If no column remains, directly test the residual equations.

\subsection{Local optimization and bit complexity}\label{ip:local}

\paragraph{Preprocessing.}
Within each general type, group columns by their pair $(A_{\cdot j},B_{\cdot j})$.
There are at most $T=(2\Delta+1)^{r+s}$ groups. Within a group sort the
variables by cost, storing prefix sums of capacities and capacity-weighted
costs. A query for the minimum cost of a prescribed integral total in the
group fills the prefix with smallest costs and possibly part of the next
variable. Its value as a function of the total is discrete convex. Binary
search and prefix sums give $\operatorname{poly}(b)$ bit cost per query. All prefixes
have $O(b)$ bits up to constant factors. This preparation and eventual
expansion of the output cost $f(r,s)L b^{O(1)}$ bit operations.

\paragraph{Separation and rounding queries.}
For any price $p$ the adjustment is constant per unit within a column
group. The same sorted order therefore works throughout the algorithm.
Clear the price denominators to give an integral separable discrete
convex objective on the group totals. For the exceptional copies in
Section~\ref{ip:rounding}, add at most $r$ equations by using a bounded
slack for each interval of linking values. The resulting problem has
at most $r+s$ rows with entry bound $\Delta$. Its explicit description,
oracle query time, and output bit lengths are bounded by
$\operatorname{poly}(T,r,s,b)$. We use the oracle model of \cite[Theorem~1]{js}
with $\eta=1$, which costs
\[
  f(m)\Delta^{2m}\operatorname{poly}(I)
\]
for $m$ rows when $I$ bounds input length, query time, and output length.
Here the sorted lists are shared read-only tables accessed by the value
oracle. In particular, a call does not copy the entire table. Zero matrices can be handled
directly. A price query scans the options in each choice brick.
Each query to a general type thus costs $f(r,s)\Delta^{O(r+s)}b^{O(1)}$.
For the dual oracle one needs only the cost, linking vector, and
group totals. Assignments are realized by the prescribed sorted prefixes.
Only the $O(r+1)$ final assignments per type need expansion.

\paragraph{Computing the candidate lists.}
For each class of general bricks and each nonzero $w$ in the prescribed
box, solve
\[
\begin{aligned}
 \min\ &c_i^\top(d^+-d^-)\\
 \text{subject to }\quad
 &B_i(d^+-d^-)=0,\qquad A_i(d^+-d^-)=w,\\
 &\mathbf 1^\top(d^++d^-)\le G_0,\qquad
   0\le d^+\le u_i-z_i,\quad 0\le d^-\le z_i,\quad d^\pm\text{ integral}.
\end{aligned}
\]
The positive and negative directions use separate sorted profiles.
Build these once per class using the stored nondecreasing cost order
within each column group for positive changes and its reverse for
negative changes. There are at
most $r+1$ original assignments per type and only $r$ exceptional
copies, so these scans cost $f(r,s)Lb^{O(1)}$ in total. For
each signed column, taking a cheapest prefix realizes any fixed total.
The two directions may both use a coordinate. Cancellation leaves its
net value in the box and preserves the net cost. Conversely every eligible
move occurs via its positive and negative parts. This gives exactly the
minimum needed for that class. The problem has at most $r+s+1$ rows after
adding one slack variable, so it has the same asymptotic cost as a
separation query. The number of possible increments is
$(2H_0+1)^r=f(r,s)\Delta^{O(rs)}$. Each class contributes at most $P_0$ indices
per increment, even when its multiplicity is larger. Only the cheapest
list entries per increment need to survive. For choice bricks we instead
use the individual option records, without enumerating an increment box
for each brick.

Only a cost, an increment and indices are needed in the lists.
After selecting the indices, scan those bricks once to construct the
truncated columns. The number of classes and increments, the list
lengths and the cost per query give a total of
\[
 f(r,s)\bigl(L+n\Delta^{O(rs)}\bigr)b^{O(1)} .
\]
Indeed $r+s+1=O(rs)$, and the bit length of an index into an enumerated
list is polynomial in $r,s,b$. After solving the residual problem, expand
the selected prefixes and restore the untouched bricks. Evaluating the
original cost by summation also fits the stated bound. This completes
the proof of Proposition~\ref{ip:reduction}.

\subsection{Combining the reduction and the search}\label{ip:combine}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Apply Proposition~\ref{ip:reduction}. If it has not already settled
the instance, let $K$ denote the binary length of the residual problem.
Its row bounds are $r,s$ and its entry bound is at most $\Delta$.
Apply Proposition~\ref{prop:search} once to this problem. For some
absolute constant $a$ the search takes at most
\[
\begin{aligned}
 f(r,s)\Delta^{O(rs)}(1+K)^a
 &\le f(r,s)\Delta^{O(rs)}
             \bigl(1+f(r,s)\Delta^{O(rs)}b^{O(1)}\bigr)^a\\
 &\le f(r,s)\Delta^{O(rs)}b^{O(1)}
\end{aligned}
\]
bit operations. Raising the residual length to a fixed power adds
only $O(rs)$ to the exponent of $\Delta$. This includes all
threshold queries in Proposition~\ref{prop:search}. Infeasibility
transfers to the original problem. Otherwise we lift the optimal tuple
and restore the objective constant. Since $n\ge1$, the search cost
is absorbed by the $n\Delta^{O(rs)}$ term in the reduction and
recovery bound, proving~\eqref{eq:det-time}.
\end{proof}

Repeated general bricks allow a sharper bound.
Let $q$ count distinct tuples $(A_i,B_i,b_i,u_i,c_i)$ among general
bricks, including column order. The same algorithm takes
\[
              f(r,s)\bigl(L+(q+1)\Delta^{O(rs)}\bigr)b^{O(1)}
\]
bit operations. Each general type uses at most $r+1$ starting
assignments before rounding, and there are at most $r$ exceptional
copies in total. Thus at most $(r+1)q+r$ classes require candidate
lists. Choice bricks contribute one record per option. When $q=0$
all bricks are choice bricks, but the residual instance can still
require one search. This accounts for the additional unit in $q+1$.

\section{Separable discrete convex objectives}\label{sec:convex}

We prove Theorem~\ref{th:convex} by reducing~\eqref{intro:eq:convex}
to one instance of Theorem~\ref{th:main}. The reduction has two
ingredients. A bound on the distance from a reference tuple to an
optimum limits how many marginal costs we need for each column.
A relaxation over distributions gives a reference tuple with this
property. We first develop the two ingredients for a system with
few equations, since computing the reference tuple for the full
problem requires minimizing adjusted convex costs in each brick.

\subsection{Representing bounded changes by binary variables}\label{cv:units}

We use the two-increment case of separable convex
superadditivity~\cite[Proposition~8]{theory}. For a separable
discrete convex function $\psi$ and conformal displacements $h,k$ we have
\begin{equation}\label{cv:conformal}
          \psi(z+h)+\psi(z+k)\le \psi(z)+\psi(z+h+k)
\end{equation}
whenever $z$ and $z+h+k$ are in the box. Indeed, in each coordinate
the cost of taking the $h$-steps can only increase if we first take
the $k$-steps in the same direction. For negative steps this follows
by reading the forward differences in reverse order and negating them.
Adding an affine function to $\psi$ preserves~\eqref{cv:conformal}.

The use of binary variables for successive marginal costs appears in
Hochbaum and Shanthikumar~\cite[Section~2]{hs}. Jansen and
Schumacher~\cite[Section~3.1 and Lemma~20]{js} represent the
marginal lists implicitly. We start at a reference point in
the box, allow both directions and share a single truncation
bound across all lists with the same signed column.

Let $C\in\Z^{m\times w}$ have columns $C_j$, let
$u\in\Z_{\ge0}^w$, and fix a truncation bound $K\in\Z_{\ge0}$.
On the integer box $0\le y\le u$ let
$\psi(y)=\sum_j\psi_j(y_j)$ be separable discrete convex.
Fix an integral reference point $z$ in this box. For each $j$ form two implicit
lists of binary variables, which we call units. Unit $q$ in the
list of sign $\sigma\in\{-1,1\}$ has column and linear cost
\begin{equation}\label{cv:marginal}
   \sigma C_j,\qquad
   \mu^\sigma_{j,q}
        =\psi_j(z_j+\sigma q)-\psi_j(z_j+\sigma(q-1)).
\end{equation}
The positive list has length $u_j-z_j$ and the negative list has
length $z_j$. Both are in nondecreasing cost order, starting at
$q=1$. For each distinct resulting column, retain its $K$ cheapest
units across all lists, or all its units if there are fewer than $K$.
Store the source coordinate and sign of each retained unit for lifting.

\begin{lemma}[Truncating marginal costs]\label{cv:truncation}
For any $h\in\Z^w$ with $z+h$ in the box and $\normIP{h}_1\le K$,
a selection of at most $\normIP{h}_1$ retained units has column sum
$Ch$ and cost at most $\psi(z+h)-\psi(z)$. Conversely, any selection of $a$ retained
units of cost $c'$ and column sum $v$ gives a displacement $h$ with
\[
 0\le z+h\le u,\qquad Ch=v,\qquad
 \normIP{h}_1\le a,\qquad \psi(z+h)-\psi(z)\le c'.
\]
\end{lemma}
\begin{proof}
Realize $h$ by taking a prefix of one list in each changed coordinate.
The costs telescope. For each resulting column, replace its chosen
units by the same number of cheapest units of that column. At most
$K$ units of any column are needed.

Conversely, if $a_j$ positive and $d_j$ negative units come from
coordinate $j$, put $h_j=a_j-d_j$. The two list lengths ensure the
box bounds. The column sum is unchanged, and the norm can only
decrease by cancellation. By prefix ordering, the selected units
at $j$ cost at least
\[
 \psi_j(z_j+a_j)+\psi_j(z_j-d_j)-2\psi_j(z_j)
   \ \ge\ \psi_j(z_j+a_j-d_j)-\psi_j(z_j).
\]
The inequality follows by comparing the $d_j$ forward differences
starting at $z_j-d_j$ with those starting at $z_j+a_j-d_j$.
Summing proves the claim.
\end{proof}

To find the cheapest units without expanding the lists, group the
nonempty lists by signed column and put their first units
in a minimum heap for each group. After extracting a unit, advance
only its list. For $\normIP{C}_\infty\le\Delta$ the signed columns
belong to $[-\Delta,\Delta]^m\cap\Z^m$, so there are at most
$(2\Delta+1)^m$ heaps and at most $K$ extractions per heap.
If $\beta$ bounds the bit lengths of the data and answers and
covers $\log(2+w)$ and $\log(2+K)$, sorting the heads and processing
the heaps takes
\begin{equation}\label{cv:heap}
        f(m)\bigl(w+(2\Delta+1)^m K\bigr)\beta^{O(1)}
\end{equation}
bit operations for queries of cost $\beta^{O(1)}$. We never have to
enumerate an entire long list to obtain its first few entries.

\subsection{A local solver for many variables and few equations}\label{cv:local}

To use exact separation we need a bound on the heights of oracle
values. This bound can be obtained from the oracles. Each univariate
function attains its maximum at an endpoint. A minimum occurs just
before the first nonnegative forward difference, or at the right
endpoint if all differences are negative. Binary search and the two
endpoint queries therefore suffice, with one query for a singleton.
Over the original instance this costs $L b^{O(1)}$ bit operations.

\begin{lemma}[Local convex optimization]\label{cv:few}
For $m\ge1$, let $C\in\Z^{m\times w}$, $d\in\Z^m$ and
$u\in\Z_{\ge0}^w$, with $\normIP{C}_\infty\le\Delta$ for an integer
$\Delta\ge2$. Consider minimizing $\psi(y)=\sum_j\psi_j(y_j)$
over $Cy=d$, $0\le y\le u$, $y\in\Z^w$, where each $\psi_j$
is integer valued, has nondecreasing forward differences and
is given by an exact value oracle.
Let $\beta$ bound the bit lengths of the
local data and answers, including $\log(2+w)$ and $\log(2+\Delta)$,
and suppose each query costs $\beta^{O(1)}$. One can find an optimum or report
infeasibility deterministically in
\[
                   f(m)\bigl(w+\Delta^{O(m)}\bigr)\beta^{O(1)}
\]
bit operations.
\end{lemma}
\begin{proof}
Regard the coordinates as $w$ individual bricks, with $m$ linking
equations and no local constraints except their bounds. Minimize
$\mathbb E[\psi(y)]$ over distributions on integral box points
satisfying $\mathbb E[Cy]=d$. A dual inequality at a point $y$ is
\[
                 v\le \psi(y)+p^\top(Cy-d).
\]
For a given price $p\in\R^m$, separation minimizes
$\psi_j(q)+(p^\top C_j)q$ in each interval by binary search on
forward differences. Each inequality has $O((m+1)\beta)$ bits.
The mixture recovery and reweighting in Section~\ref{ip:relax}
apply with one group per coordinate. They use
$\operatorname{poly}(m,\beta)$ separation calls, each taking
$w\operatorname{poly}(m,\beta)$ bit operations, and at most
$w\operatorname{poly}(m,\beta)$ further bit operations.
An unbounded dual proves infeasibility. Otherwise the optimal
mixture has at most $m$ coordinates with nontrivial marginals,
and each marginal is supported on adjusted minimizers.

These minimizers form an integer interval in each coordinate.
Rounding the means down gives an adjusted minimizer $z$ with
$\normIP{d-Cz}_\infty\le m\Delta$. We claim that, if feasible,
the problem has an optimum within distance
$K=(2m^2\Delta+1)^m$ of $z$ in $\ell_1$. Choose a nearest optimum
$x$ and decompose $x-z$ into conformal signed unit steps. If a
nonempty subfamily sums to $h$ with $Ch=0$, then
\[
 \psi(x)-\psi(x-h)\ge\psi(z+h)-\psi(z)\ge0
\]
by~\eqref{cv:conformal} and adjusted minimality at $z$. Reversing
the subfamily at $x$ contradicts the choice of $x$. Thus, unless
$z$ is already feasible and optimal, appending $Cz-d$ to the
column increments gives a minimal zero sum. All terms are integral
and have $\ell_\infty$-norm at most $m\Delta$. In a Steinitz
ordering the partial sums before the final return to zero are
distinct lattice points in $[-m^2\Delta,m^2\Delta]^m$.
There are at most $K$ such points.

Apply Lemma~\ref{cv:truncation} with this $K$ and solve the binary
linear problem with right-hand side $d-Cz$. Each feasible selection lifts to
a box point satisfying $Cy=d$. The nearby optimum, if one exists,
can be represented by retained units. Thus the binary optimum plus
$\psi(z)$ is the original optimum, and any binary optimum lifts. There are at most $(2\Delta+1)^m K$
variables. Since $\log(2+K)\le f(m)\beta$, the list construction
in~\eqref{cv:heap} has the stated cost. The binary input length is
$f(m)\Delta^{O(m)}\beta^{O(1)}$, so the linear few-row algorithm
of Section~\ref{intro:tools} fits the same bound. For a zero matrix,
test the right-hand side and minimize each function independently.
\end{proof}

\subsection{A nearby optimum for the full problem}\label{cv:near}

We return to~\eqref{intro:eq:convex}. Use $G_0,H_0,R_0,P_0$
from Section~\ref{ip:rounding} and $D_0=P_0G_0$ as in
Section~\ref{ip:truncate}. We minimize
\begin{equation}\label{cv:relax}
   \mathbb E[\varphi(x)]\qquad
   \text{subject to }\quad
   \mathbb E[\mathbf A x]=b_0,\quad
   x\text{ distributed on }Y_{\rm init}.
\end{equation}
Taking brick marginals gives the configuration LP of Knop
et al.~\cite{high} with unit multiplicities. Conversely, the
product of the marginals preserves the expected linking sum
and cost by separability. We evaluate the cost at each integral tuple before taking the
expectation. For example, equal weights on $0$ and $2$ give expected
cost $2$ for the function $q^2$, although the mean has cost $1$.

\begin{lemma}[Reference tuple and proximity]\label{cv:prox}
In $f(r,s)(L+n\Delta^{O(rs)})b^{O(1)}$ bit operations we can
report infeasibility or find a tuple $z\in Y_{\rm init}$ and a
price $p$ such that
\[
 z_i\in\arg\min_{y\in X_i}\{\varphi_i(y)+p^\top A_i y\},
 \qquad \normIP{b_0-\mathbf A z}_\infty\le R_0 .
\]
If the instance is feasible, some optimum $x$ differs from $z$
by at most $P_0$ moves of norm at most $G_0$, conformally in
each brick. In particular $\normIP{x-z}_1\le D_0$.
\end{lemma}
\begin{proof}
Test the fibers for emptiness first. Apply Section~\ref{ip:relax}
to~\eqref{cv:relax} with each brick in its own group. The dual
maximizes $v$ subject to
\[
       v\le\varphi(x)+p^\top(\mathbf A x-b_0)
                     \qquad(x\in Y_{\rm init}).
\]
Separation minimizes $H_i(y)=\varphi_i(y)+p^\top A_i y$ on
each $X_i$. The dual inequalities have $O((r+1)b)$ bits. If the
dual is unbounded, no feasible tuple exists. Otherwise the same
reweighting preserves the expected linking sum and leaves at most
$r$ mixed bricks. Every supported point minimizes $H_i$ and at
most $r+1$ points occur in any one brick.

To round the mixed bricks, we first show that the required changes
preserve local optimality. Let $a,a'$ minimize $H_i$ and write $a'-a$ as a conformal sum
of short local kernel vectors as in Section~\ref{ip:rounding}.
For any subsum $h$, both $a+h$ and $a'-h$ are locally feasible.
Applying~\eqref{cv:conformal} to $h$ and $a'-a-h$ gives
\[
        H_i(a+h)+H_i(a'-h)\le H_i(a)+H_i(a').
\]
Both new points are therefore minimizers. This is the property
needed in the rounding argument of Lemma~\ref{ip:round}. For a
mixture of two points the vertex rounding there changes the linking
mean by at most $rH_0$. At most $r$ merges give an error at most
$r^2H_0$ per mixed brick, hence at most $R_0$ in total.

For a mixed brick with mean linking vector $v_i$, find the
required minimizer of $H_i$ by adding
$\normIP{A_i y-v_i}_\infty\le r^2H_0$ and rounding the interval
endpoints inward. The preceding argument guarantees the unrestricted
minimum is attained in this box. Each linking interval uses one
bounded slack with zero cost. Both separation and rounding now use
Lemma~\ref{cv:few} on at most $r+s$ rows. With no rows, direct
univariate minimization suffices. After clearing the price denominators
by a common positive multiplier, the adjusted functions are integral
and discrete convex. Their values, query times and the extra
right-hand sides have bit complexity polynomial in $r,s,b$ by the
price and weight bounds of Section~\ref{ip:relax}.
Each pass consequently costs
$f(r,s)(L+n\Delta^{O(r+s)})b^{O(1)}$. There are only
$\operatorname{poly}(r,b)$ passes and $r+s\le2rs$.

To prove the proximity bound, take a nearest optimum $x$ and use the same conformal decomposition
in each brick. For a subfamily with total displacement $h$ satisfying
$\mathbf A h=0$, adjusted minimality and~\eqref{cv:conformal} imply
\[
  \varphi(x)-\varphi(x-h)\ge\varphi(z+h)-\varphi(z)\ge0.
\]
A nonempty such subfamily would give a closer optimum or a strict
improvement. Thus every move has nonzero linking increment and no
nonempty subfamily has zero linking sum. The last paragraph of the
proof of Lemma~\ref{ip:few} now gives at most $P_0$ moves.
\end{proof}

\subsection{One call to the linear algorithm}\label{cv:finish}

\begin{proof}[Proof of Theorem~\ref{th:convex}]
Find $z$ by Lemma~\ref{cv:prox}. If $\mathbf A z=b_0$, adjusted
minimality proves optimality. Otherwise, in each brick $i$ apply
Lemma~\ref{cv:truncation} with $\psi=\varphi_i$, reference $z_i$,
$K=D_0$, and stacked columns
\[
                 C_j=\begin{pmatrix}(A_i)_{\cdot j}\\ (B_i)_{\cdot j}\end{pmatrix} .
\]
Every variable in the new instance represents a change from $z$,
including in choice bricks. The local right-hand sides are zero
and the linking right-hand side is $b_0-\mathbf A z$. The signed
columns preserve the entry bound $\Delta$, and no row is added.

If the original instance is feasible, Lemma~\ref{cv:prox} gives an
optimum within distance $D_0$ of $z$. Representing that optimum in
each brick gives a feasible binary selection of cost at most
$\mathrm{OPT}-\varphi(z)$. Conversely, every feasible binary selection
of cost $c'$ lifts to an original feasible tuple of cost at most
$\varphi(z)+c'$. Thus feasibility is equivalent and, in the feasible
case,
\begin{equation}\label{cv:value}
                 \mathrm{OPT}=\varphi(z)+\mathrm{OPT}_{\rm bin}.
\end{equation}
In particular, every optimal binary selection lifts to an optimum.

Each brick has at most $(2\Delta+1)^{r+s}D_0$ binary variables and
$D_0=f(r,s)\Delta^{O(rs)}$. By~\eqref{cv:heap}, constructing the
lists and lifting the solution together take
$f(r,s)(L+n\Delta^{O(rs)})b^{O(1)}$ bit operations. Empty bricks
can be omitted and a residual with no columns is tested directly.
Write $L',n',b'$ for the parameters of the binary instance. We have
\[
    L'\le f(r,s)n\Delta^{O(rs)}b^{O(1)},\qquad
    n'\le n,\qquad b'\le f(r,s)b .
\]
Indeed the costs are differences of two oracle values, and the
residual right-hand side has norm at most $R_0$. The bound on
$\log(2+L')$ follows from $\log(2+n),\log\Delta=O(b)$.
Source indices and signs are stored separately for lifting.
The linear call therefore costs at most
\[
 f(r,s)\bigl(L'+n'\Delta^{O(rs)}\bigr)(b')^{O(1)}
 \le f(r,s)n\Delta^{O(rs)}b^{O(1)} .
\]
Adding the construction and lifting costs proves the theorem.
The reduction processes each brick separately and needs no test
for equality of two oracle functions.
\end{proof}

More generally, suppose that a common parameter $I$ bounds the explicit input
length, the query time and the answer length as in~\cite{js}.
Charging each query its actual time in the preceding analysis gives
$f(r,s)\Delta^{O(rs)}\operatorname{poly}(I)$.
The query-time assumption in Theorem~\ref{th:convex} gives the
finer accounting in terms of $L$ and $b$.

\clearpage
\section{Residual search and local row bounds}\label{search:I}

We now prove Proposition~\ref{prop:search}. We allow a larger
bound on linking coefficients in this proof because even a short
change in a single brick may have a large linking increment.
In Sections~\ref{search:I}--\ref{search:X} we use $d$ for
the dimension of the linking space and $r$ for the local row
bound. The correspondence for the instance in the proposition is
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Quantity & Sections~\ref{intro:model}--\ref{sec:convex} & Residual search proof\\
\midrule
Linking dimension and block & $r,\ A_i$ & $d,\ D_i$\\
Local row bound and block & $s,\ B_i$ & $r,\ A_i$\\
Common coefficient bound & $\Delta$ & $N$\\
Total number of variables & $N$ & $m$\\
Large scale in Section~\ref{intro:plan} & $\mathcal S$ & $s$\\
\bottomrule
\end{tabular}
\end{center}
Here $n$ and $L$ count the blocks and the bits of the instance
passed to the search. The term \emph{block} here refers to one brick.

\subsection{Search input and threshold queries}\label{search:model}
For $i=1,\ldots,n$ let $A_i\in\Z^{\ell_i\times t_i}$ with $\ell_i\le r$,
$D_i\in\Z^{d\times t_i}$ and $u_i\in\Z_{\ge0}^{t_i}$. We use
\[
 X_i=\{x_i\in\Z^{t_i}: A_ix_i=b_i,\quad 0\le x_i\le u_i\},
 \qquad Y_{\rm init}=\prod_{i=1}^n X_i .
\]
The input has integral right sides $b_i,b_0$. Given signed integral costs $c$, we minimize $cx$ subject to
\begin{equation}\label{search:eq:program}
                 x\in Y_{\rm init},\qquad \sum_iD_ix_i=b_0 .
\end{equation}
Matrices need not be repeated and the widths $t_i$ may vary.
Take $d,r\ge1$ and $N\ge2$ integral. We allow
$\|A_i\|_{\max}\le N$ and $\|D_i\|_{\max}\le N^r$,
where the norm is the largest absolute entry.
In particular a common bound $N$ is covered. Empty row systems
may be padded with zeros. Finite integral lower bounds can
be translated to zero. The total binary length is $L$, and
$f$ denotes a computable parameter function that may change
between occurrences.

In this notation we prove the bound
\begin{equation}\label{search:bound}
              f(d,r)N^{O(rd)}(1+L)^{O(1)} .
\end{equation}
The factor $N^{O(rd)}$ covers both the number of nodes and
the coefficient dependence of the work at each node.
We solve threshold queries $cx\le b_c$ and return a feasible
tuple on a positive answer. Binary search on the finite
cost range takes a polynomial number of such queries.
Throughout, $x$ denotes a hypothetical solution to one
threshold query on the shortened instance. If there is an
original solution meeting the threshold, an original optimum
also meets it and the box reduction retains such an optimum.
Only verified tuples are ever output.

\subsection{Organization of the proof}\label{sec:plan}
The product of the block fibers is simple to optimize over
until one imposes the linking equations. We keep a computable
product $Y$ with a smaller product $Y^-$ inside it. An unknown
solution may have to use a different pattern of fixed counts
in some blocks. A corrected product $Y^p$ permits this, with
a witness in $Y^-$ and a lattice offset relating its label to
the affine target $H$. The corrected product occurs only in
proofs. All searches use known data.
\begin{enumerate}
\item We specify the local integer optimization calls using
a separate bound for each row. A mixed-radix expansion
reduces these calls to the few-row algorithm of
Section~\ref{intro:tools}. Shortening the boxes first
bounds the range of price scales.
\item The alphabet of short physical changes provides label
coordinates. A new alphabet can change the dimension.
The affine target and a lattice cover transport the possible
errors. A pair of bounded residues implements all the upper
tests on one representative in each block.
\item To compare two loads in a local block we remove positions
of small available margin and reflect integer means to a
common fiber. This gives both a bound on endpoint departures
and a way to certify many cheap changes.
\item A batch scans modular rows at a fixed price. A high
report supplies cheap changes, permitting recovery in a
residue class. Their use on the full corrected entry product
is justified in Section~\ref{sec:high}. Recovery failure on a
ray yields a low batch, a split, or a price whose cap can
be used to restrict the alphabet.
\item A segment of prices includes a contribution from the
previous step. A width argument finds a thin cap or gives
a weak price whose low report or split can be used. The
cost terms cancel in suitably rescaled differences of prices.
The resulting affine rows can be grouped to relative accuracy
using a common point in half copies of the caps.
\item A known nonnegative record and an upper endpoint
approximate a true active price. On a bounded list of blocks
we treat the upper coefficient by one common subdivision.
In the remaining blocks we search for a point satisfying
all earlier short price tests. Only a bounded number of
blocks can require individual treatment.
\item The local estimates and witness construction show
that the recorded price is still small
at later transfers. This justifies the regions used in
the price search. The final count uses containment of
the entire child region, so it includes unsuccessful
branches as well.
\end{enumerate}
In particular, the dependence of the price choice on the
local transition is an induction over entries. The geometric
calculation assumes the earlier records paid for, then
constructs the new price. The local transition pays for
that price before the next entry. The fixed-price scan can
be evaluated independently of any future price.

\subsection{The size of an augmented block}\label{tr:setting}
In one block take $r\ge1$ original equations with integer
coefficients of absolute value at most $N\ge2$ and finite
integer bounds. The algorithmic goal is a dependence of the
form $f(d,r)N^{O(rd)}\operatorname{poly}(L)$ in the presence
of $d$ linking equations. Here $L$ counts all binary data.
We consider adding $r_0-r$ more local equations whose coefficients
have magnitude at most one, allowing $r_0$ to be any fixed function
of $d,r$. In particular the new equations can involve overlapping
sets of old variables. Their right hand sides can be large.
Write $A$ for the augmented matrix and take
\[
 S=\operatorname{diag}(N^{-1}I_r,I_{r_0-r}),\qquad
 G=(8r_0+5)^{r_0}N^r,\qquad
 J=(2N+1)^r3^{r_0-r}.
\]
We use the conformal decomposition underlying the Graver
basis~\cite{graver}. A packet is a nonzero integral kernel vector of length at most
$G$ in $\ell_1$. The number of distinct column types is at most
$J$. Both quantities are at most $f(r_0)N^r$.

\begin{lemma}\label{tr:packet}
Every integral kernel vector splits conformally into packets.
Every difference of integral points of the same box fiber thus
splits into changes of which any subset is applicable at the
initial endpoint and reversible at the other.
\end{lemma}
\begin{proof}
Divide the multiset of signed columns into minimal nonempty
zero sums. Apply the Steinitz rearrangement inequality
\cite{steinitz} in the norm $\|S\cdot\|_\infty$ to each such sum.
All partial sums have norm at most $r_0$. In the original integral
coordinates at most $(2r_0 N+1)^r(2r_0+1)^{r_0-r}\le G$ lattice points occur in the resulting
box. The partial sums before the final one are distinct by
minimality. No coordinate changed sign, which proves the
statement about subsets.
\end{proof}

\begin{lemma}[Proximity to a box optimum]\label{tr:prox}
Suppose the box fiber contains an integer point. Let $v$ be a
real optimal vertex at some linear objective, $\rho$ an optimal
load multiplier and $r_j'$ the resulting reduced costs.
If $x$ is integral at the same load, write $e$ for its excess
above the integer optimum. For any set of coordinates $I$ on
which $|r_j'|\ge a>0$, using the preferred endpoints,
\[
                      d_I(x)\le (4r_0+1)^{r_0} N^r+2r_0+e/a .
\]
Here $d_I$ is the sum of the distances to the indicated endpoints.
\end{lemma}
\begin{proof}
Move every fractional coordinate of $v$ to the next integer
toward $x$ to form $v'$. There are at most $r_0$ such coordinates.
Remove a maximum-cardinality zero sum from the list of signed
columns from $v'$ to $x$. Call its count change $g$. The leftover
list balances the sum of at most $r_0$ real column fractions.
Append those signed fractions, apply Steinitz in the same norm,
and delete the appended terms from the order. All partial sums
of the remaining ordered list are integral and have norm at most
$2r_0$. They are distinct by maximality of the removed sum.
Its complement therefore has size at most $(4r_0+1)^{r_0}N^r$.
Every nonzero reduced cost puts $v$ at the preferred endpoint,
so the contribution of $g$ to the cost is the sum of the
absolute reduced contributions. Since $x-g$ is integer feasible,
that contribution is at most $e$. On $I$ the removed portion
has length at most $e/a$, giving the claim. The inequality
extends to means by affinity of all the distances and of excess.
\end{proof}

\subsection{Rank losses measured after scaling the rows}\label{tr:rank}
For a rational column span $V$ define
\[
       \nu_S(V)=\det_{\rm rel} S(V\cap\Z^{r_0}),\qquad
       \nu_S(\{0\})=1 .
\]
The determinant is relative Euclidean volume in $SV$.
Use $P_0=\sqrt{r_0}$, so $\|S A_j\|_2\le P_0$ for all columns.

\begin{lemma}\label{tr:ratio}
For spans $W\subseteq V$ generated by columns of $A$ write
$k=\dim V-\dim W$. Then
\[
 N^{-r}\le\nu_S(V)\le P_0^{\dim V},
 \qquad
 1\le P_0^k\,\nu_S(W)/\nu_S(V).
\]
The $k$-volume of $k$ scaled columns projected to $SV\cap(SW)^\perp$
is at least $\nu_S(V)/\nu_S(W)$ whenever they extend $W$
to $V$.
\end{lemma}
\begin{proof}
Take an integer lattice basis of $V\cap\Z^{r_0}$.
A nonzero maximal minor after scaling has magnitude at least
$N^{-r}$ since at most $r$ of its rows are scaled. Euclidean
volume dominates this minor. Independent generating columns
span a sublattice and give the upper bound. Adjoin the $k$
columns to a basis of the integer lattice of $W$. The volume
after scaling is $\nu_S(W)$ times their projected volume.
They generate a sublattice of the scaled lattice of $V$,
so the product is at least $\nu_S(V)$. The upper bound on
the projected volume is $P_0^k$.
\end{proof}

\begin{corollary}\label{tr:chain}
Allow additive increases totaling $D_0$ including the initial
value in a nonnegative distance estimate. At each strict rank
decrease from $V$ to $W$ allow multiplication by
\[
                 (c_{r_0}P_0)^k\nu_S(W)/\nu_S(V),\qquad c_{r_0}\ge1.
\]
Along any nested chain the result is at most $f(r_0)N^rD_0$.
The conclusion allows new unit rows with a new slack column
at each insertion, followed by further deletions.
\end{corollary}
\begin{proof}
In the final ambient space lift each old span to its full
inverse image under deletion of later rows. Adjoining an equation
and a unit slack extends the current span to that inverse image
before deletions. Scaling the old rows and leaving the new ones
unscaled preserves its old covolume, by appending the new
coordinate axes to a lattice basis. Thus the chain of lifted
spans is nested. All factors are at least one, so charge the
whole additive sum at the beginning. The ratios telescope,
the sum of the rank losses is at most $r_0$, and
Lemma~\ref{tr:ratio} bounds the endpoints.
\end{proof}

\subsection{The local oracle for unequal row bounds}\label{tr:radix}
The number of small rows can exceed the number of original rows. We keep their coefficient bounds separate.

We use the following reduction for systems built from a single
block. Keeping the product of the row bounds small lets us
impose a parameter-dependent number of new equations.

\begin{prop}[Reduction to uniform coefficients]\label{tr:mixed}
Suppose bounded linear integer optimization with $k$ rows
of a common bound $\Delta\ge2$ costs
$f(k)\Delta^{O(k)}(1+L)^{O(1)}$.
If a bounded integer program with a linear objective has
$m$ rows of respective absolute coefficient bounds
$\Delta_1,\ldots,\Delta_m\ge1$, its bit cost is at most
\[
             f(m)\left(\prod_i(1+\Delta_i)\right)^{O(1)}
                                      (1+L)^{O(1)}.
\]
Thus $r$ rows with bound $N$, $O(d)$ more with bound
$f_0(d,r)N^{O(r)}$, and any parameter number of unit rows give
$f_1(d,r)N^{O(rd)}(1+L)^{O(1)}$ for $d\ge1$.
\end{prop}
\begin{proof}
For $m>0$ take the least integer $b\ge2$ with
$b^m\ge\prod_i(1+\Delta_i)$. Express each coefficient in row
$i$ in $k_i=\lceil\log_b(1+\Delta_i)\rceil$ signed digits
of magnitude at most $b-1$. Write $c_{ij}$ for the digit row
at position $j$ counted from zero, and $b_{ij}$ for the
corresponding right hand side digit, leaving its full signed
quotient in the top row. Impose
\[
            c_{ij}x+v_{ij}-b v_{i,j+1}=b_{ij},
  \qquad v_{i0}=v_{i,k_i}=0 .
\]
For the right hand side one can use remainders between zero
and $b-1$ below the top. Successive integer divisions produce
the carries for any solution of the original row. Conversely
the sum weighted by $b^j$ reconstructs that row. If variable
bounds are $\ell,u$, each carry has magnitude at most
$2+2\sum_a\max(|\ell_a|,|u_a|)$, by the recurrence below
the top digit. Assign zero cost to the carries.

We have $\sum_i k_i\le2m$ and
$b^m\le2^m\prod_i(1+\Delta_i)$. Apply the uniform
bound in the hypothesis to at most $2m$ equations of bound $b$.
The expansion gives the asserted product of row bounds to an
absolute power. All extra
integers have polynomial bit length. With no equations the
linear objective separates.
\end{proof}

The algorithm of Jansen and Schumacher~\cite[Theorem~1]{js}
with $\eta=1$ supplies the hypothesis of Proposition~\ref{tr:mixed}.
In particular, $O(r)$ rows of bound $N$, a parameter-dependent
number of unit rows, and $O(d)$ rows of bound $f(d,r)N^{O(r)}$
have product of row bounds at most $f(d,r)N^{O(rd)}$.
Replacing every row bound by the largest one would lose this estimate.

\subsection{Parameters and the two price scales}\label{sec:scales}
We give generous separations between elementary bounds so that
dependencies on the parameters can be checked. Put
\[
 \begin{gathered}
 p_*=5+2000r(d+1)^2,\qquad
 p_{\rm all}=(8d+4)p_*,\qquad r_0=2(r+80d p_{\rm all}+1),\\
 F_0=2^{10^6(r_0+d+1)^8},\quad
 P_*=F_0^{100(d+1)}N^{2r},\quad s=P_*^{10^6},\qquad
 u_*=F_0^{2000}\left\lceil N^{1/(d+1)^2}\right\rceil,\\
 D_*=P_*^{100},\qquad K=P_*^{300},\qquad Z_*=P_*^{1000},\qquad
 E_*=s^{80000},\\
 B=s^{1000000},\quad R=P_*^{250}B,\quad D=s^{10}R,
 \quad W=s^{100} B,\qquad U=u_*^{16}B .
 \end{gathered}
\]
Here $B$ is the height scale of a new price cap and $U$ bounds
the most recent recorded price. $W$ is the radius of
the search region in label space. We use $K$ for short changes in
counts, $R$ for a witness distance, and $D$ for a transfer in
label space. $Z_*$ sets the smallest reduced cost that requires a
new inequality. All of these quantities are at most
$f(d,r) N^{O(r)}$. Most importantly
\[
    u_*^{O(d^2)}\le f(d,r)N^{O(1)},\qquad
    2\le u_*\le P_*^{2001},\qquad
    1+\lceil\log_{u_*} Z_*\rceil\le p_* .
\]
There are at most $8d+4$ charged primitive prices per real step. The definition of $r_0$ precedes the choice of $F_0$. The last
inequality follows separately for the parameter and $N$ factors
of $Z_*$. We use a common $G,J$ from Section~\ref{tr:setting}
for all submatrices. Both are at most $P_*$.

The maximum number of restrictions used in any prefix is
\[
     m_* = 2+\lceil\log_{3/2}(s^{3d})\rceil+400d
               \le\min(P_*^2,u_*) .
\]
The bound involving $u_*$ follows from $\log N\le
(d+1)^2 N^{1/(d+1)^2}$ for natural logarithms and the factor
$F_0^{2000}$. We allow at most $80d$ real price restrictions,
each adding at most $p_{\rm all}$ inequalities per block in reduced
cost bands. In addition each block can receive inequalities
when a rank actually drops. The number of these will be at most
$r+80d p_{\rm all}$. The path counts and the row bound are proved on
prefixes. Computations exceeding the stated budgets are discarded.
We use
\[
 \epsilon=s^{-33},\quad \delta_{\rm mod}=s^{-32},\qquad
 \tau=B s^{-2000},\quad t_0=B s^{-1000}.
\]
Write $M=s^{20000}$ for the segment bound and use $s^{16000}$
for the coefficient change at a weak price.
The quantities $\tau,t_0$ are radii in the geometry of the price caps.
All lengths, cardinalities and rational ceilings can be implemented
by integer comparisons. For instance one can take the least positive
integer with $(d+1)^2$-th power at least $N$ in $u_*$.

\subsection{A guide to the state of the search}\label{sec:map}
A path in the search tree need only preserve one unknown
threshold solution. The search itself never guesses the set
of blocks where this solution differs from a reference.
The following distinctions are useful when tracing a path.

\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}p{.21\linewidth}XX@{}}
\toprule
Object & Available to the algorithm & Used to prove coverage\\
\midrule
Block counts
& An outer and an inner reference, with a common anchor.
All completions of an admitted pattern are available.
& A tuple $x$ with canonical slacks, a nearby witness in the
inner reference and a correction on selected blocks.\\
Labels
& A set of physical letters, coordinates for them, the lattice
$\Lambda$ and the affine target $H$.
& An offset in the lattice bringing the witness to $H$,
and corrected labels for changes at $x$.\\
Prices
& The most recent record $F$, a part $\mathsf I$ of it,
an upper price $\mathsf B$, a slope $\lambda_*$ and saved
earlier tests with their pending or fixed scalar choices.
& A true price $\Theta$ with small excess at $x$ and a
coefficient $t$ in $[0,1]$. On the reference,
$F+t\mathsf B$ approximates its increments.\\
Blocks
& Flags fix a whole pattern. Tracking adds a block
to the common subdivision for the parameter $t$.
& Exceptions can require a correction while still ordinary.
The argument bounds their number without identifying them.\\
\bottomrule
\end{tabularx}
\end{center}

The search uses three operations. A \emph{split} adds an equation on the label without
changing a reference. A \emph{modular restriction} tests
a label row modulo one, removing some letters. A
\emph{real restriction} installs a price and sometimes
also removes letters. Each restriction can change the
reference. Several modular restrictions at one price
form a batch. A high report ends such a calculation
with enough changes for recovery. Only the low report
commits the corresponding restrictions when chosen.

The price estimates depend on the product being considered.
For assignments $y,z$ in the reference we bound the error
in a price \emph{difference} by a small fraction of
$F(y)+F(z)$ and one label reading. A corrected assignment
may have a pattern excluded from that reference. There
we use a different fact. Changes preserving all marked
positions can be read on the raw kernel using the
reduced costs of earlier prices. Sections~\ref{sec:comparison}
and~\ref{sec:upper-exchange} explain where each estimate
is used.

To bound the size of the search tree, we must account for choices
along an entire path. The label dimension and the number of real restrictions
are both $O(d)$. Thus an independent choice from
$s^{O(d)}$ possibilities at each such restriction
could be too expensive. There are three savings.
Changes of label lattice use a ratio of normalized volumes.
The price list is reduced using volumes of caps.
Finally the local subdivisions are shared across blocks.
The proof combines these counts in Section~\ref{sec:count}.

\subsection{Shortening the boxes before searching}\label{bits:box}
Let $m=\sum_i t_i$ and put
\[
          H_0=G N^r,\qquad
          H_1=d(d+1)H_0,\qquad
          H_2=G(2d H_1+1)^d .
\]
These symbols are local to this section. A block of width zero
is feasible exactly when its local right-hand side is zero.
Check and remove such blocks, reporting infeasibility if a check
fails. If $m=0$, it remains to test $b_0=0$. Henceforth $1\le n\le m$.
The following reduction keeps binary capacities out of the
bound on the number of price scales. It is applied to the
residual instance only. Its polynomial dependence on the length
of that instance is allowed by Proposition~\ref{prop:search}.

\begin{lemma}\label{bits:shortbox}
One can detect infeasibility or replace the boxes by translated
boxes of side lengths at most $2H_2$, retaining some optimum
whenever one exists. The work is $f(d,r)N^{O(rd)}(1+L)^{O(1)}$.
\end{lemma}
\begin{proof}
Minimize expected cost on the finite product $Y_{\rm init}$
subject to $\mathbb E\mathbf D x=b_0$, where
$\mathbf D x=\sum_iD_ix_i$. An empty program proves
infeasibility. Separation in its dual is minimization of
$c+\lambda\mathbf D$ on the product, using the few-row
algorithm separately in each block. Take a basic minimizing
distribution on at most $d+1$ tuples and an optimal multiplier
$\lambda$. Each of these tuples minimizes $c+\lambda\mathbf D$
on the product.

Round this mean to one minimizing tuple $z$ with
$\|\mathbf D z-b_0\|_\infty\le H_1$. To combine two tuples,
partition their differences into conformal packets in each
block. Each packet has adjusted increment zero since it is
applicable at one minimizing tuple and reversible at the other.
Its linking change has maximum norm at most $H_0$. Interpolate
the packet multiplicities in their integer intervals at the
desired mixing fraction. Take a vertex preserving the resulting
$d$ sums. Round at most $d$ fractional multiplicities to their
neighboring integers. This gives error at most $d H_0$.
Combine the supporting tuples in succession at their relative
weights. Earlier errors contract, proving the stated bound.
Multiplicities can be obtained in binary by the procedure in
Section~\ref{sec:pair}, which uses Lemma~\ref{tr:packet} only.

Choose an optimum $x$ of the integer problem closest to $z$
in count distance, assuming one exists. Partition $x-z$
into conformal packets as before. No nonempty sublist has
linking sum zero. Its change would be nonnegative in adjusted
cost by comparison at $z$, hence nonnegative in cost. Removing
it from $x$ would improve the objective or the distance.
If the list is nonempty, append the one vector
$\mathbf D z-b_0$. This is a minimal zero sum in the integral
cube of radius $H_1$, since the complement of a proper zero
sum containing the appended vector would also be a zero sum.
Steinitz rearrangement and distinct partial sums give at most
$(2dH_1+1)^d$ terms. Thus $\|x-z\|_1\le H_2$.
Intersect the original intervals with $[z_j-H_2,z_j+H_2]$
coordinatewise and translate their lower bounds to zero.
Restore the translation and its constant cost at output.
\end{proof}

Write $\ell_c=\lceil\log_2(2+\|c\|_\infty)\rceil$ for the
largest cost length. After translation one may discard any
equality whose right side exceeds the absolute row range by
reporting infeasibility. Consequently the fresh tuple
coordinates, right sides, and tuple costs have bit lengths at most
\[
          f_0(d,r)\bigl(\ell_c+\log(2+m)+\log N\bigr).
\]
This bound concerns lengths of numbers. A local optimization
call still has access to its entire list of variables.

\subsubsection{A rounded tuple need not have the target}
Take two single-coordinate blocks with a zero local row,
bounds $0\le x_i\le U$ for $U\ge2$, equation $2x_1+3x_2=3$,
and cost $2Qx_1+(3Q+1)x_2$ with integral $Q>0$. Take the
multiplier $-Q$. The adjusted price is $x_2$ and the optimal
mean can mix $(1,0)$ and $(2,0)$ equally. Rounding to
$z=(2,0)$ preserves adjusted optimality at the cost of
one unit of linking error. The unique integer solution
$x=(0,1)$ has linking changes $-2,-2,3$ from $z$. There is
no nonempty zero sum among these three changes. Appending
the rounding error $1$ gives a minimal zero sum, exactly
as in Lemma~\ref{bits:shortbox}. Neither $Q$ nor $U$ enters
the length of this list.

\subsubsection{Which losses the parameters allow}
A useful way to compare the estimates is to take the logarithm
of their dependence on $N$, with $d,r$ fixed. The following
table lists the contributions before a parameter factor. We
use the actual exponents only to check that all needed gaps
can be made simultaneous.
\begin{center}
\begin{tabularx}{\linewidth}{@{}l l X@{}}
\toprule
Quantity & Exponent of $N$ & Role in the proof \\
\midrule
$G,J$ & at most $r$ & One kernel change and the number of types\\
$K$ & $600r$ & Carrying a whole ordinary pattern\\
$Z_*$ & $2000r$ & Converting a later count distance into a small
price change\\
$u_*$ & $1/(d+1)^2$ & The ratio between consecutive bands\\
$W/B$ & $2\cdot 10^8 r$ & The inverse error of a supporting row\\
$U/B$ & $16/(d+1)^2$ & The dilation paid at each price choice\\
\bottomrule
\end{tabularx}
\end{center}
For example, the number of bands needed between $1/Z_*$ and
one is bounded by a function of $d,r$. A position in a band
$[b,u_* b)$ has price contribution at most $u_* b$ per unit of
movement. If two assignments are each within $L'/b$ of the same
endpoints in that band, their total price difference on the
band is at most $2u_*L'$. This simple estimate, summed over
bands, replaces a power of $P_*$ in the dilation $U/B$.
Each band introduces a unit row, which is why the mixed
oracle and scaled determinant estimates are needed together.

Even for small $d,r$ the displayed constants give large powers.
The claimed improvement concerns the order of the exponent as
the parameters vary. These constants are not intended as
practical choices for implementation.

\section{Reference products and label coordinates}\label{search:II}

\subsection{Counts, letters and corrections}\label{core:sec:model}
Write $\mathbf D x=\sum_i D_i x_i$. Count distance is the
$\ell_1$ distance including all augmented coordinates.
We call a restriction \emph{modular} when it is driven by
a single phase test and \emph{real} when it installs a price.
Each of these can restrict the physical alphabet and change
the reference product. Splitting an affine equation on the
target does neither. The depth $j$ counts restrictions only.

\smallhead{Letters and labels}
A symmetric alphabet \(\arc\) starts as the integral cube of radius \(KN^r\) in dimension \(d\). Keep zero. The formal letters \(u_w\) for \(w\in\arc\) are taken modulo the rational span of all physical signed relations of length at most \(2s\). Put
\[
 C=\conv\{u_w:w\in\arc\},\qquad \Lambda=\Zspan\{u_w:w\in\arc\},
 \qquad F_{\rm ph}u_w=w,\qquad h=\rank\Lambda .
\]
Use \(\|e\|_C\) for the gauge and \(\|\mu\|_*=\max_{u\in C}|\mu u|\) for the dual norm. The number \(m(\arc)\) of physical sums of at most \(s\) letters satisfies
\(\binom{s+h}{h}\le m(\arc)\le s^{3d}\), so \(h\le4d\). Use determinant doublings (Section~\ref{core:sec:add}) to use \(h\) letters as axes. Thus \(C\) contains the unit crosspolytope and lies in \([-2,2]^h\).

\smallhead{Augmented equations}
Write
\[
 d_I(x)=\sum_{k\in I}|x_k-e_k|,\qquad e_k\in\{0,u_k\}.
\]
Such distances are affine on the box. New equations have the form
\begin{equation}\label{core:eq:permanent}
       d_I(x)+\sigma=C_0\quad\text{or}\quad
       d_I(x)+\sigma-e=C_0 .
\end{equation}
Here $0\le\sigma\le C_0$, and $0\le e\le\sum_{k\in I}u_k$
in the second form. All new counts are integral, with physical
column zero. Each set $I$ may involve positions from previous
rounds, including old slacks. Write $\widetilde X_i$ for the
integer fiber including all installed equations, initially $X_i$.
Use the second form with $e$ marked and fixed at zero in both
reference products. For the solution being carried choose
$e=(d_I(x)-C_0)_+$, $\sigma=(C_0-d_I(x))_+$. In a corrected
factor holding $e$ at this value, all completions in the
augmented box are allowed subject to its prescribed pattern.
In particular no minimality condition on $e$ is imposed on a
completion.

Use an inner reference product \(Y^-=\prod Y_i^-\) and an outer product \(Y=\prod Y_i\), with \(Y_i^-\subseteq Y_i\subseteq\widetilde X_i\). A common set \(\mathcal M_i\) of nonfree positions consists of fixed positions and a pool with a bound on total distance from specified endpoints. The pool bound is at most \(D_*\) for both products. A further test on the pattern on \(\mathcal M_i\) is given in Section~\ref{core:sec:nested}. All completions of admitted patterns on the other, raw, positions are allowed in \(\widetilde X_i\). The set \(\mathcal M_i\) grows and can include old slacks. We include even positions of zero capacity in algebraic packet tests. The diameter of allowed patterns in a block is at most \(2D_*\).

At the current anchor \(a\in Y^-\) the labels \(T_i\) vanish and \(F_{\rm ph}T_i(y_i)=D_i(y_i-a_i)\). Every reference pair in a block at distance at most \(K\) has label increment the letter of its physical change. At the same nonfree pattern use a linear map \(U_i\) on the raw kernel for increments. It gives the prescribed letter on every algebraic raw packet, a nonzero integral raw kernel vector of length at most \(G\), even if the current intervals prohibit that packet. Write \(T(y)=\sum_i T_i(y_i)\) and \(Z=\conv T(Y)\).

Use Lemma~\ref{tr:packet} to partition any block difference conformally into packets. The same argument partitions any algebraic kernel vector. In the reference combine all packets meeting the marked set into one piece. It has length at most \(2GD_*<K\). All subsets of the resulting pieces are feasible from the first endpoint and reversible at the second, with additive label increments.

\smallhead{Targets and corrections}
A node stores a physical origin \(\mathfrak o\in\Z^d\) and a rational affine space \(H\) of allowed labels. Every \(v\in H\) has \(\mathfrak o+F_{\rm ph}v\in \{b_0\}\). Initially \(Y_i^-=Y_i=X_i\), \(\mathcal M_i=\varnothing\), \(\mathfrak o=\mathbf D a\) for any feasible block tuple \(a\), and \(H=\{v:\mathfrak o+F_{\rm ph}v\in \{b_0\}\}\). An empty block ends the algorithm. Write \(w_0=\mathfrak o-\mathbf D a\).

A correction \(p\) selects blocks with \(r_i\in Y_i\), \(r'_i\in\widetilde X_i\) and
\[
   \sum_{i\ {\rm selected}}(1+\|r_i-r'_i\|_1)\le R,\qquad
      w_p=\sum_{i\ {\rm selected}}D_i(r'_i-r_i).
\]
In each such block \(Y_i^p\) permits every completion in \(\widetilde X_i\) of the nonfree pattern of \(r'_i\). Use
\[
            T_i^p(x_i)=T_i(r_i)+U_i(x_i-r_i')_{\rm raw}
\]
there, keeping \(Y_i,T_i\) elsewhere. At restriction depth \(j\) include in the correction an offset
\[
 o\in\Lambda\cap H_j\wh C,\quad H_j=(1+j/s)s^2(1+R),\quad
 C\subseteq\wh C\subseteq s C,\qquad F_{\rm ph}o=w_p-w_0 ,
\]
where \(\wh C\) is the body of Section~\ref{core:sec:packing}. The corrected label is \(L_p(x)=o+\sum_iT_i^p(x_i)\). Its physical image is \(\mathbf D x-\mathbf D a-w_0\).

For coverage a witness $y\in Y^-$ selects all differing blocks and may retain further selections. On these blocks use $r_i=y_i$ and $r_i'=x_i$. Require distance including selections at most $R$ and $T(y)+o\in H$. Then $L_p(x)=T(y)+o$. At the root use $y=x$ and $o=0$. These data are quantified over in the coverage proof. The algorithm never lists all corrections.
 
\smallhead{Prices}
For a nonnegative cost coefficient $\beta$ and a row $p$, the
price $P=(\beta,p)$ reads $\beta c+pT$ on the reference and
$\beta c+pL_{\rm corr}$ after correction, writing $L_{\rm corr}$
for $L_p$ with the correction as subscript. New slacks have
zero cost. Write $m_Y(P)=\min_Y P$ and $E_Y^P=P-m_Y(P)$,
using the same convention for other sets. Block excesses sum to
total excess on products. Extend these definitions to means by
expectation. Put $V=H-H$. Unless otherwise indicated $p\in V^\perp$,
and $pH$ denotes the common reading there. Increments ignore
additive constants. Write $\ang{z}$ for distance to the nearest
integer.

\subsection{Coordinates for short sums}\label{core:sec:add}
We use short relations to construct coordinates, as in the
multi-choice setting of Chen et al.~\cite[Lemma~3.2]{chmz}.
Put \(M_{\rm box}=KN^r\). For any symmetric set \(A\subseteq[-M_{\rm box},M_{\rm box}]^d\cap\Z^d\) containing zero put \(m(A)=|\sums{s}{A}|\). In particular
\begin{equation}\label{core:eq:m}
      1\le m(A)\le(2sM_{\rm box}+1)^d\le s^{3d}.
\end{equation}
Start with the formal rational vector space on symbols indexed by \(A\). Divide by the rational span of all signed relations of length at most \(2s\), and call the images \(u_v\), \(v\in A\). Write \(E=\{u_v:v\in A\}\), \(\Lambda=\Zspan E\), \(\nu=\rank\Lambda\), and \(C=\conv E\). Work in the resulting real span. There is a linear map taking \(u_v\) to \(v\), and any labels preserving these relations factor through the \(u_v\). Thus \(E\) is symmetric, contains zero, and its \(s\)-sums correspond bijectively to those of \(A\). The bound \(\binom{s+\nu}{\nu}\le m(A)\) follows from independent generators. Indeed if $\nu\ge4d$, just $4d$ independent letters would give at least $(s/(4d))^{4d}>s^{3d}$ different sums. We will use $\nu\le4d$.

In this section \(A=\arc\) and \(\nu=h\). The construction uses only an absolute polynomial in \(s,m(A),|A|\) and the input bit size. Use the layered graph of physical sums with layers \(0,\ldots,s\), padding by zero. Keep a formal word at each reached vertex and identify each incoming word (a retained prefix plus one letter) with the retained word at its endpoint. Impose these comparisons together with \(u_0=0,\ u_{-v}=-u_v\). Each incoming comparison has length at most \(2s\). Every relation of length at most \(2s\) splits into two words of length at most \(s\) with equal physical sum. The comparisons at the successive prefixes imply equality of these two formal words. Rational linear algebra and lattice basis algorithms now give the coordinates.

\subsubsection{The lattice index from short relations}\label{sec:newindex}
We use the determinant improvement argument for barycentric
spanners of Awerbuch and Kleinberg~\cite{ak}. Choose $h$
independent letters as axes. Replace an axis when
a letter has absolute coordinate greater than two on it.
Every replacement more than doubles the absolute determinant,
so only polynomially many replacements are needed by the
bit bounds for the original presentation. In the resulting
coordinates $\Z^h\subseteq\Lambda$ and $C\subseteq[-2,2]^h$.

\begin{lemma}[Volume of the additive coordinates]\label{core:le:volume}
For the parameters of Section~\ref{sec:scales} we have
\[
     [\Lambda:\Z^h]\le m(A),\qquad
     (3s)^h\vol(C)/\det\Lambda\le s\,m(A).
\]
\end{lemma}
\begin{proof}
Dimension zero is immediate. Write $\mathcal G=\Lambda/\Z^h$
and $\bar E$ for the images of the letters in this group.
Let $B_j$ consist of sums of at most $j$ of these images.
We first show that $\mathcal G$ is covered by relatively
few translates of $B_{\lfloor s/2\rfloor}$.

\smallhead{A short presentation of the quotient group}
Choose a maximal list of images $v_1,\ldots,v_l$ whose
subset sums are distinct. We have $l<s$, since a prefix
of length $s$ would give $2^s>m(A)$ sums. In particular
$2^l\le m(A)$ and $l\le 3d\log_2 s$. Every image is a
signed sum of the list using coefficients in $\{-1,0,1\}$,
since otherwise that image could be appended. For $l=0$
the group is trivial and the covering uses one translate.
Assume for now that $l>0$.

Let $D:\Z^l\to\mathcal G$ send the coordinate vectors
to the list entries. For each letter $u\in E$ choose
a vector $c_u\in\{-1,0,1\}^l$ mapping to its image, using
the respective coordinate vectors at the chosen letters
and zero for the $h$ axis letters. Write $L_0=\ker D$.
The vectors
\[
        \sum_{u\in E} n_u c_u,\qquad
     \sum_{u\in E} n_u u=0,\qquad \sum_{u\in E}|n_u|\le2s,
                      \quad n_u\in\Z ,
\]
belong to $L_0$ and span $\R^l$. Indeed, if a row $q$
annihilates them, $u\mapsto q c_u$ respects all the
defining relations. It extends to a real linear functional
on the letter space by the quotient construction. On the
axes the functional is zero. Evaluating it on the chosen
letters shows $q=0$. Thus $L_0$ contains $l$ independent
vectors of count length at most $2sl$. Rounding in this
real basis gives an integral representative of each coset
of $L_0$ of $\ell_1$ norm at most $sl^2$.

\smallhead{Packing in the quotient space}
Let $U_0$ be the real span of vectors in $L_0$ of norm
at most $s/(8l)$ in $\ell_1$, and $k=l-\dim U_0$. Choose
$k$ coordinate vectors independent modulo $U_0$. Their
nonnegative sums of length at most $j=\lfloor s/(16l)\rfloor$
are distinct modulo $L_0$. A collision would give a
difference in $L_0$ of norm at most $2j$, hence in $U_0$.
Consequently when $k>0$,
\[
      s^{k/2}\le \left(\frac{s}{32lk}\right)^k
            \le \binom{j+k}{k}\le |B_s|\le s^{3d}.
\]
Here $32l^2\le\sqrt{s}$ by the scale choice. Thus $k\le6d$.

Project the representatives to $\R^l/U_0$ with the quotient
of the $\ell_1$ norm. A maximal subset at pairwise distances
greater than $s/8$ has size at most $(1+16l^2)^k$ by
packing balls of radius $s/16$ in the ball of radius
$sl^2+s/16$. Any representative differs from a selected
one by a vector within $s/8$ of $U_0$. Round the approximating
point of $U_0$ in a basis of the indicated short lattice
vectors. The extra error is at most $s/16$. Subtracting
that lattice combination leaves an integral vector of
norm at most $3s/16$. Its image lies in $B_{\lfloor s/2\rfloor}$
by symmetry. This proves the covering, including $k=0$.

\smallhead{Counting words}
For each element of $B_{\lfloor s/2\rfloor}$ take one
representative word. Add to it all nonnegative axis words
of length at most $\lfloor s/2\rfloor$. The resulting
labels in distinct cosets are disjoint, and they all have
length at most $s$. Hence
\[
 |\mathcal G|\le (1+16l^2)^{6d}|B_{\lfloor s/2\rfloor}|
      \le (1+16l^2)^{6d}(2h/s)^h\,m(A).
\]
Use $\det\Lambda=1/|\mathcal G|$ and $\vol(C)\le4^h$.
The two conclusions follow since
\[
              (1+16l^2)^{6d}(24h)^h\le s .
\]
For instance put $g=\log_2s$. The left side is at most
$[10^3(d+1)(1+g)]^{20d}$, whose base-two logarithm is at
most $60d\sqrt{g}\le g$ by Section~\ref{sec:scales}.
This also justifies $32l^2\le\sqrt{s}$ above.
\end{proof}

Hermite normal form now lists the lattice cosets.
For a ball $T C$ enumerate integer translates in each
coset inside the coordinate cube of radius $2T$ and
test membership by linear programming. For $T=s^{O(1)}$
this costs $s^{O(d)}$ up to polynomial bit factors.
The proof of the index bound requires no construction
of the maximal list or of the quotient norm packing.

\subsection{Nesting with one short representative}\label{core:sec:nested}
Suppress the block index. The inner pool allowance starts at zero and grows by the small charges specified below, staying below \(P_*^{50}\). At depth \(j\le m_*\) use the outer allowance
\[
               D^+_j=(2m_*+2-j)P_*^{50}<D_* .
\]
Until a block is flagged, pooled positions keep their endpoints. At flagging fix all nonfree counts at the new anchor, and from then on keep all nonfree positions fixed. The pool is then empty and the two products coincide on that block.

At step \(j\) we have a list of rows \(\lambda\) on the current label space. Keep
\[
                \arc'=\{w\in\arc:\ang{\lambda u_w}\le\delta_{\rm mod}
                                      \text{ for all current rows}\}.
\]
There is a canonical linear map \(\pi u'_w=u_w\), by the defining relations. The scalar $\epsilon$ is given in Section~\ref{sec:scales}. Denote the projection forgetting the new slack counts by \(P_{\rm old}\). For each algebraic packet on the new raw positions require, writing \(g\) for its old projection,
\begin{equation}\label{core:eq:raw}
               \ang{\lambda U_i g}\le(20G+2)\epsilon .
\end{equation}
The projection is either zero or an old raw packet. It avoids the old \(M\). This condition will follow from the construction in Section~\ref{core:sec:short} and the local transition proofs.

At depth \(j\), both products require a representative \(q\in\widetilde X_i\) that agrees with the assignment on \(M\) and satisfies
\begin{equation}\label{core:eq:key}
   \|q-a\|_1\le K/8,\qquad w=D_i(q-a)\in\arc_j,\qquad
     \ang{\sigma_{\ell}+\lambda_\ell u^\ell_w}\le b_j
                          \quad(\ell<j).
\end{equation}
Here \(u^\ell\) and \(\lambda_\ell\) are the letters and any tested row at depth \(\ell\), with a separate \(\sigma_\ell\) per block and row. Use respectively
\[
   b^-_j=(j+1)\eta,\qquad b^+_j=(3m_*+5-j)\eta,\qquad
                         \eta=1000 K(G+1)\epsilon .
\]
Initially there are no earlier tests. Choose the next anchor \(z\) in the old inner product with inner representative \(q_z\). Extend it to the new equations, whose bounds will admit it. Update the offsets by
\begin{equation}\label{core:eq:off}
 \sigma'_\ell=\sigma_\ell+\lambda_\ell u^\ell_{D_i(q_z-a)}\pmod1
                \quad(\ell<j),\qquad \sigma'_j=0 .
\end{equation}
The letter zero passes both tests since \(\ang{\sigma'_\ell}\le b^-_j\). The new count rules will admit \(z\), so \(Y'^-\subseteq Y'\) are nonempty. Additional real tests below use this same representative. These tests replace the old tests in the local optimization problems.

\begin{lemma}[Two implications of the representative rule]\label{core:le:nesting}
For the count and modular tests, the labels of Section~\ref{core:sec:model} exist on the entire outer product, and
\begin{equation}\label{core:eq:nesting}
        P_{\rm old}Y'\subseteq Y,\qquad
        T(P_{\rm old}y')=T(z)+\pi T'(y')\quad (y'\in Y').
\end{equation}
For inner retention, suppose a new assignment passes the inner count rules and admits a representative \(q\) within \(K/8\) of \(z\) projecting into the old inner product. If its change from \(z\) has phase less than \(2\epsilon\) on all current rows, this assignment belongs to \(Y'^-\).
\end{lemma}
\begin{proof}
First take a new outer representative and call its old projection \(b\). It has length from \(z\) at most \(K/8\) in the old coordinates. The old pattern of \(b\) satisfies the old fixed and outer pool rules. Indeed the outer pool decreased and included the old pooled positions, or the old positions are now fixed at \(z\). Take the packets from \(a\) towards \(b\) hitting old \(M\) to obtain \(q_0\) with that old pattern. Then \(\|q_0-a\|_1\le2GD_*<K/8\), and
\[
           q_0-a=(q_z-a)+(b-z)+f
\]
where \(f\) is an old raw kernel vector of length at most \(3K/8\). Partition \(f\) into algebraic packets. Their readings at every earlier row satisfy~\eqref{core:eq:raw} by projection. The two keys on the right are already in \(\arc_j\).

The key \(w_0'=D_i(q_0-a)\) belongs to the initial cube. Suppose it belongs to \(\arc_\ell\), \(\ell<j\). The displayed equality gives a defining short relation there. Therefore
\[
 \ang{\sigma_\ell+\lambda_\ell u^\ell_{w_0'}}
       \le b^+_{j+1}+(3K/8)(20G+2)\epsilon\le b^+_j .
\]
Since \(\ang{\sigma_\ell}\le b^-_j\), the phase of the letter itself is below \(\delta_{\rm mod}\). Induction gives \(w_0'\in\arc_j\) and all old outer tests. This proves that \(b\) and any old completion at its pattern belong to \(Y\), proving inclusion. For the inner assertion use an old inner representative \(q_0\) of \(b=P_{\rm old}q\) instead. Both \(b,z\) are in the old product, so \(D_i(b-z)\in\arc_j\) by shortness and it enters \(\arc_{j+1}\) by the present tests. The same relation, solved for \(b-z\), gives the earlier bounds \(b^-_j+(3K/8)(20G+2)\epsilon\le b^-_{j+1}\). The present bound holds by hypothesis.

For completeness consider two new outer assignments within distance \(K\). Subtract their representatives and partition the remaining raw difference of length at most \(5K/4\) into packets. All new raw packets give surviving letters by~\eqref{core:eq:raw}. At each successive depth through \(j\), the difference belongs to the next alphabet, since the short relation and cancellation of offsets give phase at most
\[
              2b^+_{j+1}+(5K/4)(20G+2)\epsilon<\delta_{\rm mod} .
\]
The induction again starts in the full cube. The same argument at the root uses no tests.

Use the raw linear map on fundamental kernel vectors of the raw columns, assigning to each vector its letter, using the following construction. Indeed for a basis minor of magnitude \(m\), the vector \(g^l\) with nonbasis coordinate \(m\) at \(l\) has length at most \(G\) by the minor bound. Take \(m=1\) at rank zero. The relation \(mg=\sum_l g_l g^l\) for any packet \(g\) gives its prescribed letter by shortness. For a representative \(q\) set
\[
                     T_i'(y)=u'_{D_i(q-z)}+U_i'(y-q).
\]
Two representatives differ by a raw vector of length at most \(K/4\), so the same short relations give independence and the preceding pair argument gives the short-change rule. Every new raw increment projects correctly by partition into packets. The old projection of \(q\) is in \(Y_i\), and its change from \(z\) gives the old letter by shortness. This proves the identity in~\eqref{core:eq:nesting}.
\end{proof}

Alternatively, one may fix all current and new marks at an outer
anchor and admit every raw completion.
Here the old pattern is permitted by construction. No old representative
tests are needed at the new fixed pattern. Nesting and label agreement
follow from the raw rule. In particular an inner anchor is required
by the preceding representative update only in blocks still using
that update.

To test the modular conditions at a given key, use table lookup
on the physical alphabet and the stored offsets. In the next sections we add upper tests
on the same representative. At a fixed key the label is affine in
the assignment and its representative. Their common positions
on $M$ share one variable. Multiple distances use the segment
construction of Section~\ref{upper:sec:oracle}.

\subsection{A short representative and the upper tests}\label{upper:sec:local}

In this section only, write $U$ for the raw map, $W$ for the largest
weight and $C$ for an integer cost row. A representative $q$ must
pass all count and modular rules. For clarity its pattern and key obey
\begin{equation}\label{upper:eq:key}
     q_M=y_M,\qquad \|q-a\|_1\le K/8,\qquad w=D_i(q-a)\in\arc .
\end{equation}
As above, $T(y)=u_w+U(y-q)$. Two raw kernel vectors of length at
most $3K$ with the same physical image have identical $U$-images,
by the short relations on the letters of their packets. Below we
write $D$ for the physical matrix $D_i$ within a block.

The upper tests use rows \(j\) with nonnegative rational weights \(a_j\), rational label readings \(p_j\), offsets \(\sigma_j\), and thresholds \(b_j\). The anchor vector \(a\) and the scalar \(a_j\) are distinct data. To round the cost row, set
\[
              W=s^{10}\max_j a_j,\qquad C_k=\lfloor Wc_k\rfloor .
\]
When there are no rows put \(W=0\). With \(W=0\) take all ratios \(a_j/W\) below to be zero. The additional tests on the \emph{same} representative are
\begin{equation}\label{upper:eq:row}
       \sigma_j+(a_j/W)C(q-a)+p_j u_w\le b_j\qquad\text{for every }j .
\end{equation}
Here \(C\) is an integer row. It can have arbitrarily large entries. For every integer \(v\),
\begin{equation}\label{upper:eq:round}
                   |(a_j/W)Cv-a_j cv|\le s^{-10}\|v\|_1 .
\end{equation}
Let \(Y\) be the set of assignments with an admitted representative. Nothing in the tests uses another raw completion of the same pattern. In particular every raw completion is available.

For \(W>0\) assume that for some known row \(p_*\)
\begin{equation}\label{upper:eq:raw}
              |Wcg+p_*Ug|\le s^{12}
                     \qquad\text{on every algebraic raw packet }g.
\end{equation}
This can be $s^{10}$ times the row paired with a largest \(a_j\). The bound \(s^{12}\) may be replaced by any fixed power of \(s\), increasing the modulus below. No such bound on changes of the pattern is assumed.

\begin{theorem}[Upper price oracle]\label{upper:th:main}
In the model of Section~\ref{upper:sec:local}, one can minimize any price
\[
                           t c y+pT(y),\qquad t\ge0 ,
\]
over the allowed block, including its rounded upper tests. The answer is exact for this block definition. Ties may be broken first by \(cy\) and then by any supplied linear row. For \(t>0\) the \(cy\) tie break can be omitted. The same claims hold inside a ball of count radius at most \(K\) around a supplied allowed assignment.

With the parameter sizes of Section~\ref{upper:sec:local} the running time is
\[
                         f(d,r) N^{O(rd)}(1+L_{\rm loc})^{O(1)} ,
\]
where \(L_{\rm loc}\) includes all test descriptions. The number of earlier upper tests and the width of the block enter only through this polynomial.
\end{theorem}

The common coefficient row \(c\) and a bound on its adjusted increments on the remaining raw kernel are essential to the proof. Two short vectors are compared. Their difference is raw, so a small residue class determines its rounded cost once the physical changes are specified. A second residue class ensures that minimizing the true cost also minimizes the relevant rounded cost. One then checks every upper test on the same minimizer.

\subsection{Two residue classes suffice}\label{upper:sec:oracle}
Consider first a given \(z\in Y\) and a distance bound \(k\le K\) around \(z\). Obtain an admitted representative \(q_z\). For a given \(z\), this is just enumeration of \(w_z=D(q_z-a)\) followed by minimization of \(C(q_z-a)\) in~\eqref{upper:eq:key} with the pattern of \(z\) fixed. All the tests in~\eqref{upper:eq:row} are upper bounds with nonnegative coefficients on the same scalar. This also tests membership in \(Y\).

Form the following integer vectors for a candidate \(y,q\),
\[
                 v=y-z,\qquad h=(q-q_z)-v .
\]
Then \(h_M=0\), \(Ah=0\) and \(\|h\|_1\le5K/4\). In these formulas \(A\) includes all local equations. Use the local modulus \(M_{\rm res}=s^{20}\). Enumerate
\begin{equation}\label{upper:eq:keys}
       w=D(q-a),\quad w'=Dv,\quad Cv\bmod M_{\rm res},\quad Ch\bmod M_{\rm res} .
\end{equation}
The first two changes have infinity norm at most \(KN^r\). Impose the box, equations, fixed and pool rules, the distance from \(z\), \eqref{upper:eq:key}, the desired values in~\eqref{upper:eq:keys} and the tests on \(w\) alone. Temporarily leave out~\eqref{upper:eq:row}.

\begin{lemma}\label{upper:le:min}
For every nonempty class, minimize \(cy\), breaking ties by a requested linear row if needed. If the resulting pair fails any inequality~\eqref{upper:eq:row}, no pair in the class passes all those inequalities. Otherwise it gives a minimizer for Theorem~\ref{upper:th:main} in the class.
\end{lemma}
\begin{proof}
All pairs in the class have the same \(Dh=w-w_z-w'\). Thus \(Uh\) is constant by the short relation of Section~\ref{upper:sec:local}. It follows that
\[
                      T(y)-T(z)=u_w-u_{w_z}-Uh
\]
is constant as well. For \(W=0\) the cost in~\eqref{upper:eq:row} vanishes and the assertions already follow.

For \(W>0\), partition \(h\) into packets. By~\eqref{upper:eq:round} applied to a largest weight, and by~\eqref{upper:eq:raw},
\[
              |Ch+p_*Uh|\le (5K/4)(1+s^{12})<M_{\rm res}/2 .
\]
The residue class of \(Ch\) fixes its \emph{exact} integer value in this open interval, common to all pairs of the class. In particular
\begin{equation}\label{upper:eq:recover}
                      C(q-a)=C(q_z-a)+Cv+Ch
\end{equation}
varies only through \(Cv\).

Write \(v_1,v_2\) for changes in the class with \(cv_1\le cv_2\). Then
\[
          Cv_1-Cv_2\le Wc(v_1-v_2)+2K\le 2K<M_{\rm res} .
\]
The left side is divisible by \(M_{\rm res}\), so \(Cv_1\le Cv_2\). In case of a tie both orders apply. Thus every true cost minimizer minimizes \(C(q-a)\). The claim now follows from the sign of each coefficient in~\eqref{upper:eq:row} and the constant label in the class. When \(t=0\) we use the stated cost tie break.
\end{proof}

Compare the successful minimizers across all classes using the actual prices. For \(t>0\), equality of the objective within a class implies equality of costs, so a requested secondary linear row suffices there. Across classes compare the primary and requested secondary rows in their prescribed order. Rational lexicographic objectives in a finite integer box are implemented by clearing denominators and using a weight exceeding the range of the lower priority objective.

For an unrestricted query, first find a minimizer \(z\) at the fixed pattern \(a_M\), with the requested tie rule. This uses ordinary optimization on the raw box fiber with affine labels and a representative of \(a\). From \(z\) to any global minimizer \(y\), partition conformally into packets. Combine all packets hitting \(M\) into one piece of length at most \(K/8\). All other pieces are raw. Every subset is applicable from \(z\), with pattern either \(z_M\) or \(y_M\), and price increments add, including the tie rows. Every raw piece has lexicographically nonnegative increment because \(z\) is optimal at its own pattern. Keeping the combined piece alone thus gives a global minimizer within \(K\) of \(z\). The preceding algorithm finds one.

The number of classes is at most \((2KN^r+1)^{2d}M_{\rm res}^2\). The two congruences use coefficients reduced modulo \(M_{\rm res}\) and one quotient variable each. Bounds on the quotients follow by summing the absolute contributions of the count boxes after reduction. No large entry of \(C\) enters the constraints. Use one shared variable for each common marked coordinate of \(q,y\). For a variable shared by the two distance tests, split its interval at both centers. Use bounded amounts filled in the consecutive segments. For each distance, add its value at the lower endpoint to the dot product of its successive slopes with those amounts. The slopes are nondecreasing, so this upper bounds the distance. Filling in order attains both distances for the same count. This gives exactly the required projection with only two linking inequalities.

Two copies of the mixed local equations contribute $2r$ rows
of bound $N$ and a parameter number of unit rows. The physical
changes give $2d$ rows of bound $N^r$, the congruences two rows
of bound $s^{20}$ and the remaining distances and pool tests
a constant number of unit rows. Proposition~\ref{tr:mixed} gives
the asserted time bound. This proves Theorem~\ref{upper:th:main}.

\smallhead{Mean values and tie breaking}
Let \(Y\) be a product of the blocks above. Write \(T\) and \(c\) for the summed label and cost, and put
\[
       \mathcal D=\{(\mathbb E T,\mathbb E c+v):
                 \text{distributions on }Y,\quad v\ge0\}.
\]
Every finite linear minimum on this epigraph has nonnegative cost coefficient. Consequently Theorem~\ref{upper:th:main} suffices for rational linear programming with this epigraph by optimization and separation~\cite{gls}. One may also separate the dual directly, checking one inequality per assignment by minimizing its left side, and checking the vertical ray separately. The vertices have bit bounds from the labels and counts. There is no need to maximize the cost in a block.

In particular fix a feasible mean label \(w\), minimize mean cost, and among minimizers minimize mean \(\ell y\) for a supplied row \(\ell\). First get a dual label multiplier \(p\) for the first minimum. Every optimal distribution is supported on minimizers of \(c+pT\), since its expected excess for this price is zero. Conversely every distribution on those minimizers with mean label \(w\) is optimal. To solve the second program, the needed oracle on this face minimizes a linear combination of \(\ell y\) and the labels. This is a tie break at the strictly positive cost coefficient one. The label term in the tie break is constant within each class of~\eqref{upper:eq:keys}, and is included when comparing classes. At the fixed pattern used in the unrestricted call it is affine in the raw counts. This implements the oracle also for a tie row containing labels. The product is treated one block at a time. These arguments apply to rational basic solutions with the usual bit bounds by determinants.

\subsection{Real tests and the price of changing patterns}\label{sec:real}
A real restriction records a nonnegative block price $F_b$ on
the incoming factor, affine in cost and label with a row common
to all blocks. It is the sum of designated nonnegative terms.
We use the following interface, verified in
Sections~\ref{sec:real-action} and~\ref{sec:account-bounds}.
Only ordinary blocks have a variable pattern. At the restriction
creating $F_b$ use an allowance $L_b\ge1$, equal to one if
the block stays ordinary. Every new raw kernel vector $g$ has
a linear reading $F_b[g]$, equal to the price increment on
its projection. It has the form $\sum r_j g_j$, with
$|r_j|\le 1/G$ on the new raw positions. The new slacks have
reading zero. Positions with $|r_j|>1/Z_*$ belong to at most
$p_*$ bands. In each band, for some $b_0>0$ and endpoints,
\begin{equation}\label{eq:band}
       b_0\le |r_j|\le u_* b_0,\qquad
       d_{\rm band}(y)\le\lceil 10^6 L_b/b_0\rceil
\end{equation}
in the reference box with the new overflow variables $e$ fixed
at zero. These inequalities remain valid on projecting any
later reference box having all earlier $e$ fixed at zero.
They do not need to hold on the solution in a corrected factor.

\begin{lemma}[Raw readings]\label{lem:raw}
If a raw difference $g$ at this first child is a signed sum
of at most six assignments in that box, with coefficients
$1,-1$ summing to zero, then
\[
         |F_b[g]|\le 10^8 p_* u_* L_b+\|g\|_1/Z_* .
\]
The same holds after projecting away any later slacks.
\end{lemma}
\begin{proof}
In a band subtract the indicated endpoint in each summand,
then use the triangle inequality and \eqref{eq:band}.
The remaining coefficients have magnitude at most $1/Z_*$.
Only the sum needs to be raw. The terms need not pass any
representative test.
\end{proof}

For a real price born while the block stays ordinary, retain
one extra test on the common key in \eqref{core:eq:key}.
At depth $j$ use the corresponding inner or outer threshold,
\[
 \sigma_l+(a_l/W)C(q-a)+f_l u^l_w\le b_j^\pm,\qquad
 b_j^-=(j+1)u_*^2,\qquad b_j^+=(3m_*+5-j)u_*^2.
\]
Here $a_l,f_l$ are its original cost coefficient and label row,
and $W,C$ are recomputed as in Section~\ref{upper:sec:local}
at each use of the tests. The letter $u^l_w$ is the original key. These real thresholds are separate from the modular
ones. Use offset zero at birth. Add the exact unrounded reading of
$q_z-a$ to the offset on each subsequent ordinary transition,
using the same $q_z$ as in \eqref{core:eq:off}. On fixing
the whole pattern at a flag, discard the tests for that block.
The chosen anchor in a continuing ordinary block always belongs
to the old inner factor. At birth it satisfies $F_b(z)\le1/32$.

\begin{lemma}\label{lem:real-nest}
The two implications of Lemma~\ref{core:le:nesting} remain
valid with the real tests if the representative in the inner
implication has new real increment at most one at birth.
In the first child and in all later references, any two
assignments $v,y$ in this block satisfy
\begin{equation}\label{eq:payment}
          |F_b(v)-F_b(y)|\le u_*^4 L_b+ \|v-y\|_1/Z_* .
\end{equation}
Here the old price at a descendant is read on its projection.
\end{lemma}
\begin{proof}
Use the same key relation as in the modular proof. The unrounded real
difference of the two tests after updating the offset is the
reading on the raw vector
\[
                g=(q_0-a)-(q_z-a)-(b-z).
\]
All terms satisfy the box with old band inequalities. In the
outer direction $b$ satisfies the fixed-count rules and $q_0$
takes its old marked counts, including every $e=0$. In the inner
direction the two old points are admitted already.
For each prior record project to its first child. The vector
is raw there since marks only grow. Its length is at most $3K/8$,
so Lemma~\ref{lem:raw} with $L_b=1$ gives an absolute reading
below $u_*^2/2$. The two rounding errors total at most $Ks^{-10}$. The old key identity for that row follows from
the short relations, independently of the real tests.
The threshold difference therefore proves both implications.
In detail, construct the old key using only the old count rules
and modular tests, check its old real tests as just proved,
then use outer membership in the label identity.
The inner representative at birth passes the new test by
assumption. For the anchor itself its own new representative
works by the same bounds.

For \eqref{eq:payment} it suffices to compare in the first
child. In a flagged block all differences are raw and
Lemma~\ref{lem:raw} applies directly. In a continuing ordinary
block take the two representatives. Their own price increments
from $z$ at birth lie between $-1/32$ and
$(3m_*+5)u_*^2$, up to an extra $Ks^{-10}$ on the upper side,
by nonnegativity and the rounded real test. The remaining difference is raw, is a signed sum
of four box points and has length at most $\|v-y\|_1+K/4$.
Apply Lemma~\ref{lem:raw} again. Since $m_*\le u_*$ and
$10^8p_*\ll u_*$, the stated bound follows.
\end{proof}

Nonnegative cost coefficients are preserved throughout.
The assumption \eqref{upper:eq:raw} follows for the largest
weight from the raw bound one on its first child. It persists
by projection. A price increase at most one for a new representative
therefore passes its rounded inner test. All optimizations use
Section~\ref{upper:sec:oracle}, including in blocks where a real
test is the only new restriction.

\subsection{Moving between products}\label{core:sec:transfer}
In the recovery proof we restrict \(Y^p\) further, by fixing a permitted pattern on \(M_i\) in some blocks, tightening some raw box intervals, or both. We call the resulting product a restricted product. It must be nonempty.
Throughout the search we measure tightening in integer units.
Round each lower endpoint up and each upper endpoint down
before summing the inward changes at both ends of all intervals.
Thus each interval whose integer range shrinks contributes at
least one unit. Allow at most \(2s^{93}\) newly fixed patterns
and a total tightening of at most \(2Ks^{93}\) units.
Allow a label translation of norm at most \(2s^{93}\) on this product. Its labels, denoted by \(L_Q\) on a product \(Q\), need not be lattice points after this last translation. The products \(Y\) and \(Y^p\) retain their labels \(T\) and \(L_p\).

Fix any linear cost \(c^\flat\) on counts and a row \(q\) on labels. In each product consider excess \(E_Q\) above the minimum of \(c^\flat x+qL_Q(x)\). Additive constants are immaterial.

\begin{lemma}[Exchange of a small part]\label{core:le:transfer}
Between \(Y\) and \(Y^p\), and between \(Y\) and a restricted product, every source tuple \(x\) has a destination tuple \(y\) with
\begin{equation}\label{core:eq:transfer}
  E_{\rm dest}(y)\le E_{\rm source}(x),\qquad
   \|x-y\|_1\le D_1,\qquad L_{\rm dest}(y)-L_{\rm source}(x)\in D_1 C,
        \quad D_1=s^{10}R.
\end{equation}
In the application we take the restricted factors to be nonempty. The same holds between \(Y^p\) and its restricted product with \(D_1\) replaced by \(s^{100}\). All these bounds extend to means.
\end{lemma}
\begin{proof}
In an affected block use the two endpoint assignments in the two products, one of them a minimizer on the destination. Partition the difference conformally into local kernel packets. Choose all packets touching the nonfree positions, and then enough others to absorb any violations by the \(Y\) endpoint of the tightened raw intervals in \(Q\). More explicitly, going from that endpoint towards the \(Q\) endpoint, keep taking a packet that reduces some remaining deficit. None can increase another deficit. For the resulting sum \(e_i\) and raw remainder \(f_i\), taking \(e_i\) from \(Y\) reaches \(Q\), and taking \(f_i\) from \(Y\) stays in \(Y\). Reversing \(e_i\) from \(Q\) reaches \(Y\), and reversing \(f_i\) stays in \(Q\). The increase of the objective on \(f_i\) is the same in both products by the common raw linear map. Thus the point obtained by exchanging \(e_i\) from the input endpoint has destination excess at most the source excess. Indeed the new excess is the signed adjusted increment along the raw remainder from the destination minimum, which can be subtracted at the source. In unaffected blocks retain the given assignment.

Write \(d_i=1+\|r_i-r_i'\|_1\) on corrected blocks and zero elsewhere. With \(l_i\) the total tightening, the exchanged length is at most \(G(2D_*+d_i+l_i)\) on an affected block. There are at most \(R+2(K+1)s^{93}\) affected blocks. To bound labels, write \(y\in Y_i,x\in Q_i\) for the endpoint and its transfer in either order. In an uncorrected block their label distance before shifts is at most the count distance, by the short pieces. In a corrected block partition \(y-r_i=e_0+f_0\) into the combined nonfree piece and a raw remainder. Allow \(e_0=0\). Then \(\|e_0\|_1\le2GD_*\) and
\[
       T_i^p(x)-T_i(y)= U_i(x-r_i'-f_0)_{\rm raw}-u_{D_i e_0}.
\]
The algebraic raw vector has length at most \(\|x-y\|_1+\|r_i-r_i'\|_1+2GD_*\). Its image in \(C\)-norm is bounded by that length, by partitioning into packets. Sum over blocks, adding the offset of norm at most \(sH_j\) and any extra shifts. This gives~\eqref{core:eq:transfer}. Starting from \(Y^p\) both corrected labels and the offset are shared. The same calculation uses \(d_i=0\), at most \(2(K+1)s^{93}\) blocks, and at most \(2s^{93}\) in shifts, giving the second bound.
\end{proof}

In any of these products we can preserve the mean label and mean cost of a distribution while ensuring that each label in its support differs from the mean label by a member of \(s C\). First use a basic distribution on at most \(h+2\) tuples preserving both means, counting the normalization equation. Between two tuples interpolate every piece of their difference at the same desired fraction. Decompose the vector of fractions into vertices of the cube section fixing its \(h\) label sums. Each vertex has at most \(h\) fractional entries. Rounding them with the right means keeps the expected counts and adds error in \(hC\). Combine the tuples one by one at their relative weights. Earlier errors are multiplied by factors at most one. The bound \(h(h+1)C\subseteq s C\) follows. If the original tuples all minimize some adjusted cost at one price, so does every resulting tuple, since every piece is reversible and hence has zero adjusted increment. The pieces in a restricted product are valid because the intervals are boxes and the pattern is still either unchanged or taken as a whole. A constant translation of all labels preserves the argument.

\subsection{Comparison within a residue class}\label{base:sec:cong}
Let \(\Gamma\subseteq\Lambda\) have index \(I\le s\), where index means full rank and finite index. Write
\[
    X_{p,\Gamma}(x)=\{y\in Y^p:L_p(y)-L_p(x)\in\Gamma\}.
\]
In any list in the quotient group, repeatedly remove a nonempty zero-sum sublist of length at most \(I\) until fewer than \(I\) terms remain. Such a sublist exists among any \(I\) terms by the \(I+1\) partial sums including zero. If the total was zero, the last nonempty remainder can itself be removed.

\begin{lemma}\label{base:le:cong}
For two assignments in \(X_{p,\Gamma}(x)\), the pieces of Section~\ref{core:sec:model} can be grouped into parts of at most \(I\) pieces each, with every subset preserving the residue. This holds also after fixing allowed patterns and tightening boxes in the product before imposing the congruence. In particular a mean of labels and a cost in any of these sets is realizable by a distribution with every label within \(s^2 C\) of the mean.
\end{lemma}
\begin{proof}
Apply the quotient argument to the increments of the pieces.
Each removed part preserves the residue and different parts use
disjoint pieces. For the mean assertion, Carath\'eodory's theorem
in label and cost space reduces the distribution to at most $h+2$
tuples. To mix two tuples, start with the same interpolation
fraction on each part. Decompose this vector into vertices of
the unit cube intersected with the $h$ equations fixing its
interpolated label. Each vertex has at most $h$ fractional
entries. Round these entries to zero or one with their prescribed
expectations. Every outcome exchanges whole parts and hence
remains feasible in the residue class. The expected counts, cost
and label agree with the interpolation, and the label error
belongs to $hI C$.

Mix in the remaining tuples in order, applying this procedure
to each outcome of the previous mixture and the next tuple.
The old error is multiplied by the weight of the previous
mixture, which is at most one. Thus every final error belongs to
$h(h+1)I C\subseteq s^2C$. If the initial tuples minimize one
adjusted price, every outcome of positive probability is also a
minimizer, since its price is at least the minimum and the
expected price equals that minimum.
\end{proof}

\begin{lemma}[Transfer]\label{base:le:trans}
Let \(X=X_{p,\Gamma}(x)\). A nonempty subset \(F\) obtained by fixing at most \(s^{95}\) more allowed patterns and tightening raw intervals by a total of at most \(2Ks^{95}\) units may also have a constant label translation in \(s^{95}C\). Between any two of \(Y,Y^p,X,F\), a tuple can be transferred without increasing its excess at any one fixed linear price on labels and counts. The distance in counts and in label norm is at most \(D\), and at most \(s^{100}\) if neither set is \(Y\). The same holds for distributions.
\end{lemma}
\begin{proof}
Use as endpoints the source tuple and a destination minimizer. In affected blocks first exchange the short part of Lemma~\ref{core:le:transfer} that matches patterns and enables all tightened box intervals. More explicitly, take packets meeting the marked positions wherever a pattern must be matched. In going from a larger to a tighter box, include enough further packets to cure any deficits in the raw intervals. Conformity bounds their number by the total tightening. This part can be exchanged between the endpoints, leaving the remainder applicable separately in both products with identical increments. The same construction applies in the opposite direction by orienting the partition from the looser box. On unaffected blocks leave all pieces in the remainder.

From this remainder take out zero sums in \(\Lambda/\Gamma\) as above and add the fewer than \(I\) leftover pieces to the exchange. The remaining part has zero increment modulo \(\Gamma\). Thus after exchanging the short part each resulting tuple can be reached from the original endpoint of \emph{its own} product by moves preserving its residue. In particular both required congruences hold, also when one side has no congruence. The price increment from the destination minimum to the transferred point can be subtracted at the source, so it is at most the source excess.

Raw interval tightenings alone may touch $2Ks^{95}$ blocks. Allow
$n_a=(1+2K)s^{95}$ affected blocks in addition to selections. Thus with \(Y\) involved the first exchange costs at most
\(G(2D_*(R+n_a)+R+2Ks^{95})\) units. The extra pieces cost at most \(IK\). For labels, the comparison on a selected block with base pair \(r_i,r_i'\) in Section~\ref{core:sec:model} costs at most its count distance plus
\(\|r_i-r_i'\|_1+2GD_*+1\) in \(C\)-norm. Indeed separate the combined marked piece towards the reference base and partition the difference of the remaining raw vectors. Add the offset of norm at most \(s^5R\), and the optional translation. This is less than \(D\). Without \(Y\) both corrected patterns and offsets agree, so the estimate uses just \(G(2D_*n_a+2Ks^{95})+IK\) in counts and the translation in addition for labels. The label bound here uses the common pieces at the shared patterns, with at most $n_a$ extra letters for changed marked patterns. Both bounds are below \(s^{100}\). Transfer each tuple for a distribution.
\end{proof}

These exchanges give two further estimates. First, the difference of price minima on \(X\) and \(Y\), as a function of the label row with cost coefficient fixed, is \(D\)-Lipschitz in dual norm. Along a segment compare derivatives using a transferred pair of minimizers at interior points of the common linearity intervals. Second, from a point \(x\) of class excess at most \(B\) the sum of full block excesses outside fewer than \(I\) blocks is at most \(B\). To see this, partition the difference from a full product minimizer to \(x\). Every piece has nonnegative increment. The union of the removed zero sums can be reversed at \(x\), so their total increment is at most \(B\). Discard the blocks touched by the remainder.

\section{Lattice sections and offsets}\label{search:III}

\subsection{Covering lattice points and splitting narrow sets}\label{core:sec:cover}
We give two versions of a lattice calculation based on the
width method of Lenstra~\cite{lenstra}. They use strong rational optimization in the label dimension, with vertex encoding bounds. The underlying linear programs may be given by separation.

\begin{lemma}\label{core:le:net}
For a compact rational polytope \(P_0\subseteq\R^h\) and integer \(A\ge2\), one can list points of \(P_0\cap\Lambda\) so that for every \(v\in P_0\cap\Lambda\) some listed point satisfies
\begin{equation}\label{core:eq:net}
        v'=(1-1/A)v+w/A,\qquad w\in P_0.
\end{equation}
The list and work require \(f(h)A^{O(h)}\) times a polynomial in the bit and oracle sizes.
\end{lemma}
\begin{proof}
Recurse on affine sections of \(P_0\). Stop an empty call. Find the affine hull by maximizing and minimizing equations vanishing on the current affine span of points already found, adjoining points outside it. Test by integer normal forms whether the affine hull contains lattice points, and if so write them as a lattice translate. Keep the origin of this translate separate from the simplex base point below.

At dimension \(l>0\) build an inscribed simplex with vertex \(v_0\) and edges to \(l\) other vertices, using rational vertex optimizations. Take coordinates \(t\) of differences from \(v_0\) in the edge basis. By optimizing each coordinate in both signs, replace an edge by one with the same base if the absolute coordinate exceeds two. Each replacement more than doubles the relative determinant. Polynomially many replacements suffice by vertex bit bounds. We now contain the standard simplex with barycenter \(a\) and lie in \([-2,2]^l\). The simplex contains \(a+[-\delta_0,\delta_0]^l\), \(\delta_0=1/(l(l+1))\).

On the lattice of differences in these coordinates take a reduced basis \(b_i\) with coordinate rows \(b_i^\vee\). By the orthogonality defect bound for LLL reduction~\cite{lll},
\[
                  \|b_i^\vee\|_2\,\|b_i\|_2\le 2^{l(l-1)/4} .
\]
If some \(\|b_i\|_2>\delta_0/(2lA)\), the corresponding row has width at most \(f(l)A\) on the cube. Branch on all its possible values on the translate in this range. This takes at most \(f_1(l)A\) sections of smaller dimension. It is permissible to require \(w\) in~\eqref{core:eq:net} to belong to the same section as \(v\).

Otherwise cover the coordinate cube by a rational grid of infinity radius \(\delta_0/(4A)\). For each grid point \(t_0\) round \((1-1/A)t_0+a/A\) to the lattice translate by rounding in the basis. The error is at most \(l\max_i\|b_i\|_2/2\le\delta_0/(4A)\). For each point of interest a rounded point thus differs from the desired contraction towards \(a\) by at most \(\delta_0/(2A)\). This proves~\eqref{core:eq:net}. Discard outputs outside \(P_0\). In dimension zero give the single point if it belongs to the lattice. There are at most \(f_2(l)A^l\) grid points per call and the branching consumes one dimension each time, as claimed.

For bit complexity, in fixed dimension the new equation lengths grow by dimension factors times the sum of previous lengths and the vertex or facet bounds for \(P_0\). Indeed Cramer's rule bounds vertices of a section directly from the original facets and section equations. After common denominators are cleared, lattice bases and a translate can be bounded using minors and reduction modulo a basis. A reduced basis has bit lengths bounded by a dimension factor times the input lengths, by the determinant and orthogonality defect bounds after scaling to integral vectors. Rational calculations at most \(h\) levels deep therefore give an absolute polynomial in the initial bit sizes with a parameter factor. This applies to projected polytopes since facets in the small space have bounds from its vertices.
\end{proof}

\smallhead{Width test for a full-dimensional slice}
Let $\cP$ be a compact rational polytope in an affine space $H$
with a relative interior point there. In the application it is a
sweep level. Test whether $H$ meets $\Lambda$, then take any lattice
origin $v^0$ there. Set $W_0=H-H$ and $\Lambda_0=W_0\cap\Lambda$.
A row on $W_0$ acts on differences. Use the simplex and reduced
basis from the preceding proof on $\cP$ when $l=\dim W_0>0$.
If every \(\|b_i\|_2\le1/(s^{19}R)\), a nonzero integral row on the lattice has value of magnitude at least one on some \(b_i\), hence Euclidean norm at least \(s^{19}R\). Its width on the simplex is at least this divided by \(\sqrt l\), giving the width certificate below. Otherwise one coordinate row has width on the cube at most \(4\sqrt l\,2^{l(l-1)/4}s^{19}R<s^{21}R\). Bring it back to a row \(\psi\) on \(W_0\) and split by all possible integer values of
\[
                                  \psi(v-v^0) .
\]
It is nonconstant on \(\cP\) while the earlier equations are constant there. Every lattice point of the slice has one of these values. The real range on the slice has length below \(s^{21}R\). Each branch adds an equation to \(H\) and keeps all coordinates and products unchanged. Without such a split we have
\begin{equation}\label{core:eq:width}
             \operatorname{width}_{\cP}(\psi)>s^{18}R
              \quad(0\ne\psi\in\Lambda_0^*).
\end{equation}
Width is the maximum minus the minimum. This certificate is automatic if \(l=0\).

For comparison, the following elementary consequence of the same computation will be used inside an existence argument. A bounded full-dimensional rational polytope in a translate of \(W_0\) with no point of the translated lattice has an integral row of width at most
\[
                 \kappa_l=4\sqrt l\,2^{l(l-1)/4}l^2(l+1)<s/2 .
\]
Indeed use the same simplex coordinates. If all basis vectors have length at most \(1/(l^2(l+1))\), rounding the barycenter in lattice coordinates reaches a point of the translated lattice in the simplex. Otherwise a coordinate row has the stated width. This calculation concerns positive \(l\).
For a nonempty lower-dimensional polytope with no lattice point
in the ambient affine translate, take a nonzero rational normal
to its affine hull inside the direction space of the translate.
After scaling it is integral on the lattice of differences and has
width zero. This covers lower-dimensional intersections in the
separation argument as well.

\subsection{The affine update and the offset to cover}\label{core:sec:coverage}
At a restriction, apply the offset construction of Section~\ref{core:sec:packing}, with translation \(T(z)\) for the new anchor and the fixed \(R\). It gives centers \(\xi\in\Lambda\) in \((H_j+2R)\wh C\subseteq s^6 R C\). In each child put
\begin{equation}\label{core:eq:offset}
                       \mathfrak o'=\mathfrak o+F_{\rm ph}(T(z)+\xi),\qquad
                       H'=\{v':T(z)+\xi+\pi v'\in H\},
\end{equation}
where we retain only the affine target equations. In old labels and counts below, project away the new slacks without changing the notation. Suppose the local construction gives a witness \(y'\) at distance including selections at most \(R\). Then \(y,y'\) are both in the old product at count distance at most \(2R\). Thus \(T(y)-T(y')\in2R C\) by partition into pieces. The offset to cover is
\begin{equation}\label{core:eq:error}
                  e=o+T(y)-T(y')\in\Lambda\cap(H_j+2R)\wh C .
\end{equation}
Thus for one center there is \(o'\in\Lambda'\cap H_{j+1}\wh C'\) with \(e=\xi+\pi o'\). By~\eqref{core:eq:nesting},
\[
             T(z)+\xi+\pi(T'(y')+o')=T(y)+o=L_p(x)\in H.
\]
Taking physical images and using \(F'_{\rm ph}=F_{\rm ph}\pi\) gives \(\mathfrak o'+F'_{\rm ph}(T'(y')+o')=\mathbf D x\). This is exactly the physical condition on \(o'\) when selecting the new differing blocks and retaining prior selections and using \(r_i=y'_i,\ r'_i=x_i\). The new witness is valid.

Let $v$ belong to the new corrected product for this witness. Projection takes this product into the preceding corrected
one since previously selected patterns persist and a newly
selected pattern was previously permitted. In unselected
blocks apply ordinary nesting to $v,x$. In a newly or previously
selected block $v-x$ is raw and its projection has the same increment
in old coordinates. Hence, writing $\operatorname{pr}$ for deletion
of the new slacks,
\[
 L_{\rm old}(\operatorname{pr}v)-L_{\rm old}(x)
     =\pi(L_{\rm new}(v)-L_{\rm new}(x)),\quad
 L_{\rm old}(\operatorname{pr}v)=T(z)+\xi+\pi L_{\rm new}(v).
\]
The second equality uses the witness identity at $x$. In particular
excess bounds at $x$ persist when a price is pulled back to a
nested corrected product.

\subsection{Changes of dimension and lattice volume}\label{core:sec:mass}
For one restriction write
\[
             a=h-\rank\pi,\qquad b'=h'-\rank\pi .
\]
Let \(E,E'\) denote the letter sets in the respective coordinates. Here \(b'\) measures the dimension of the kernel of \(\pi\). Call a restriction regular if \(a=b'=0\).

\begin{lemma}[Total dimension change]\label{core:le:ranktotal}
On every path the sums of \(a\) and of \(b'\) are both \(O(d)\). The number of equation splits is \(O(d)\) as well.
\end{lemma}
\begin{proof}
At each restriction choose \(a\) letters from \(E\) independent modulo \(\pi\Span E'\). Suppose the total number of such letters on a path were at least \(q=8d\). Select \(q\) of them, each at its own stage. Allow each of these to have any multiplicity from zero to \(\lfloor s/q\rfloor\). All the resulting physical sums are different. Indeed if two were equal, start at the first selected stage. Both words have length at most \(s\) using that alphabet, so the defining relations give equality of their labels at this stage. Later letters are in the image of the very next space. Independence modulo that image forces identical multiplicities at the first stage. Cancel these terms physically and repeat at the next selected stage. This proves distinctness. But
\[
                 (1+\lfloor s/q\rfloor)^q>s^{3d}
\]
by the size of \(s\), a contradiction. Thus \(\sum a<8d\). Since \(h'-h=b'-a\), we have \(\sum b'\le 4d+\sum a\). Track just the matrix \(V\) of equations added by the splits of Section~\ref{core:sec:cover}, initially empty. Under~\eqref{core:eq:offset} their pullbacks still hold throughout the new target. The rank of \(V\) drops by at most \(a\) on replacing it by \(V\pi\). Each equation split increases the rank by one and it never exceeds \(4d\). This gives the last assertion.
\end{proof}

For a full-dimensional symmetric convex body \(B\) in the current label space put
\[
                  \nu(B,\Lambda)=\vol(B)/\det\Lambda,\qquad
                  \nu=\nu(C,\Lambda).
\]
Use volume and determinant one in dimension zero. The quotient is independent of coordinates. When \(B\) contains independent lattice vectors spanning the space,
\begin{equation}\label{core:eq:count}
   (t-h)^h\nu(B,\Lambda)\le |\Lambda\cap t B|
                      \le (t+h)^h\nu(B,\Lambda)\qquad(t>h).
\end{equation}
Indeed for each coset modulo the sublattice on these vectors use translates of its fundamental parallelepiped, contained relative to their basepoints in \(hB\). Comparison of volumes in each tiling and summation give the two inequalities. Also \(\nu\ge2^h/h!\) by the crosspolytope on independent letters. The initial \(\nu\) is at most \((2KN^r)^d\), since the initial cube gives ordinary physical labels via the coordinate relations of length at most \(1+dKN^r\).

\begin{lemma}[Size of a projected ball]\label{core:le:alias}
For \(T\ge s\), the map \(\pi\) on \(\Lambda'\cap T C'\) has at most \(s(5T/s)^{b'}\) points over any image point.
\end{lemma}
\begin{proof}
First put \(Z=\Lambda'\cap s C'\cap\ker\pi\). The \(m(\arc')\) label sums of length at most \(s\) in the new space have distinct images under \(\pi\), since they have distinct physical images. Adding each of these sums to \(Z\) gives disjoint translates in \(\Lambda'\cap 2s C'\). By~\eqref{core:eq:count} and Lemma~\ref{core:le:volume},
\[
              |Z|m(\arc')\le (2s+h')^{h'}\nu(C',\Lambda')
                                   \le s\,m(\arc') .
\]
The difference of any two points of a fiber in the lemma is in \(2T B_0\) where \(B_0=C'\cap\ker\pi\). In this \(b'\)-dimensional space, a maximal disjoint packing of translates of \((s/2)B_0\) centered at such differences from one fixed point has at most \((1+4T/s)^{b'}\) centers by volume. The translates of \(s B_0\) around these centers cover the differences. Each contains at most \(|Z|\) of them because the centers are lattice points. This proves the claim, including \(b'=0\).
\end{proof}

\subsubsection{A restriction with equal dimensions and a kernel}
\label{sec:rank-example}
An equality $h'=h$ need not give an invertible map. The
following example concerns the geometry of a subalphabet,
independently of which rows a particular run selects.

Take $m=5000$, $d=m+1$, $q=P_*^{250}$, and start with the
full physical cube, so the old label space has dimension
$d$. Retain zero and both signs of the $m+1$ letters
\[
        a_0=e_1,\qquad a_i=e_{i+1}-q e_i\quad(1\le i<m),
                  \qquad a_m=-q e_m .
\]
These belong to the cube since $q\le K$. Their physical
span has dimension $m$ and their integral relations, when
opposite signs are identified, are generated by
\[
              q^m a_0+q^{m-1}a_1+\cdots+q a_{m-1}+a_m=0 .
\]
Indeed each coordinate prescribes the previous coefficient
as $q$ times the next one. The length of every nonzero
relation is at least $q^m=P_*^{1250000}>2s$.
Thus the new formal letters are independent. In their axes
$C'$ is the unit crosspolytope, $\Lambda'=\Z^{m+1}$,
and $\pi$ has the $a_i$ as its columns. Its kernel and
image codimension both have dimension one.

For a fixed lattice image point the preimages differ by
integer multiples of $(q^m,q^{m-1},\ldots,1)$. In $sC'$
there is at most one, while a sufficiently large ball
contains many over zero. In particular a count based
only on $h'-h$ could miss an entire direction of growth.
The two dimension sums in Lemma~\ref{core:le:ranktotal}
pay for these effects separately.

\subsection{Covering the error sets}\label{core:sec:packing}
Write \(H=H_j,\ H'=H_{j+1}\) in this section for the scalar offset radii, with \(R\) unchanged. Use \(Q,Q'\) here only for the following normalized volumes, independently of the counts in the later price regions. Start with \(\wh C=C\). In a regular step keep the old body in the new coordinates, setting \(\wh C'=\pi^{-1}\wh C\), if
\begin{equation}\label{core:eq:hold}
                                \wh C\subseteq s\pi C'.
\end{equation}
Otherwise reset to \(\wh C'=C'\). Every nonregular step also resets. Throughout \(C\subseteq\wh C\subseteq s C\), by \(\pi C'\subseteq C\). Use the potential
\[
                         Q=\nu(\wh C,\Lambda),
                  \qquad Q'=\nu(\wh C',\Lambda').
\]
This use of a transported body prevents a dimension-dependent packing charge at every small change of shape.

\begin{lemma}\label{core:le:pack}
There is a finite set of centers \(\xi\in\Lambda\cap(H+2R)\wh C\) whose translates of \(\pi(\Lambda'\cap H'\wh C')\) cover all values in the right side of~\eqref{core:eq:error}. The numbers of centers can be bounded as follows.
\begin{enumerate}
\item In a regular step keeping the body, use \(Q/Q'\) centers.
\item In a regular reset, use at most \((Q/Q')^2\) centers, with \(Q/Q'\ge1\).
\item In a nonregular step, use at most \(f(d)s(H')^a Q/Q'\) centers.
\end{enumerate}
\end{lemma}
\begin{proof}
In any regular step put \(I=[\Lambda:\pi\Lambda']\). When keeping the body, \(Q/Q'=I\). Use one center per coset, reduced into \(h C\) by subtracting integer multiples of \(h\) independent letters from \(\pi E'\). Reduction can be done by rounding their real coefficients down. For \(e\) in~\eqref{core:eq:error}, subtract its representative \(\xi\). Then \(e-\xi\in\pi\Lambda'\) and
\[
             e-\xi\in(H+2R+h)\wh C\subseteq H'\wh C
                                             = H'\pi\wh C'.
\]
Indeed \(H'-H\ge s(1+R)\) by definition. Invertibility gives the required cover.

For a reset put \(T=H'/2\ge s\). Choose a maximal family of disjoint translates of
\[
                       Z=\pi(\Lambda'\cap T C')
\]
with centers in the right side of~\eqref{core:eq:error}. Every other possible center has its translate meeting one chosen translate. Since \(Z-Z\subseteq\pi(\Lambda'\cap H'C')\), the resulting centers give the cover. All disjoint translates are inside \(\Lambda\cap 2H'\wh C\). Their number \(J\) therefore satisfies
\begin{equation}\label{core:eq:jn}
 J\le
 \frac{(2H'+h)^h Q}{(T-h')^{h'}Q'}\,
                  s(5T/s)^{b'}
       \le f_1(d)s(H')^{a}\frac Q{Q'} ,
\end{equation}
using~\eqref{core:eq:count}, Lemma~\ref{core:le:alias}, and \(h-h'+b'=a\). This proves the third assertion.

In a regular reset the map is invertible, so the fiber factor can be omitted. With \(T=H'/2\) and \(H'\ge s^2\) we obtain \(J\le 8^h Q/Q'\). Moreover
\[
                  \frac Q{Q'}=I\frac{\vol(\wh C)}{\vol(\pi C')}.
\]
Failure of~\eqref{core:eq:hold} gives \(x\in\wh C\) and a functional \(l\) with \(l x>s\), \(\max_{\pi C'} l=1\). The sets \(\theta x+\tfrac12\pi C'\) lie in \(\wh C\) for \(0\le\theta\le1/2\) by convexity and nesting. Taking \(\theta=0,2/s,4/s,\dots\) up to \(1/2\) gives at least \(s/4\) disjoint translates by their \(l\)-intervals. Hence \(Q/Q'\ge s/(4\cdot 2^h)\ge8^h\). This proves the second assertion. In dimension zero the regular step always keeps the body.
\end{proof}

\subsubsection{Multiplying bounds along a path}
Write \(J_i\) for the actual number of centers at restriction \(i\), and \(q_i=Q_i/Q_{i+1}\). In a regular step \(q_i\ge1\) and \(J_i\le q_i^2\). On nonregular steps take \(B_i=f_1(d)s(H_{i+1})^{a_i}\ge1\) as in~\eqref{core:eq:jn}. The covered error set always contains zero, so \(1\le J_i\le B_i q_i\). Hence \(J_i\le B_i^2 q_i^2\) there. Taking \(B_i=1\) on the other steps gives
\[
        \prod_i J_i\le
             \left(\frac{Q_{\rm initial}}{Q_{\rm final}}\right)^2
             \prod_{\text{nonregular }i} B_i^2
             \le f(d)s^{O(d)}.
\]
Indeed \(Q_{\rm initial}\le (2KN^r)^d\), \(Q_{\rm final}\ge 2^{h_{\rm final}}/h_{\rm final}!\), and \(H_i\le2s^2(1+R)\). There are only \(O(d)\) nonregular steps and the sum of their \(a_i\) is \(O(d)\) by Lemma~\ref{core:le:ranktotal}. This calculation allows \(Q\) to increase at a change of dimension.

To find the centers in a regular step, first transport the vertex list of the held body by inverting \(\pi\). The list is no longer than the initial alphabet. Check~\eqref{core:eq:hold} on these vertices by linear programming. For a held body, integer normal forms enumerate the cosets, and reduction into \(hC\) gives the specified small centers. In a nonregular step proceed directly to a reset. For any reset, enumerate the lattice balls of possible centers and projected points explicitly as in Section~\ref{core:sec:add}. Greedily keep disjoint translates. The cost of the enumerations and even pairwise comparisons is \(f(d)s^{O(d)}\) up to polynomial bit costs.

\subsubsection{An offset update in one dimension}\label{core:example}
Take the integer alphabet $[-8,8]$ in one physical dimension,
then retain just its even letters. Use the letter of value four
as axis at both stages. The bodies are $[-2,2]$ and $\pi$ is
the identity. The lattice changes from $\tfrac14\Z$ to
$\tfrac12\Z$. Holding the body, use centers $0,\tfrac14$.
The normalized volume decreases by a factor of two.

Take a block with physical columns $1,2$, capacities $3,2$,
no local equations, zero anchor and physical target $7$.
The witness $y=x=(3,2)$ has label $7/4$ and offset zero.
Suppose the next reference fixes the first position at two
with anchor $z=(2,0)$. The new witness $y'=(2,2)$ has old
label $6/4$ and new label $1$. Thus $e=1/4$ in
\eqref{core:eq:error}. Taking $\xi=1/4$ and $o'=0$ gives
\[
      T(z)+\xi+\pi(T'(y')+o')=2/4+1/4+1=7/4 .
\]
The physical origin moves by three, two from the anchor and
one from the coset. Omitting the coset would require a label
$5/4$ in $\tfrac12\Z$. This illustrates the offset rule for
given nested products independently of the test selecting them.

\section{Changing a local load}\label{search:IV}

\subsection{Changing the load of a local fiber}\label{core:sec:fiber}
All notation in this section is local. Use the mixed matrix $A$ of Section~\ref{tr:setting}. Fix a set of positions \(F\) and put \(U=\overline F\). A type means all positions in \(U\) with one given column. There are at most \(J\) types. On real counts in the box write
\[
     \sat_k(y)=\min(y_k,u_k-y_k),\qquad \flex_I(y)=\sum_{k\in I}\sat_k(y).
\]
We first give two elementary tools.

\begin{lemma}[Choosing endpoints]\label{core:le:ends}
For a nonempty polytope \(Q\) of real counts in the box, set \(W(I)=\max_{y\in Q}\flex_I(y)\). There are choices of endpoints on \(I\) such that \(d_I(y)\le 2W(I)\) for all \(y\in Q\), computable by linear programming.
\end{lemma}
\begin{proof}
By linear minimax
\[
 \min_{\alpha\in[0,1]^I}\max_{y\in Q}
       \sum_{j\in I}\big(\alpha_j y_j+(1-\alpha_j)(u_j-y_j)\big)=W(I).
\]
Choose endpoint zero where an optimal \(\alpha_j\ge1/2\), the upper endpoint elsewhere. This at most doubles the objective at every \(y\).
\end{proof}

\begin{lemma}[Integer hull at a prescribed load]\label{core:le:hull}\label{core:hull}
Let \(v\in A_U\Z^U\), and let \(0\le m\le u_U\) have load \(v\) and \(\flex_I(m)\ge JG\) in every remaining type. Then \(m\) is a mean of integral assignments in the same box at \(v\).
\end{lemma}
\begin{proof}
Take any integral preimage of \(v\), allowing entries outside the box. Pass to type totals both there and at \(m\). Their difference is in the real kernel of the matrix with one column per type. Decompose it without sign cancellation into at most \(J\) nonnegative multiples of primitive integral circuits. One can choose a nonnegative ray of minimal support in the signed orthant, subtract its largest possible multiple and repeat, losing a nonzero coordinate each time. Each primitive circuit has length at most \(G\) by the minimal zero-sum bound of Section~\ref{tr:setting}. Round its multiplier to neighboring integers with its correct mean. The type totals obtained from the integral preimage are integral with load \(v\), have the prescribed means and differ from the required totals by at most \(JG\) in each type.

For an error \(\delta_I\) in a type, use the real allocation
\[
                  m_j+\delta_I\,\sat_j(m)/\flex_I(m),\qquad j\in I .
\]
The allocation respects the box, has the rounded total and has the required mean. At a fixed integral total a box with integral endpoints has integral vertices, by the single sum equation. Decompose these allocations into integral ones. Combining the types preserves load and all required means.
\end{proof}

\subsection{Preparing one load for many nearby loads}\label{load:statement}
Here and through Section~\ref{load:short} notation is local.
Let $A$ be an augmented matrix with $r_0$ rows, padded by
zero rows, and let $S$ scale its first $r$ rows by $1/N$.
For the remaining positions $U$, take the integer box fiber
\[
       X(v)=\{y\in\Z^U:0\le y\le u,\ A_U y=v\}.
\]
Write $V_B=\Span A_B$ for $B\subseteq U$,
$k(B)=\dim V_U-\dim V_B$, $P_0=\sqrt{r_0}$, and
$\nu(V)=\nu_S(V)$ for the scaled covolume of
Section~\ref{tr:rank}. The norm of a load in the determinant
comparisons is $\|S v\|_2$. All distances between assignments
are unscaled sums of absolute differences.

At the known load $v_0$ take an anchor $z\in X(v_0)$ and a
pair of rational affine functions $a,b$ nonnegative on the
integer hull there. Use
\[
 p_t=a+t b,\quad 0\le t\le1,\quad H\ge1,\qquad p_1(z)\le H/4 .
\]
The preparation sets
\[
 Q_t=\{y\in\conv X(v_0):p_t(y)\le H,\ \|y-z\|_1\le s^5 H\}
\]
contain the anchor and decrease as $t$ increases. Other affine prices $p$ are
allowed if, on the same hull within distance $s^8 H$ of $z$,
\begin{equation}\label{load:relative}
 \tfrac34 p_t(y)-H/2\ \le\ p(y)-p(z)\
                    \le\ \tfrac54 p_t(y)+H/4 .
\end{equation}
No control away from this neighborhood is required.
For a distance allowance $0\le\mathcal D\le sH$ the possible
changed-load assignments are
\begin{equation}\label{load:admissible}
 \begin{gathered}
 x\in X(v_0+\Delta),\quad \Delta=A_F q,\quad F=\overline U,\quad
                  q\in\Z^F,\quad \|q\|_1\le\mathcal D,\\
 p(x)-\min_{v\in X(v_0+\Delta)}p(v)\le H .
 \end{gathered}
\end{equation}
The signs of the fixed-column change have been absorbed into $q$.
Only the increment of the price is used on this second fiber.
For the algorithmic assertions we take $H$ and $\mathcal D$ to be
given rationals. The preparation does not require the actual
values of $t,p,\Delta$ or $x$.
Put
\begin{equation}\label{load:scales}
 \begin{gathered}
 S_*=10^6(r_0+1)(J+1)^3G,\quad C_{r_0}=10^{14}(r_0+1)^{10},\\
 T(B)=\left\lceil(\mathcal D+S_*)(C_{r_0}P_0)^{k(B)}
                   \frac{\nu(V_B)}{\nu(V_U)}\right\rceil,\qquad
 \widehat T(B)=
 \begin{cases}S_* & k(B)=0,\\ T(B)&k(B)>0.\end{cases}
 \end{gathered}
\end{equation}
In particular $T(B)\le s^2H$ by Lemma~\ref{tr:ratio} and the
choice of parameters.

\begin{theorem}[Local comparison]\label{load:uniform}
One can cover $[0,1]$ by
$f(r_0)(1+J+\log(2+N+\mathcal D))$ consecutive intervals
such that, for each interval with left endpoint $\ell$,
one can compute $U=I\mathbin{\dot\cup}B$ and endpoints on $I$
such that $\max_{Q_\ell} d_I\le\widehat T(B)$. For any set of positions
$J'\subseteq U$ with any prescribed endpoints and any number
\[
             \max(G,\max_{Q_\ell} d_{J'})\le T'\le s^2H,
\]
every $x$ in \eqref{load:admissible} for any $t$ in this interval at any price in
\eqref{load:relative} satisfies
\[
         d_{J'}(x)\le 100T'+\widehat T(B)
                               {\bf1}_{I\cap J'\ne\varnothing}.
\]
In particular $d_I(x)\le101\widehat T(B)$. The computation
does not use $p,t,x$ or $\Delta$. It requires only rational linear
optimization and integer optimization on mixed box fibers.
\end{theorem}

The smaller value in \eqref{load:scales} at unchanged rank
is important. A repeated charge proportional to $\mathcal D$
without rank loss would give an excessive product of factors.
The large radius used in the comparison will cost only a fixed
power of $s$.

\subsection{The integer change on the removed positions}
\label{load:projection-section}

Apply the Euclidean arguments below in scaled coordinates,
including the orthogonal projections and all volume calculations.
Use the unscaled integer counts for the equations and their
lattice tests. First consider an arbitrary partition \(U=I\mathbin{\dot\cup}B\).
For column spans \(W\subseteq V\), extend a basis of \(W\) to one
of \(V\) by any suitable \(j=\dim V-\dim W\) columns in \(V\).
The absolute determinant of the new columns projected orthogonally
onto \(V\cap W^\perp\) is at least \(\nu(V)/\nu(W)\). Indeed, append
the columns to a lattice basis of \(W\cap\Z^{r_0}\).
The resulting parallelepiped has scaled volume equal to \(\nu(W)\) times
the absolute projected determinant. Its vectors span a full sublattice
of \(V\cap\Z^{r_0}\), so this volume is at least \(\nu(V)\). Consequently
\begin{equation}\label{load:det}
 P_0^j\,\nu(W)/\nu(V)\ge1 .
\end{equation}
This shows \(T(B)\ge\mathcal D+S_*\). Before taking ceilings,
its defining expression grows by a factor at least \(C_{r_0}^j\)
when another deletion lowers the rank by \(j\).

\begin{lemma}[Projecting the change of load]\label{load:projection}
Suppose \(x\in X(v_0+\Delta)\) and \(\Delta=Aq\) with
\(\|q\|_1\le\mathcal D\). Put \(d=x_I-z_I\), \(k=k(B)\).
There is an integer vector \(d_0\) lying coordinatewise between
\(0\) and \(d\) such that
\begin{align}
 w&=\Delta-A_I d_0\in A_B\Z^B,\label{load:lattice}\\
 \|d_0\|_1
 &\le kP_0^k\frac{\nu(V_B)}{\nu(V_U)}\mathcal D+2r_0G
 \le\widehat T(B).\label{load:small-change}
\end{align}
In particular the first term vanishes at \(k=0\).
\end{lemma}
\begin{proof}
Let \(\pi\) be orthogonal projection onto \(V_U\cap V_B^\perp\).
Minimize \(\|d'\|_1\) over real \(d'\) in the indicated coordinate
intervals with \(\pi A_I d'=\pi\Delta\). This is a linear program
since every sign is fixed, and \(d\) is feasible. At any optimum the
signed projected columns with positive weights \(|d'_j|\) have no
nonzero nonnegative dependence. Otherwise one could subtract a small
multiple of that dependence while moving each coordinate toward
zero and strictly decreasing the objective.

If the support is empty the real minimum is zero, as it also is
when \(k=0\). Otherwise separate the convex hull of these signed
columns from zero. There is a row \(l\) on the projection space
with reading at least one on all of them. Extend a basis of their
span by other projected columns and impose reading zero on the
added ones. A feasible row still exists by linear extension.
The resulting polyhedron has no lines, so it has a vertex. At
this vertex \(k\) independent projected columns have readings of
magnitude at most one. Their absolute determinant is at least
\(\nu(V_U)/\nu(V_B)\) by the preceding lattice argument. Each
dual basis vector has norm at most \(P_0^{k-1}\) divided by that
determinant, by the volume bound for the other \(k-1\) columns.
It follows that
\[
 \|d'\|_1\le l\pi\Delta
 \le kP_0^{k-1}\frac{\nu(V_B)}{\nu(V_U)}\,P_0\mathcal D .
\]

For the integral assertion, rewrite the projected constraint as
\(A_I d'+A_B v=\Delta\) with unrestricted real \(v\).
The equivalence uses \(\Delta\in V_U\). Impose finite integral box
bounds on \(v\) large enough to include a real optimum and the
integer feasible point \((d,x_B-z_B)\). Take a real optimal vertex
\(u^*\) of this bounded program, and an integer feasible point
\(u'\) nearest to it in \(\ell_1\). At most \(r_0\) coordinates of
\(u^*\) are fractional, since all box bounds are integral.

Make a list of signed columns for the whole units of \(u'-u^*\),
rounding magnitudes down. It has no nonempty zero sum, since reversing
one at \(u'\) keeps the box and equations and decreases the distance.
Its total is integral, with each entry at most $r_0$
times the respective row bound in magnitude. Split the opposite total
coordinatewise into $r_0$ integral vectors respecting the same mixed
row bounds. Partition the resulting list into minimal nonempty zero
sums. Each has length at most $G$ by the scaled Steinitz argument of
Lemma~\ref{tr:packet} and contains an added vector. Thus
\(\|u'-u^*\|_1\le r_0G+r_0\).
The \(I\)-part of \(u'\) gives \(d_0\) with \eqref{load:lattice}.
The bound \eqref{load:small-change} follows from the real estimate,
\eqref{load:det} and \eqref{load:scales}.
\end{proof}

\subsection{Intervals determined by feasible load changes}
\label{load:intervals}

Positions with the same column form one type. Put
\[
 \sat_j(y)=\min(y_j,u_j-y_j),\qquad
 \flex_K(y)=\sum_{j\in K}\sat_j(y),\qquad
 W_t(K)=\max_{y\in Q_t}\flex_K(y).
\]
For \(B\subseteq U\) define the centrally symmetric convex sets
\[
 \mathcal L_B=V_B\cap\{Aq:\|q\|_1\le1\},\qquad
 R_B(t)=\{A_B g: |g_j|\le\sat_j(y)\ (j\in B),\ y\in Q_t\}.
\]
The first set uses all columns of \(A\) in the representation of a
load. This is important when the change comes from fixed counts.
The second set uses only the margins on the surviving columns, with
one common witnessing mean on all of \(U\). The sets \(R_B(t)\)
and the numbers \(W_t(K)\) decrease with \(t\).

Begin the list of indices with zero and a positive dyadic \(t_1=2^{-j}\le1\) so small
that \(t_1\max_{X(v_0)}b\le H\). A bound from the box suffices.
Double from \(t_1\) up to one. For any listed \(h\), all \(t\) between
zero and the next index, or up to one at the last index, satisfy
\begin{equation}\label{load:double}
 p_t(y)\le2H\qquad(y\in Q_h).
\end{equation}
For \(h=0\) this uses the choice of \(t_1\). For \(h>0\) use
\(t\le2h\) and nonnegativity of both affine prices on the original
integer hull.

To group consecutive indices, define
\[
 K_0=10^7(r_0+1)^4,\qquad
 M_0=\left\lceil K_0\big(2+(\mathcal D+S_*)(C_{r_0}P_0)^{r_0}P_0^{r_0}N^r\big)
                      \right\rceil,\qquad
 Z_t=(R_U(t)\cap M_0\mathcal L_U)+\mathcal L_U.
\]
For every \(B\subseteq U\), \(M_0\ge K_0 T(B)\), since
\(\nu(V_U)\ge N^{-r}\), \(\nu(V_B)\le P_0^{\dim V_B}\).
The nested \(Z_t\) contain \(\mathcal L_U\) and lie within
\((M_0+1)\mathcal L_U\). In particular they have the same span.

For any symmetric polytope spanning its ambient space we use a
basis of points from the polytope in which every point has all
coordinates of magnitude at most two. Start with independent points
and replace a basis point whenever a coordinate of magnitude greater
than two is available. Each replacement more than doubles the
absolute determinant. Section~\ref{sec:count} gives bit bounds
for this construction.

Start a group at the first unused index \(\ell\) and take such a
basis of \(Z_\ell\) in \(V_U\). Include consecutive indices through
the last \(h\ge\ell\) satisfying both tests below.
\begin{enumerate}
\item Half of each basis point belongs to \(Z_h\).
\item For every type \(K\) of \(U\), the truth value of
\(W_h(K)\ge10^4J^2G\) agrees with that at \(\ell\).
\end{enumerate}
The first test is vacuous in dimension zero. Associate to this
group the interval from \(\ell\) through the index immediately
following \(h\), or through one if there is no such index. Thus
\eqref{load:double} holds throughout the interval. By the first
test and the bound on basis coordinates,
\begin{equation}\label{load:comparison}
                         Z_\ell\subseteq 4r_0 Z_h .
\end{equation}
The next group starts at the first index after \(h\).

\begin{lemma}[Number of starts and common refinement]\label{load:groups}
The number of starts has the bound in Theorem~\ref{load:uniform}.
For finitely many preparations specified in advance with the same
parameter \(t\), use a common dyadic list and the union of their
starts. On each resulting interval the calculations that follow can
all be run with the same left endpoint.
\end{lemma}
\begin{proof}
The type tests change at most \(J\) times in total. If the basis
test fails at the next start \(h'\), choose a basis point \(v\)
with \(v/2\notin Z_{h'}\). In \(V_U\) a separating row \(p\),
normalized to have maximum one on \(Z_{h'}\), satisfies \(pv>2\).
Writing \(m=\max_{Z_\ell}p\) and taking a maximizer \(v_*\),
the copy \(3v_*/4+Z_\ell/4\) lies in \(Z_\ell\) and has readings
at least \(m/2>1\) by symmetry. Thus at least a fraction \(4^{-r_0}\)
of relative volume is lost. The total volume ratio is at most
\((M_0+1)^{r_0}\). There are at most
\(4^{r_0}r_0\log(M_0+1)\) such failures with natural logarithms.
This also covers the zero-dimensional case, where none occur.
Substitution of \(M_0\) gives the bound claimed.

For a common list choose \(t_1\) satisfying the most stringent of
the finitely many initial bounds. Take the union of group starts.
In a given preparation let \(\ell_0,h\) be the original group
containing a new start \(\ell\) as a listed index. Then
\(\ell_0\le\ell\le h\). Retain \(h\) and repeat the removals with
\(Q_\ell\). By nesting, \(Z_\ell\subseteq Z_{\ell_0}\subseteq
4r_0 Z_h\), and the type tests still agree at \(\ell,h\).
Equation~\eqref{load:double} holds up to the end of the refined
interval. These three facts are all that the next sections require.
At shared endpoints either incident interval may be used. The count
of refined starts is at most the sum of the individual counts.
\end{proof}

\subsection{Removing positions and lifting changes of load}
\label{load:removals}

Use the scaling $S$ for every Euclidean load comparison
and the scaled covolumes of Section~\ref{tr:rank}.
Fix \(\ell,h\) for one interval. Start with \(I=\varnothing,B=U\).
For each removal \(K\subseteq B\), add \(K\) to \(I\) with endpoints
whose distance sum on \(Q_\ell\) is at most \(2W_\ell(K)\).
Use the endpoint selection of Lemma~\ref{core:le:ends} with the
polytope \(Q_\ell\). Keep the same
\(Q_\ell\) on all of \(U\) throughout the removals.

First remove any nonempty type \(K\) with \(W_\ell(K)<10^4J^2G\).
All removals below also take whole types, so these small charges
sum to at most \(2\cdot10^4J^3G\). Whenever none of these tests
applies, every surviving type has a positive margin at some witness
in \(Q_\ell\). Thus \(R_B(\ell)\) spans \(V_B\).

If \(V_B=0\), stop. To test the remaining span when it is nonzero,
take a basis from \(R_B(\ell)\) with
coordinate bound two and average its witnessing means to obtain
\(\bar y\). Then
\[
 Z=\sum_{j\in B}[-\sat_j(\bar y),\sat_j(\bar y)]A_j,\qquad
                    Z\subseteq R_B(\ell)\subseteq 2r_0 Z .
\]
Indeed the first inclusion uses the common witness \(\bar y\).
For the second combine the basis preimages with coefficients of
magnitude at most two. The sum of their coordinate margins is
bounded by \(r_0\) times the margin of their average by concavity.
For each point \(v\) of a basis in \(\mathcal L_B\) with coordinate
bound two, test \(2r_0K_0T(B)v\in Z\). If all pass, stop. The
coordinate bound and symmetry then give
\begin{equation}\label{load:initial-room}
                    K_0T(B)\mathcal L_B\subseteq R_B(\ell).
\end{equation}
This also holds at a stop in rank zero.

For a failed vector \(v\) choose a vertex \(p\) of the polar of
\(Z\) relative to \(V_B\), maximizing \(pv\). Thus
\(1<2r_0K_0T(B)pv\). Remove all \(K=\{j\in B:pA_j\ne0\}\).
The survivors \(B'=B\setminus K\) span the kernel of \(p\) in
\(V_B\). In fact the exposed face of \(Z\) at a polar vertex
is a facet, and its parallel space is spanned by the positive-length
segments annihilated by \(p\). Take \(j_*\) minimizing
\(|pA_j|\) on \(K\). Writing \(h_F\) for the support function of \(F\),
\begin{align*}
 2W_\ell(K)
 &\le 2h_{R_B(\ell)}(p)/|p A_{j_*}|\\
 &\le 8r_0^2 K_0 T(B)P_0\,\nu(V_{B'})/\nu(V_B).
\end{align*}
For the first inequality choose the signs of preimage coordinates
according to \(pA_j\) at a maximizing mean for \(\flex_K\).
For the second use \(h_{R_B(\ell)}(p)\le2r_0\),
\(\|v\|_2\le P_0\), and the determinant bound of
Section~\ref{load:projection-section} for the perpendicular
component of \(S A_{j_*}\).

Restart the tests after the removal. Its charge is at most
\(16r_0^2K_0 T(B')/C_{r_0}\), allowing a factor two for the ceiling
in \(T(B)\). There are at most \(r_0\) such removals. All other
deletions are whole small types and \(T\) is nondecreasing. Since
\(16r_0^3 K_0/C_{r_0}<1/2\) and \(2\cdot10^4J^3G<S_*/2\),
at termination
\begin{equation}\label{load:anchor-charge}
                  \max_{y\in Q_\ell} d_I(y)\le\widehat T(B).
\end{equation}
If rank was preserved only small types were removed. In the next
argument always use the full \(T=T(B)\) of \eqref{load:scales}.

\begin{lemma}[A linear lift at the second index]\label{load:lift}
There exist \(y\in Q_h\) and a linear map \(C:V_B\to\R^B\) with
\(A_B Cv=v\) for all \(v\in V_B\), satisfying
\begin{equation}\label{load:margins}
 \begin{gathered}
 |(Cv)_j|\le\sat_j(y)/1000
                \quad (v\in T\mathcal L_B,\ j\in B),\\
 \flex_K(y)\ge5000JG\qquad\text{for every type \(K\) in \(B\)}.
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
For \(v\in\mathcal L_B\) the point \(K_0 T v\) belongs to
\(R_U(\ell)\cap M_0\mathcal L_U\) by \eqref{load:initial-room}.
By \eqref{load:comparison} write
\[
 K_0 T v/(4r_0)=A_B g_B+A_I g_I+e,\qquad
 |g_j|\le\sat_j(y'),\quad y'\in Q_h,\quad e\in\mathcal L_U.
\]
The part \(A_Ig_I+e\) lies in \(V_B\) and has a representation
of length at most \(T+1\), since \(Q_h\subseteq Q_\ell\) and
\(\sum_{j\in I}\sat_j(y')\le d_I(y')\le T\). Hence
\[
 (K_0T/(4r_0))\mathcal L_B\subseteq
                           R_B(h)+(T+1)\mathcal L_B .
\]
Taking support functions and subtracting the last summand gives
\(10^4r_0T\mathcal L_B\subseteq R_B(h)\).

For a basis of \(\mathcal L_B\) with coordinate bound two, take
witnesses for \(10^4r_0T\) times its vectors in \(R_B(h)\).
Choose these preimages to minimize their count length in the
given symmetric margins. A minimum length preimage of a load in
$t\mathcal L_B$ has length at most $r_0 Gt$. Indeed its signed
nonzero columns have no positive dependence. As in the proof of
Lemma~\ref{load:projection}, in their scaled span take a vertex
of the rows reading at least one on each. On $k$ independent
tight columns the volume is at least $N^{-r}$ by an integral
minor before scaling. The row has norm at most
$k P_0^{k-1}N^r$ and the load has norm at most $tP_0$,
as required. The zero load uses the zero preimage.
Divide the preimages by that factor to define \(C\) on the basis.
For \(v\in T\mathcal L_B\), the absolute values of the coordinates
of \(Cv\) are bounded by \(2r_0/(10^4r_0)\) times the corresponding
margins of the average of those witnessing means. This follows
from the coefficient bound and concavity. Each remaining type \(K\)
has \(W_h(K)\ge10^4J^2G\) by the common type test at both indices. Average one such
witness per type, then take its midpoint with the preceding average.
This gives \eqref{load:margins}. For \(V_B=0\) take the zero map
and the type average alone, or \(y=z\) if \(B\) is empty.
The same basis construction gives
\[
           \|Cv\|_1\le 2r_0^2Gt\qquad(v\in t\mathcal L_B).
\]
In particular the points $\widehat y,t^\pm$ in the following
section are within $s^5H$ of $z$. Their $B$-parts use half of
$y-z$ and at most $6r_0^2G T$ further counts, their other changes
cost at most $T$, and $T\le s^2H$.
\end{proof}

\subsection{Reflecting an integer mean to the anchor load}
\label{load:reflection}

Keep \(I,B,T,y,C\) from Section~\ref{load:removals}. In this section
a mean at a load is a point in the convex hull of the integer box
fiber at that load. We repeatedly use Lemma~\ref{core:hull} on the
columns \(B\). It suffices that the load have an unrestricted integer
preimage and that the margin sum on each remaining type be at least
\(JG\). By \eqref{load:margins}, retaining even a tenth of the
original margins of \(y_B\) suffices for the latter condition.

\begin{lemma}[Balanced representation of a mean]\label{load:balance}
Fix a set of positions \(J'\subseteq U\) and one endpoint of each
of their intervals. For any \(y\in\conv X(v_0)\) there is a
distribution on \(X(v_0)\) with mean \(y\) such that
\[
            |d_{J'}(y')-d_{J'}(y)|\le G
            \qquad\text{at every support point }y'.
\]
The distribution may depend on \(J'\) and its chosen endpoints.
\end{lemma}
\begin{proof}
Among distributions with mean \(y\), choose one minimizing the second
moment of \(d_{J'}\). The fiber is finite, so compactness gives a minimum.
Suppose two support points have readings \(l<h\) with \(h-l>G\).
Partition the difference from the lower to the higher point conformally
into integer kernel packets of length at most \(G\) by
Lemma~\ref{tr:packet}. Since \(d_{J'}\) is affine on the box,
some packet increases it by \(a_0\in(0,G]\). Apply that packet
at the lower point and reverse it at the higher point. Conformality
keeps both new points in the fiber. Moving the same sufficiently
small mass \(\eta>0\) from each old point to its new point
preserves the mean and changes the second moment by
\[
 \eta\big((l+a_0)^2+(h-a_0)^2-l^2-h^2\big)
        =-2\eta a_0(h-l-a_0)<0 .
\]
This contradicts minimality. The support readings therefore lie in
an interval of length at most \(G\). Their average \(d_{J'}(y)\)
lies in the same interval, giving both bounds.
\end{proof}

Both \(y\) and \(z\) have endpoint distance at most \(T\) by
\eqref{load:anchor-charge}. To restore the counts on the
removed positions, set
\[
 \tau=A_I(y_I-z_I)=A_B(z_B-y_B),\qquad
 m_0=(z_B+y_B)/2,\qquad m=m_0+C\tau/2,\qquad
 \widehat y=(z_I,m).
\]
Since \(\tau\in2T\mathcal L_B\), \eqref{load:margins} shows that
\(\sat_j(m)\ge\sat_j(y)/3\) on \(B\). Also \(A_Bm=A_Bz_B\).
Lemma~\ref{core:hull} therefore makes \(\widehat y\) a mean at
\(v_0\).

The complement \(y+z-\widehat y\) is also a mean at \(v_0\).
Apply Lemma~\ref{load:balance} to \(y\) with \(J'=I\).
For each resulting support point \(y'\),
keep \(y'_I\) and use the remaining mean
\[
 m'=m_0-C\tau/2-C A_I(y'_I-y_I).
\]
The argument of the last lift is in \(V_B\) because \(y',y\) have
the same load, and it has a representation of length at most
\(2T+G\le3T\). Thus \(m'\) retains at least a third of the margins
of \(y_B\). Its load is \(v_0-A_Iy'_I\), with integer preimage \(y'_B\).
Apply Lemma~\ref{core:hull} and then average over \(y'\) to get the
claimed complement. This construction controls the price of
\(\widehat y\) without evaluating the price of a lift in isolation.

We next construct two opposite changes. Fix any \(x,\Delta\)
under \eqref{load:admissible} and use \(d_0,w\) from Lemma~\ref{load:projection}.
Since \(w\in V_B\) has a representation of length at most
\(\mathcal D+T\le2T\), the two vectors \(m\pm Cw\) have at least
a quarter of the margins of \(y_B\). Define
\[
 t^+=(z_I+d_0,m+Cw),\qquad t^-=(z_I,m-Cw),\qquad
 x^-=(x_I-d_0,x_B).
\]
All three belong to the box by the coordinate intervals for \(d_0\).
The point \(t^+\) is a mean at \(v_0+\Delta\), since its \(B\)-load
is \(A_Bz_B+w\in A_B\Z^B\) and Lemma~\ref{core:hull} applies.
The loads of \(t^-,x^-\) are \(v_0-w,v_0+w\), respectively.
Their midpoint has two useful expressions,
\begin{equation}\label{load:identity}
 y^*=\tfrac12(x^-+t^-)=\widehat y+\tfrac12(x-t^+).
\end{equation}

\begin{lemma}[Exact reflected mean]\label{load:exact}
The point \(y^*\) belongs to \(\conv X(v_0)\).
\end{lemma}
\begin{proof}
The issue is that the removed positions need not have margins.
Put \(a_0=x_I-z_I-d_0\). The identity
\(A_I a_0=w-A_B(x_B-z_B)\in A_B\Z^B\) allows completion of \(a_0\)
to an integer kernel vector on \(U\), without box restrictions on
its \(B\)-part. Partition this vector conformally into packets.
Retain the nonzero \(I\)-parts \(a_j\). Then
\[
 a_0=\sum_j a_j,\qquad \|a_j\|_1\le G,\qquad
                        A_Ia_j\in A_B\Z^B.
\]
Every subset sum can be added to \(z_I\) in its box, since
\(z_I+a_0=x_I-d_0\) is in the box and the partition is conformal.

In the cube of coefficients \(0\le\gamma_j\le1\), impose
\[
                       \sum_j\gamma_j A_Ia_j=A_Ia_0/2 .
\]
Represent the vector with all coefficients \(1/2\) as a mean of
vertices. Each vertex has at most \(r_0\) fractional coefficients.
Round these to zero or one with their correct expectations,
conditionally on the vertex. The resulting subset sum \(a'\) has
mean \(a_0/2\), and at every occurrence
\[
                  v'=A_I(a'-a_0/2)\in r_0G\,\mathcal L_B .
\]
In fact \(v'\in V_B\) by the individual packet loads, and the
rounding differences at that vertex give a representation of
length at most \(r_0G\).

Use counts \(z_I+a'\) and \(y^*_B-Cv'\). Their load is \(v_0\)
and their expectation is \(y^*\), by linearity of \(C\). The
remaining load is \(A_B z_B-A_Ia'\in A_B\Z^B\).
The margins of \(y^*_B\) are at least one eighth of those of \(y_B\)
by the first expression in \eqref{load:identity}. The correction
uses at most one thousandth by \(r_0G\le T\) and \eqref{load:margins}.
This leaves more than a tenth. Applying Lemma~\ref{core:hull} at
every occurrence gives a distribution of integer completions with
the required mean.
\end{proof}

\subsection{A short comparison at a different load}\label{load:short}
We finish the proof of Theorem~\ref{load:uniform}. Only this
section uses the comparison with the unknown price. The possible
loss in that comparison grows with distance. Extending a
price estimate at $z$ to the entire fiber could therefore lose
an arbitrarily large factor.

\begin{lemma}[Support near an integral vector]\label{load:near}
In the construction of Lemma~\ref{core:hull}, let $b$ be any
integral vector in the box. A distribution giving mean $m$ can
be chosen so that each support point $u_+$ satisfies
\[
             \|u_+-b\|_1\le\|m-b\|_1+J^2G+2J .
\]
\end{lemma}
\begin{proof}
After rounding the totals, the real allocation in any type
differs from $m$ by at most $JG$ counts there. Divide that type
into positions at or above $b$ and the remaining positions, using
the new allocation. Restrict each interval to its indicated side
of $b$, keep the prescribed integral total and bound the subtotal
on the first part by its floor and ceiling at the allocation.
The resulting polytope has integral vertices. If the subtotal
is tight each of the two parts has an integer sum. Otherwise
the single sum suffices at a vertex. The distance to $b$ is affine
in each part with opposite slopes, so its sum over the type
increases by at most two at any such vertex. Decompose the
allocation and average as in the hull lemma.
\end{proof}

Fix an endpoint set $J'$ in the theorem. Write
$T_0=\widehat T(B)$, and take $T'$ as in the statement.
Suppose the conclusion fails for $x$, so
\[
             d_{J'}(x)>P'=100T'+T_0{\bf1}_{I\cap J'\ne\varnothing}.
\]
Set $R_0=s^5H$. First use the construction of $t^+$ with this
$x$. Its $I$-part is integral and its $B$-part has the required
type margins. Its distance from $z$ is at most $R_0$ by the
short lift and the bound on $d_0$. By Lemma~\ref{load:near},
choose an integer $u_+$ at the changed load with
\[
            \|u_+-z\|_1\le 2R_0,\qquad p(u_+)\le p(t^+).
\]

\smallhead{Truncating without a price loss}
Order the columns as $(F,U)$ and take $q$ from
\eqref{load:admissible}. Since $A_U(x-z)=\Delta=A_Fq$,
the integral vector $(-q,x-z)$ belongs to $\ker A$.
Apply the first assertion of Lemma~\ref{tr:packet} to this vector.
This requires no box bounds on the $F$-part. Keep all packets
touching $F$. By conformity there are at most
$\|q\|_1\le\mathcal D$ of them, since each uses at least one
unit on $F$. Their $F$-parts sum to $-q$, so the sum of their
$U$-parts has load $\Delta$. Every remaining packet vanishes
on $F$ and has zero load on $U$.

Write $x'$ for $z$ plus the $U$-parts of the packets kept so far.
As we add packets, $x'$ stays coordinatewise between $z$ and $x$
and has load $v_0+\Delta$. Keep at most $\|d_0\|_1\le T_0$ more
packets so that $x'_I-z_I$ contains $d_0$ conformally. Indeed,
$d_0$ lies between zero and $x_I-z_I$, so a remaining packet
can supply a missing unit whenever one is needed.

Add further packets until $x+u_+-x'$ is in the box. The initial
total violation is at most $\|u_+-z\|_1+G(\mathcal D+T_0)$,
by comparison with $x$. The complementary point moves
conformally towards $u_+$, so whenever it violates a bound we
can choose a packet reducing the violation by at least one unit
without increasing any other violation.
Keep adding packets that increase $d_{J'}$ until $d_{J'}(x')>P'$,
doing nothing if the test already holds. There are enough since
the final value at $x$ exceeds $P'$. No more than
$\lfloor P'\rfloor+1$ such packets are needed. The box test
continues to hold and
\[
           \|x'-z\|_1\le
         G\big((1+G)(\mathcal D+T_0)+2R_0+\lfloor P'\rfloor+1\big)
                    \le s^7 H .
\]
The discarded sum $x-x'$ uses only free kernel packets. Thus
$x+u_+-x'$ is an integer point at the changed load. The price
hypothesis on $x$ gives
\begin{equation}\label{load:reverse}
       p(x')-p(u_+)=p(x)-p(x+u_+-x')\le H .
\end{equation}
By the additional packets retained at the start, the same $d_0,w,t^+,t^-$ apply to $x'$, since
$x'_I-d_0$ lies between $z_I$ and $x_I$. In particular
Lemma~\ref{load:exact} applies to this $x'$.

\smallhead{Returning to the prepared set}
Use $y^*$ in \eqref{load:identity} with $x'$ in place of $x$.
The old-load means $\widehat y,y^*$ are both within $s^8H$
of $z$. The complementary mean gives
$p_t(\widehat y)\le p_t(y)+p_t(z)\le9H/4$ since
$y\in Q_h$ and \eqref{load:double} holds. By the comparison
\eqref{load:relative}, \eqref{load:reverse} and affinity,
\[
   p(\widehat y)-p(z)\le 49H/16,\qquad
   p(y^*)-p(z)\le 57H/16,\qquad p_\ell(y^*)\le p_t(y^*)\le6H .
\]
Here $p(u_+)\le p(t^+)$ is used in the middle inequality.
Although $y^*$ can lie outside the preparation radius, we claim
$d_{J'}(y^*)\le50T'$. Otherwise apply Lemma~\ref{load:balance}
to $y^*$ for this particular $J'$ and its prescribed endpoints.
Every support point $v$ satisfies
$d_{J'}(v)\ge d_{J'}(y^*)-G>50T'-G$. Since $p_\ell$ is affine,
some such $v$ also satisfies $p_\ell(v)\le p_\ell(y^*)\le6H$.
Starting at $z$,
take from a conformal partition towards $v$ just enough packets
of positive endpoint increment to exceed $20T'$. The point $v'$
so obtained is within $G(\lfloor20T'\rfloor+1)\le R_0$ of $z$.
By the feasible complementary point and nonnegativity of $p_\ell$,
\[
                   p_\ell(v')\le p_\ell(v)+p_\ell(z)\le 25H/4 .
\]
Consequently $(9z+v')/10\in Q_\ell$ with distance to the endpoints
greater than $2T'$, a contradiction. Finally the midpoint formula
gives $d_{J'}((x'_I-d_0,x'_B))\le2d_{J'}(y^*)$ by nonnegativity
on the box. Restoring $d_0$ contradicts $d_{J'}(x')>P'$.
This proves the short comparison for every requested endpoint set. With $J'=I$ use $T'=\widehat T(B)$.
This finishes the proof of Theorem~\ref{load:uniform}.

\subsection{A supply of changes at every admissible load}\label{core:sec:short}

Use the notation of Section~\ref{load:statement}. A load
$v_0+\Delta$ is admissible here if $\Delta=A_Fq$ for some
$q\in\Z^F$ with $\|q\|_1\le\mathcal D$ and
$X(v_0+\Delta)\ne\varnothing$. We assume that the known price
$\phi$ has the same linear part on the free kernel at every
admissible load. Precisely, there is a linear functional $\ell$
on $\ker A_U$ such that at each fixed pattern with load $v$,
\[
       \phi(y)-\phi(y')=\ell(y-y')
       \qquad (y,y'\in\conv X(v)).
\]
The additive constant may depend on the fixed counts.
For a price $(\beta,p)$ of Section~\ref{core:sec:model}, extend
a free change $g$ by zero on the fixed positions. Its increment
in block $i$ is $\beta c_i^\top g+pU_i g$ on both reference and
corrected patterns. Fixing additional positions simply restricts
this functional to the smaller kernel.

Let $z$ minimize $\phi$ on $X(v_0)$, put $a=\phi-\phi(z)$ on
the anchor fiber, and set
\[
             Q=\{y\in\conv X(v_0):a(y)\le H\}.
\]
Here $H>0$ and $\mathcal D\ge0$ are arbitrary. Use $Q$ at both
indices of Section~\ref{load:removals}, without a radius constraint.
The removals give \eqref{load:anchor-charge}, and
\eqref{load:initial-room} implies $10^4r_0 T(B)\mathcal L_B\subseteq R_B$
for the margin set $R_B$ defined using $Q$. This gives the lift
in \eqref{load:margins}. Use the full $T(B)$ for its margins even when $k(B)=0$.
The reflection through Lemma~\ref{load:exact} requires no bound on
the total distance of $Q$ from $z$.

\begin{lemma}\label{phase:exact}
At every admissible load, each integer point $x$ of conditional
$\phi$-excess at most $H$ satisfies
\begin{equation}\label{phase:all}
       d_I(x)\le 5\widehat T(B),\qquad
       d_{J'}(x)\le4\max_Q d_{J'}\quad(J'\subseteq B).
\end{equation}
If $x$ is a conditional minimizer at that load, the mean $t^+$
has conditional excess at most $2H$.
\end{lemma}
\begin{proof}
The complementary mean $y+z-\widehat y$ belongs to $\conv X(v_0)$.
Since $a$ is affine and nonnegative there and $a(z)=0$, we have
$a(\widehat y)\le a(y)\le H$. Both $x$ and $t^+$ have the changed
load. Thus $x-t^+\in\ker A_U$, and \eqref{load:identity} gives
\[
  0\le a(y^*)=a(\widehat y)+\tfrac12\ell(x-t^+)
             =a(\widehat y)+\tfrac12\bigl(\phi(x)-\phi(t^+)\bigr).
\]
The conditional minimum is a lower bound on $\phi(t^+)$ because
$t^+$ is a mean at that load. Hence $a(y^*)\le 3H/2$. If $x$ is a
conditional minimizer, the lower bound in the display gives
$\phi(t^+)-\phi(x)\le 2a(\widehat y)\le 2H$.

Put $\bar y=(y^*+z)/2\in Q$. For any set $S$ with prescribed
endpoints, affinity and nonnegativity of the endpoint distances
on the box give
\[
  4d_S(\bar y)=d_S(x^-)+d_S(t^-)+2d_S(z)\ge d_S(x^-).
\]
For $S=J'\subseteq B$ we have $x^-_{J'}=x_{J'}$. For $S=I$,
restore the removed change using \eqref{load:small-change} to get
\[
 d_I(x)\le4\max_Q d_I+\|d_0\|_1\le5\widehat T(B).
\]
In particular, if $k(B)=0$, only small types were removed, so
$\max_Q d_I\le S_*$ and $\|d_0\|_1\le2r_0G\le S_*$ independently
of $\mathcal D$.
\end{proof}

Let $\lambda$ be the modular row under test on the current letters.
The phase of a label $v$ means $\ang{\lambda v}$. A packet on
the raw positions is eligible if its label has phase at least
$2\epsilon$, $\epsilon=s^{-33}$. Take an integer $m_0\ge1$.
A bin is a subset of a surviving type. Set
\[
   L_0=1000(J+1)(G+1)m_0,\qquad U_0=10^7(JG+1)^4m_0 .
\]

\begin{lemma}[Disjoint units in bins]\label{core:le:bins}
Take disjoint bins in $B$ with a list of at most $G$ signed
slots in them, one sign per bin and total signed column zero.
Suppose some $y_0\in Q$ has flex at least $L_0$ on each used
bin, and every assignment of positions to the slots, allowing
repetitions within the bins, gives an eligible packet.
At every admissible load there are two integer completions
of summed conditional excess at most $4H$, differing by a
conformal sum of $m_0$ eligible packets on $B$.
\end{lemma}
\begin{proof}
Choose a minimizer $x$ at that load. In the construction of $t^+$ in
Section~\ref{load:reflection} replace $y$ by $(y+y_0)/2$,
keeping the same map $C$. Its margin bounds now use $1/500$
and every surviving type still has flex at least $2500JG$.
The new $\tau$ is in $2T\mathcal L_B$ since both points belong
to $Q$. Hence the $B$-part $m+Cw$ of $t^+$ retains at least
one third of the new margins, by its formula. In particular
it has at least $2JG$ flex in each type and $L_0/6$ in each
used bin. Its load has an unrestricted integral preimage.
The proof of Lemma~\ref{phase:exact} still applies with the
averaged $y$. The lift uses at most $1/500$ of its margins per
$T\mathcal L_B$, so the last midpoint corrections leave more
than a twentieth of those margins. The resulting type flex
exceeds $JG$, as required by Lemma~\ref{core:hull}. Thus
$\phi(t^+)-\phi(x)\le 2H$.

Consider count vectors $v$ with $v_I=t^+_I$ and with the same
type totals on $B$ as $t^+$. Require flex at least $2JG$ per
type and $L_0/6$ per used bin. Use one triangle
$0\le b_j\le v_j$, $b_j\le u_j-v_j$ per position in $B$ to
witness these lower bounds by sums of the $b_j$. Every feasible
allocation has the same $B$-load as $t^+$, with the same
unrestricted integral preimage. By Lemma~\ref{core:hull} on $B$,
the full count vector belongs to $\conv X(v_0+\Delta)$.
Hence $\phi$ is affine throughout this program. Take an optimal
vertex for the minimization of $\phi$ and write $v^*$ for its
full count vector. Feasibility of $t^+$ gives $\phi(v^*)\le\phi(t^+)$.

At most $2J+G$ triangles are away from their vertices, since
otherwise a nonzero two-sided motion could preserve all the
coupling rows. Each position can give $\lfloor 2b_j\rfloor$
units of capacity at occupation $1/2$, leaving the remaining
count in the remaining box. Flooring loses nothing at a triangle
vertex. Thus each used bin supplies its slots in $m_0$ copies
using disjoint units, since $L_0/3>Gm_0+2J+G$.

Let $r^-$ and $r^+$ count the reserved units in the negative
and positive slots, respectively, extending both vectors by
zero on $I$. Put $k=r^-+r^+$. Delete the reserved units by
passing to capacities $u_j-k_j$ and counts $v^*_j-k_j/2$. Each margin
decreases by $k_j/2$. Every used type contains a used bin and
therefore retains flex at least $L_0/6-Gm_0/2\ge JG$.
Unused types retain their original flex. The zero signed column
sum gives $A_Ur^-=A_Ur^+=A_Uk/2$. Subtracting either pattern
on $B$ from the old integral preimage gives an integral preimage
of the residual $B$-load. By Lemma~\ref{core:hull} in the
smaller box, there is a random integral completion $R$ with
the unchanged $I$-counts and $\mathbb E R=v^*-k/2$.

For each realization, both $R+r^-$ and $R+r^+$ belong to
$X(v_0+\Delta)$. Evaluate the price on this fiber and put
\[
 Z(R)=\tfrac12\bigl(\phi(R+r^-)+\phi(R+r^+)\bigr).
\]
By affinity on the same fiber,
\[
 \mathbb E Z(R)=\phi\bigl(\mathbb E R+k/2\bigr)
               =\phi(v^*)\le\phi(t^+)\le\phi(x)+2H .
\]
Choose one realization with $Z(R)\le\mathbb E Z(R)$ and use it
for both restorations. Their summed conditional excess is
$2Z(R)-2\phi(x)\le4H$. Their difference $r^+-r^-$ is a sum of
$m_0$ eligible packets, one for each copy of the slot list.
Disjointness of the bins and consistency of signs give conformity.
\end{proof}

\subsection{Testing one modular row}\label{phase:tests}
Fix one grid row $\lambda$ and the set $Q$ and partition $I,B$
of Section~\ref{core:sec:short}. For $S\subseteq B$ write
$W(S)=\max_{y\in Q}\flex_S(y)$. A positive test supplies the
bins of Lemma~\ref{core:le:bins}. Otherwise the test specifies
an additional set $M_\lambda\subseteq B$ to mark for this row.

For each surviving type $K'$ with $W(K')<U_0$, include the whole
type in $M_\lambda$. In each other type $K'$ put
$\theta_k=\lambda U_{i,k}\bmod 1$, where $U_{i,k}$ is a column
of any fixed linear extension of the raw map. A unit exchange
within the type has phase equal to the circle distance between
its two readings.

Choose $y\in Q$ with $\flex_{K'}(y)\ge U_0$ and give position $k$
weight $\sat_k(y)$. Divide the circle into quarters and choose
one of weight at least $U_0/4$. Within that quarter take a
weighted median $\theta_{K'}$. If the tail more than $4\epsilon$
to its left has weight at least $L_0$, pair it with the portion
at or to the right of the median. These two bins have flex at
least $L_0$ each and all cross distances are at least $4\epsilon$.
This is a positive test, as is the symmetric right-tail case.

Otherwise the weight within $4\epsilon$ of $\theta_{K'}$ is at
least $U_0/4-2L_0\ge U_0/8$. For the exterior set
\[
  O_\lambda(K')=\{k\in K':\ang{\theta_k-\theta_{K'}}>10\epsilon\}
\]
test whether $W(O_\lambda(K'))\ge2L_0$. If so, average a maximizer
with $y$. By concavity both the inner and exterior bins have flex
at least $L_0$ at this mean. Their cross distances are at least
$6\epsilon$, giving a positive test. Otherwise include just
$O_\lambda(K')$ from this type in $M_\lambda$.

Now test whether any algebraic packet on $B\setminus M_\lambda$
has phase greater than $(20G+2)\epsilon$ on $\lambda$. Enumerate
its physical output and test existence by bounded positive and
negative counts of total length at most $G$ and signed load zero,
using Proposition~\ref{tr:mixed}. Read the phase from the letter.
A nonzero phase excludes a zero packet.

If such a packet exists, group its signed slots by type and
cancel opposite slots within each type. Replace the remaining
slots arbitrarily within the respective arcs of radius $10\epsilon$
about $\theta_{K'}$. The signed load stays zero. Each cancellation
or replacement changes the phase by at most $20\epsilon$, so the
total change is at most $20G\epsilon$. At least one slot remains
and every such assignment is eligible. Average the witnessing
means of the at most $G$ types still used. Each of their arcs
then has flex at least $U_0/(8G)>L_0$, proving the last
positive test.

If all tests for $\lambda$ are negative, use
Lemma~\ref{core:le:ends} on $M_\lambda$. Each of the at most $J$
types contributes either a whole type of maximum flex below $U_0$
or one exterior set of maximum flex below $2L_0$. Thus
\[
 \max_Q d_{M_\lambda}\le 2W(M_\lambda)\le 2JU_0+4JL_0 .
\]
By \eqref{phase:all}, every assignment $x$ of conditional
excess at most $H$ at an admissible load satisfies
\[
 d_I(x)+d_{M_\lambda}(x)\le5\widehat T(B)+8JU_0+16JL_0 .
\]
Every algebraic packet on the remaining positions has phase at
most $(20G+2)\epsilon$ on $\lambda$. The additional charge is
independent of $\mathcal D$.

The scans in Sections~\ref{rec:grid} and~\ref{sec:mod-action}
start from the same state for each candidate row. Only the
accepted scan installs its marks $I\cup M_\lambda$ and incurs
the displayed charge. The eight simultaneous tests at a real
restriction are handled separately by the reduced costs in
Sections~\ref{sec:comparison} and~\ref{sec:real-action}.

\subsubsection{Why the two endpoint prices are added}
In a fiber $y_1+y_2=2m$ with both upper bounds $2m$, consider
the mean $(m,m)$ and $m$ copies of the signed change $(1,-1)$.
Using $m$ half-occupied units in each coordinate leaves the
residual mean $(m/2,m/2)$. Give equal probability to the
residual completions $(0,m)$ and $(m,0)$. From each completion
form two points by adding $(m,0)$ and $(0,m)$, respectively.
The expectation of the
average price of the two restored points is $\phi(m,m)$ by
affinity on the original fiber. Thus one completion gives
average price at most $\phi(m,m)$. For $\phi(y)=y_1$ we may
take the completion $(0,m)$. The final points are
$(m,m)$ and $(0,2m)$, with excesses $m$ and zero. The estimate
needed for reserving a switch is on their sum. Requiring that
both points be minimizers would rule out all these switches.

\section{Supply and recovery}\label{search:V}

\subsection{The phase grid and the end of a fixed-price batch}
\label{rec:grid}

Use the alphabet, labels and outer product at entry to the batch.
Write \(m=|\Sigma_s\arc|\), where \(\Sigma_j\) denotes sums of at
most \(j\) letters of the physical alphabet. During the batch the price
\(\Phi\) stays fixed in entry coordinates. On each smaller alphabet its
label row is pulled back, with the additive translation restored whenever
prices at different stages are compared. The following grid is built
anew at every tested alphabet.

For this construction write \(E_0,\Lambda_0,C_0,h_0\) for the current
letters, lattice, body and dimension. In the chosen letter axes,
\(\Z^{h_0}\subseteq\Lambda_0\), \(C_0\subseteq[-2,2]^{h_0}\).
The phase of \(u\) for a row \(\theta\) is
\(\ang{\theta u}=\min_{j\in\Z}|\theta u-j|\).
The rows are taken modulo the dual lattice
\(\Lambda_0^*=\{\theta:\theta\Lambda_0\subseteq\Z\}\subseteq\Z^{h_0}\).
Use one translate of \([0,1)^{h_0}\) per representative of
\(\Z^{h_0}/\Lambda_0^*\). Take the mesh \(s^{-45}\) in each coordinate
and retain a row if
\begin{equation}\label{rec:grid-cut}
                  \max_{u\in E_0}\ang{\theta u}\ge s^{-30}.
\end{equation}
The grid is empty for \(h_0=0\). Integer normal forms and the letter
index bound give at most
\([\Lambda_0:\Z^{h_0}]s^{45h_0}\le f(d)s^{O(d)}\) tests.
Every real row with maximum phase at least \(2s^{-30}\) has a retained
grid row differing on every letter by at most \(2h_0s^{-45}\) modulo
one. Indeed, reduce by the dual lattice and round down on this mesh.

\smallhead{Stopping rule}
Try each row from the same current state. A scan that reports
supply leaves that state unchanged. Only an accepted restriction
updates the state within the batch. All such updates are provisional
until the batch is chosen for continuation.
If all rows report supply, return high, retaining the final alphabet
and its map for recovery and leaving the entry state unchanged.
A report of an empty restriction
family ends this calculation with a low answer and no descendants.
Otherwise accept the first successful restriction and continue, except
that a low answer is returned immediately after a restriction if either
of the following conditions holds.
\begin{enumerate}
\item The single map from the new real label space to its predecessor
has a nonzero kernel or a proper image.
\item The current number of short physical sums is at most
\(m s^{-1/8}\), measured against entry to this batch.
\end{enumerate}
The accepted grid restriction retains only letters of phase at most
\(s^{-32}\) on the chosen row. If \(\mathcal B\) is the surviving
alphabet, translate \(\Sigma_{s-1}\mathcal B\) by a physical letter
attaining \eqref{rec:grid-cut}. This translate is disjoint from
\(\Sigma_s\mathcal B\). An equality would be a relation of length at
most \(2s\) giving phase at most \(2s\cdot s^{-32}<s^{-30}\) on the
translating letter. Both sets lie among the preceding short sums.
We give the size comparison needed here and again at a high answer.

\begin{lemma}\label{rec:delete}
For \(b_0=\lfloor\sqrt{s}\rfloor\) and every alphabet \(\mathcal B\)
encountered in the calculation,
\[
                |\Sigma_{s-b_0}\mathcal B|
                    \ge \tfrac12|\Sigma_s\mathcal B|.
\]
\end{lemma}
\begin{proof}
For each sum choose a shortest word, with lexicographic ties on its
multiplicity vector. Every subword is chosen for its own sum by
substitution. Subset sums of the distinct letters in a chosen word
are distinct, since in a tie one of the two subwords would lose.
Thus the support has size at most \(l_0=\lceil3d\log_2 s\rceil\) by
the bound \(s^{3d}\) on the number of short sums. For a chosen word
of length \(s-b_0<t\le s\), remove between one and
\(\lfloor t/(2l_0)\rfloor\) copies of a most frequent letter.
The results for that word are distinct and still contain the letter.
Each resulting word has at most \(l_0\) possible parents of length \(t\),
since the number removed is known. Consequently
\[
          |\Sigma_t\mathcal B|
            \le (1+4l_0^2/t)|\Sigma_{t-1}\mathcal B|.
\]
The product of these \(b_0\) ratios is at most
\(\exp(4l_0^2 b_0/(s-b_0))<2\) by the choice of \(s\).
\end{proof}

Each accepted restriction therefore reduces the preceding count by a
factor at least \(3/2\), so testing terminates. A high answer describes
the entry problem. The intervening tests for that answer supply
information, and their restrictions are not imposed on the solution.

\begin{lemma}[The lattice of a high answer]\label{rec:index}
Let \(\Lambda,C\) be the entry lattice and body, and
\(\Lambda',C'\) those at the high answer. The composite map \(\pi\)
back to entry is invertible and
\[
       \Gamma=\pi\Lambda'\subseteq\Lambda,\qquad
       I=[\Lambda:\Gamma]\le s,\qquad C\subseteq s^2\pi C'.
\]
\end{lemma}
\begin{proof}
Every accepted map is invertible, and every final letter maps to its
entry letter. The final alphabet \(\arc'\) satisfies
\[
       |\Sigma_{s-b_0}\arc'|
            \ge\tfrac12|\Sigma_s\arc'|>\tfrac12 m s^{-1/8}.
\]
If \(I>s\), words of length at most \(b_0\) on the entry letters
meet at least \(b_0+1\) different cosets. Indeed, a proper ball in
this generated quotient grows at each step. Translate the displayed
shorter sums by one physical word per coset reached. A collision
between different translates would give equal residues by the entry
relations of length at most \(2s\). The resulting number of sums
would exceed \(m\).

If the body inclusion fails, some entry letter has reading greater
than \(s^2\) for a row of dual norm one on \(\pi C'\), by separation
and symmetry. Translating the same shorter sums by zero through
\(b_0\) copies of that letter gives disjoint sets, since any two
shorter sums have readings differing by at most \(2s\). This gives
the same contradiction. In rank zero the index is one and the
bodies are singletons.
\end{proof}

\subsection{Filling a lattice neighborhood by subset sums}
\label{rec:fourier-section}

The construction of a reserve of changes builds on the subset
sum arguments for bounded variables~\cite{cmzb,cmze,js} and
products of option sets~\cite{chmz}. Use the final coordinates
at a high answer, writing \(E'\) for the
letters and \(h'\) for the dimension. A list is called dissociated
if all its subset sums are distinct. Such a list of letters has
fewer than \(s\) members, since a prefix of \(s\) would give
\(2^s>s^{3d}\) short sums. Adjoining a letter outside the signed
sums with coefficients in \(\{-1,0,1\}\) preserves dissociation,
by subtraction of two putatively equal subset sums.

\begin{lemma}\label{rec:fourier}
Let a list of letters be divided into \(s^{92}\) collections, each
of size less than \(s\). Suppose each retained final grid row has a
letter of phase at least \(s^{-36}\) in each collection. With
\(\sigma'\) the total of the list, every point of
\[
                    \Lambda'\cap(\sigma'/2+s^{20}C')
\]
is a subset sum, counting the entries of the list separately.
\end{lemma}
\begin{proof}
The empty subset suffices in dimension zero. Otherwise fix a lattice
point \(z\) in the indicated set. Take each entry independently with
probability \(1/2\). The probability that the sum is \(z\) equals the
normalized integral on \(\R^{h'}/(\Lambda')^*\) of
\begin{equation}\label{rec:integral}
        \exp\big(2\pi\mathrm i\,\theta(\sigma'/2-z)\big)
                  \prod_{u\ {\rm in\ the\ list}}\cos(\pi\theta u).
\end{equation}
Indeed the expression is the expected character of the difference
from \(z\). Integration of a nontrivial character gives zero by
translation, and the trivial character gives one. The whole
expression is periodic, irrespective of the choice of representatives
for its individual factors.

On the region \(\max_{u\in E'}\ang{\theta u}\ge2s^{-30}\), the mesh
estimate gives a letter of phase at least \(s^{-38}\) in every
collection. Since
\(|\cos(\pi t)|\le1-2\ang{t}^2\), the absolute value of
\eqref{rec:integral} is at most
\((1-2s^{-76})^{s^{92}}\le\exp(-2s^{16})\).

On the complement take the signed representatives of all letter
readings modulo one of magnitude less than \(2s^{-30}\).
On any defining relation they sum with signs to an integer of
magnitude at most \(4s^{-29}<1\), hence to zero. They therefore
define a real row on the quotient label space. The row differs
from \(\theta\) by a dual lattice vector. In this representative
every cosine is positive and
\(|\theta(\sigma'/2-z)|\le 2s^{-10}\), so the real part is
nonnegative throughout this complement.

On the cube \([0,s^{-110}]^{h'}\) all letter readings have magnitude
at most \(2h's^{-110}\). The product of at most \(s^{93}\) cosines
is at least \(3/4\), by \(1-\cos t\le t^2/2\), and the real part of
\eqref{rec:integral} is at least \(1/2\). This cube embeds in the
torus and has normalized measure \(s^{-110h'}/J'\), where
\(J'=[\Lambda':\Z^{h'}]\).

By Lemma~\ref{core:le:volume}, $J'\le s^{3d}$.
Hence $s^{-110h'}/(2J')>\exp(-2s^{16})$, since
$h'\le4d$. The integral is positive, proving the claim.
\end{proof}

\subsection{Reserving changes in the solution's residue class}
\label{rec:switch-section}

Fix a high answer and a carried solution \(x\) at entry. Use
Lemma~\ref{rec:index} and the full corrected entry product \(Y^p\).
Work in the class
\[
          X=\{y\in Y^p:L_p(y)-L_p(x)\in\Gamma\}.
\]
Only the reservations made below restrict this class. The analytical
pins for earlier prices are irrelevant here. For a price \(\Phi\)
write \(E^\Phi_Q(y)=\Phi(y)-\min_Q\Phi\) on a nonempty set \(Q\).

A switch specifies a change between two assignments in one block at
count distance at most \(K\). In a previously unused unselected block
we may fix the whole marked pattern to the first endpoint. On a raw
coordinate with increment \(j>0\) decrease its current upper bound
by \(j\). For an increment \(-j<0\) increase its lower bound by \(j\).
These restrictions define the first state of the switch. They reserve
the starting vacancies and occupied units.
The first endpoint is still allowed. For a raw packet in any block
only the interval reservations are needed, and the endpoints must
respect the intervals already in force.

At most one switch per block changes its marked pattern, and that
one is reserved first. From any tuple respecting the final first
states, every subset of switches can be applied. Indeed, each
coordinate has the necessary slack in both directions for the total
increments of the corresponding sign. The equations are unchanged,
and the marked pattern in each block is one of the two allowed
patterns or is unchanged. Apply any marked-pattern switch first.
Its label increment is independent of the raw completion, by the
short-pair rule, and the other increments add by the raw linear map.
All increments below are images under \(\pi\) of final letters,
hence lie in \(\Gamma\). Thus all resulting tuples belong to \(X\).

\begin{lemma}[Reserved switches]\label{rec:switch}
For every carried solution at a high answer there exists a nonempty
restriction \(F\) of \(X\) by first states of at most \(s^{93}\)
switches of the preceding kind. Write \(\sigma\) for the sum of
their label increments. With prices evaluated on unshifted labels,
\[
     0\le b_F=\min_F\Phi-\min_X\Phi\le s^{95},
     \qquad |\Delta\Phi|\le1\quad\text{on each switch}.
\]
The subset sums of the increments contain
\begin{equation}\label{rec:fill}
                   \Gamma\cap(\sigma/2+s^{18}C).
\end{equation}
\end{lemma}
\begin{proof}
Suppose fewer than \(s^{93}\) switches have been inserted, and let
\(Q\) be the current nonempty restriction of \(X\). We show how to
reserve one more switch for any specified final grid row. Its
preimage has phase at least \(\epsilon=s^{-33}\) on that row, its
absolute price change is at most one, and the minimum on \(Q\)
increases by at most \(I\). Use the two alternatives of
Lemma~\ref{int:lem:int-high}. All block excesses in those alternatives
are relative to the full corrected factors at entry.

\smallhead{Pairs in distinct blocks}
There are more than \(s^{200}\) distinct blocks with a
supplied pair in their full corrected factors of distance at most \(K\), summed excess at most one,
and the required phase. Choose \(I\) of them avoiding blocks already
used for reservations. On selected blocks these pairs have the
fixed pattern and only the raw reservation is needed. Starting with a minimizer on \(Q\), consider
replacing the chosen blocks separately by their first endpoints.
The \(I\) resulting label differences contain a nonempty sublist
with zero sum modulo \(\Gamma\), by the \(I+1\) partial sums.
Make precisely those replacements. The new tuple lies in \(Q\),
and the price increases by at most \(I\), since every replacement
has block excess at most one. Reserve the supplied switch in just
one of the replaced blocks. The new tuple satisfies its first state,
and the two endpoints have price difference of magnitude at most one.

\smallhead{A conformal sum in one block}
Here a pair at the same marked pattern has summed excess at most
\(6H_b\) and differs by \(m_0=s^4 H_b\) conformal raw packets,
with \(H_b\ge s^{400}\). Each packet has preimage of phase at least
\(2\epsilon\). Complete the other blocks with full factor minimizers.
Transfer the two endpoints from \(Y^p\) to \(Q\) at \(\Phi\) using
Lemma~\ref{base:le:trans}, obtaining \(a_1,a_2\). The summed excess
relative to \(Q\) is at most \(6H_b\) and the count movement at each
endpoint is at most \(s^{100}\). The transfer lemma applies because
there have been fewer than \(s^{93}\) pattern fixes and at most
\(Ks^{93}\) units of interval tightening.

Delete packets until the remaining sum can be added at \(a_1\)
and subtracted at \(a_2\) in the tightened boxes. Initially the
total interval violation in these two tests is at most
\(2s^{100}+4Ks^{93}\), by comparison with the original opposite
endpoints. At a violated coordinate delete a packet contributing
to the violation. Conformity and feasibility of \(a_1,a_2\)
ensure that no violation increases and at least one unit is
removed. More than \(m_0/2\) packets remain. Every subset can now be
used in either indicated direction. The packets are raw, so their
increments do not depend on the patterns at \(a_1,a_2\).

Choose a minimizer \(y_0\) of \(\Phi\) on \(Q\). Partition
\(a_1-y_0\) into the reversible parts of Lemma~\ref{base:le:cong}.
Each has length at most \(IK\), and nonnegative price increment
by minimality. We construct for each surviving packet \(g\) a tuple
\(y_g\) obtained from \(y_0\) by taking just enough parts to allow
\(g\). To give the multiplicity bound, on each raw coordinate regard
the interval above its lower bound as slots, with its first slots
occupied up to the count. Assign the packets disjoint occupied slots
of \(a_1\) for negative increments and disjoint vacancies for positive
increments. This is possible by feasibility of the surviving sum.
Conformity of the parts from \(y_0\) to \(a_1\) allows each slot
changed along that difference to be assigned to exactly one part,
using its unit multiplicities. For each required slot that is in
the wrong state at \(y_0\), take the part that changes it. The
assigned slots are just a count of occupied and vacant units.
After taking the indicated parts there are enough units for \(g\),
irrespective of the order of slots. No part is required by more
than \(IK\) packets.

Each \(y_g\) lies in \(Q\), as does \(y_g+g\) since the packet
preserves the residue. Thus
\[
 \sum_g E_Q^\Phi(y_g)\le IK E_Q^\Phi(a_1),\qquad
 \sum_g\max(0,\Delta_g\Phi)\le E_Q^\Phi(a_2).
\]
For the second inequality reverse all packets of positive price
at \(a_2\). The sum over \(g\) of the two excesses at \(y_g,y_g+g\)
is therefore at most
\(2IK E_Q^\Phi(a_1)+E_Q^\Phi(a_2)\le12IK H_b\).
Some pair has summed excess at most \(24IK/s^4<1\).
Reserving that raw switch preserves a feasible first state and
raises the minimum by at most one.

\smallhead{Reserving switches for all rows}
Work with the preimages of the increments in the final coordinates.
Start a collection empty. While a retained row has no preimage in
this collection of phase at least \(s^{-36}\), insert a switch for
that row as above. Its preimage is outside the signed sums of the
current collection, since any such sum has phase at most
\(s\cdot s^{-36}<\epsilon\) there. The collection stays dissociated
and ends with fewer than \(s\) switches. Repeat for \(s^{92}\)
collections, retaining all earlier reservations. The insertion
bound holds at every prefix, and the total increase of the minimum
is at most \(s^{93}I\le s^{95}\). Lemma~\ref{rec:fourier} fills
the translate of \(s^{20} C'\) in the final lattice. Its image
contains \eqref{rec:fill} because \(\pi\) is invertible,
\(\Gamma=\pi\Lambda'\) and \(C\subseteq s^2\pi C'\).
In rank zero use \(F=X\) with no switches.
\end{proof}

\subsection{Contractions that respect the cost sublevel}
\label{rec:sublevel-section}

Let \(\mathcal D\subseteq\R^h\times\R\) be a compact rational
polytope with strong rational optimization and a vertex bit bound.
Write \(P_0\) for its label projection and
\(f_0(v)=\min\{z:(v,z)\in\mathcal D\}\).
The lattice translate in the next lemma is prescribed, while the
cost level of the point to be covered is unknown.

\begin{lemma}\label{rec:sublevel}
Given an integer \(A\ge2\), a rational vector \(v_*\in\mathbb Q^h\)
and a full-rank lattice \(\Gamma\) specified by a rational basis,
one can list points in \(P_0\cap(v_*+\Gamma)\) so that every
\(v\) in this intersection has a listed point
\begin{equation}\label{rec:contract}
      v'=(1-1/A)v+w/A,\qquad w\in P_0,\qquad f_0(w)\le f_0(v).
\end{equation}
The size and work are bounded by \(f_1(h) A^{O(h)}\) times an
absolute polynomial in the input, vertex and oracle bit bounds.
\end{lemma}
\begin{proof}
Use affine sections of label space, initially the whole space.
In each section use the intersection with the original lattice
translate, computed by integer normal forms. Drop the call if this
intersection is empty. Write \(k\) for the section dimension.

We first show how to find a cheapest lattice point in the section,
even under additional rational linear restrictions. Given a threshold, intersect
\(\mathcal D\) with the restrictions and the upper bound on \(z\),
then project to the labels. Strong rational optimization for this
projection follows by separation and optimization~\cite{gls}.
Apply Lemma~\ref{core:le:net} with contraction parameter two to
test lattice feasibility and obtain a witness, translating the
lattice origin as needed. Strict inequalities on lattice points can
be made closed by clearing denominators in lattice coordinates.

The projection is in a cube with coordinate bit bounds from the
vertices of \(\mathcal D\). Every candidate lattice label thus has
bit bounds from that cube and a common denominator of the translated
lattice. At such a fixed label the value \(f_0\) has a denominator
bounded by some \(J_0'\) of polynomial bit length. For instance use
the vertex heights to bound facet heights by minors in the affine
hull and intersect the vertical line with these equations and
inequalities. Starting with a feasible upper endpoint and an
infeasible lower endpoint, bisect to an interval shorter than
\(1/(J_0')^2\). A witness at its upper endpoint must be optimal,
since distinct possible values differ by at least \(1/(J_0')^2\).
Its exact cost follows by continuous optimization at that label.
The empty case is detected by testing the original projection.
At \(k=0\) return just the feasible point if present.

\smallhead{Successive simplices in a section}
Take a cheapest lattice point \(v_0\) and maintain an affinely
independent list of lattice points \(v_0,\ldots,v_j\), starting
with \(j=0\). In their affine span \(U_0\) write
\[
     v=v_0+\sum_{i=1}^j t_i(v_i-v_0),\qquad
     Q_0=\{v\in U_0:\|t\|_\infty\le2\}.
\]
For \(j=0\) the cube is the singleton \(v_0\). Find a cheapest
lattice point of the current section in \(P_0\) outside \(Q_0\).
This uses both strict signs of each equation of \(U_0\), and on
\(U_0\) both strict violations of each coordinate interval.
Let \(\gamma\) be its cost, or \(+\infty\) if there is no such point.
Let \(\beta\) be the highest cost of all points already taken in
this sequence, including replaced points and excluding the pending
outside point. If \(\gamma>\beta\), record the current simplex and
cube for \([\beta,\gamma)\).

If no outside point exists, end the sequence. Otherwise take the
pending point. If it is outside \(U_0\), append it and increase
\(j\). If it lies in \(U_0\), replace a vertex \(v_i\), \(i>0\),
for which \(|t_i|>2\). This more than doubles the edge
parallelepiped volume. In the original ambient coordinates, if \(J\)
clears the lattice denominators, a nonzero \(j\)-minor gives a lower
volume bound \(J^{-j}\). The bounding cube gives an upper bound by
the product of the edge lengths. There are therefore polynomially
many replacements with a dimension factor between successive
increases of \(j\).

The recorded intervals cover all attainable lattice costs in this
call. The running maximum advances precisely when
\(\gamma>\beta\), to the next value \(\gamma\), with the last
interval unbounded above. For \(f_0(v)\in[\beta,\gamma)\), every
lattice point of cost at most \(f_0(v)\) in this section is in
the recorded cube, and every real point of the recorded simplex
has cost at most \(f_0(v)\) by convexity. This argument requires
no nesting of the successive cubes.

\smallhead{Grids on wide intervals}
Call an interval narrow if \(j<k\). At \(j=k>0\) take a reduced
basis \(b_i\) for the section lattice of differences in the
\(t\) coordinates, with dual coordinate rows \(b_i^\vee\).
By lattice basis reduction~\cite{lll},
\[
          \|b_i^\vee\|_2\|b_i\|_2\le 2^{k(k-1)/4}.
\]
With \(\delta_0=1/(k(k+1))\), also call the interval narrow if
some \(\|b_i\|_2>\delta_0/(2kA)\). Otherwise cover the cube by
a rational grid of infinity radius \(\delta_0/(4A)\).
For each grid point \(t_0\), round
\((1-1/A)t_0+a_0/A\) in the lattice basis, where \(a_0\) is the
standard simplex barycenter. Here \(v_0\) is a lattice point,
so the translated lattice has origin zero in these coordinates.
Rounding costs at most \(k\max_i\|b_i\|_2/2\) in infinity norm.
For \(v\) covered by the interval, the grid error and rounding error
together are at most \(\delta_0/(2A)\). Consequently the resulting
point has form \eqref{rec:contract} with \(w\) in the simplex,
which contains \(a_0+[-\delta_0,\delta_0]^k\) in these coordinates.
Keep only points in \(P_0\).

\smallhead{Recursion on the last narrow interval}
If any narrow intervals occur, take the last one. All lattice
points with costs in any narrow interval have cost below its upper
endpoint, so lie in its cube. For \(j<k\) recurse just in \(U_0\).
For \(j=k\) use a row \(b_i^\vee\) with the offending basis length.
Its values on the lattice in the cube are integers with at most
\[
       1+8k\sqrt{k}\,2^{k(k-1)/4}A/\delta_0
\]
possibilities, by the cube width and the dual bound. Recurse on
the corresponding affine equations. Use the full original cost
polytope in each new section. Requiring the point \(w\) in the
same section as \(v\) still suffices in \eqref{rec:contract}.
This proves coverage by induction on \(k\).

There are at most \(f_2(h)A\) recursive calls from a section,
each losing a dimension. All wide grids there cost at most
\(f_3(h)A^k\) times a polynomial in the bit bounds. In particular,
the number of recorded cost intervals does not multiply the
branching factor. For bit sizes, the simplex vertices are lattice
points of the original bounding cube. Their lengths in bits are
bounded directly from the original data. Affine span equations,
changes of coordinates and the reduced lattice bases and inverses
then have lengths bounded by a dimension factor times the data
lengths, by minors, integer normal forms and basis reduction.
One can rebuild each child from the original lattice and the
equations of its section, using the simplex span whenever it is
the section. The \(t\)-coordinates extend by any independent row
minor of the edge matrix. Thus new rows in ambient coordinates
need only dimension factors on the previous lengths, and the
right sides use the same cube bounds. This avoids iteration of a
polynomial degree down the at most \(h\) levels. Summing the work
gives the claimed complexity.
\end{proof}

\subsection{The search on the known product}
\label{rec:search}

For recovery use a high price \(\Phi=\beta_\Phi(c+\lambda T)\) on \(Y\),
with \(\beta_\Phi>0\) and \(\lambda\) constant on the affine target \(H\).
In a corrected product replace \(T\) by \(L_p\).
The search knows \(\Lambda,\Gamma,Y,T,H,\Phi\) and the input.
It has no access to \(x,p,X,F\) or their switches.

\smallhead{A common tie rule for lattice labels}
Number all current counts, including slacks, in a fixed order.
Let \(J_\Lambda=[\Lambda:\Z^h]\), so that \(J_\Lambda T(y)\)
is integral. Take an integer \(U_1\ge2\) bounding the absolute
cleared label coordinates and all counts. This is available directly
from the boxes. Indeed a difference from the reference anchor
partitions into at most the total augmented capacity many pieces,
each changing any label coordinate by at most two. At a lattice
mean label a basic distribution on \(Y\), subject to normalization
and this label, has a common denominator at most
\[
         D_2=(h+1)!\,U_1^{h+1}
\]
by independent minors after clearing the label denominators.
All its mean counts have this common denominator. Choose an integer
\(B_0>16 U_1D_2^2+2\) and put
\(\ell y=\sum_j B_0^{-j}y_j\).
Two different basic mean count vectors have a first differing
coordinate of difference at least \(1/D_2^2\), greater than the
geometric tail in its units. Thus minimizing first mean \(\Phi\)
and then mean \(\ell\) gives unique mean counts at each feasible
lattice label. Indeed both optima select faces of the original
distribution polytope, whose vertices are basic distributions
there. The tie row has polynomial bit length.

To implement this rule first use the dual label multiplier for the
mean \(\Phi\) minimum at the prescribed label. The optimal face
consists of distributions at this label on the tuples minimizing
\(\Phi+qT\) for that multiplier \(q\), by equality of the expected
excess to zero. Optimization on this support with a count row and
a label row is a tie query at a strictly positive cost coefficient
for the block oracle. This solves the second linear program by
rational separation~\cite{gls}. A basic supporting distribution
can be recovered from the dual inequalities by the same rational
linear programming algorithm. Alternatively the individual mean
counts can be read by minimizing their coordinates on this final
optimal face. The latter method uses a further tie inside the
previous ties, implemented by rational lexicographic weights in
the finite box. Retain the mean counts only if integral, in \(Y\),
and having the prescribed label and the computed optimal readings.
In particular, any actual tuple attaining both optima at its own
label is recovered.

\smallhead{Searching all translates}
Enumerate \(e\in\Lambda\cap s^{12}R C\). For each such \(e\) form
the compact projected epigraph
\[
 \mathcal D_e=\{(e+\mathbb E T,z):
      \text{distributions on }Y,\quad e+\mathbb E T\in H,\quad
                   \mathbb E\Phi\le z\le U_\Phi\}.
\]
Take \(U_\Phi\) strictly above the absolute price bound from the
count and label boxes. The bounded epigraph admits strong rational
optimization by the block oracle and rational separation. In the
dual program the inequality on the mean price has a nonnegative
multiplier in a minimization, and the label equations add label
rows. Equivalently, first optimize on the unbounded epigraph
where all finite linear minima have nonnegative cost coefficient,
then intersect with the specified affine equations and upper
bound. Height bounds for its vertices follow from the graph
points and minors in dimension \(h+1\).

Apply Lemma~\ref{rec:sublevel} with \(A=s^{20}R\) for every one
of the \(I\le s\) cosets of \(\Gamma\) in \(\Lambda\). For every
listed label \(v'\) enumerate all
\(\mu\in\Lambda\cap(v'+s^{12}R C)\). At each such \(\mu\) try the
tie rule on \(Y\) at mean label \(\mu\), discarding infeasible
queries. Use every retained tuple \(y\) in the following table.

\smallhead{Dynamic programming for signed costs}
Discard the slacks of \(y\) and put \(R_0=s^{15}R\).
We use a layered dynamic program over blocks as in Hemmecke,
Onn, and Romanchuk~\cite{hor}, with local optimization for each
linking increment as in Jansen et al.~\cite{jlr}.
The table searches the original instance, with none of the
auxiliary representative or residue constraints. In each block
\(i\) enumerate an integer allowance \(j\in[0,R_0]\) and an
integer physical change \(w\) in the cube of radius \(N^rj\).
For each entry minimize \(c_i z_i\) subject to
\[
 \begin{gathered}
       A_i z_i=b_i,\quad 0\le z_i\le u_i,\quad z_i\in\Z^{t_i},
       \qquad D_i(z_i-y_i)=w,\\
                       \|z_i-y_i\|_1\le j .
 \end{gathered}
\]
Use variables \(z_i=y_i+z_i^+-z_i^-\), bounded by
\(0\le z_i^+\le u_i-y_i\), \(0\le z_i^-\le y_i\), and the row
\(\sum_k(z_{ik}^++z_{ik}^-)\le j\) with one bounded slack.
Every allowed displacement has such a representation by its
positive and negative parts, and every representation respects
the allowance. Apply Proposition~\ref{tr:mixed} to $r$ rows of bound $N$,
$d$ rows of bound $N^r$ and one unit row. This costs
$f(d,r)N^{O(rd)}$ times a polynomial in the bit lengths per entry. Keep one minimizing block assignment, or an
infeasibility mark.

Start with value zero at total allowance and change \((0,0)\).
Process blocks in order by adding the two keys and the costs.
Discard allowances exceeding \(R_0\), and retain only a cheapest
predecessor for each resulting key. Every partial physical change
lies in the cube of radius \(N^rR_0\). At the end accept a key if
its total change added to \(\sum_iD_i y_i\) gives the target and
its cost meets the input threshold. Reconstruct and verify the
original equations, bounds and objective. An original solution
within distance \(R_0\) contributes its actual block distances
and changes to these tables. Replacing a prefix at a fixed key by
a cheaper one preserves every possible continuation, so this search
finds a solution whenever one exists in that ball.

To bound the search cost, consider first the offset and neighborhood
enumerations. Both use the cosets of
\(\Z^h\) in \(\Lambda\) and the coordinate bound \(C\subseteq[-2,2]^h\).
Each has size at most \(f(d)s^{O(d)}\), since
\(R\le s^{1000001} \) and \(h\le4d\).
The contracted lists use \(A^{O(h)}=s^{O(d)}\) with an
additional parameter factor and an absolute polynomial in the
bit sizes. There are at most \((1+R_0)(1+2N^rR_0)^d\) table keys
per block or prefix. Even all pairwise combinations of two
successive tables fit the same order of work. Objective values
are compared as binary numbers, with no table indexed by their
magnitudes. Altogether the search uses
\(f(d,r)s^{O(d)}(1+L_{\rm node})^{O(1)}\) work, where
\(L_{\rm node}\) includes the current descriptions and oracle
heights. The degree on the bit lengths is absolute.

\subsection{Recovery on the translate of the unknown solution}
\label{rec:recover-section}

Use \(X,F,\sigma,b_F\) from Lemma~\ref{rec:switch} for a carried
solution \(x\) at the high price \(\Phi=\beta_\Phi(c+\lambda L_p)\).
Define \(T_x=E_X^\Phi(x)\). Choose margins \(l,b\) satisfying
\[
      l\ge b\ge0,\qquad T_x\ge l+b,\qquad b_F\le b,\qquad
                        \sum_{\rm switches}|\Delta\Phi|\le b .
\]
For example \(l=s^{120},b=s^{100}\) work when
\(T_x\ge s^{120}+s^{100}\). If every positive price difference
in the corrected product exceeds \(s^{100}\), both the switch
differences and \(b_F\) vanish by Lemma~\ref{rec:switch}, and one
may take \(l=b=0\). Put \(\widehat L=L_p+\sigma/2\) on \(F\),
keeping the original unshifted prices. Define
\begin{equation}\label{rec:core}
 \mathcal K=
 \{\mathbb E\widehat L:\text{distributions on }F,\quad
                  \mathbb E E_X^\Phi\le T_x-l\}+s^{10}C .
\end{equation}
The minimum on \(F\) shows that the set before addition is nonempty.
The set and margins are for the proof only.

\begin{lemma}[Recovery on a prescribed residue translate]
\label{rec:recovery}
If \(\mathcal K\cap H\) contains a point of \(L_p(x)+\Gamma\),
the search of Section~\ref{rec:search} recovers an original feasible
solution of cost at most \(cx\) when run to the minimum over its
tables. It can stop earlier at any verified solution meeting the
input threshold.
\end{lemma}
\begin{proof}
Let \(v\) be a point in the stated intersection. Its representing
distribution on \(F\) has shifted mean label within \(s^{10}C\)
of \(v\) and mean excess over the minimum on \(F\) at most
\(T_x-l-b_F\). Transfer to \(Y\) at \(\Phi\) by
Lemma~\ref{base:le:trans}, using the permitted label translation
\(\sigma/2\) of norm at most \(s^{93}\). The translation adds only
a constant to a price, so does not affect any comparison of
excesses. Round on \(Y\) by the product version of
Lemma~\ref{base:le:cong}, taking the trivial quotient. The same
proof applies directly using the ungrouped pieces. We obtain a
tuple \(y_0\) of price at most the transferred mean and label within
\(s^2 C\) of its mean. In particular
\[
       e=v-T(y_0)\in\Lambda\cap s^{12}R C,\qquad
                E_Y^\Phi(y_0)\le T_x-l-b_F ,
\]
since \(s^{10}+D+s^2\le s^{12}R\).

At the label \(v\), the lower boundary of \(\mathcal D_e\) is at
most \(\Phi(y_0)\). For the coset \(L_p(x)+\Gamma\), the list
therefore gives a \(v'\) in this same coset and a real point \(w\)
with
\[
           v'=(1-1/A)v+w/A,\qquad
           w-e=\mathbb E T,\qquad \mathbb E\Phi\le\Phi(y_0)
\]
for a distribution on \(Y\). Transfer that distribution to \(F\)
at \(\Phi\). Its shifted mean label is within
\((D+s^{12}R)C\subseteq s^{13}R C\) of \(w\), and its mean
excess on \(X\) is at most \(T_x-l\), adding back \(b_F\).
Mix with the original distribution on \(F\) for \(v\) in the
displayed proportions. The resulting shifted mean label \(\mu_0\)
satisfies
\[
        \|\mu_0-v'\|_C\le s^{10}+s^{13}R/A\le s^{11},
        \qquad \mathbb E E_X^\Phi\le T_x-l .
\]

To preserve the tie rule during rounding, optimize at the shifted
mean label \(\mu_0\) on \(F\). First minimize mean
\(\Phi\), then mean \(\ell\) for the row of Section~\ref{rec:search}.
This only decreases the unperturbed mean excess. For a sufficiently
small rational \(\eta>0\) the same optimum order is realized by
\(\Phi+\eta\ell\) on the basic distributions at this label.
Choose \(\eta\) also to respect this order at all feasible lattice
mean labels on \(Y\). There are finitely many such labels and
finitely many basic distributions at each. This common choice
is existential and is not used by the search.

By linear programming duality there is a label row \(q\) such that
the chosen distribution is supported on minimizers in \(F\) of
\(\Phi+\eta\ell+q\widehat L\). Apply Lemma~\ref{base:le:cong} to
this support, preserving the shifted mean label and the unperturbed
mean price \(\Phi\). In the initial reduction to at most \(h+2\)
tuples retain only tuples from this support. In each two-tuple
mixing, the expectations of all counts and labels are those of the
mixture. Thus the expected adjusted objective remains at its
minimum and every positive-weight outcome is still a minimizer.
Every outcome is within \(s^2 C\) of the prescribed label.
Choose one, \(\bar x\in F\), whose unperturbed price is at most the
mean. It satisfies
\[
    E_X^\Phi(\bar x)\le T_x-l,\qquad
      v'-L_p(\bar x)\in\Gamma\cap(\sigma/2+s^{18}C).
\]
Indeed \(v'\) and \(L_p(\bar x)\) are in the same coset and
\(s^{11}+s^2<s^{18}\).

By \eqref{rec:fill} some subset of switches takes \(\bar x\) to
\(x^*\in X\) with \(L_p(x^*)=v'\). Its excess on \(X\) is at most
\(T_x-l+b\le T_x\). Both \(v'\) and \(L_p(x)\) lie in \(H\),
so the label term \(\lambda\) has the same value at them.
Positivity of \(\beta_\Phi\) implies \(cx^*\le cx\). By the physical
label identity and the target invariant, \(x^*\) satisfies the
original global equations as well as its block constraints.

It remains to show that the search examines a ball containing this
solution. Transfer \(\bar x\) to \(Y\) at the adjusted objective
\(\Phi+\eta\ell+q\widehat L\), using \(T\) for the label on \(Y\).
Lemma~\ref{base:le:trans} gives a minimizer \(y\) there with
\[
            \|T(y)-v'\|_C\le D+s^{11}+s^2\le s^{12}R .
\]
At its own lattice label \(T(y)\) the tuple minimizes the perturbed
mean cost, since the additional label row is constant there.
The choice of \(\eta\) makes it a lexicographic minimizer at this
label. The unique mean counts of the tie rule consequently recover
\(y\) in the search. Its distance from \(x^*\) is at most
\(D+Ks^{93}\le s^{15}R\), and deleting the augmented slacks can
only reduce this distance. The original signed-cost table therefore
contains a verified solution of cost at most \(cx^*\), as claimed.
\end{proof}

\section{Selecting prices on a segment}\label{search:VI}

\subsection{A common product for the proof of coverage}\label{geo:sec:pins}
Fix one carried solution $x$. The following restrictions, called
pins, are used only in the proof of coverage. The algorithm scans
the known reference factors. Lemma~\ref{int:lem:int-high} proves
the supply guarantee of a high report on the full corrected entry
product $Y^p$ before imposing any pins. For recovery the algorithm
enumerates the cosets of $\Gamma$ in $\Lambda$, uses the known
product $Y$ and labels $T$, and searches the original variables
as in Section~\ref{rec:search}. It needs neither the correction
nor the identity of the coset containing $L_p(x)$.

\begin{lemma}\label{geo:le:pins}
Suppose the price excess of $x$ on its own class modulo a sublattice
of index $I\le s$ in the corrected product is at most $H_0\ge0$.
One can fix fewer than $I$ marked patterns at $x$ and tighten raw
intervals by at most $IK$ units in total, retaining $x$, so that its
excess in the resulting product is at most $IH_0$.
\end{lemma}
\begin{proof}
While possible choose a single applicable piece from $x$ in the
currently restricted product improving the price by more than $H_0$.
A piece is a raw packet or a combined marked piece of a conformal
partition as in Section~\ref{core:sec:model}. If it changes a pattern,
fix that pattern at $x$ for future choices. For each raw coordinate
consumed in the positive direction lower its upper endpoint by that
amount, and for the negative direction raise its lower endpoint.
Feasibility of the piece in the current intervals keeps $x$ feasible.
All subsets of chosen pieces can be applied at $x$ in the original
product, since each pattern changes at most once and the two raw
directions have separate reserves. Their label and price increments
add by the common linear map on raw changes.
Among $I$ pieces a nonempty subset has zero residue by partial sums,
contradicting the class bound. Hence the process stops before $I$.

Partition the difference to a minimizer in the remaining product.
Remove zero-sum sublists of increments until fewer than $I$ pieces
remain. Their removed union improves by at most $H_0$ since it stays
in the original class. Each remaining piece improves by at most $H_0$
by termination. Adding proves the result.
\end{proof}

For each chosen price, we impose pins only for the constant number
of ray certificates used to form it. In particular, maximizing over
a list of directions does not require pinning the whole list. We
intersect the new restrictions with the previous ones at $x$. A
price with a given excess bound retains it on any smaller product
containing $x$.
Positive combinations of prices have excess at most the same
combination of the bounds, by superadditivity of minima.

Keep selections even after counts agree. At projection keep tightened
intervals on still raw positions, and on every affected block fix the
whole new marked pattern at $x$ in the auxiliary product. Old selected
patterns persist. At a first selection the old pattern was permitted,
and all its raw completions were available. This gives nesting of the
auxiliary products, up to forgetting new slacks, with agreement of price
increments by the raw map and ordinary nesting. A pin is never imposed
on the actual reference by this argument. Over $m_*$ stages even four
new certificates per stage affect at most $4m_*s$ blocks and tighten by
at most $4m_*sK<s^5$ units. Lemma~\ref{core:le:transfer} therefore
transfers $x$ to $Y$ at any one price with count and label errors at
most $D$, without increasing its auxiliary excess.

Consider a conformal family of raw packets reversible at $x$ at a
fixed pattern. If reversing the family would violate a tightened
interval, discard a packet that reduces the deficit in that
interval. Repeat until the reversal respects all pins. Each discard
reduces a deficit by at least one unit and cannot increase another.
At most $s^5$ discards suffice, and all subsets
of the remainder reverse as well. This statement is used at the stage
of the relevant price before any later marking. Fixing a pattern in the
auxiliary product does not impede a change avoiding that pattern.

\subsection{The data retained from one real restriction}\label{sec:record}
A price is a pair $(\beta,p)$ with cost coefficient $\beta\ge0$
and label row $p\in V^\perp$. Write $\beta(P)$ for that
coefficient. For $\beta(P)>0$ the slope of the price is
$p/\beta(P)$. We use equivalence $\equiv$ for equality of
increments, dropping additive constants. When a quantity is
defined by nonnegative block readings, its constants stay in
force until a new definition replaces it.

Here are the data at the entrance to a group. They are zero
at the root. The search knows
\begin{itemize}
\item a price $F$ stored as a sum of nonnegative block readings
on the reference where it was installed,
\item a nonnegative part $\mathsf I$ with
$0\le\mathsf I_i\le\kappa F_i$ in each block,
\item an upper price $\mathsf B$ and a row $\lambda_*$.
\end{itemize}
The last row belongs to $V^\perp$. A nonzero $\mathsf B$ has
positive coefficient and slope $\lambda_*$. Both $\mathsf I$
and $\mathsf B$ are taken to be zero when their respective
cost coefficients vanish. The constants of $\mathsf B$ can be
reset when measuring its excess in a new product. Write
\[
     \gamma=10^{-8}B/U,\qquad
     \kappa=10^{-24}(d+1)^{-6},\qquad \alpha=\kappa^2/100 .
\]
Recall that $B$ without the special typeface denotes a number.

\smallhead{A certificate for a carried solution}
There is a price $\Theta$ and a scalar $0\le t\le1$, used only
in the proof. After the pins already imposed,
\begin{equation}\label{eq:theta}
 E_{\rm aux}^{\Theta}(x)\le s^{55000},\qquad
 E_{\rm aux}^{\mathsf I+t\mathsf B}(x)\le u_*^8 B,\qquad
 E_{\rm aux}^{t\mathsf B}(x)\le u_*^8 B .
\end{equation}
Each bound refers to excess above the minimum of the indicated
price on the auxiliary product. There is a common
$\nu\in V^\perp$ with $\|\nu\|_*\le s^{-80}$ such that on any
two assignments or means of a block of the current reference,
\begin{equation}\label{eq:localrel}
 \big|\Delta\Theta-\Delta F-t\Delta\mathsf B-\nu\Delta T\big|
                      \le e\,(F_i(y)+F_i(z)),\qquad e\le1/4 .
\end{equation}
Here the increment is the reading at $y$ minus the reading at $z$.
Only $F_i$ has its block index displayed. The same estimate holds
after summation over blocks, with the row $\nu$ applied to the
total label difference. In addition, writing $C_\lambda=c+\lambda T$,
\begin{equation}\label{eq:dir}
  \mathsf I+t\mathsf B\equiv w C_{\lambda_*}+bT,\qquad
  w=\beta(\mathsf I)+t\beta(\mathsf B),\qquad
  \|b\|_*\le s^{1100}.
\end{equation}
The label in $C_\lambda$ is changed to the appropriate corrected
label on an auxiliary product.

In the next group, only $F$ enters the offset constraint. For a new active price
$P$ and a scalar $a\ge0$ our geometric trials will approximate
\begin{equation}\label{eq:mixed}
       Z(a)=aP+Y_0,\qquad
       Y_0=\gamma(\mathsf I+t\mathsf B).
\end{equation}
The price used to justify the local restrictions will be a
multiple close to one of $aP+\gamma\Theta$. The difference
between these expressions contains the old nonnegative
$F-\mathsf I$. This allows the new record to include a positive
multiple of $F$ and still use only \emph{one} unknown scalar.
The second bound of \eqref{eq:theta} is what makes the geometric
trials available. Its proof will use the short exchange in
Section~\ref{sec:upper-exchange}.

All known data and the certificates are pulled back along the
maps of Section~\ref{core:sec:coverage}. Label norms of rows
cannot increase under pullback. The affine constants of the
reference prices are carried by projection. A modular
restriction or an affine split without a new real installation
preserves these assertions by nesting. At a real restriction
we retain the former prices for the local tests and proofs,
but replace the entire list of data displayed here.

\subsection{The region of attainable offsets}\label{geo:sec:region}
Use $\mathcal R=F$, the last recorded price on its reference
at birth, zero at the root. At a descendant evaluate its
block readings by projection, preserving the constants.
Its linear part in the current coordinates is a price with
nonnegative cost coefficient and label row constant on $H$,
by \eqref{core:eq:offset}. At each attainable offset $e$ let $f(e)$ be the minimum mean
cost in $Y$ subject only to $\mathbb E T+e\in H$.
Every such minimizing mean minimizes $\mathcal R$ and every
other price with nonnegative cost coefficient and row in
$V^\perp$ at that offset. With $W_j=(2-j/s)W$, put
\begin{equation}\label{eq:region}
 S_0=\{e\in W_j C:\ \mathbb E T+e\in H,\quad
              \mathbb E\mathcal R\le U\text{ for a mean on }Y\},
                  \qquad S_1=S_0+\tau C.
\end{equation}
We may discard an empty region. A restriction retaining the record, or a new target
equation, gives
\[
            \xi+\pi S'_0\subseteq S_0,\qquad
            \xi+\pi S'_1\subseteq S_1 .
\]
Indeed $\pi C'\subseteq C$, $\|\xi\|_C\le s^6R\le W/s$ and
the price keeps all its constants. When the record is
replaced the same statement holds for the box and target
parts. The old price bound is then restored by contraction
about a contact, as proved in Section~\ref{sec:count}.

For coverage we use the following inductive invariant, proved in
Section~\ref{sec:birth} for each carried solution.
The solution has a witness in the inner product as specified in
Section~\ref{core:sec:model}. The witness and each transfer of
$x$ from the pinned product of Section~\ref{geo:sec:pins}
to $Y$ by Lemma~\ref{core:le:transfer} have $\mathcal R\le U/2$.
Here only blocks selected or affected by pins need change. For such transfers
we use the construction of the lemma, counting the packets
hitting the pattern. Their displacements from $L_p(x)\in H$
have label norm at most $D$. At the root this is immediate.

For $A=(\beta,p)$ with $p\in V^\perp$ and an attainable $e$ write
\[
       E_A(e)=\beta f(e)+pH-pe-m_Y(A),\qquad
       K_A=\{e\in S_0:E_A(e)\le B/16384\}.
\]
On a tuple or mean use $E_Y^A$ for the same excess.
A \emph{contact} for $A$ is a mean $y_A$ on $Y$ with
offset $e_A\in S_0$ satisfying
\[
       \|e_A\|_C\le D,\qquad \mathcal R(y_A)\le U/2,\qquad
                         E_A(e_A)\le \kappa^4 B.
\]
We always choose a cost-minimizing mean at $e_A$. This is
without loss by the definition of $f(e_A)$, since the prices
in the contact test have nonnegative cost coefficients and their
label rows are constant on the target. In particular
$E_Y^A(y_A)=E_A(e_A)$.
The historical constraint at a contact is a condition on a
total price. It imposes no new integer equation inside a block.
We call a set thick if it contains a translate of $t_0B_1$,
where $B_1$ is the unit crosspolytope in the current letter
axes. We call it thin otherwise. Linear programming with
one common center and separate means at the $2h$ vertices
tests thickness. In dimension zero a nonempty set is thick.

Every nonempty thin compact convex polytope $K$ admits a narrow
rational row $p$ with $\|p\|_*=1$ and
$\operatorname{width}_K(p)\le 2h t_0$. Indeed some
$2ht_0 e_j$ lies outside $K-K$, where $e_j$ is a letter axis.
Otherwise write all $2ht_0 e_j$ as differences in $K$.
The average of their $2h$ endpoints admits each shift
$\pm t_0 e_j$ in $K$ by replacing one endpoint by the other.
Separate the missing point and normalize. The bound uses
$|pe_j|\le1$. Here $p$ need not be constant on $H$.

\subsection{A finite list of centers}\label{geo:sec:centers}
For $\beta\ge0$ and $p\in V^\perp$ put $m(P)=m_Y(P)$ and define
$F_\beta(p)=m((\beta,p))-pH$. From an input row $p_0\in V^\perp$
choose $p_1$ maximizing
\[
                     F_\beta(p)-2D\|p-p_0\|_* .
\]
When there is a feasible mean within $DC$ of $H$, the maximum is
attained. Indeed this is the dual of minimizing
$\beta\mathbb Ec+p_0(\mathbb ET-H)$ subject to
$\mathbb ET+e\in H$, $e\in2DC$. The expression involving $H$ uses
any point of $H$. The minimizing distribution minimizes $(\beta,p_1)$
without the constraint by complementary slackness.

\begin{lemma}\label{geo:le:rec}
Suppose $(\beta,p)$ has a mean at offset $e_*$ with
$\|e_*\|_C\le D$ and excess at most $b$. Then
\[
          \|p_1-p_0\|_*\le b/D+3\|p-p_0\|_* .
\]
For any centering $(\beta,p')$ with minimizing offset of norm at most
$2D$ and any attainable $e$ of norm at most $2W$ one has
$E_{(\beta,p')}(e)\le E_{(\beta,p)}(e)+(2W+2D)\|p-p'\|_*$.
\end{lemma}
\begin{proof}
Evaluate $F_\beta(p_1)$ at the given mean to bound it by
$F_\beta(p)+b+D\|p_1-p\|_*$. Compare the penalized objective at
$p_1$ and $p$ and use the triangle inequality. For the second bound
evaluate the minimum for $p$ on the minimizing mean for $p'$ and
subtract the two readings at $e$. Their cost terms cancel.
\end{proof}

To sample supporting rows in $[-5W,5W]^h$, use a grid of mesh
$Ws^{-5000}$. At each attainable
grid point $g$ compute one supporting row $\lambda_g$ for the
unconstrained value $f$ by dualizing the target condition.
Then $\lambda_g\in V^\perp$ and
$f(e)\ge f(g)+\lambda_g(e-g)$. Keep both these rows and the list
of their centerings with $\beta=1$. Include also the centering of
zero with $\beta=1$, so the ray list is nonempty. An infeasible
centering program rules out the current witness.

Write $A(P,z)=\{e\in S_0:E_P(e)\le z\}$ throughout
the price selection. If $A((\beta,p),z)$ is thick, some grid point $g$ lies within
$t_0/2$ in $\ell_1$ of its inball center. The $2h$ neighbors
$g\pm(t_0/2)e_j$ are in the cap. Subtract the lower supporting
inequality at $g$ from their upper bounds, using $E_{(\beta,p)}(g)\ge0$.
This gives
\[
                    \|p-\beta\lambda_g\|_*\le 4hz/t_0 .
\]
Here the coordinate bound is $2z/t_0$ and $C\subseteq2hB_1$.
For $\beta>0$ centering commutes with scaling the entire problem,
so the centered list contains $\lambda'$ with
$\|p-\beta\lambda'\|_*\le b/D+16hz/t_0$ under the preceding contact
hypothesis. Only $s^{O(d)}$ grid points are required.

\subsection{Searching one ray of centered prices}\label{geo:sec:ray}
Use the fixed-price tests of Section~\ref{rec:grid}, with the local
supply guarantee of Lemma~\ref{int:lem:int-high}. The latter concerns
only the test at a given price and does not require the present ray
argument. Each price is tested from the same entry state.

\begin{prop}[Alternatives on a ray]\label{geo:ray}
Use any centered $\lambda\in V^\perp$, meaning the
price $(1,\lambda)$. After unsuccessful recovery the following
alternatives suffice \emph{for each solution}. A certificate of excess
uses its own class of index at most $s$ in the full corrected product.
\begin{enumerate}
\item A known positive multiple $P$ of $(1,\lambda)$ with a low
batch. A true price $P+(0,u)$ has class excess at most $s^{300}$,
$\|u\|_*\le s^{-29000}$, $u\in V^\perp$.
\item A known positive multiple $P$ with a narrow equation. Its
class excess is at most one. The split covers all lattice points
$v\in H$ obtained as $\mathbb ET+e$ with $\|e\|_C\le4D$ and
$\mathbb EE_Y^P\le10W$.
\item A price $(t,t\lambda+q)$ with $t\ge0$, $q\in V^\perp$,
$\|q\|_*=1$ and class excess at most $s^{31000}$.
\end{enumerate}
Only the first two alternatives require explicit prices from the ray.
In the first alternative, the certificate guarantees a nonempty
continuation for the unmodified low test by Lemma~\ref{lem:low}
after imposing the pins of Section~\ref{geo:sec:pins}.

\end{prop}
\begin{proof}
Take a dyadic range of multiples of $c+\lambda T$. At its small end
every price difference has magnitude at most one. At its large end
every nonzero price difference has magnitude above
$s^{600}(1+D_{\rm lab})$ on $Y$ and all corrected products, where
$D_{\rm lab}$ bounds their label diameters in $C$-norm.
For instance sum twice all augmented capacities and add two,
using the actual ranges of all augmented variables.
The scaled price has the corresponding interpretation on every
product. The unscaled differences are sums of integral costs and
rational letter readings, so clearing a common denominator and using
the box bounds gives both ends. The number of integer exponents
is polynomial in these bit lengths.

If the small end is low, use that answer for every solution. If
the large end is high, write $\Phi$ for its price and call this the exact case.
Otherwise, with a high lower end and a low upper end, bisect integer
exponents until adjacent. Only opposite reports are needed. Keep the
low batch at $2\Phi$ and the high information at $\Phi$.
For the high answer take $\Gamma$ from Lemma~\ref{rec:index}. It is
known independently of the solution. For a carried $x$ let
$X=X_{p,\Gamma}(x)$ and $T_x=E_X^\Phi(x)$.
In the adjacent case only, if $T_x\le s^{300}/2$, use the low
certificate at $2\Phi$. For the other solutions in the adjacent case
take $l=s^{120}$ and $b=s^{100}$. In the exact high case take
$l=b=0$ for every solution, including $T_x=0$.
Lemma~\ref{rec:switch} gives $b_F\le b$ and a total of absolute
switch increments at most $b$. In the exact case these vanish by the
gap. In both cases $T_x\ge l+b$. Write $\mathcal K$ for the shifted
core in Lemma~\ref{rec:recovery} with these parameters.
The recovery search enumerates all cosets of $\Gamma$ in $\Lambda$.
If it fails, Lemma~\ref{rec:recovery} applied to the coset of
$L_p(x)$ gives $\mathcal K\cap H\cap(L_p(x)+\Gamma)=\varnothing$.

Use the sweep sets
\[
 P_z=(Z(z)+4DC)\cap H,\qquad z=1+j s^{160}\quad(j\ge0),
\]
where $Z(z)$ is the sublevel of mean $\Phi$-excess in $Y$ projected
to labels. The center gives $w_0\in P_1$ within $2DC$ of a minimizing
mean label. Discard a target missing the label lattice. In positive
target dimension $P_1$ contains a relative
neighborhood. Start at level one and take a final level covering all of $Y$ and all $T_x$, using the box bounds. If the last level is narrow use its split alone for the remaining solutions. If the first level is wide, use it without a split. Otherwise bisect the level index. Use the last tested narrow level $z_0$ at a narrow/wide
junction, or the terminal narrow level if the sweep ends narrow.
Bisection only needs opposite reports at the ends. For $T_x\le z_0$
use $P=\Phi/z_0$. A point of the enlarged split above contracts toward
$w_0$ by the factor $1/(10W)$ into $P_{z_0}$ by mixing its mean with
the minimizing mean. Dilate the \emph{real} interval of the narrow
integral row about its reading at $w_0$ by $10W$, then list lattice
values. The width bound in Section~\ref{core:sec:cover} gives at most
$2+10W s^{22}R$ values. A zero-dimensional nonempty target is wide.

For remaining solutions when there is an adjacent wide level $z_+$,
$z_+/2\le T_x-l-b$ since $T_x>z_+-s^{160}$ and
$T_x>s^{160}+2(l+b)$. Mix halfway with $w_0$. At the first level
if wide, use it directly when $1\le T_x-l-b$. The exceptional case
is exact with $T_x=0$. There, in a mean of excess at most one, replace
all nonminimizers by a minimizer. Their mass is at most
$1/[s^{600}(1+D_{\rm lab})]$, so the label moves by at most one.

Use $F$ and $\sigma$ from Lemma~\ref{rec:switch}. Write
$\widetilde P$ for the wide set, after the half contraction when
required. The preceding means have $\Phi$-excess in $Y$ at most $T_x-l-b$.
Transfer to $F$ does not increase excess relative to its own minimum,
and the excess of that minimum in $X$ is at most $b$. Hence every
point of the retained wide set is within $7D$ of $\mathcal K$.
The errors are bounded by $4D$ from the sweep, one for the exact
case replacement, $D$ for transfer, and $\|\sigma/2\|_C\le s^{93}$.
The width in the dual of the class lattice on $V$ exceeds $s^{16}R$
because $I\psi$ is integral on $V\cap\Lambda$ for
$\psi\in(V\cap\Gamma)^*$, $I=[\Lambda:\Gamma]\le s$, and the contraction
loses at most another factor of two.

\smallhead{Separation}
If $\mathcal K\cap H$ is empty, strict separation gives a unit row
$q\in V^\perp$ with $qH-m_{\mathcal K}(q)<0$. If the intersection is
nonempty, apply the width bound from Section~\ref{core:sec:cover} to
the translate $L_p(x)+(V\cap\Gamma)$. This gives \(0\ne\psi\in(V\cap\Gamma)^*\) of width at most \(s\) on \(\mathcal K\cap H\). In dimension zero this nonempty case would already give a lattice point. Extend \(\psi\) linearly. Dualizing the equations for \(H\) yields
\[
   q_\pm=\pm\psi+r_\pm,\qquad
   m_{\mathcal K\cap H}(\pm\psi)=m_{\mathcal K}(q_\pm)-r_\pm H
\]
with \(r_\pm\) constant on \(H\). Put \(T_0=\max\|q_\pm\|_*\). On \(\widetilde P\) the width of \(\psi\) is at most \(s+14D T_0\) by its distance to \(\mathcal K\), so \(T_0>1\). Put \(p_\pm=q_\pm/T_0,\ p_0=p_++p_-\). Adding the two formulas gives
\[
 s\ge p_0H-m_{\mathcal K}(p_0)
             +s^{10}\big(\|p_+\|_*+\|p_-\|_*-\|p_0\|_*\big).
\]
Indeed the minimum on the set before adding $s^{10}C$ in the definition of $\mathcal K$ is superadditive. Both terms are nonnegative. Thus \(\|p_0\|_*\ge1-s^{-9}\). Its normalization gives, also covering strict separation, \(qH-m_{\mathcal K}(q)\le2s\).

\smallhead{Dualizing one cost bound}
Transfer any distribution on $X$ with mean excess at most $T_x-l-b$
to $F$ at $\Phi$. Its excess relative to $X$ is then at most $T_x-l$.
Lemma~\ref{base:le:trans} gives the smaller transfer bound between
these sets. With the half-shift the label error is at most $2s^{100}$
in $C$-norm. Thus the minimum $q$-reading under this one bound is
at least $qH-2s-2s^{100}$. Since $L_p(x)\in H$, ordinary linear
duality of the distribution problem gives a multiplier $b'\ge0$
such that
\[
 E_X^{qL_p+b'\Phi}(x)\le s^{101}+b'(l+b).
\]
For $b'\le s^{30000}$ this gives the third alternative. For larger $b'$
in the adjacent case multiply by $2/b'$ to obtain the first alternative.
In the exact case with $b'>s^{30000}$ comparison with a $\Phi$-minimizer forces $T_x=0$
and replacing $b'$ by one leaves the excess unchanged by the gap.
\end{proof}

\subsection{Comparing slopes along the price segment}\label{geo:sec:chords}
Assume $S_0$ thick. For a price $Q$ and a nonnegative number
$z$ write $A(Q,z)=\{e\in S_0:E_Q(e)\le z\}$. Put
\[
                         M=s^{20000},\qquad m=s^{16000}.
\]
Here $m$ is a multiplier local to price selection. Call a
price $P$ active if after the indicated pins its excess at
$x$ is at most $s^{32000}$. A convex combination of two
active prices, or a contraction toward zero, is active with
the joint pins. A price of \eqref{eq:mixed} for $0\le a\le M$
then satisfies
\begin{equation}\label{eq:nearZ}
 E_{\rm aux}^{Z(a)}(x)\le s^{52000}+\gamma u_*^8B
                                           \le 2u_*^{-8} B.
\end{equation}
The transfer of $x$ at this price gives the same excess
bound on $Y$ at an offset of norm at most $D$, with $F\le U/2$.
Here and below $F$ without a new subscript denotes the
incoming record.

\begin{lemma}[Equal cost coefficients]\label{geo:le:chord}
Let every price on a segment with constant cost coefficient
have a thick cap at height $2B$. Then the endpoint label
rows differ by at most $s^{2200}$ in dual norm.
\end{lemma}
\begin{proof}
The assertion is immediate if $h=0$. Otherwise write the
segment rows as $p_\xi=p_0+\xi u$. For $\xi<\xi'$ and
$e,e'$ in the respective caps, compare each minimum with
the minimizing mean at the other offset. Adding gives
\[
                     ue\le ue'+4B/(\xi'-\xi).
\]
If $\|u\|_*>s^{2200}$, normalize the row to norm one.
A thick cap has projected width at least $t_0/h$ on this
row by the letter axes. Take $s^{1102}+1$ equally spaced
parameters. The right end of each projection is at most
$4Bs^{1102-2200}$ beyond the next left end. Adding the
widths contradicts the interval $[-2W,2W]$ containing
every projection.
\end{proof}

\begin{lemma}[Change of cost coefficient]\label{lem:slopes}
Suppose $Z(a)$ has a thick cap at $B$ throughout
$[0,a_0]$. Write $w_0=\beta(Y_0)$, $z=a_0\beta(P)$.
When $w_0,z>0$, the slopes $\lambda_0,\lambda_P$ of
$Y_0,P$ satisfy
\begin{equation}\label{eq:min-slope}
      \min(w_0,z)\|\lambda_P-\lambda_0\|_*\le s^{2300}.
\end{equation}
In particular for $\lambda_Z$ the slope at $a_0$,
\[
 w_0\|\lambda_Z-\lambda_*\|_*\le s^{2301},\qquad
 z\|\lambda_Z-\lambda_P\|_*\le s^{2300}.
\]
Each of these last two inequalities applies whenever its
multiplier is positive. If $\beta(P)=0$ and $p$ is its
label row, then $\|a_0p\|_*\le s^{2300}$.
\end{lemma}
\begin{proof}
Normalize the segment from $a_0/2$ to $a_0$ to cost
coefficient $w_0+z/2$, scaling each price down. It still
has thick caps at $B$. When the common coefficient is positive
the normalized rows cover the line segment between the
new endpoints, by continuity and the expression as
weighted averages. Their difference is
\[
             \frac{w_0z}{2(w_0+z)}(\lambda_P-\lambda_0)
\]
if both weights are positive. Apply Lemma~\ref{geo:le:chord}
and then \eqref{eq:dir}. With zero new cost the unnormalized
difference is $a_0p/2$ and the cost coefficient is already
constant. When $w_0=0$ the price $Y_0$ is zero. These facts
give the assertions at the missing endpoints.
\end{proof}

\subsection{Choosing the next price for one solution}\label{sec:selection}
We first describe the choice in the proof of coverage.
Section~\ref{price:trial} gives the actual lists. If $S_0$ is
thin there is a direct step. There is also a direct step if
$A(Y_0,B/256)$ is thin. For the other cases assume both sets
thick. Run the ray searches at the centers in
Section~\ref{geo:sec:centers}. The high tests may use the
nearby prices of Section~\ref{sec:robust}. That section explains
how the finite tests can be specified before the outcomes of
the searches are known.

\smallhead{The first transition}
For a selected active $P$, consider the least height $b(a)$ at
which $A(Z(a),b(a))$ is thick. The function is continuous.
Indeed, at each offset the common minimizing mean evaluates
all the prices. The excess changes by at most
$|a-a'|$ times the range of $P$ on $Y$, since the two price
minima can change by no more than the extreme increments.
The same bound holds for the least height covering a given
translate and then for the minimum over translates. Compactness
gives attainment. If some $a\in[0,M]$ has $b(a)>B/256$,
there is a rational $a_0\in[0,M]$ such that
\begin{equation}\label{eq:height-switch}
 B/1024<b(a_0)<B/32,\qquad b(a)\le B\quad(0\le a\le a_0).
\end{equation}
For example take the first crossing of $B/256$ from below,
allowing zero, and approximate from the left to error less
than $B/2048$ in height. A dyadic denominator bounded by
$2+4096(1+\operatorname{range}_Y P)/B$ up to a factor two
suffices. In this case use $Q=Z(a_0)$ as a generic trial.

We show that either a first transition occurs or a low or split
certificate is available. Select such a certificate on any ray
where it is active for $x$. If none is available, take a
third-kind certificate on every ray and one with largest
cost coefficient $\beta$. Call its price $P=(\beta,p)$.
Whenever the first transition occurs we use it and stop the
selection. Otherwise $\beta>0$ by the last assertion of
Lemma~\ref{lem:slopes} and the unit label row required at
coefficient zero.

Use a supporting slope $\lambda_g$ from the grid in a thick
cap of $Z(M)$ at $B$. By Section~\ref{geo:sec:centers},
\[
     (w_0+M\beta)\|\lambda_Z-\lambda_g\|_*
                \le 4h B/t_0 .
\]
Lemma~\ref{lem:slopes} gives
$\|p-\beta\lambda_g\|_*\le s^{-17000}$.
Transfer at $P$ itself, whose excess is at most $s^{32000}$,
and center at radius $2D$. The list includes a centered
$\lambda'$ with $\|p-\beta\lambda'\|_*\le s^{-16900}$.
Its third-kind certificate has coefficient $\beta'\le\beta$.
Scale $P$ by $\beta'/\beta$ and interpolate to that
certificate. The endpoint rows differ by at least
$1-s^{-16900}$. If no active $P'$ on this segment gives a
first transition, every price $MP'+Y_0$ on the resulting
equal-coefficient segment has a thick cap at $B$,
contradicting Lemma~\ref{geo:le:chord}. This argument
uses only two sets of ray pins. A rational interpolation
is sufficient by the finite grid argument in that lemma.

\smallhead{Low and split certificates}
For a low or split certificate write $P=\phi+(0,\mu)$
where $\phi=\beta C_\lambda$ is the known centered price,
$\beta>0$, $\|\mu\|_*\le s^{-29000}$. Again use the first
transition if it occurs. If
\begin{equation}\label{eq:aligned}
                 \beta\|\lambda-\lambda_*\|_*\le s^{-9000},
\end{equation}
choose the smallest coefficient among the listed reports of
the same kind satisfying \eqref{eq:aligned}. Denote it by
$\beta'$ and its ray price by $\phi'$. This is a single
known choice for each kind, including the case $w_0=0$.
The active price $(\beta'/\beta)P$ differs from $\phi'$ by
a label row of norm at most $3s^{-9000}$. Follow its low
batch at $\phi'$ itself or its enlarged split. There is
no real installation in this case.

In the remaining case
\[
                 w_0\le s^{12000}\beta .
\]
Indeed if $w_0$ were larger, the two bounds
\eqref{eq:min-slope} and \eqref{eq:dir} would give
\eqref{eq:aligned}. Use the weak trial
\begin{equation}\label{eq:weak-price}
                 Q=Z(a_0),\qquad a_0=m-w_0/\beta .
\end{equation}
It has coefficient $m\beta$, a thick cap at $B/256$, and
the contact bound \eqref{eq:nearZ}. Its label row differs
from that of $m\phi$ by at most $s^{2400}$. This follows
by applying \eqref{eq:min-slope} at $M$ and using the bound
on $\mu$. These assertions include $w_0=0$.

For any enlarged split used here or later it suffices that an
active price agree with the chosen ray price up to a label
error of norm $\le s^{-4900}$. Transfer at the active price
and compare with a centered minimizing mean for the ray.
The excess in the known ray price is at most
$s^{32000}+3Ds^{-4900}<10W$, and the label discrepancy
from $L_p(x)$ is at most $D$. Proposition~\ref{geo:ray}
therefore covers the required lattice value. The two ray
certificates need not use the same class.

\subsection{The two direct restrictions}\label{sec:direct}
There are two exceptional geometric choices. Neither needs
a scalar guess. Write $J=\mathsf B$ for the incoming upper
price. If $J\ne0$ find the largest $\sigma\in[0,\gamma]$
for which some mean on $Y$ has
\[
 \mathbb ET+e\in H,\quad \|e\|_C\le D,\qquad
 F\le U/2,\qquad \sigma E_Y^J\le\kappa^4 B .
\]
First minimize the unscaled excess at the indicated offsets.
This gives $\sigma$ by a single division with truncation,
taking $\gamma$ for zero excess. When $J=0$ take $\sigma=\gamma$
and find any such mean. An impossible test rules out the
carried solution. By the third bound of \eqref{eq:theta}
and transfer, $\gamma t\le\sigma$. Use a common cost-minimizing
mean at its offset.

If $S_0$ is thin, set $a=0$. Otherwise the other direct case
to be covered is that $A(Y_0,B/256)$ is thin. On $S_0$ we have
\[
      E_{Y_0}(e)\le\gamma\big(\kappa U+t E_J(e)\big)
\]
by evaluating at the common minimum and using
$\mathsf I\ge0$. Hence $A(\gamma tJ,B/512)$ is thin. For
$J\ne0$ and $S_0$ thick, try the direct restriction if
$A(\sigma J,B/512)$ is thin. Start with $a=\sigma$ and
halve until $A(aJ,B/512)$ is thick. This terminates by
boundedness. On the required branch $0<a<\gamma t$ by
monotonicity in $a$, and $A(aJ,B/1024)$ is thin by the
preceding failure. These tests cost a polynomial number of
operations in the binary lengths. When $J=0$ this second
case cannot occur.

In either construction take
\[
      A=aJ,\qquad \mathsf B'=(\sigma-a)J,\qquad
      t'=\frac{\gamma t-a}{\sigma-a}
\]
with $t'=0$ for a zero denominator. In a covering choice
$t'\in[0,1]$. There is a joint contact for these prices
because their sum is $\sigma J$. Use $K_A$, equal to $S_0$
in the first case, and its narrow row. For the certificate
take $\Theta'=\gamma\Theta$. In increments
\[
     \Theta'= A+t'\mathsf B'+\gamma(\Theta-t\mathsf B).
\]
All the old nominal price $F$ is available as a positive
term in this identity up to the relative error.
In particular these choices make no subtraction of
$\mathsf I$. A zero upper price can always be omitted.

\subsection{Listing the mixed prices}\label{price:trial}
Use this list when $S_0$ is thick, even if a direct choice is
also available. The two kinds of mixed prices in
Section~\ref{sec:selection} will be called generic and weak.
We keep the weak low and weak split lists separate.

All three lists use a common mesh of cost coefficients.
For $\beta(Q)>0$ multiply $Q$ by $r$ so that $r\beta(Q)$ is
the next power of $1+\kappa^3$ below it, allowing equality.
Thus $1-\kappa^3<r\le1$. Take $r=1$ at coefficient zero.
The new excess bound at the transfer in \eqref{eq:nearZ}
still holds. We allow the entire mesh in a finite exponent
range, as well as zero.

For a generic trial use the supporting rows of
Section~\ref{geo:sec:centers}. At coefficient $\beta'$ try
rows $\beta'\lambda_g+q$ with $q\in V^\perp$,
$\|q\|_*\le s^{1002}$, using coordinate cubes of mesh
$s^{-500}/(2h)$ and a feasible point per cube. Include the
zero correction in dimension zero. Thickness at $B$ gives
this residual bound for the desired $rQ$. For a weak trial
use the ray report at $\phi=\beta C_\lambda$ and take the
mesh predecessor $\beta'$ of $m\beta$. Try the analogous
grid about $\beta'\lambda$ with radius $s^{2401}$.
This list remembers the report at $\phi$. For the preliminary
tests of Section~\ref{sec:robust} it suffices to use every
possible low price on the dyadic ray.

We now center each grid row $p_0$ at radius $3W$ instead of
the radius $2D$ of Section~\ref{geo:sec:centers}. Use the price
at the resulting row $p_1$. Keep a generic candidate $A_0$ if it has a contact
as in Section~\ref{geo:sec:region}, a thick cap at $B$ and
a thin $K_{A_0}$. Use the first two tests on weak candidates
and require the final row to be within $s^{2402}$ of
$\beta'\lambda$.

To verify retention, let $p$ be the row of $rQ$. The grid
provides $\|p-p_0\|_*\le s^{-500}$. The maximizing property
in the centering program, evaluated at the transfer, gives
\[
 (3W-D)\|p_1-p_0\|_*
       \le 2u_*^{-8}B+(3W+D)\|p-p_0\|_* .
\]
Thus $\|p_1-p\|_*\le s^{-98}$, and in fact
$6W\|p_1-p\|_*\le\kappa^6 B$ by the parameter bounds.
A minimizing mean for $A_0$ at offset of norm at most $3W$
exists by the centering dual. Using it for one comparison
and the transfer for the other gives
\[
       |E_{A_0}(e)-E_{rQ}(e)|\le 2\kappa^6 B\qquad(e\in S_0).
\]
For the direction using the transfer we use its excess
at most $2u_*^{-8}B$. The transfer itself therefore supplies
the contact. The separations in \eqref{eq:height-switch}
and the weak thickness at $B/256$ give all the cap tests.
The price $rQ$ of the covered solution differs from $A_0$
only by the displayed small label row.

\smallhead{Bit lengths and list size}
A third-kind certificate on a ray can be chosen rational.
Fix the sign and letter attaining the norm equality, impose
the other letter inequalities and the affine-target conditions,
and impose the excess inequality against each tuple of its
class. These are linear inequalities in $h+1$ variables.
A basic feasible solution after splitting unrestricted
variables has the height bound from determinants in this
dimension, using only the tuple data and the ray. There is
no need to list the inequalities. For a perturbed low certificate
keep its ray multiple and its class fixed. A feasible row
$\mu$ satisfies $\mu\in V^\perp$, the two signs of
$\mu u_w\le s^{-29000}$ on all letters, and
\[
   (\phi+(0,\mu))(x)-(\phi+(0,\mu))(y)\le s^{300}
                               \qquad(y\in X).
\]
The original certificate proves feasibility. A vertex gives
the same height bound, since the letter inequalities bound
the polytope and its dimension is at most $h$. There is no
height issue for a split, which uses the specified ray multiple.
The chord grid, the
approximation in \eqref{eq:height-switch}, and the selection
of a weak multiplier use only these lengths and the incoming
certificate lengths. In particular, for a bound $b_0$ in bits
on the numerator and denominator of a positive coefficient
before the mesh operation, exponents of magnitude at most
$4(b_0+1)/\kappa^3$ suffice. The height accounting in
Section~\ref{geo:sec:heights} supplies a uniform such bound.
The price list can depend polynomially on the full cost length.
The branching calculation will use its logarithm.

\subsection{Grouping trials using the cap itself}\label{price:groups}
Work with $S_0$ thick. Group by kind only, with three lists for generic, weak low
and weak split trials. Each list contains all its cost
coefficients together. In each resulting list every $K_A$
contains a translate of $bC$ with $b=t_0/(65536h)$ for $h>0$.
Indeed mix the contact with weight $1/32768$ on the translate
of $t_0B_1$ at height $B$. Dimension zero has a singleton
cap, one common point and the scalar subdivision described below. Assume $h>0$ for
the geometric calculations. Use a simplex based at any fixed point of $K_A$,
replacing edges by determinant doublings until all edge
coordinates in the body have magnitude at most two.
The volume $\widehat V(K_A)$ of this simplex satisfies
\[
       \widehat V(K_A)\le\vol K_A\le4^h h!\widehat V(K_A).
\]
Do the same for $S_1$. Group trials by the nonnegative integer
\[
          v=\max\left(0,\left\lfloor
              \log_s\frac{\widehat V(S_1)}{\widehat V(K_A)}
                             \right\rfloor\right).
\]
Thus $s^{-v-2}\le\vol K_A/\vol S_1\le s^{2-v}$.
Since $S_1\subseteq 3WC$ and $K_A$ contains a translate
of $bC$, there are $O(1+h)$ possible indices.
Subdivide each index further into dyadic ranges of
$\widehat V(K_A)$, at most $O_h(1+\log s)$ ranges,
so volumes within the refined index have ratio at most
$2\cdot 4^h h!$. For each refined index we seek a small set of
lattice points meeting all the corresponding half copies of the caps.

For the simplex barycenter $z_A$, take
$K_A^\circ=(z_A+K_A)/2$. In this section the superscript
denotes a half copy. For any affine $g$ nonnegative on $K_A$,
\begin{equation}\label{eq:half}
      \max_{K_A}g\le c_h g(z)
          \quad(z\in K_A^\circ),\qquad
             c_h=2(2h+1)(h+1).
\end{equation}
Indeed all affine coefficients on the simplex vertices are
at most $2h+1$ and $g(z_A)\le2g(z)$.

For any convex body $M$ containing a translate of $b' C$,
$b'>h$, tiling by unit cubes in each coset of $\Z^h$ gives
\begin{equation}\label{eq:tiles}
 (1-h/b')^h\frac{\vol M}{\det\Lambda}
       \le|\Lambda\cap M|\le
 (1+h/b')^h\frac{\vol M}{\det\Lambda}.
\end{equation}
Indeed the cube is contained in $hC$, so use inner and
outer dilations about the translate center.
For $S_1$ and the half copies use $b'=\tau$ and $b'=b/2$.
Every half copy therefore contains at least a fraction
$s^{-v-4}$ of $\Lambda\cap S_1$. Repeatedly take a lattice
point meeting the most remaining half copies, assigning
all of those trials to that point. Averaging shows that
$1+s^{v+4}\log(2+n_{\rm tr})$ points suffice for $n_{\rm tr}$
trials. All the lattice points to test can be listed inside
$[-6W,6W]^h$ using Section~\ref{core:sec:add}.

\subsection{Replacing an entire range by two endpoint prices}
\label{sec:endpoints}
Fix one common point $z$ of half copies as above. Use $*$ for an
assigned trial of largest coefficient $\beta_*$. The function
\[
       g_i=E_i-\rho_i E_*,\qquad
       \rho_i=\beta_i/\beta_*
\]
is affine as a function of the offset, by cancellation of the
minimum mean cost. Here $E_i$ denotes the excess of trial $i$
and we take $\rho_i=1$ if all coefficients are zero.
Write $b_0=B/16384$ in this section.

\smallhead{Widths of the caps}
On $K_*$ the affine function $g_i+b_0$ is nonnegative, and
at $z$ it is at most $2b_0$. Hence by \eqref{eq:half},
\[
              |g_i|\le 2c_h b_0,\qquad E_i\le 3c_h b_0
                               \quad\hbox{on }K_* .
\]
Each $K_i$ contains the contraction of $K_*$ about the
contact of trial $i$ by $1/L_0$, where $L_0=8c_h$.
We also have, for every row $q$,
\begin{equation}\label{eq:width-back}
       \operatorname{width}_{K_i}(q)
         \le C_h \operatorname{width}_{K_*}(q)
\end{equation}
with a dimension constant. To see this, use the simplex
edge coordinates of $K_*$. In these coordinates all its
points have absolute coordinates at most two relative to
the base vertex. Each $K_i$ contains a translate of the
standard simplex scaled by $1/L_0$. Its volume is at most
$2\cdot4^h h!$ times that of $K_*$ by the refined index.
For any point of $K_i$, replace one edge in the contained
simplex by the vector from its base to that point. The
determinant bounds each such coordinate by
$2\cdot4^{2h}(h!)^2L_0^{h-1}$. Summing over coordinates
gives \eqref{eq:width-back}, for instance with
$C_h=10(h+1)4^{2h}((h+1)!)^2 L_0^h$. At $h=0$ take
$c_0=2$, $C_0=10$ and the width assertion is vacuous.

\smallhead{Subdivision by residuals}
Use bins of length
\[
             \ell=\frac{\kappa^8 B}{100(h+1)C_h}
\]
on the values of $g_i$ at $z$ and its increments on the
simplex edges of $K_*$. There are at most $f(d)$ cells.
On each $K_j$ assigned to this point, two residuals in
the same cell differ by at most $\kappa^8 B$ in absolute
value. Indeed their difference has width at most $4h\ell$
on $K_*$, and $z\in K_j$.

Within a cell choose the trials of least and greatest cost
coefficients, denoting their prices by $A$ and $B_1$ here.
If the coefficients differ, retain a two-endpoint choice for
the trials with
\[
    \xi_i=(\beta_i-\beta_A)/(\beta_{B_1}-\beta_A)\le\kappa^2 .
\]
Place the other trials in single-coefficient sublists, using
one representative $A$ per sublist. These additional trials
have $\beta_i\ge\kappa^2\beta_{B_1}$, so the coefficient mesh
gives only $f(d)$ such sublists. Equal coefficients throughout
the cell require just one single-coefficient choice.
For a two-endpoint choice put $\mathsf B'=B_1$. Use its
contact $y_B$. At that contact
\[
 E_A-E_{B_1}=(\rho_A-\rho_{B_1})E_*+g_A-g_{B_1}
                                              \le\kappa^8 B .
\]
Thus $E_Y^A(y_B)+E_Y^{\mathsf B'}(y_B)\le3\kappa^4 B$.
For a single-coefficient choice use $\mathsf B'=0$ and
the contact of $A$, with $\xi_i=0$.

\begin{lemma}\label{lem:endpoint}
For every covered mixed trial there is a scalar
$0\le t'\le1$ and a multiplier $1-\kappa^3\le r'\le1+2\kappa^2$
such that
\begin{equation}\label{eq:rprice}
 r' Q \equiv A+t'\mathsf B'
                       +\left(\sum_j c_j r_j+\nu_0\right)T ,
 \qquad |c_j|\le\alpha,\qquad \|\nu_0\|_*\le s^{-97}.
\end{equation}
Here $r_j=(B/4)v_j^\vee$ are the duals of the simplex edges
$v_j$ of $K_A$, multiplied by $B/4$. They have width at most
$B$ on $K_A$.
\end{lemma}
\begin{proof}
Use $t'=\xi_i/(1-\xi_i)$ and $r'=r/(1-\xi_i)$, including
the single-coefficient case. Before division by $1-\xi_i$,
the difference of the excess functions of the grid trial and
the corresponding combination of the two endpoints is
$g_i-(1-\xi_i)g_A-\xi_i g_{B_1}$. It is affine with absolute
value at most $\kappa^8B$ on $K_A$. The difference of
the price rows is the negative of its linear part. Evaluate
on each simplex edge, multiply by $4/B$ and divide by
$1-\xi_i$ to obtain the coefficient bounds. The centering
error after division is the row $\nu_0$.
\end{proof}

\smallhead{Slope bounds for weak trials}
For two positive coefficients $\beta_i\le\beta_j$ assigned
to this point,
\begin{equation}\label{eq:cell-slope}
                \beta_i\|\lambda_i-\lambda_j\|_*\le s^{1005}.
\end{equation}
Indeed the linear parts of $g_i,g_j$ have norm at most
$s^{1004}$ by the inscribed translate of $bC$ in $K_*$ and
the bounds above. Subtract $(\beta_i/\beta_j)g_j$ from $g_i$.
For a weak choice let $\phi_r$ be the ray report attached to
the lower representative $A$. Its cost coefficient is at most
twice that of any covered report. Each of these trial rows
differs from its own cost coefficient times its ray slope by
at most $s^{2402}$. Thus the active weak price of a covered
solution, scaled to the coefficient of $\phi_r$, differs from
$\phi_r$ by a label row of norm at most $s^{-12000}$.
The same bound holds between $\phi_r$ and any positive
rescaling of $A+T'\mathsf B'$ to the coefficient of $\phi_r$,
for $0\le T'\le1$. These estimates use $m=s^{16000}$
and the convex combination formula for slopes.
For a weak split the scaled active price therefore covers
the enlarged equation as in Section~\ref{sec:selection},
allowing the factor two on the excess.

\subsubsection{A flat part of the cost graph}\label{example:two}
Here is why different cost coefficients can sometimes
be represented together. Use one offset $e\in[-2,2]$,
a singleton target at zero and mean label $-e$.
Take the lower cost graph
\[
                  f(e)=q e+\max(0,|e|-1)
\]
for any signed integer $q$. This graph is the lower
boundary of the convex hull of the data at
$e=-2,-1,1,2$. It can be realized by choosing exactly
one of four columns in a block, with labels translated
to the desired origin. Use a trial price with coefficient
$\beta$ and label row $\beta q$. Its minimum is zero
and its excess on offsets is
\[
                  E_\beta(e)=\beta\max(0,|e|-1).
\]
At height one the cap for each $\beta\ge1$ has length
$2+2/\beta$. All these caps contain zero in their
central half copies, and their volumes are comparable
even when the largest coefficient has thousands of bits.
The residual against the largest coefficient vanishes
identically.

For illustration take coefficients $1,2,1+M'$ with
$M'>1$. With $A$ the smallest and $B_1$ the largest
price, the middle price $Q$ satisfies
\[
  Q=(1-1/M')A+B_1/M',\qquad
            \frac{M'}{M'-1}Q=A+\frac{1}{M'-1}B_1 .
\]
Thus a coefficient close to the lower end in relative
position can be represented by an upper term of small
weight, even if its ratio to the lower coefficient is two.
For general prices the residual cell supplies the error
term in \eqref{eq:rprice}. This example isolates the
interpolation, omitting the mesh and the preliminary
filtering of the full search.

Now add a term $\delta$ to the middle label row, with
$0<\delta<1/4$. As the offset goes from $-2$ to $2$,
the new unnormalized reading is
$2\max(0,|e|-1)-\delta e$. Its minimum is $-\delta$,
attained at $e=1$. After subtracting the appropriate
multiple of the largest excess, the residual becomes
\[
                      g(e)=\delta(1-e).
\]
The term $\delta$ in this residual comes from normalization.
It disappears in an increment, but matters when two
contacts are compared. On a simplex edge from $-1$ to $1$
the increment is $-2\delta$, independent of the large
numbers $q$ and $M'$. Dividing the affine row by
$1-1/M'$ accounts for the exact rescaling in the example.
The two signs of a supporting price in the next section
allow either sign of this small error.

Grouping the prices limits the branching at each node. For a binary
cost with $\ell_c$ bits, we can inspect on the order of $\ell_c$
dyadic coefficients at a single node. \emph{Branching} on all of them
at each node along a path of length proportional to $d$ would be
too expensive. The grouped construction pays for distinct common
points and residual cells, independent of the separation between the
least and greatest coefficient in a cell. Its dependence
on the length of the list is logarithmic. The price of
this reduction is that the actual interpolation parameter
is unknown. Sections~\ref{search:VII}--\ref{search:IX} establish that this uncertainty
can be retained through the next restriction.\par

\section{The certificate for one restriction}\label{search:VII}

\subsection{A pair of supporting prices for each row}\label{sec:pair}
Work on the outer product $Y$ at entry, before any low batch or split.
Let $\mathcal R$ denote the incoming record, $\mathsf I_o$
its part $\mathsf I$, and $\mathsf I_0=\mathsf I_o$ for
a mixed trial, zero for a direct choice. Write $y_A$ for the
joint contact and $e_A$ for its offset. We have
\[
 \mathcal R(y_A)\le U/2,\qquad
 E_Y^A(y_A)+E_Y^{\mathsf B'}(y_A)\le3\kappa^4 B .
\]
The unprimed $F$ below is the newly constructed record.
For a mixed trial take both signs of each residual row
$r_i$ from Lemma~\ref{lem:endpoint}. In every direct or generic
choice also take both signs of $s^{250}p$, using a unit row
$p$ of width at most $2ht_0$ on $K_A$. Write
$\mathcal J$ for this list. In the thin-$S_0$ case only the
last pair occurs. Each row $b\in\mathcal J$ has width at most
$B$ on $K_A$. For the narrow pair when present the stronger bound
$2h s^{250}t_0\le s^{-700}B$ holds. Define $h_b$ to be
$B$ or $s^{-700}B$ respectively.

\begin{lemma}\label{lem:pair}
For each $b\in\mathcal J$ there are rational numbers
$\lambda_b,\gamma_b\ge0$ and a row $a_b$ with
\[
 b-a_b\in V^\perp,\quad
 \lambda_b\le 32768h_b/B,\qquad
 \gamma_b\le 2h_b/U,\qquad \|a_b\|_*\le 2h_b/W
\]
such that the price
\[
                 J_b=(b-a_b)T+\lambda_b A+\gamma_b\mathcal R
\]
has excess at most $h_b$ at the known contact $y_A$.
\end{lemma}
\begin{proof}
Maximize $b(e-e_A)$ over $K_A$ using $e=w-\mathbb E T$,
$w\in H$. Dualize $E_Y^A\le B/16384$ and $\mathcal R\le U$
on the mean. For a copy $e'\in W_j C$ use the term
$a_b(e'-e)$. Finiteness on $H$ requires $b-a_b\in V^\perp$.
Separating the supremum on tuples and on $e'$ gives, by
linear programming duality,
\[
 \begin{split}
 E_Y^{J_b}(y_A)&+\lambda_b(B/16384-E_Y^A(y_A))
            +\gamma_b(U-\mathcal R(y_A))\\
             &+W_j\|a_b\|_*-a_b e_A\le h_b .
 \end{split}
\]
Use the contact inequalities, including $W_j-D\ge W/2$.
These programs are bounded in value and feasible by construction,
also for a lower-dimensional $S_0$.
\end{proof}

\smallhead{The recorded price}
Define
\[
 \begin{gathered}
      c_A=1-\kappa\sum_{b\in\mathcal J}\lambda_b,\qquad
      c_R=\gamma-\kappa\sum_{b\in\mathcal J}\gamma_b,\\
      F=c_A E_Y^A+(c_R\mathcal R-\gamma\mathsf I_0)+
                 \kappa\sum_{b\in\mathcal J} E_Y^{J_b}.
 \end{gathered}
\]
Here $c_A\ge1/2$, $c_R\ge\gamma(1-4\cdot10^8(h+1)\kappa)$.
Retain these constants when storing $F$. The middle term is at least
$\gamma(1-5\cdot10^8(h+1)\kappa)\mathcal R$ in each block.
Each term is a sum of nonnegative block readings,
so we can write $F=\sum_i F_i$ in block notation.
For increments, the opposite signs cancel exactly, giving
\begin{equation}\label{eq:cancel}
                F\equiv A+\gamma(\mathcal R-\mathsf I_0)
                      -\kappa\sum_{b\in\mathcal J} a_b T .
\end{equation}
The sign $\equiv$ means equality up to an additive constant.
The label row of $F$ is constant on $H$. Also
\begin{equation}\label{eq:dominates}
 F\ge \tfrac12 E_Y^A+\tfrac12\gamma\mathcal R,\qquad
 F(y_A)+E_Y^{\mathsf B'}(y_A)\le B .
\end{equation}
The second assertion uses the contact and the individual
bounds on all paired prices.

\smallhead{An integral contact tuple}
There is a computable $z^e\in Y$ with
\begin{equation}\label{eq:ze}
  T(z^e)+e^e\in H,\quad \|e^e\|_C\le2D,\qquad F(z^e)+E_Y^{\mathsf B'}(z^e)\le B .
\end{equation}
Reduce the contact distribution to at most $h+2$ tuples
preserving its mean label and cost. Combine them at
successive relative weights. At each combination minimize
the full linear price $F+E_Y^{\mathsf B'}$ at a vertex of the interpolation
polytope preserving the prescribed label sums. The common
interpolation fraction is feasible. Round each fractional
multiplicity to a neighbor in the direction of nonincreasing
combined price. The increments are additive on the pieces, which proves the price bound in \eqref{eq:ze}.

Here are the details of the binary computation.
Between two tuples in a block find a conformal packet that can
be repeated the largest number of times in the remaining
difference. For a proposed repetition count, divide the
remaining absolute counts down by this integer and ask for a
nonzero kernel vector of the given signs of length at most
$G$ within those bounds. Use Proposition~\ref{tr:mixed}
and binary search. Take all copies, recording their multiplicity
in binary. Some nonzero residual coordinate before this deletion
decreases in magnitude by at least half, by maximality of
the multiplicity for the chosen packet. There are only a
polynomial number of deletions. Collect all copies touching
marks into one piece. Interpolate the multiplicities of the
remaining packets in their integer intervals, with a single
$[0,1]$ variable for the combined piece in each block. At
a vertex preserving the $h$ label sums, at most $h$ entries
are fractional. Rounding them to an adjacent integer yields
label error at most $hC$. Earlier errors contract in each
successive mixture. This gives one tuple with the stated
accuracy without listing individual units.

\subsection{The new certificate and its error}\label{sec:comparison}
Use subscript $o$ for the incoming data, so $F_o=\mathcal R$,
and write $F$ for the output of Section~\ref{sec:pair}.
For a mixed trial use
\[
           \Theta'=r'(a_0P+\gamma\Theta_o)
\]
with \eqref{eq:rprice}. For a direct choice take
$\Theta'=\gamma\Theta_o$, $r'=1$, and no residuals.
Excess on the nested auxiliary product is bounded by
$2(s^{52000}+\gamma s^{55000})\le s^{55000}$
by the active bound for $P$ and the old certificate.

\begin{lemma}\label{lem:compare}
The estimate \eqref{eq:localrel} holds at entry for
$\Theta',F,t',\mathsf B'$. The row $\nu'$ can be taken
in $V^\perp$ of norm at most $s^{-80}$. It continues to
hold if $\mathsf B'$ is scaled down and $t'$ scaled up
with their product fixed.
\end{lemma}
\begin{proof}
Write $D_o=\Theta_o-\mathcal R-t_o\mathsf B_o$ in
increments. For the positive member $r_i$ of each residual
pair use the coefficient $c_i$ in \eqref{eq:rprice}.
Equations \eqref{eq:cancel} and \eqref{eq:rprice}, or the
direct-step identity, give
\begin{align*}
 \Theta'-F-t'\mathsf B'\ \equiv\
   &\sum_i c_i(J_{r_i}-\lambda_{r_i} A-\gamma_{r_i}\mathcal R)\\
   &+\gamma(r'-1)(\mathcal R-\mathsf I_0)
                           +r'\gamma D_o\\
   &+\left(\nu_0+\sum_i c_i a_{r_i}
                          +\kappa\sum_{b\in\mathcal J} a_b\right)T .
\end{align*}
Use zero $\nu_0$ in a direct choice. The last parenthesis
is constant on $H$, since all other label rows are. Its
norm is at most $s^{-94}$ by the dual bounds
and \eqref{eq:rprice}. Add $r'\gamma$ times the previous
error row for $\nu'$.

In estimating the first line, the sum of absolute multipliers
on the $A$ excess is at most $32768h\alpha$, on any one
$J$ excess at most $\alpha$, and on $\mathcal R$ at most
$2h\alpha B/U$. Divide by their nonnegative weights in
$F$, using the lower bound on the middle term of $F$.
Do the same with $\gamma|r'-1|\mathcal R$ for the
second line. With $\omega=10^{11}(4d+1)\kappa$ the relative
errors thus satisfy
\[
          e_0=0,\qquad e_{j+1}\le\omega+(1+\omega)e_j .
\]
Indeed the old error term uses
$r'\gamma/\big(\gamma(1-5\cdot10^8(h+1)\kappa)\big)
\le1+\omega$. For $j\le80d$ we get $e_j\le2j\omega<1/4$.
This argument uses the nonnegative readings with their
original additive constants. The estimate extends to means
by averaging.
\end{proof}

\smallhead{The linear expansion on raw changes}
At every installation charge the readings
\[
             F,\qquad c_A E_Y^A,\qquad
             \kappa E_Y^{J_b}\quad(b\in\mathcal J)
\]
as in Section~\ref{sec:real-action}. We refer to these
as the charged primitives. The price $\Theta'-t'\mathsf B'$
in increments is a linear combination of all charged
primitives up to this step, plus the row $\nu'$.
Indeed expand the last display of the proof recursively,
using $D_o$ and $\mathcal R$ from the preceding step.
The retained part $\mathsf I$ in Section~\ref{sec:direction}
is itself a positive combination of scaled $A$ excesses of
total coefficient at most one. The total absolute coefficient
in the expansion of $\Theta'-t'\mathsf B'$ is at most
$10^4(d+1)^2$. To see this, the contributions from all
new terms and the immediate $\mathcal R,\mathsf I_0$ have
sum at most ten by the same coefficient bounds, and the
recursive term has multiplier $r'\gamma\le1/2$.
This is an algebraic identity, so it applies to linear
increments on a raw kernel even at a different load.

Now fix an admitted pattern with anchor $z$. Every completion
belongs to the outer factor. The label is affine on the free
kernel with operator norm at most one from count distance to
$\|\cdot\|_C$. Indeed every real kernel vector is a sum of
nonnegative multiples of conformal primitive circuits, by the
successive minimal-support argument of Lemma~\ref{core:hull}.
Each primitive integral circuit is a packet, and the sum of
the multipliers is at most the count length.
Take $a=F_i$, $b=E_i^{\mathsf B'}$ and $p$ the linear reading of $\Theta'$ at this
pattern. If $a(z)+b(z)\le H/8$, equation \eqref{eq:localrel} gives
\eqref{load:relative} within $s^8H$ of $z$ since the remaining
error is at most $s^{-72}H$. The same reasoning applies with
further counts fixed at $z$. Only increments of the two prices
are used at a changed load.

\smallhead{Modular tests for the narrow row}
Whenever a narrow row is present use the eight modular tests
\[
                   \lambda_j=s^{25j}p/8\qquad(0\le j\le7).
\]
Here $p$ is the unit narrow row of Section~\ref{geo:sec:region}.
For an old letter $v$ with phase at most $s^{-32}$ at all
eight tests, there is no wrap. The first reading has magnitude
at most $1/8$, and after a pass the next has magnitude at most
$s^{-7}$. Hence $|pv|\le8s^{-207}$.

Conversely suppose a short letter increment has changes of
absolute value at most $s^3$ on $A$ and on $J_{s^{250}p}$,
and at most $s^{10}$ on $\mathcal R$. Then $|pv|\le s^{-240}$
by Lemma~\ref{lem:pair} with $h_b=s^{-700}B$. This gives
phase below $\epsilon$ on all eight tests. The implication
also applies to an algebraic packet using its linear readings.
If two admitted old points each have $F_i$-value at most one,
the first two bounds follow from nonnegativity and the
coefficients $c_A,\kappa$ of the respective excesses.
The historical bound on short admitted pairs is immediate from
\eqref{eq:payment} for ordinary blocks. For large $L_b$ we
use the raw packet bounds and the fixed pattern, as detailed
in Section~\ref{sec:real-action}.

\subsection{A direction shared by earlier scalar parameters}\label{sec:direction}
The following choice of $\mathsf I$ has a second purpose.
It keeps a positive fraction of a large cost coefficient
in the next segment, even when an entire interval was
replaced by a single price. Write $A^+$ for $E_Y^A$ if
$\beta(A)>0$, and the zero function otherwise. Take
\[
 \mathsf I'=
 \begin{cases}
    (\kappa/8) A^+ &\text{at a mixed trial},\\
    (\kappa/8)( A^+ +\gamma\mathsf I_o)&\text{at a direct step}.
 \end{cases}
\]
This definition gives $\mathsf I'\le\kappa F$ block by
block from \eqref{eq:dominates}. It gives the same comparison
of cost coefficients. Indeed \eqref{eq:cancel} expresses
the cost coefficient of $F$ as that of $A$ plus
$\gamma$ times that of $\mathcal R-\mathsf I_0$,
where the induction bounds the subtracted coefficient
by $\kappa\beta(\mathcal R)$. Thus every retained price
has nonnegative cost coefficient. At a mixed trial take
$\lambda_*'$ to be the slope of the upper endpoint if
nonzero, otherwise that of $A$ if positive in cost, otherwise
zero. Use the original endpoint before any later decrease of
its scale. At a direct step keep $\lambda_*$. These rules
give \eqref{eq:dir} by \eqref{eq:cell-slope} for a mixed
trial, and by multiplication of the previous error by
$\kappa\gamma/8$ for a direct step. A direct step uses only
nonnegative multiples of the old upper price for $A$ and
the new upper price.

\begin{lemma}\label{lem:alignment}
At a later group, in its current label space, every earlier
uncertain upper term $t_j\mathsf B_j$ satisfies
\[
           t_j\beta(\mathsf B_j)
                \|\lambda_j-\lambda_*\|_*\le s^{3000}
\]
when its coefficient is positive. Here $\lambda_j$ is
the slope at its birth, pulled back to the current space.
\end{lemma}
\begin{proof}
Use $w$ from \eqref{eq:dir}. At every step
\[
          w'\ge (\kappa\gamma/16)w,\qquad
          w\|\lambda_*'-\lambda_*\|_*\le s^{2400}
                   \quad(w>0).
\]
For a direct choice the assertions follow from
$\beta(A)+t'\beta(\mathsf B')=\gamma t_o\beta(\mathsf B_o)$.
At a mixed trial the total coefficient
$\beta(A)+t'\beta(\mathsf B')$ equals $r'\beta(Z(a_0))$
and is at least $\gamma w/2$. For the slope change first
use Lemma~\ref{lem:slopes} at $a_0$. The difference between
the trial slope and $\lambda_*'$ multiplied by the trial
coefficient is at most $s^{1100}$ by \eqref{eq:cell-slope}
and the norm bounds on the residual rows in
\eqref{eq:rprice}. For those bounds the inscribed translate
of $bC$ gives $\|r_j\|_*\le B/(2b)$. Finally
$1/\gamma\le s$ by the parameter choices.

At birth $t_j\beta(\mathsf B_j)\le w_j$.
Along any path of at most $80d$ installations
\[
     (16/(\kappa\gamma))^{80d}\le s .
\]
For the $N$ factor this uses $d/(d+1)^2\le1/4$.
For the parameter factor use
$P_*\ge F_0^{100(d+1)}$, $u_*\le2F_0^{2000}N^{1/(d+1)^2}$
and $1/\kappa\le F_0$. Summing the one-step bounds after pullback proves
the assertion with the indicated allowance.
\end{proof}

\subsection{Testing a ray at several nearby prices}\label{sec:robust}
We give the modification of the fixed-price test used in
Proposition~\ref{geo:ray}. At price $\phi$ on the ray, try
$\phi$ itself and a finite family of prices $\phi'$ with
the same cost coefficient, satisfying
$\|\operatorname{row}(\phi'-\phi)\|_*\le s^{-4900}$.
A test specifies both a fixed price for the entire batch and a
set of at most $s^{56000}$ ordinary blocks designated for
initial flagging. Section~\ref{sec:mod-action} applies these
designations to every row tried before the first accepted
restriction. The unmodified test uses $\phi$ and the empty set.
If any test is high, use that high answer for $\phi$. Otherwise
keep the low reports separately, even for tests with the same
price and different designations.
An empty family rules out only that test. For the covering
choice, Section~\ref{sec:trim} verifies the price comparison
needed in Lemma~\ref{lem:low} for the prescribed test.

\begin{lemma}\label{lem:robust}
The high answer retains the supply guarantees at $\phi$,
allowing $6H_b$ in the second alternative of
Lemma~\ref{int:lem:int-high}. All class and recovery tests
then use $\phi$.
\end{lemma}
\begin{proof}
Take a pair $a,b$ supplied at $\phi'$ in one corrected entry
factor, and a minimizer $u$ there for $\phi$. From $u$ toward
$a$ take the combined piece on the marks, and then enough
raw packets to permit $b-a$. A violated interval can be
repaired by a packet curing at least one unit, and the
movement toward $a$ introduces no new violation.
At most $\|b-a\|_1$ further packets suffice. Denote the
result by $v$. Then $v,v+b-a$ have the patterns of $a,b$
respectively. The price and label changes from $v$ to
$v+b-a$ agree with those from $a$ to $b$ since $v-a$ is raw.
By conformity the omitted raw packets can also be applied
jointly at $u$. They give the tuple $u+a-v$ in the same factor,
so $\phi'(u+a-v)\ge\min\phi'$ there.
Therefore
\[
 \phi'(v)-\phi'(u)\le E^{\phi'}(a),\qquad
 \phi'(v+b-a)-\phi'(u)\le E^{\phi'}(b).
\]
For either inequality the change from $\phi'$ to $\phi$
costs at most $(2+2\|b-a\|_1)s^{-4900}$ by the piece
bound and the form of the supplied difference.
The first alternative has distance at most $K$ and the
proof there gives summed excess at most $3/4$ before this
loss. In the second alternative $\|b-a\|_1\le Gs^4H_b$.
The claimed bounds follow. The packets in the second case
remain conformal with the same label increments and are
applicable at their new endpoints. The grid and its final
alphabet have not changed.
\end{proof}

We can specify the nearby prices to test before searching any ray.
Make a preliminary weak low list using every dyadic price
that can be queried on any of the finitely many centered
rays in the stated range, regardless of the batch outcome.
Use the weak grids of Section~\ref{price:trial}, including
the centering and contact tests. For any ordered pair of
passing candidates $A,B_1$ and also for a single $A$ with
$B_1=0$, allow the following prescription at the ray price
attached to $A$. Compute $T'$ and the designated initial
blocks by Section~\ref{sec:trim}. Try the multiple of
$A+T' B_1$ with the cost coefficient of that ray price,
provided the norm test above holds. The prescription only
uses these two prices and the entry factors. In particular
it can be applied without the simplex used in the price
grouping. Reuse the preliminary grid choices and centerings
when forming the weak low list from the actual reports.
For each resulting ordered pair or singleton use its own
prescribed test if it exists. The total number of tests is polynomial in
the preliminary list length. For the covered low choice the
slope comparison in Section~\ref{sec:endpoints} guarantees
the norm test. This order of computation avoids a dependence
of the ray decision on its later representative.

\subsection{Choosing the upper weight for a low batch}\label{sec:trim}
All the minima in this section use the entry factors. Use the
lower and upper endpoints $A,\mathsf B'$ of
Section~\ref{sec:endpoints}. Set $q_*=s^{56000}$ and
$\rho=s^{-60}$. For the still ordinary blocks form
\[
        d_i(v)=\min_{Y_i^-}\left(E_i^A+v E_i^{\mathsf B'}\right)
                        \qquad(0\le v\le1),
\]
where both excesses are relative to the outer entry factor.
The functions are nondecreasing. Consider the sum of
$(d_i(v)-\rho)_+$ after dropping the $q_*$ largest values,
or all values if there are fewer. This sum is nondecreasing,
being a minimum over possible dropped sets.

\begin{lemma}\label{lem:trim}
For the initial unknown $t'$ in \eqref{eq:rprice} the sum is
at most $10B$ on a covering branch.
\end{lemma}
\begin{proof}
Use the integral contact $z^e$ in \eqref{eq:ze}.
Off the exceptions of Section~\ref{sec:rules}, in a still
ordinary block $x_i$ belongs to the inner factor. Take the
combined marked piece from $z_i^e$ toward $x_i$. The result
$b_i$ has the pattern of $x_i$ and hence belongs to that
inner factor. The same piece reverses at $x_i$ in the
auxiliary factor, with identical increment. Write $h_i$ for
the block excess of $\Theta'$ there. The short label has
norm at most one, so Lemma~\ref{lem:compare} gives
\[
 \tfrac34 F_i(b_i)+t'E_i^{\mathsf B'}(b_i)
  \le \tfrac54 F_i(z_i^e)+t'E_i^{\mathsf B'}(z_i^e)+h_i+s^{-80}.
\]
The lower bound on $F$ in \eqref{eq:dominates}, the total
contact bound and $\sum h_i\le s^{55000}$ prove the assertion.
Subtracting $\rho$ before summation absorbs the small error
even with an arbitrary number of ordinary blocks.
\end{proof}

We use this bound to specify the test for the low batch.
If the sum test succeeds at $v=1$, take $T'=1$.
Otherwise use the first failing dyadic value above the
passing interval, with the following convention at the
bottom of the list. Use a final positive dyadic $v_0$
so small that $v_0\max_Y E_Y^{\mathsf B'}\le1$, using
the box bounds. If this value fails, take $T'=v_0$ provided
zero passes. If zero fails, this pair need not be prescribed.
In a covered choice $T'\ge t'$. For initial flagging designate
the blocks of the $q_*$ largest terms at $T'$, or all the
ordinary blocks if there are fewer. Break ties by block index.
For the other ordinary blocks we have
\begin{equation}\label{eq:trim}
                   \sum (d_i(T')-2\rho)_+\le21B .
\end{equation}
Indeed doubling a passing parameter at most doubles its
untruncated minima by nonnegativity. At the bottom use a
zero-weight minimizing tuple and the bound one on the total
extra cost. Dropping the largest terms only helps.
This calculation does not require the true parameter or
any dual row for the cap.

After rescaling to the ray coefficient, $A+T'\mathsf B'$
is the fixed price for the chosen low batch.
Its micro certificate is the active price $P$ of the
covered report scaled to that same coefficient. It has
auxiliary excess at most $2s^{32000}$, and their label
difference has norm at most $s^{-4900}$ by
Section~\ref{sec:endpoints}. Thus the local low calculation
of Section~\ref{sec:low} applies at the chosen price.

\section{Carrying a solution}\label{search:VIII}

\subsection{Two distance bounds in a block}\label{sec:rules}
We describe the local algorithm before proving its estimates
over the entire path. A block is initially \emph{ordinary}.
Later it may be \emph{flagged}. On flagging, fix the pattern
of every marked position at an outer anchor $z$ and keep all
its completions. From then on use the same factor in both
products, keeping old marked values fixed and fixing each new
mark at the chosen anchor. All flags persist. A second permanent
designation, \emph{promotion}, made in a modular step, requires
a flag. Each flagged block is selected in the correction for the
solution even if the patterns happen to agree.

The proof also keeps track of exceptional blocks.
At a real restriction count every block touched by a
pin and every block with auxiliary excess above $s^{-50}$
at the new true price $\Theta'$ as exceptional. For each
low batch do the same with the true micro certificate,
including its own pins, at batch entry. For a low batch
preceding a real installation count the $\Theta'$ exceptions
at entry as well. Use the same rule for an aligned low
choice without a real installation, with only the micro
certificate. Once an exception, always an exception.
By \eqref{eq:theta}, the micro bound $2s^{32000}$ and
the pin count there are at most $s^{56000}$ exceptions
on the whole path. Products shrink at each transition in the sense of
Section~\ref{geo:sec:pins}. Excesses computed on the smaller
products cannot increase. In a provisional high test use
only the exceptions at entry.
No algorithmic test asks for their identities. In an ordinary
block outside these exceptions $x$ stays in the inner factor
and the block stays unselected. At an exceptional ordinary
block one may instead select it and take a witness at the
anchor pattern. Keep prior selections. The auxiliary statements
below are required on a branch covering the given solution.

\smallhead{The small bound}
Locally use $M$ for the marked positions, including the fixed zeros
of the $e$ variables. At an ordinary block with inner pool
allowance $a_*$ set $\mathcal D_s=2a_*$. Both $x$ and an
inner anchor obey the pool bound outside the exceptions.
If a block is first flagged, use $2D_*$ instead for this
transition, allowing an arbitrary outer anchor. Thereafter
$\mathcal D_s$ bounds the full distance from $x$ to the fixed
pattern on $M$. This bound is required only outside the
exceptions until the merge defined below. In the small
calculation fix $M$ at $z$ and use all other positions in
the augmented matrix. A charge $c$ on newly marked positions
means an endpoint bound for both $x$ and $z$ when this calculation
is applicable. Increase the inner allowance by $c$ while ordinary,
or the full distance bound by $2c$ while flagged.
For ordinary blocks with new fixed zeros, the small calculation
must also prove that $x$ takes zero there. A zero imposed this
way consumes no pool allowance.

\smallhead{The large bound}
Until a merge keep a second calculation valid even for the
exceptions. Fix at $z$ the positions in $M$ together with a
set $V_+$ of positions used as fixed positions only in this
calculation. It starts empty. The new positions of $V_+$
are precisely the groups and their slacks described next.
The bound $\mathcal D_+$ is an upper bound on the full distance
from $x$ on $M\cup V_+$ to \emph{any} current outer point.
One may count each position just once, giving priority to
$V_+$ on overlaps. Both calculations use the same actual $x$
including all its earlier slack values. In either calculation
the changed load is the image of the change on the fixed counts.
Every completion at the anchor counts lies in the old outer
factor. At the actual counts every completion lies in the
corrected factor. This holds also in unselected blocks, where
the actual pattern is then permitted.

A block can also be \emph{tracked}. This permanent
designation just adds it to a common scalar calculation.
All flagged blocks are tracked. An ordinary block can be
tracked while retaining its variable patterns. Except in
an untracked real step, apply the removal procedure of Section~\ref{load:removals}
also to the large free set. For a modular step use its version
from Section~\ref{core:sec:short}. Denote its removal set and
integer endpoint charge by $I_+,C_+$. Take initial charges $C_+^0=101\widehat T$
for real and $5\widehat T$ for modular steps, with the data
of this calculation. Use $C_+=C_+^0+2Gs^6$ for large charges.
\begin{enumerate}
\item If the rank does not drop, mark $I_+$ with these
endpoints, charging $C_+^0$ also in the small calculation.
This is bounded by $101 S_*$, independent of the large distance.
\item If the rank drops, impose $d_{I_+}+\sigma=C_+$ with
the computed endpoints. Add $I_+$ and its slack to $V_+$.
These positions need not become marked in the reference.
The new equation admits $z$ and $x$. At any two assignments
satisfying the equation, the distance on the group, including
the slack, is at most $3C_+$. This pays for the group at every
future large calculation, even if part of it is later marked.
\end{enumerate}
In both cases charge at most $3C_+$ to the large distance.
On the remaining large free positions use the additional
charges specified below, paying for distances to the anchor
by twice the endpoint bounds. At an ordinary output add $2D_*$
to cover a change from the anchor to any outer pattern on the
new marks. Old marked positions are already covered because of
outer nesting. At a flagged output all new marks are fixed
at $z$. When combining marked groups take a position only on
its first occurrence, using the first chosen endpoint. Distance
estimates on a subset are valid with the original group bound.

\smallhead{The merge threshold}
Store a nondecreasing integer $L_i$, initially one, separately
for each block. Each real step at a flagged output adds
$\lceil\delta_i\rceil$, including the first flag. A promotion
adds $Z_*E_*$ once. No other increase is used. For brevity
write $L_b$ for the current allowance of the block under
discussion, distinct from the total input length $L$.
As soon as
\[
                           L_b\ge Z_* E_*
\]
merge once, before the new calculation. The block is flagged.
Use the previous $\mathcal D_+$ as a bound on the distance on
all actual marks, dropping $V_+$ as a fixed set. All earlier
equations remain. From this point use only the small calculation,
now valid for every $x$, including exceptions. For an immediate
first flag and merge the old large bound applies to the chosen
outer anchor as well. The purpose of this threshold is to
absorb the cost of the previous large calculation just once.

\subsection{Endpoint charges with tightened intervals}\label{sec:pinchange}
In a preparation fix the earlier marked counts, and in the large
calculation the additional positions $V_+$, at their \emph{actual}
values for the changed-load comparison. This does not impose
the analytical pins in the preparation. In an unselected block
the actual pattern is admitted. In a selected block it is the
corrected pattern. Work in the entire box fiber at this load.
If two prices agree on all increments, any of their linear
extensions can be used.

\begin{lemma}\label{lem:pinchange}
Suppose a conditional price $p$ has excess at most $h$ at $x$
in the auxiliary factor, and another price $\phi$ differs from
$p$ by at most $\eta$ on each free packet. Suppose all integer
points at this load within $\phi$-excess $H$ of the unrestricted
conditional minimum satisfy $d_J\le C$. With $C$ an integer, if
\[
                        h+(2C+1)\eta\le H ,
\]
then $d_J(x)\le C+Gs^5$. With no pins one can omit the last term.
When $\eta=0$ the same conclusion holds for any $C\ge0$ if
$h\le H$.
\end{lemma}
\begin{proof}
Partition from an unrestricted conditional $\phi$-minimizer to
$x$ on the free positions. From packets meeting $J$ discard at
most $s^5$ to allow reversal at $x$ under the tightened intervals,
as in Section~\ref{geo:sec:pins}. Pins on marked patterns have
no effect at the actual fixed counts. Every remaining subset
reverses there, so $k$ of these packets applied at the minimizer
have $\phi$-excess at most $h+k\eta$. If there were at least
$2C+1$ such packets the first $2C+1$ would give two points
at distance at least $2C+1$ on $J$, each within the charge.
Taking all remaining packets now proves the assertion.
For exact prices take them all immediately.
\end{proof}

Apply this enlargement to every new large charge separately.
For a merged block also enlarge the small charges by $2Gs^6$
per group, already covered by $L_b\ge Z_*E_*$. On a large
removal of unchanged rank, the small charge $C_+^0$ before
merging applies to every nonexceptional solution. Indeed use
the large comparison at its extra fixed counts with no pins.
In particular these small charges require no additive term
involving $s^5$ before a merge. Endpoint bounds at the
reference anchor always use the unpinned estimates.

\subsection{One scan at a fixed price}\label{sec:mod-action}
A scan tests one grid row, with the same price $\phi$ as in
the rest of the batch. It starts at the current reference.
We use the terms \emph{small} and \emph{large} for the
two calculations of Section~\ref{sec:rules}. The following
choices are independent of the solution and of the offset
translations. Conditional prices use increments of $\phi$
pulled back from batch entry.

In the small calculation the allowance $L_b$ determines both
the excess tolerance and the packet count. We set
\[
 (H_s,m_0)=
 \begin{cases}
      (1/64,1)&L_b<s^{1000},\\
      (\lceil L_b/s^{500}\rceil,s^4\lceil L_b/s^{500}\rceil)&L_b\ge s^{1000}.
 \end{cases}
\]
Thus $m_0\le L_b$ and $H_s\ge s^{400}$
in the second line. In every large calculation before the
merge put $H_+=H_s+s^{79000}$.

\smallhead{The ordinary screen}
Let $\phi$ denote the fixed price at which the scan runs.
For a prescribed test of Section~\ref{sec:robust}, every row
tried before the first accepted restriction of this batch starts
with the same designations. In each such scan tentatively flag
each designated block at an entry outer $\phi$-minimizer and
use the flagged rule below. This alone requires no promotion.
A supply report discards all tentative changes, including these
flags, so the next row starts again from the same entry state.
Once a restriction is accepted, the flags persist in the batch.
In each remaining ordinary block take an inner $\phi$-minimizer
as anchor. If the difference between its price and the outer
minimum exceeds $1/16$, flag and promote the block, taking
an outer minimizer instead. More than $s^{57000}$ such
gaps give an empty family. In the other ordinary blocks test
for an inner point within $K$ counts of the anchor, at price
at most $1/2$ above it and of phase at least $\epsilon$
from it. Enumerate its physical change and minimize cost at
that label difference using Theorem~\ref{upper:th:main}
with the distance and physical key. The label is determined
by the short-change rule.

Set aside the positive blocks. In each other ordinary block
use the small calculation at the marked counts of the anchor.
Its bin tests in Section~\ref{phase:tests} must be negative.
Otherwise at the anchor load take the resulting pair of
summed excess at most $4/64$ and one eligible packet apart.
From the anchor towards the first endpoint take at most $G$
packets needed to enable that packet, choosing one reducing
a violated coordinate each time. Both new points lie within
$G^2+G<K$ of the anchor at its fixed pattern. Omitting the
other packets cannot increase either excess since those
packets individually have nonnegative price at the anchor.
One of the two points has phase at least $\epsilon$ from
the anchor, contradicting the screen.

\smallhead{Flagged blocks and supply reports}
Use a minimizing point in the common factor of every previously
flagged block. In a flagged block not yet promoted run the small
calculation with the displayed data. Add any positive block to
those set aside. If more than $s^{57000}$ blocks have been set
aside in total, report supply. Otherwise flag and promote all of
them. Keep the inner anchor on a positive ordinary screen.
A promotion adds $Z_*E_*$ to the allowance and merges the
calculations if necessary. Discard tentative tests on such a
block. Run the small calculation for each promoted block, old
or new, with its resulting allowance and fixed counts at the
chosen anchor. Any positive outcome reports supply.

\smallhead{A negative outcome}
For the row $\lambda$ of this scan, use the small removal set
$I$ and the additional marks $M_\lambda$ of Section~\ref{phase:tests}.
Their combined endpoint charge before enlargement is
$c_s=5\widehat T_s+8JU_0+16JL_0$. In a block still using two
calculations apply one large removal, with its own fixed
positions and tolerance $H_+$. Handle its removal by
Section~\ref{sec:rules}. Restore the extra fixed counts
at $z$ to embed the large anchor fiber in the small one.
Both conditional price minima at the anchor loads are attained
by $z$. Thus mixing any point of the large preparation with
$z$, with weight $H_s/H_+$ on the former, gives a point
of the small preparation. On the small marks outside the
large fixed and removed sets this gives a charge at most
$c_s H_+/H_s$ on the large preparation. By \eqref{phase:all}
the large charge at any admissible load is at most
$\lceil4c_s H_+/H_s\rceil$ before enlargement.
Use the enlargements in Section~\ref{sec:pinchange}.

Keep the alphabet at the threshold $\delta_{\rm mod}$ on the
chosen row. New raw packets project to zero or to packets
surviving the small calculation, so \eqref{core:eq:raw}
holds. The chosen anchor extends to the next inner factor.
Use the nesting and offset updates for this restriction,
without a new upper price test. All old real tests are
updated. The batch uses the first successful row according
to Section~\ref{rec:grid}. Its scans need only the block
rules and the current alphabet. In particular a later
offset choice cannot affect which scan produced a low
report. The next two sections justify the implications of
the two reports.

\subsection{Following a low report}\label{sec:low}
Suppose the chosen low batch covers $x$ by
Section~\ref{sec:selection} or Section~\ref{sec:trim}.
Write $\phi$ for the price at which it runs.
Throughout the batch use its true price
$\phi+(0,\mu)$, with $\|\mu\|_*\le s^{-4900}$ at entry and
auxiliary excess at most $s^{55000}$. Price increments are
pulled back from that entry. On every new packet and short
admitted pair the absolute error is at most $s^{-4900}$ since
letter maps are contractions. At a fixed pattern this applies
also to the raw kernel packets used at the actual load.
Nesting preserves the true excess in the pinned product, and
an unselected nonexceptional factor still has true excess
at most $s^{-50}$ there.

\begin{lemma}\label{lem:low}
In a low batch satisfying the preceding hypotheses for $x$,
each accepted scan has an offset choice carrying $x$ to the
next state. The empty-family report cannot occur along this
continuation.
\end{lemma}
\begin{proof}
In an ordinary block outside the exceptions take the combined
marked piece from an outer minimizer towards $x_i$.
It reaches the inner pattern of $x_i$ and can be reversed
there at the same price. The nominal increment is at most
$1/1000+s^{-4900}$, so the large gap test can only flag
exceptions. This justifies its budget.

For the endpoint bounds use Lemma~\ref{lem:pinchange} with
$\eta=s^{-4900}$. In a small calculation before merging use
$h=1/1000$. In a large calculation or a merged small calculation
use $h=s^{55000}$. For clarity the explicit bounds on the
unrounded original charges in Section~\ref{sec:account-bounds}
give the following sufficient estimates.
\[
 \begin{array}{ll}
 \text{small}& C\le P_*^{220} L_b,\quad
       L_b/H_s\le 64s^{1000},\\
 \text{large}& C\le P_*^{220}(L_b+Z_*E_*)\ \text{for the removal},
       \quad C\le 1+4P_*^{130}L_b H_+/H_s
                         \ \text{for the other group}.
 \end{array}
\]
For the large removal,
$C/H_+\le 2P_*^{220} Z_* s^{1000}$ since $L_b<Z_*E_*$.
For the other group $C/H_+\le 1+256P_*^{130}s^{1000}$.
The size of the extra charge fits the large account because
$L_b/H_s\le64s^{1000}$ and $s^{79000}s^{1000}=E_*$.
After the merge $H_s\ge L_b/s^{500}\ge s^{79500}$.
Thus in all cases the tolerance covers $h+(2C+1)\eta$.
This verifies the charges even at a first promotion.
They prove that the new equations admit $x$ and the new
distance bounds hold.

For an ordinary block staying ordinary outside the exceptions
partition in the augmented equations from the anchor towards
$x_i$. Take just the packets touching the new full marked
set. This reaches the entire pattern of $x_i$ at distance
at most $2GD_*<K/8$. The projection is in the old inner
factor. Its change reverses at $x_i$ there, with the same
price increment because the complementary part is raw.
Consequently the nominal increase is at most
$1/1000+s^{-4900}$. The negative ordinary screen gives
phase less than $\epsilon$. The inner implications of
Lemmas~\ref{core:le:nesting} and~\ref{lem:real-nest} apply.
At a flag the complete reference pattern is fixed at the
anchor. In all the blocks requiring a correction use the
witness construction of Section~\ref{sec:birth}, whose count
bound also applies at each intermediate step. The offset
cover then gives the asserted continuation.
\end{proof}

Each accepted scan extends its anchor into the next inner
factor, including an outer minimizer chosen at first flagging.
The next scan chooses a minimum in a factor containing this
extension. Thus the anchors of the accepted scans, followed
if needed by one current trial, have weakly decreasing
$\phi$-readings in entry coordinates. This comparison does
not use anchors of discarded trials. By outer nesting, if a
block was flagged at entry, designated for initial flagging,
or flagged for a large initial gap, its last anchor attains
the entry outer minimum. In every other block its last reading
is at most the entry inner minimum. These comparisons are
within one fixed-price batch.

\subsection{Supply in the corrected entry product}\label{sec:high}
A high report is used at entry to an entire batch. In
particular $\phi$ need have no small excess at $x$ for
this proof. All preceding restrictions of this batch are
provisional. Let $\pi$ denote the map from the last alphabet
to the entry alphabet in Lemma~\ref{rec:index}.

\begin{lemma}\label{int:lem:int-high}
At each retained grid row at the high report, in the full
corrected entry product $Y^p$ at least one of the following
is available, measuring block excesses at $\phi$ there.
\begin{enumerate}
\item More than $s^{200}$ distinct blocks have pairs at
distance at most $K$, of summed excess at most one. Each
pair has label difference the image under $\pi$ of a last
letter of phase at least $\epsilon$. In selected blocks
both endpoints have the same corrected pattern.
\item A single block has a pair with the same marked
pattern, of summed excess at most $5H_b$, differing by
a conformal sum of $s^4 H_b$ raw packets, with
$H_b\ge s^{400}$ an integer. Each packet has label
the image of a last letter of phase at least $2\epsilon$.
\end{enumerate}
\end{lemma}
\begin{proof}
Ignore the analytical pins. In a block selected at entry
let $w$ minimize $\phi$ on its full corrected factor. Its
entry marked pattern agrees with that of $x$. Thus it has
the starting small distance whenever this is required.
The large distance applies as well. Indeed the part of
that bound for $V_+$ was charged at three times each
permanent right side, covering every completion with the
given marked counts. The rest was charged for the marks
outside $V_+$. This reasoning also applies when a permanent
group is later partially marked.

In a block designated for initial flagging use the same
starting distance rules as at any first flag.
In a block unselected at entry take $w$ to be the anchor of
the first accepted restriction of the batch, or the anchor
of the current trial if there were no earlier restrictions.
It has entry outer excess at most $1/16$ and is a minimizer
at its own marked pattern. Its conditional excess there is zero.
The initial distance bounds hold. If the block remains
ordinary use its inner pattern for the small distance.
At a first flag the outer diameter suffices.
In a selected ordinary block use the large distance until
a merge. All selected ordinary blocks are entry exceptions.

For each of these choices follow $w$ at its own fixed
counts, extending it to new slacks. At each accepted scan
its conditional excess with these counts is zero. Every
allowed completion there projects to the original pattern
of $w$, with its original price increments. The small
endpoint charges hold for $w$ whenever using that calculation
off the entry exceptions, and after a merge in all blocks.
The large charges hold in all blocks that need them.
To see the induction explicitly, each negative test bounds
the endpoint distances of $w$ at the current fixed counts
by \eqref{phase:all} and the mixing argument in
Section~\ref{sec:mod-action}. Any imposed permanent equation
therefore admits $w$. A small bound in a continuing ordinary
block uses the resulting inner \emph{count} bounds on $w$,
without requiring its pattern to pass further tests.
The large bound includes the outer diameter term and the full
allowance for each new permanent group. Thus the next
distance comparisons hold, including the one used on promotion.
This argument needs no membership of $w$ in the later
reference products. It uses only the box and the actual
fixed counts for that comparison.

If the report used many positive tests, omit the at most
$s^{56000}$ entry exceptions. An ordinary positive screen
in a remaining block gives two points in its entry factor,
with summed excess at most $1/2+2/16$ by monotonicity of
the anchors. A small positive test at the fixed counts of
$w$ gives a pair of conditional summed excess at most
$4H_s$. Both completions project into the entry corrected
factor, so the sum of their entry excesses is at most
$4H_s+2/16$. For $m_0=1$ this suffices for the first
alternative. Otherwise it gives the second, with $H_b=H_s$.
A positive report in a promoted block uses this latter
case directly, including on an entry exception. In all
cases increments agree under projection, by the raw rule
at fixed patterns and by ordinary nesting for the single
screen. The map $\pi$ is injective. No nonzero phase packet
can vanish on deleting the new slacks, and the conformal
sums remain conformal. This proves both alternatives.
\end{proof}

\subsection{Recovering a contact after a low batch}\label{sec:late}
Write $Y,T,H$ for the entry data of the whole price choice.
Keep the constants of $F$ from this product throughout.
Write $\bar Y$ for the outer product just before installing
the real price, after any low batch. Read all its tuples in
entry coordinates by projection. A split leaves the product
unchanged. Use the old affine space $H$ for the following
test, including in the split case.

\begin{lemma}\label{lem:late}
One can decrease the scale of the upper endpoint to
$\widehat{\mathsf B}$ and find a tuple $z^0\in\bar Y$ such that
\begin{equation}\label{eq:z0}
 \begin{gathered}
  T(z^0)+e^0\in H,\qquad\|e^0\|_C\le5D,\\
  \delta_i:=F_i(z_i^0)+E_i^{\widehat{\mathsf B}}(z_i^0),
                  \qquad \sum_i\delta_i\le 100B .
 \end{gathered}
\end{equation}
On a covering choice $t'\mathsf B'=\widehat t\widehat{\mathsf B}$
for some $\widehat t\in[0,1]$. If the computational tests fail
the branch may be discarded.
\end{lemma}
\begin{proof}
Without a batch use \eqref{eq:ze} and keep the endpoint as
it is. For a low batch write $J=t'\mathsf B'$. Apply the packet
construction of Lemma~\ref{core:le:transfer} to transfer $x$ at
the true price $\Theta'$ from the pinned product to the entry
product. Change only blocks selected at entry or affected by pins. This gives $u$ with
$\Theta'$-excess at most $s^{55000}$ and $L_p(x)-T(u)\in DC$.
Compare $u$ with $z^e$ by Lemma~\ref{lem:compare}. Since
$L_p(x),T(z^e)+e^e\in H$ and $\nu'\in V^\perp$, the error on
the total label difference is bounded by
\[
 \bigl|\nu'(T(u)-T(z^e))\bigr|
 \le \|\nu'\|_*\bigl(\|T(u)-L_p(x)\|_C+\|e^e\|_C\bigr)
 \le 3Ds^{-80}.
\]
Using \eqref{eq:ze} and $0\le t'\le1$ now gives
\[
  \tfrac34 F(u)+E_Y^J(u)
       \le\tfrac54 F(z^e)+E_Y^J(z^e)+s^{55000}+3Ds^{-80},
       \qquad F(u)+E_Y^J(u)\le 2B .
\]
Here $E_Y^J=t'E_Y^{\mathsf B'}$ and both $F$ and $E_Y^J$
are nonnegative on the entry product.

Let $\mathcal I$ consist of all flags at the end of the
batch and all exceptions through this choice.
By the bounds up to the last modular restriction in
Sections~\ref{sec:account-bounds} and~\ref{sec:birth},
$|\mathcal I|\le F_0 B+s^{56000}$ and
$\|u-x\|_1\le P_*^{255}B$ in entry counts. Those bounds do
not require the new real installation. For $i\in\mathcal I$ let
$a_i$ be the last accepted modular anchor. Write
\[
   G_i(v,y_i)=E_i^A(y_i)+vE_i^{\mathsf B'}(y_i)
       \qquad (0\le v\le1)
\]
with both excesses normalized on the entry outer factor.
The block-$i$ reading of the batch price is a positive
multiple of $G_i(T',\cdot)$ up to a constant. Let $\mathcal I_0$ consist of the blocks flagged
at entry or designated for initial flagging. By the anchor
comparison in Section~\ref{sec:low}, $G_i(T',a_i)$ equals its
entry outer minimum for $i\in\mathcal I_0$. For
$i\in\mathcal I\setminus\mathcal I_0$ it is at most the entry
inner minimum $d_i(T')$ of Section~\ref{sec:trim}.
The sum of the former minima is at most $3\kappa^4 B$ by
evaluating at the joint contact, since $T'\le1$ and all block
excesses are nonnegative. For the latter terms use \eqref{eq:trim}.
Since $0\le t'\le T'$ and $2\rho|\mathcal I|<B$, this gives
\begin{equation}\label{eq:gaps}
 \sum_{i\in\mathcal I}(E_i^A(a_i)+E_i^J(a_i))
     \le 3\kappa^4 B+21B+2\rho|\mathcal I|\le 23B .
\end{equation}

\smallhead{A simultaneous exchange}
We construct $v\in\bar Y$ with $\|v-x\|_1\le P_*^{270}B$,
comparing entry prices to $u$. All entry selections and all
blocks affected by pins belong to $\mathcal I$ by persistence
of flags and exceptions. Off $\mathcal I$, the low batch keeps
$x_i$ in the inner factor by Lemma~\ref{lem:low}, so we can use
$v_i=x_i=u_i$ in projection. In each remaining block extend $u_i$
through the permanent equations added in this batch only.
Temporarily replace each $d_J+\sigma=C_0$
by $d_J+\sigma-e=C_0$. Take the positive parts
$\sigma=(C_0-d_J)_+$ and $e=(d_J-C_0)_+$.
For $x_i$ and $a_i$ all these new $e$ counts are zero.
The distance from the extension to $x_i$ is at most
$2^{r_0}$ times its entry distance, since the sum of the two
new count differences is at most the old distance at each
addition. This observation allows groups involving preceding
slacks. The temporary columns are unit columns and the
number of equations is unchanged.

Write $\widetilde u_i$ for the extension and $\widehat M_i$
for the final marks together with the temporary overflow positions.
Partition
from $\widetilde u_i$ toward $a_i$ and take exactly the packets
meeting $\widehat M_i$. The resulting $v_i$ has all temporary
overflows zero and the admitted pattern of $a_i$. Dropping the
temporary columns therefore gives a point of $\bar Y_i$.

By conformity, each packet taken accounts for at least one
unit of the distance on $\widehat M_i$. In entry counts put
$D_u=\|u-x\|_1$. Then
\[
 \sum_{i\in\mathcal I}\|(\widetilde u_i-a_i)_{\widehat M_i}\|_1
 \le 2^{r_0} D_u+
       \sum_{i\in\mathcal I}\|(x_i-a_i)_{\widehat M_i}\|_1
 \le 2^{r_0} D_u+R .
\]
For the last inequality use the witness length estimate of
Section~\ref{sec:birth} at the last modular scan. The small
bound applies to flags outside the pre-merge exceptions.
For every pre-merge exception the large bound applies to any
final outer anchor, including the anchor of an ordinary block.
In the augmented counts of $\bar Y$ we thus obtain
\[
 \|v-x\|_1\le 2^{r_0}D_u+G(2^{r_0}D_u+R)\le P_*^{270}B ,
\]
using $D_u\le P_*^{255}B$, $2^{r_0},G\le P_*$ and $R=P_*^{250}B$.
The temporary equations are used only in this existence proof.

In entry counts $u_i+a_i-v_i$ is feasible, with the pattern
of $u_i$. Indeed it is the complementary point of the
partition, projected to entry. The difference $a_i-v_i$
is raw there. Hence for either $Q=A$ or $Q=J$
\[
          Q_i(v_i)-Q_i(u_i)=Q_i(a_i)-Q_i(u_i+a_i-v_i)
                                  \le E_i^Q(a_i).
\]
\smallhead{The incoming price at the exchanged tuple}
If there was no earlier real installation, $\mathcal R=0$.
Otherwise let $y^{\rm old}$ be the first witness after the
installation of $\mathcal R$, and let $\operatorname{pr}$ delete
all counts added since that first child. The induction hypothesis
at that installation gives $\mathcal R(y^{\rm old})\le300B$
and $\|y^{\rm old}-\operatorname{pr}x\|_1\le R$. Both
$\operatorname{pr}v$ and $y^{\rm old}$ lie in the outer product
of that child by nesting. They agree off $\mathcal I$, since the
first witness could differ from $x$ only on flags or exceptions
that persist. Projection cannot increase count distance, so
\[
   \|\operatorname{pr}v-y^{\rm old}\|_1\le P_*^{270}B+R .
\]
Write $L_i^{\rm old}$ for the allowance at that installation.
By monotonicity and \eqref{eq:sumL} through the last modular scan,
the flags in $\mathcal I$ contribute at most $F_0B$ to their sum.
Each of the at most $s^{56000}$ remaining exceptions contributes
one. Applying \eqref{eq:payment} in the first child and summing
only over $\mathcal I$ gives
\[
 \begin{aligned}
 \mathcal R(v)
 &\le \mathcal R(y^{\rm old})+
       u_*^4\sum_{i\in\mathcal I} L_i^{\rm old}
       +\|\operatorname{pr}v-y^{\rm old}\|_1/Z_*\\
 &\le 300B+u_*^4(F_0B+s^{56000})+
                   (P_*^{270}B+R)/Z_*\\
 &\le u_*^6B\le U/2 .
 \end{aligned}
\]
Here $Z_*=P_*^{1000}$, $u_*\ge F_0^{2000}$ and $U=u_*^{16}B$.
The estimate uses only the earlier first witness and the
bounds through the last modular scan.

Finally $u$ and the projection of $v$ both belong to the entry
product. The piece rule and their distances to $x$ give
$\|T(v)-T(u)\|_C\le P_*^{270}B+D_u\le2P_*^{270}B$.
By \eqref{eq:cancel},
\[
 F(v)+E_Y^J(v)\le 2B+23B+\gamma U/2+
                    4\kappa|\mathcal J|P_*^{270}B^2/W<30B .
\]
Here $\mathcal R-\mathsf I_0$ is nonnegative and at most
$\mathcal R$.

\smallhead{Resetting the weight}
Test whether a mean on $\bar Y$ has an entry offset in $3DC$
and satisfies $F+\eta E_Y^{\mathsf B'}\le40B$ for a given
$\eta\in[0,1]$. The tuple $v$ passes this test at $\eta=t'$.
Indeed $e_v=L_p(x)-T(v)$ gives $T(v)+e_v\in H$ and
\[
 \|e_v\|_C\le\|L_p(x)-T(u)\|_C+\|T(u)-T(v)\|_C
       \le D+2P_*^{270}B<3D .
\]
Use the list $1,1/2,\ldots,2^{-k},0$, with $2^{-k}$ chosen by
the box cutoff of Section~\ref{sec:trim} for $E_Y^{\mathsf B'}$
on projected tuples. If the test fails at zero, discard the choice.
If it passes at one, set $\eta_0=1$. Otherwise double the largest passing
positive value to obtain $\eta_0$, taking $\eta_0=2^{-k}$ if
only zero passes. The test is monotone by nonnegativity, so
$\eta_0\ge t'$ on a covering choice. A mean at the same offset
bound with $F+\eta_0 E_Y^{\mathsf B'}\le81B$ exists, since
doubling at most doubles the price and the bottom positive
weight adds at most one to the price at zero.
Put $\widehat{\mathsf B}=\eta_0\mathsf B'$ and apply the one-sided
rounding of Section~\ref{sec:pair} on $\bar Y$ to the price
$F+E_Y^{\widehat{\mathsf B}}$. Projection sends each piece to an entry label in $C$,
so the offset changes by at most $s^2C$. This proves \eqref{eq:z0}
with $\widehat t=t'/\eta_0$ on the covering choice.
\end{proof}

\subsubsection{A temporary overflow in the first exchange}
Take an entry fiber $y_1+y_2+y_3=4$ with bounds $[0,4]$.
A permanent equation $y_1+\sigma=1$ has been installed and
the first count fixed at zero in the reference. Take
\[
             a=(0,4,0),\qquad u=(2,0,2),\qquad x=(1,1,2).
\]
The solution-side point $x$ admits the equation but $u$ does
not. In the temporary equation $y_1+\sigma-e=1$ their
$(\sigma,e)$ counts, in the order $a,u,x$, are $(1,0)$,
$(0,1)$ and $(0,0)$. Partition the change from $u$ to $a$
into $(-1,1,0,0,-1)$, $(-1,1,0,1,0)$ and two copies of
$(0,1,-1,0,0)$. The first two packets reach $v=(0,2,2)$
in original counts. They eliminate the overflow and reach
the required marked count. The complement $u+a-v=(2,2,0)$
is an entry point. For any linear price $A$ this gives
$A(v)-A(u)=A(a)-A(2,2,0)$. In particular, if $a$ minimizes
the entry price the exchange has no positive price change.
Here the price comparison uses the minimum on the entry fiber,
as in Lemma~\ref{lem:late}. In the second exchange,
Lemma~\ref{lem:upper-exchange} instead takes a minimizer on
the new auxiliary factor.

\subsection{Choosing anchors with one unknown coefficient}\label{sec:anchor}
Work in the outer and inner products $\bar Y,\bar Y^-$ just
before the real restriction. Use $F,\widehat{\mathsf B},z^0$
of Section~\ref{sec:late}, projected into entry coordinates
for all price evaluations. At a still ordinary block compute
\[
   d_i(v)=\min_{\bar Y_i^-}\big(F_i+v E_i^{\widehat{\mathsf B}}\big)
                           \qquad (0\le v\le1).
\]
The upper excess retains its normalization at the group entry.
Use the test of Section~\ref{sec:trim} with these functions
and the bound $300B$ in place of $10B$. If zero fails
discard the branch. On a covering choice the test passes
at $\widehat t$. Indeed, off the exceptions take the
combined marked piece from $z_i^0$ toward $x_i$.
Its price increment reverses at $x_i$ and its label
projects to a short entry letter. The comparison in
Lemma~\ref{lem:trim} applies with $z_i^0$ and the present
upper price. By \eqref{eq:z0}, subtracting $\rho=s^{-60}$
before summation leaves at most $300B$ in the test.
There are at most $q_*=s^{56000}$ exceptions.

Choose the upper weight by the same doubling rule, denoting
it here by $v_0$. Replace the upper price by
$\mathsf B_{\rm new}=v_0\widehat{\mathsf B}$. The coefficient
$t_{\rm new}=\widehat t/v_0$ lies in $[0,1]$ on the covered
choice. Put $b_i=E_i^{\mathsf B_{\rm new}}$ and
$g_i=\min_{\bar Y_i^-}(F_i+b_i)$ for ordinary blocks. Outside
the $q_*$ largest values,
\begin{equation}\label{eq:gaps-real}
                       \sum_i(g_i-2\rho)_+\le601B .
\end{equation}
Leaving an upper price equal to zero throughout needs no
division. In every formula for an actual price or a slope
bound only the product of the unknown coefficient and the
upper price occurs.

To decide which blocks to flag, use the original $\delta_i$
from \eqref{eq:z0} even if the upper price was decreased.
Flag an ordinary block if
$\delta_i>1/1000$ or $g_i>1/32$. Use the anchor $z=z_i^0$
in every flagged block and an inner minimizer of $F_i+b_i$
in a continuing ordinary block. These choices give
\[
    F_i(z)+b_i(z)\le L_b\quad\text{if flagged},\qquad
    F_i(z)+b_i(z)\le 1/32\quad\text{otherwise},
\]
where $L_b$ includes the current update of
Section~\ref{sec:rules}. Make the merge when prescribed there.

Track all flagged blocks. Also start tracking any still
ordinary block where $\delta_i>s^{-45}$ or $g_i>s^{-45}$.
This leaves its pattern rules unchanged. Once tracked,
a block stays tracked. A further, bounded set can start
tracking at the end of this step by Section~\ref{sec:hist-test}.
Use a prefix budget of $s^{60}B$ tracked blocks, and discard
if it fails. The bounds in Section~\ref{sec:account-bounds}
justify it. Thus in an untracked real step the outer
contact and the chosen inner anchor both have readings at
most $s^{-45}$ on $F_i+b_i$. This distinction will let us
use a common scalar subdivision on the tracked blocks even
when the number of input blocks is much larger than
$s^{60}B$.

\subsection{A real restriction and its reduced costs}\label{sec:real-action}
Use the known record $F$ and integral tuple $z^0$ of
Section~\ref{sec:late}. The outer and inner sets in
the tests here are those immediately before the real
restriction. All price constants are retained from the entry
to the group. Pass to the alphabet given by the
eight modular tests of Section~\ref{sec:comparison}
when a narrow row is present (keep the alphabet unchanged
otherwise), and add
the real upper test there on $F$ for each continuing ordinary
block, as in Section~\ref{sec:real}. All preparations use
the incoming counts before installing any new equations.

\smallhead{Preparation of tracked and untracked blocks}
With the fixed counts restored, take $a=F_i$ and $b=b_i$
from Section~\ref{sec:anchor}. At a tracked block make the
small preparation with $H_s=100L_b$ and, when used, the
large preparation with $H_+=100(L_b+E_*)$. The respective
distance allowances are $\mathcal D_s,\mathcal D_+$.
In both preparations $a(z)+b(z)\le H_s/8$.
The common parameter in Theorem~\ref{load:uniform}
is $t_{\rm new}$. Take the common refinement of
Lemma~\ref{load:groups} across both preparations in every
tracked block. Branch once on an interval of this refinement.
Use its same left endpoint $\ell$ in the removal calculations
and write $Q_s,Q_+$ for the resulting $Q_\ell$ sets.
The number of choices is at most $f(d,r)s^{O(1)}$
by the tracking budget and the distance bounds below.
No block outside the list contributes an interval.

On a covering choice the true price $\Theta'$ satisfies
\eqref{load:relative} on both free kernels by
Section~\ref{sec:comparison}. At the actual fixed counts
use Lemma~\ref{lem:pinchange} with $\eta=0$ and $h=s^{-50}$
for a pre-merge small calculation, $h=s^{55000}$ otherwise.
Before merging only apply the small conclusion off the
exceptions. All charge formulas below precede the
enlargements of Section~\ref{sec:pinchange}.

In an untracked block make only the small preparation
with $H_s=100$,
$a=F_i$ and upper function zero. Apply the load theorem
at the exact price $p=a$. In particular the stated
endpoint bounds hold for every inner point whose $F_i$
value is at most one. Its old pattern gives the required
load displacement and at that pattern all completions
belong to the outer factor, where $F_i$ is nonnegative.
Section~\ref{sec:bands} shows how to apply this conclusion
to $x_i$ outside the exceptions, even if $F_i(x_i)>1$.
The treatment of exceptions in untracked blocks uses
Section~\ref{sec:hist-test}.

\smallhead{Marking by reduced costs}
Let $I_s$ be the positions removed by the small calculation.
Mark them with charge $101\widehat T_s$. On the original small
free set compute, at the anchor load, real optimal supporting
load multipliers for the following charged primitives, written with
their known nonnegative constants on that fiber,
\[
             F_i,\qquad c_A E_i^A,\qquad
                         \kappa E_i^{J_b}\quad (b\in\mathcal J).
\]
Here $E_i$ denotes the corresponding excess on the incoming
outer block at group entry. Use any linear
extension to the free positions from the free kernel. A
different extension changes the price by a constant at a
given load. Mark for each price all positions where the
absolute reduced cost exceeds $1/G$, using its preferred
endpoints. On $Q_s$ each endpoint distance is
at most $G(1+H_s)$ by Lemma~\ref{tr:prox}, since the integer
excess on the anchor fiber is at most the indicated nonnegative
price, bounded by $a$ there. After taking $I_s$ first, the
remaining positions in each group have small charge at most
$100G(1+H_s)$ by Theorem~\ref{load:uniform}. Put
\[
          c_s=101\widehat T_s+100(8d+4)G(1+H_s).
\]
This covers all small marks so far, both at the anchor and
the applicable changed load. It also bounds their joint
distance on $Q_s$.

When the large calculation is needed, we bound the distances
on these marks by interpolation. Set $\lambda=H_s/(2H_+)$.
For a point $y\in Q_+$ restore
the extra fixed counts at $z$. Then
\[
                       z+\lambda(y-z)\in Q_s .
\]
Indeed the full anchor equations hold, the price is below
$H_s$ by convexity, and the distance radii are proportional
to the respective allowances. On the remaining large free
positions outside $I_+$ the distance on the small marks is
thus at most $c_s/\lambda$ on $Q_+$. Apply the large comparison
with this bound, increased to $G$ if necessary, to get charge
at most $200(c_s+G)H_+/H_s$ on these positions. Earlier
$V_+$ and $I_+$ are handled as in Section~\ref{sec:rules}.
In the case of unchanged large rank include its removal
marks also in the small calculation. The rank case and all
new equations are applied together after computing the charges.

It remains to bound the price increments on the new raw
kernel. Take the first price's reduced costs
$r_j$ on the old free columns and zero on any new columns.
The old projection of a raw change is a kernel change
annihilating the old marked positions. Thus the reduced costs
read the exact increment of $F_i$ there. The same holds for
the other primitives with their respective rows.
On an algebraic packet the absolute readings are at
most one, including when the physical box forbids the packet.
The assertions about earlier raw packet readings persist
under the projections, so $|\Delta\mathcal R|\le80d$ on
these packets. Removing $c_A$ or $\kappa$ costs at most $s^3$.
The criterion in Section~\ref{sec:comparison} when needed gives
\eqref{core:eq:raw} on every new raw packet, with room to
spare. This argument works also with the unit equations
introduced in the next section.

\subsection{Band inequalities and carrying an ordinary pattern}\label{sec:bands}
The large-rank equations in Section~\ref{sec:rules} protect
the distance calculation. We now add different equations
whose role is to bound the price of later changes.

We introduce a marked overflow variable for each band.
Apply the construction separately to every charged
primitive of Section~\ref{sec:real-action}, with its own
reduced costs $r_j$. Among still raw old positions with $|r_j|>1/Z_*$ use bands
\[
    b_l=u_*^l/Z_*,\qquad b_l\le|r_j|<u_* b_l,\qquad l\ge0 ,
\]
omitting empty bands. There are at most $p_*$, since
$|r_j|\le1/G$. For such a band $J_l$ take the preferred
endpoints of the given primitive and impose
\begin{equation}\label{eq:overflow}
     d_{J_l}+\sigma_l-e_l=C_l,\qquad
                       C_l=\lceil 10^6 L_b/b_l\rceil ,
\end{equation}
as in \eqref{core:eq:permanent}. The variable $e_l$ is marked
at zero in the reference. The slack $\sigma_l$ starts raw.

In the small preparation Lemma~\ref{tr:prox} bounds $d_{J_l}$
by $G+H_s/b_l$ on $Q_s$. It avoids $I_s$, so
Theorem~\ref{load:uniform} gives
\[
        d_{J_l}(x)\le 100(G+H_s/b_l)\le C_l
\]
in a tracked block whenever the small calculation is applicable.
In an untracked block the bound holds first on the inner
points with $F_i$ at most one. The same inequality holds at $z$.
On a merged block add the $Gs^5$ allowance of
Lemma~\ref{lem:pinchange} to the bound $100(G+H_s/b_l)$
before comparison with $C_l$. This fits because
$L_b\ge Z_*E_*$ and $Gb_l\le1$. In particular \eqref{eq:band} holds on all
reference completions with these marked zeros.
The bounds used in the theorem lie between $G$ and $s^2H_s$
since $1/b_l\le Z_*$. This remains true with $H_+$ in the
large calculation.

Consider an exceptional tracked block before the merge. On
$J_l$ outside the old $V_+$ and $I_+$, the same reduced costs
give a bound $G+H_+/b_l$ on $Q_+$, by embedding that hull in
the original small anchor fiber. We use the original small
load multiplier. The larger price cutoff is the only change
in the proximity inequality. The large comparison gives
$100(G+H_+/b_l)+2Gs^6$ there at $x$.
The extra term is absorbed by the $E_*$ term below. On $J_l$ inside $V_+\cup I_+$
use the endpoint distances at $z$ plus the actual differences
from $z$. The distance at $z$ on the entire band is at most
$G+H_s/b_l$. Because $Gb_l\le1$ and $H_s=100L_b$, the terms
proportional to $L_b$ are covered by $C_l$. Using
$e_l(x)=(d_{J_l}(x)-C_l)_+$ and disjointness within a single primitive,
\begin{equation}\label{eq:extra}
      \sum_l e_l(x)\le
          10^6 p_{\rm all} Z_* E_*+(8d+4)(\mathcal D_++3C_+) .
\end{equation}
Charge this amount once to the full large distance. There is
no analogous increase on the small side. The construction
admits the actual counts without requiring an algorithmic
choice of which blocks are exceptional.

In an untracked ordinary block, $L_b=1$. Fix one of the
groups whose charge was proved for inner points of $F_i$
at most one, including a band endpoint group. Call the charge $C$, rounding upward
where needed. All these charges are less than $s^2$ by the
bounds of Section~\ref{sec:account-bounds} and $Z_*\le s$.
In a block off the exceptions partition from $z$ toward
$x_i$ before adding the new equations. Apply the combined
old marked piece and at most $2C+1$ further packets.
The point $v$ has the inner pattern of $x_i$. The
change reverses at $x_i$ in the auxiliary factor. By
Lemma~\ref{lem:compare} and $F_i(z)+b_i(z)\le s^{-45}$,
\[
   \tfrac34 F_i(v)\le\tfrac54 s^{-45}
                  +s^{-50}+(2C+2)s^{-80}<1 .
\]
If at least $2C+1$ raw packets hit the requested group,
take exactly that many of them after the combined piece.
The points just before and after these packets both meet
the charge, and differ by at least $2C+1$ on the group
by conformity. This is impossible. Therefore all raw
packets hitting the group can be taken, proving the charge
at $x_i$. In an untracked exceptional block always use the
canonical overflow. Its distance is charged by
Section~\ref{sec:hist-distance}.

\smallhead{The inner representative}
In a continuing ordinary block off the exceptions, $x_i$ and
$z$ satisfy all endpoint bounds used for the inner pool and
all new equations with $e_l=0$. Work in these augmented
equations. From $z$ towards $x_i$ take exactly the packets
meeting an old or new mark. The resulting point $q$ has the
full new pattern of $x_i$ and
$\|q-z\|_1\le2GD_*<K/8$. Its old projection lies in the
old inner factor. The change reverses at $x_i$ in that factor
since the projection of the complementary point has the
old pattern of $z$. Label increments agree by the common
raw rule on the complementary change.
Thus $\Theta'_i(q)-\Theta'_i(z)\le1/1000$, and
\[
        \tfrac34 F_i(q)
            \le \tfrac54(F_i(z)+b_i(z))+1/1000+s^{-80}<1/8 .
\]
Old prices are evaluated on projections throughout.
The short pair $q,z$ has historical increment at most $s^{10}$,
since every earlier real price was born in an ordinary block
with $L_b=1$ and \eqref{eq:payment} applies.
When a narrow row is used all eight new phases are below $\epsilon$ by
Section~\ref{sec:comparison}, and in all cases the new real increment is
below one. Lemmas~\ref{core:le:nesting} and~\ref{lem:real-nest}
therefore put $x_i$ itself in the new inner factor. At every
other ordinary block the anchor is still admitted. Its new
marks satisfy the same endpoint charges by the anchor
calculations. In a flagged block the chosen outer pattern
is fixed, including the new marks, and no old upper test
is needed. Thus all reference factors are nonempty and
nested as required.

\section{Ordinary blocks and the next witness}\label{search:IX}

\subsection{Prices in the untracked blocks}\label{sec:hist-data}
We explain the test after an untracked real restriction.
It will give a large distance bound in all blocks that have
yet to enter the common scalar subdivision. Work just before
the offset choice of this real restriction, on its resulting
outer factors. These are determined without the offset.
Use the new alphabet for prices at this test. Pullback of
increments of old prices uses only linear maps.

For the test we retain a price record for each restriction.
Index all restrictions up to this point by $j=1,\ldots,m_1$,
including every modular restriction. In the block under
consideration let $Y_j^-\subseteq Y_j$ be the inner and
outer factors immediately before restriction $j$, and
$Y_{m_1+1}$ the present outer factor. For this section all
earlier evaluations are by projection to the indicated
counts. Write
\[
                  P_j(t)=A_j+tB_j,\qquad 0\le t\le1 .
\]
For a real step $A_j=F_{j,i}$ and $B_j$ is the final
rescaled upper excess for that block. Retain both constants
from group entry. For a modular step $A_j$ is the actual
scan price minus its minimum on $Y_j$, and $B_j=0$.
Use $t_j$ for the true parameter, zero at modular steps.
Write $\theta_j$ for the true active price, including the
micro certificate for a scan. Both summands of $P_j$ are
nonnegative and there is a known $z_j^0\in Y_j$ with
$P_j(1)(z_j^0)\le s^{-45}$, by the untracked decision
at a real step or by using an outer minimizer at a scan.
At real steps use the relative comparison of
Lemma~\ref{lem:compare}. At modular steps it holds as well
with zero relative error and label error at most $s^{-4900}$.
Use $s^{-80}$ as a common bound on the latter error per
piece. In this section a \emph{good} block is one outside
the proof exceptions, so $x_i\in Y_{m_1+1}$ and throughout
its history the true excesses in $Y_j$ are at most $s^{-50}$.

\smallhead{Choosing the rounded scalars}
Write $\beta_j$ for the cost coefficient of $B_j$. For a
zero upper term always use $l_j=0$. Each record with
$\beta_j>0$ starts
pending, with $l_j=0$. At a history test use the updated
direction of Section~\ref{sec:direction} in the new label
space, denoted here by $\lambda_*$. Write $\lambda_j$ for
the slope at the birth of record $j$, pulled back to this
space. On the present factor we have
\[
 B_j\equiv\beta_j C_{\lambda_*}+r_jT,\qquad
 r_j=\beta_j(\lambda_j-\lambda_*),\qquad R_j^*=\|r_j\|_* .
\]
These rows and norms are known before the offset choice and
are common to all untracked blocks. For the current record
with $\beta_j>0$ the two slopes agree. For earlier records
Lemma~\ref{lem:alignment} gives $t_jR_j^*\le s^{3000}$ in
the coverage proof. Pullback to the new alphabet cannot
increase the dual norm since $\pi C'\subseteq C$.

At each history test branch first on the subset of pending
records to fix now. The empty subset is allowed. A record
can be fixed only if $R_j^*>0$ and the interval
\[
           [s^{-35}/R_j^*,\,s^{3000}/R_j^*]\cap[0,1]
\]
is nonempty. For each record in the subset, split this
interval by successive doublings from its lower endpoint,
clipping the last piece at the upper endpoint. Subdivide
each piece $[b,b']$ with $b<b'\le 2b$ into $s^{3036}$
equal parts. Keep all grid endpoints, including the single
point of a degenerate interval. Branch on one such value
for $l_j$ and keep it fixed thereafter. All other pending
records retain zero and remain pending. The choices apply
simultaneously to all untracked blocks. This rule uses
neither $t_j$ nor the date of any later test.

\smallhead{Compatibility with a carried solution}
Fix the true parameters of the carried solution, using for
each $t_j$ its value after the final rescaling at its birth.
Call the scalar choices \emph{compatible} if each fixed
record with $\beta_j>0$ satisfies
\[
              0\le t_j-l_j\le s^{-3036}t_j
\]
and at every history test so far, with the choices and norms
at that test, every record with $\beta_j>0$ then present
satisfied
\[
              0\le l_j\le t_j,\qquad
              (t_j-l_j)R_j^*\le s^{-35}.
\]
We show that any compatible history admits a compatible
extension through the current test. In the proof choose
exactly the pending records with $t_jR_j^*>s^{-35}$.
For each such record, $t_j$ belongs to the displayed interval
by the product bound and $t_j\le1$. Round down to the largest
grid point at most $t_j$. On a piece $[b,b']$ the error is
at most $bs^{-3036}\le t_js^{-3036}$, and it is zero at a
singleton. For any fixed record, including one fixed earlier,
the current product bound now gives
\[
          (t_j-l_j)R_j^*\le s^{-3036}t_jR_j^*
                            \le s^{-36}<s^{-35}.
\]
The records left pending meet the tolerance with $l_j=0$.
This proves the extension even when the norms change between
tests. A record may remain pending until the search ends.

In Sections~\ref{sec:hist-point}--\ref{sec:hist-distance}
all assertions about $x$ use compatible scalar choices.
The search runs the tests on every enumerated choice.
Put $Q_j=A_j+l_j B_j$, $Q=\sum Q_j$ and $S=\sum P_j(t_j)$
in this block. For compatible choices, with $C_0=C_{\lambda_*}$ and
$V_0=\sum_j\beta_j$,
there is an unknown $v_*\in[0,V_0]$ such that
\begin{equation}\label{eq:hist-align}
        |\Delta(S-Q-v_* C_0)|\le s^{-30}
           \qquad\text{on every present piece}.
\end{equation}
Indeed take $v_*=\sum_j(t_j-l_j)\beta_j$. The remaining
rows sum to dual norm at most $m_*s^{-35}\le s^{-30}$.
Only the nominal sum $S$ occurs here. The small relative
errors in the active prices will be used at separate, short
comparisons.

\subsection{Finding a common comparison point}\label{sec:hist-point}
Suppress the block subscript in $x_i$. We first prove a
lower bound at $x$ in a good block. In $Y_j$ let $g$ be
any feasible change from $x$ with $\|g\|_1\le s^3$.
Move from $z_j^0$ toward $x$, taking the combined marked
piece and enough further packets to allow $g$. At most
$\|g\|_1$ further packets suffice, since each can be chosen
to reduce an interval violation and $x+g$ lies in the box.
Write $w$ for the result. Then $w,w+g$ have the patterns
of $x,x+g$ and the same price increments on the difference
since $w-x$ is raw. The first change $w-z_j^0$ reverses
at $x$, so
\[
 \tfrac34 P_j(t_j)(w)
       \le\tfrac54 s^{-45}+s^{-50}+(1+s^3)s^{-80}\le s^{-44}.
\]
Use nonnegativity at $w+g$ of each part of $P_j(t_j)$.
In particular
\begin{equation}\label{eq:old-short}
     \Delta Q_j(g),\quad \Delta(P_j(t_j)-Q_j)(g),\quad
                 \Delta P_j(t_j)(g)\ \ge -s^{-40}.
\end{equation}
These estimates allow changes of the old pattern. Each
present piece at $x$ projects to a change of the required
size at every older step. In the notation of
Section~\ref{sec:hist-data} it follows that on such pieces
\[
        \Delta Q\ge-s^{-16},\qquad \Delta S\ge\Delta Q-s^{-16}.
\]

\begin{lemma}\label{lem:hist-point}
In a polynomial number of block optimization calls one can
choose $z\in Y_{m_1+1}$ without $x$ or the true parameters.
For compatible scalar choices in a good block, each piece
$g$ from $x$ toward this $z$
has $\Delta P_j(t_j)(g)\le s^{-11}$ for every record.
\end{lemma}
\begin{proof}
For $0\le v\le V_0$ take a minimizer $z_v$ of $Q+vC_0$
on $Y_{m_1+1}$. Accept $v$ if
\[
 Q(w)-Q(z_v)\ge-s^{-13}\qquad
 (w\in Y_{m_1+1},\ \|w-z_v\|_1\le K).
\]
Zero always passes. In a good block every $v\le v_*$ passes.
Indeed each piece $g$ from $x$ toward $z_v$ has
$\Delta(Q+v C_0)(g)\le0$ by reversal at $z_v$.
For $v_*>0$ interpolate between $Q$ and $Q+v_*C_0$
and apply \eqref{eq:hist-align}. The increment is at least
$\Delta Q(g)-s^{-16}-s^{-30}$, so
$\Delta Q(g)\le s^{-15}$, also when $v_*=0$.

To evaluate a tested move $w-z_v$, take at most $K+1$
pieces from $x$ toward $z_v$ by the preceding enabling
argument, now with the present marked set. Reach a point
$y$ at which that move is permitted. Then
$Q(y)-Q(x)\le(K+1)s^{-15}$. The point $y+w-z_v$ is at
distance at most $(K+1)K+K$ from $x$. Partition this last
difference into present pieces. Its total $Q$-increment
is at least $-((K+1)K+K)s^{-16}$. Subtraction proves
the test since the increments from $y$ and $z_v$ agree.

Use $V_0$ if it passes. Otherwise try $V_0 2^{-a}$ with
$V_0 2^{-a}\max_g|\Delta C_0(g)|\le s^{-40}$ using a box
and label bound. This exponent has size polynomial in
the bit lengths. If the trial fails, use zero. If it passes,
bisect integer exponents, keeping a passing smaller value
and failing larger value until their ratio is two.
Take the passing value. Only the two endpoint reports matter.

For the positive value $v$ so chosen in a good block
we have $v_*/v\le2$. On a piece $g$ from $x$ toward
$z_v$ the piece bound and the test on its reverse give
$-s^{-16}\le\Delta Q(g)\le s^{-13}$. Thus
\[
 \Delta S(g)\le (1-v_*/v)\Delta Q(g)
        +(v_*/v)\Delta(Q+v C_0)(g)+s^{-30}\le s^{-12}.
\]
If zero is chosen, either $V_0=0$ or $v_*<V_0 2^{-a}$.
Optimality at zero gives the same estimate using the small
trial and \eqref{eq:hist-align}. Apply \eqref{eq:old-short}
to all other records to get the stated upper bound for each
one. Use $z=z_v$.
\end{proof}

\subsection{Finding the few blocks that need another bound}
\label{sec:hist-test}
Compute the point $z$ of Lemma~\ref{lem:hist-point} in
every still untracked block $i$. For each record $j$ form
the interval
\[
 J_{ij}=\{v\in[0,1]: P_j(v)(y)-P_j(v)(z)\ge-s^{-8}
                \text{ for all }y\in Y_j,\ \|y-z\|_1\le K\}.
\]
Use projected counts of $z$ and the original price on the
reference of the test. In particular the older equations
do not require the slacks added later.

Suppose first that the block is good. For a tested move
$g=y-z$ at that earlier stage, take the
combined present piece from $x_i$ toward $z$ and at most
$K$ further packets to permit the move in projection.
The interval argument works on the old coordinates since
the projected movement is conformal. At the resulting
point $w$, projected to $Y_j$, the old pattern is that of
$z$, so $w+g\in Y_j$ with the required increment.
The change $w+g-x_i$ has length at most $(K+1)K+K<s^3$.
By \eqref{eq:old-short} its total $P_j(t_j)$-increment
is at least $-s^{-40}$. By Lemma~\ref{lem:hist-point}
the part before $g$ has increment at most $(K+1)s^{-11}$.
It follows that $t_j\in J_{ij}$. The lower bound was
applied at $x_i$, where the earlier short comparison
is available even if $F_j(z)$ is large.

To compute the intervals, fix $v$ and use the distance
optimization oracle of
Section~\ref{upper:sec:oracle} in the old reference to
minimize the price in the test. Its cost coefficient is
nonnegative. A violation returns a separating linear
inequality in $v$. Every endpoint is zero, one, or a ratio
of two increments with the tolerance added to one of them.
The relevant heights are polynomial in the encodings of
the counts, labels and prices. Linear optimization by
separation thus computes the endpoints or detects emptiness
in polynomial time. The same oracle implements the short
test of Lemma~\ref{lem:hist-point}.

We use the intervals to decide which blocks to track.
For each $j$ designate all empty intervals, rejecting
if more than $q_*$ are empty. Also designate up to $q_*$
largest left and $q_*$ smallest right endpoints of nonempty
intervals, breaking ties consistently. The union has size
at most $3m_*q_*$. Start tracking these blocks after this
restriction. This changes none of their reference patterns.
In any block missed by the test, $t_j\in J_{ij}$ for every
$j$. Otherwise more than $q_*$ intervals would exclude
the true parameter, whereas all good blocks contain it.
There is no branch on the identity of an exceptional block.

\subsubsection{An interval calculation with one exception}
Consider one record with unknown $t_j=2/5$. Suppose the
short tests give the following five intervals in block
order, and use an exception budget of one for this example.
\[
          [0,1/2],\quad [1/4,1],\quad [1/3,2/3],
                      \quad [3/5,1],\quad [0,3/4].
\]
The fourth interval excludes $t_j$. Its left endpoint
is the largest. The smallest right endpoint belongs to
the first block. Both blocks are designated, including
one with a passing test at $t_j$. No block that escapes
designation can exclude $t_j$ on either side. If two
blocks tied for the largest left endpoint strictly
above $t_j$, the exception budget would already have
been violated.

The short tests have an exact meaning even when the
coefficient of the upper price is very large. For a
single move with increments $a,b$ at the two prices,
the inequality is $a+vb\ge-s^{-8}$. A positive $b$
only gives a lower bound and a negative $b$ only gives
an upper bound. A zero $b$ either imposes no constraint
or makes the interval empty. The algorithm uses
minimization to separate this intersection
without listing all moves.\par

\subsection{Endpoint distances throughout an older factor}
\label{sec:hist-run}
Fix any block still untracked during its present real calculation.
In all previous restrictions it remained ordinary and untracked.
Let $M_j$ be the marks just before restriction $j$.
On $Y_j$ form an affine nonnegative quantity $D_j(y)$ by
adding the following endpoint distances.
\begin{itemize}
\item Include the new marks on old positions at this
restriction, with the endpoints used in their count bounds.
\item At a real restriction also include the distance
$d_{J_l}$ for every new band of every charged primitive.
Count overlaps with their indicated multiplicities.
\end{itemize}
A new marked overflow has no coordinate yet on $Y_j$.
Its distance will be recovered from the second item.

\begin{lemma}\label{lem:run}
In the whole old outer factor,
\[
                         D_j(y)\le s^3(1+A_j(y)).
\]
\end{lemma}
\begin{proof}
Choose an inner minimizer $b$ of $A_j$ on $Y_j^-$.
For any $y\in Y_j^-$ within $1/1024$ of that minimum
we first have $D_j(y)\le s$. At a real step this follows
from $F_{j,i}(y)\le1$ and the exact small calculation of
Section~\ref{sec:real-action}. There are at most
$p_{\rm all}$ bands and each bound is at most
$1+10^6Z_*$ since $L_b=1$.
At a modular step use \eqref{phase:all} at the pattern
of $y$. Its conditional excess is at most $1/1024$
since all completions at this pattern are inner.
The small distance allowance includes both inner patterns.
For an unchanged-rank large removal the additional fixed
counts of any inner point are covered by the permanent
groups and the old marked diameter. The large distance
allowance covers these as well, and the conditional excess
can only decrease on fixing those extra counts.
Thus the large removal marks in this case cost at most
$5S_*$. A rank loss in the large calculation adds a
permanent group without marking its positions.
The bounds of Section~\ref{sec:account-bounds} now give
the claim $D_j(y)\le s$ in both cases.

For arbitrary $y\in Y_j$ partition from $b$ toward $y$,
combining all packets meeting $M_j$. That piece has
length at most $K$, hence changes $D_j$ by at most
$(1+p_{\rm all})K$. The other packets have nonnegative
$A_j$-increments, since each preserves the inner pattern
when used at $b$. Their sum is at most $A_j(y)$, since
using the combined piece alone gives a point of $Y_j$.
Set aside as singletons the increments larger than
$1/1024$. Greedily group the rest into consecutive runs
of sum at most $1/1024$. There are at most
$1+2048 A_j(y)$ runs, since adjacent runs together exceed
the bound. Each run can be used separately at $b$, so
its change of $D_j$ has magnitude at most $2s$.
Each of at most $1024A_j(y)$ singletons costs at most
$(1+p_{\rm all})G$. Adding these inequalities proves
the lemma.
\end{proof}

\subsection{The large distance after an untracked real step}
\label{sec:hist-distance}
Every assignment of $x$ through the new band equations uses
the canonical slacks and overflows. The earlier permanent
equations admit $x$ by induction. The following calculation
will bound the distance on all marks before the new offset
is chosen.

\smallhead{A block missed by the interval test}
Take $z$ from Lemma~\ref{lem:hist-point} and partition from
$z$ toward $x_i$ in the present augmented box. Group packets
hitting any mark by the first restriction $j$ at which some
position they hit was marked. A packet in such a group
avoids $M_j$. Project to the box before $j$. For each
group discard at most $s^5$ packets to respect the pins of
record $j$ upon reversal at $x_i$. Let $g$ denote the
projected sum of the $n_j$ remaining packets of that group.
The old marks are not changed, and reversal in the
appropriate auxiliary factor gives
\[
                        \theta_j[g]\le s^{55000}.
\]
Here $[g]$ denotes the linear increment on the old free
kernel. In particular this argument needs no assertion
that $x_i$ belonged to the old reference.

From $z_j^0$ toward the projected $z$ take the combined
marked piece and at most $Gn_j$ further packets to enable
$g$. The final point $z+g$ in this test lies in the box
by conformity, and $g$ preserves the old pattern.
Each enabling piece can be reversed separately at $z$
with the same price increment. Since $t_j\in J_{ij}$,
the resulting $w\in Y_j$ satisfies
\[
             P_j(t_j)(w)\le s^{-45}+(1+Gn_j)s^{-8}.
\]
Also $w+g\in Y_j$. Apply the true comparison to these
two points with label error at most $n_js^{-80}$, since
each projected packet is raw at that stage. This gives
\[
       \tfrac34 P_j(t_j)(w+g)
        \le\tfrac54P_j(t_j)(w)+s^{55000}+n_js^{-80}.
\]

Every retained packet costs at least one unit of motion
on the coordinates counted by $D_j$. For a mark on an
old position this is immediate. For a new overflow
$e_l$ the reference starts at zero. If the packet changes
it, it increases it and the terminal slack at $x_i$ is
zero. Thus the packet has nonpositive slack increment
and increases $d_{J_l}$ by at least its overflow increment.
In particular it moves a position of that band in the
projection. Conformity in the full box prevents cancellation
of these position movements, including when evaluated at
$w$. The sum of the two endpoint distances at a position
bounds its actual motion. Consequently Lemma~\ref{lem:run}
gives
\[
 n_j\le D_j(w)+D_j(w+g)
      \le s^3\big(2+P_j(t_j)(w)+P_j(t_j)(w+g)\big).
\]
The coefficient of $n_j$ on substitution is less than
$1/2$, since $G\le P_*$ and $s=P_*^{10^6}$. Hence
$n_j\le s^{55005}$. The total marked distance to any
present outer point is at most
\[
                  m_*G(s^{55005}+s^5)+2D_*<s^{56000}.
\]

\smallhead{A block just designated}
Use the chosen inner anchor extended through the new
equations. In the partition from that anchor toward $x_i$,
at most $\mathcal D_+$ packets touch an incoming mark.
For packets avoiding these marks and hitting the new ones,
omit at most $s^5$ for the current pins and use their sum
as $g$. The preceding estimate works with $w$ the inner
anchor, since $P_j(t_j)(w)\le s^{-45}$ there for the
present step. No interval test is needed for this use.
The resulting full marked distance to any present outer
point is at most
\[
                  G\mathcal D_++s^{56000}.
\]
Such a block is now tracked. This extra factor $G$ can
therefore occur only once per block.

Combining the two cases gives the following update.
For a missed block increase $\mathcal D_+$ by $s^{56000}$,
keeping all old charges for $V_+$. At designation use
$(1+G)\mathcal D_++s^{56000}$ instead. No large removal
is made on this untracked real step. In particular a
change on a new marked overflow is included in the full
distance just proved. These rules bound the old virtual
positions as well as all marks, and apply whether or not
the block was exceptional.

\subsection{Bounding the two calculations on every prefix}\label{sec:account-bounds}
We now verify the budgets assumed in the local rules.
These are upper bounds on numbers computed by the search,
regardless of whether the trial carries any solution. Their
interpretation as actual distances is needed only on a branch
chosen for coverage.

We first count the rows and bound the effect of rank losses.
Before the merge the large calculation starts with rank at
most $r$. A new band row adds at most one rank, with its own
raw slack column. A permanent equation for $I_+$ adds none
to this calculation, since it involves only the removed
positions and its slack, all put in $V_+$ immediately.
That event loses at least one old rank. There are therefore
at most $r+80dp_{\rm all}$ such equations, and the total number
of rows in each block stays below $r_0$. These observations
apply to each prefix. The small calculation also has nested
free sets after accounting for the new slacks. For the large
one we use nesting only until the merge.

Consider the update of a distance allowance in either calculation.
When its own removal loses $k>0$ ranks, the old allowance
$\mathcal D$ and all terms at most $10^4\widehat T$ from that
removal can be covered by starting with $\mathcal D+S_*+1$
and multiplying by
\[
        (10^6 C_{r_0}P_0)^k\,\nu(V_B)/\nu(V_U).
\]
Indeed $P_0^k\nu(V_B)/\nu(V_U)\ge1$ and the ceiling in
\eqref{load:scales} costs at most one. For $k=0$ use just
an additive $10^4S_*$. Extra deletions are covered by inserting
the factors of Lemma~\ref{tr:ratio}. Future rows have unit
slacks, as required by Corollary~\ref{tr:chain}. In a large
rank removal one may insert the new axis and remove it at
once after the old deletion. The projected remaining columns
have zero entries in that row. These observations show that
in either calculation the product of its own rank factors
on any uninterrupted interval is at most
\[
       (10^6 C_{r_0}P_0)^{r_0} P_0^{r_0}N^r\le P_*^2 .
\]
The same estimate applies to modular and real steps in any
order. Terms added at intervening times may all be charged
at the beginning since the factors are at least one.

\smallhead{Small calculation before merging}
At a real step the additive reduced cost part of $2c_s$
is at most $200(8d+4)G(1+100L_b)$. A modular step before promotion
adds at most twice $8JU_0+16JL_0$ with $m_0\le L_b$.
The rank-preserving large removal adds at most $202 S_*$
in either case. Including the additive terms for one's own
rank calculation, $P_*^{15}L_b$ per step suffices, by
$J,G\le P_*$ and $S_*\le P_*^6$. For an ordinary pattern
$\mathcal D_s$ is twice the inner allowance, updated by
these very bounds. With $m_*\le P_*^2$ the running allowance
is below $P_*^{30}$ until flagging, so the outer allowance
of Section~\ref{core:sec:nested} suffices. Starting again
with $2D_*$ at first flagging gives, before a merge,
\[
           \mathcal D_s,\ c_s\le P_*^{130}L_b .
\]
These estimates include tentative negative calculations.

\smallhead{Large calculation before merging}
The transferred small charges are at most
$200(c_s+G)(L_b+E_*)/L_b$ in a real step and $\lceil4c_s H_+/H_s\rceil$ in
a modular one, with the respective tolerances.
For the modular term use
\[
       L_b H_+/H_s\le L_b+64s^{1000}s^{79000}
                          \le L_b+64E_* .
\]
Include $2Gs^6$ per group for pins in the large calculation.
The $C_+$ charges consist of the original removal term and
this additive pin term. To cover the multiplicities in
\eqref{eq:extra}, multiply the large calculation on
a tracked real step, including the full removal charge,
by $100(d+1)$ after the ordinary rank factor.
There are at most $80d$ such steps. In an untracked real
step use Section~\ref{sec:hist-distance} instead of the
removal and transfer. It adds $s^{56000}$, and on at most
one designation multiplies the previous allowance by $1+G$.
Including twice the
endpoint charges and the allowance $2D_*$ for an ordinary
output, the other additive terms are at most
\[
                      P_*^{140}(L_b+Z_* E_*)
\]
per step. The rank product, $[100(d+1)]^{80d}(1+G)\le P_*^3$ and $m_*\le P_*^2$
give
\begin{equation}\label{eq:large-bound}
                  \mathcal D_+\le P_*^{170}(L_b+Z_* E_*).
\end{equation}
In particular the term proportional to $Z_*$ is multiplied
by $E_*$ alone. Using $Z_*L_b$ in its place at every
step would not give the next estimate.

\smallhead{After the merge}
At the merge $L_b\ge Z_*E_*$. The old large distance in
\eqref{eq:large-bound} is at most $2P_*^{170} L_b$ with
the updated $L_b$. Even a promoted calculation has
$m_0\le L_b$, so the earlier bound $P_*^{15}L_b$
on additive terms remains valid, including all the $2Gs^6$
pin enlargements by $L_b\ge Z_*E_*$. Start a fresh chain with
the old large distance and the full small free set.
Over the remaining steps we obtain, including after the
last step,
\[
                           \mathcal D_s\le P_*^{200}L_b .
\]
The same upper bound covers the pre-merge small calculation.
The price preparations in Section~\ref{sec:real-action}
therefore satisfy $\mathcal D\le sH$. The maximum $T'$
for the transfer of small marks to the large preparation
there is at most $2(P_*^{130}+G)(L_b+E_*)$, hence below
$s^2H_+$. The bounds for the other uses of the comparison
follow directly from \eqref{load:scales} and $Z_*\le s$.
The rank arithmetic above uses the charge formulas themselves,
so the checks justify their use inductively from the initial
allowances. For clarity, initialize the large
allowance at $2D_*$ and retain that term and all $3C_+$
charges until merging. This ensures the diameter and
permanent-group coverage used in Lemma~\ref{lem:run}.

\smallhead{Totals across blocks}
Flagging by $\delta_i>1/1000$ occurs at most $10^5 B$ times
per real step. Equation~\eqref{eq:gaps-real} and the
flagging threshold $1/32$ give at most $10^5B+s^{56000}$
additional flags. A modular step flags at most $s^{58000}$
blocks including the forced initial flags and the cases
specified by its tests. There are at most $m_*s^{58000}$ promotions. By
\eqref{eq:z0}, the total of all $\delta_i$ over real steps
is at most $8000d B$. Counting ceilings once per then flagged
block at each real step, and using $E_*=s^{80000}$, gives
\begin{equation}\label{eq:sumL}
   \sum_{\text{flagged }i} L_i
   \le (1+80d)\big(80d(2\cdot10^5 B+s^{56000})+m_*s^{58000}\big)
        +8000dB+m_*s^{58000}Z_*E_*
   \le F_0 B .
\end{equation}
Only flagged blocks have $L_i>1$.
On a branch carrying $x$ include also the at most $s^{56000}$
ordinary exceptions, using one for each of them.
The total number of tracked blocks is at most the
flag count plus
\[
           80d\big(2000s^{45}B+s^{56000}+3m_*s^{56000}\big)
\]
by \eqref{eq:z0}, \eqref{eq:gaps-real} and the designation
test. This proves the prefix bound $s^{60} B$.
An overflow at an earlier computational test is also an
allowed discard. The coverage inequalities preceding
that test show that it cannot happen along the
corresponding carried branch.

\subsection{Constructing a witness and paying for earlier prices}\label{sec:birth}
We prove the induction of Section~\ref{geo:sec:region}.
Keep $x$ itself at every ordinary block outside the exceptions.
At the other blocks select the factor and use the new anchor
$z_i$. All equations admit $x$ with its chosen slacks by the
preceding calculations. In the new augmented box partition
from $z_i$ towards $x_i$ and take all packets avoiding the
new full marked set. From these also omit up to $s^5$
packets in total so that the reverse at $x$ respects the pins
of the incoming auxiliary product. A violation in an old
coordinate can be repaired by deleting a packet curing at
least one unit there, since projection preserves conformity.
Use this prescription also at intermediate modular steps.
The resulting $y'_i$ has the anchor
pattern. Its distance to $x_i$ is at most $G$ times the
distance on the marks plus $G$ per further omission. This construction keeps old selections
because flags and the set of exceptions persist.

To bound the witness length, use the small bound $P_*^{200} L_i$
for all nonexceptional and all merged blocks needing a change.
In any pre-merge exception
use \eqref{eq:large-bound} with $L_i<Z_*E_*$.
Including one per selection the total is at most
\[
 (1+GP_*^{200})(F_0 B+s^{56000})
       +2G s^{56000}P_*^{170}Z_* E_* + Gs^5 < R/4 .
\]
This proves the required distance at every accepted restriction.
The offset construction of Section~\ref{core:sec:coverage}
supplies a child preserving the affine target and the
actual solution. It also proves the nesting of corrected
products used in \eqref{eq:theta}. The choice of child does
not affect the local rules.

\smallhead{At the birth of a real price}
We prove $F(y')\le300B$ and an extra bound for the upper price. Use entry prices and labels,
projecting all assignments from the immediate pre-installation
outer product $\bar Y$. Use a comparison point $y^*$ in
$\bar Y$. For this paragraph partition at that product,
which may follow a batch. In every flagged block and in every nonexceptional ordinary
block use the projection of $y'_i$. In a remaining
ordinary exception, start from $z_i^0$ in the pre-installation augmented
box and take all packets towards $x_i$ avoiding the pre-installation
marks. Again omit packets for the pins as needed. Use the resulting point in $y^*$.

The movement from $z^0$ to $y^*$ reverses at $x$ in the
incoming pinned product. In every flagged block
$z_i=z_i^0$ and only raw packets were used, so reversal
preserves the incoming actual pattern. The same argument
applies at the separately treated ordinary exceptions in the
pre-installation box. At an ordinary nonexceptional block $x_i$ is an
unselected point of the old product and reversal goes to
$z_i^0$ there. In each case the increments agree by the
label identities. Thus
\[
             \Theta'(y^*)-\Theta'(z^0)\le s^{55000}.
\]
In each ordinary exception both $y_i^*$ and the projection
of $y'_i$ are within $s^{81000}$ counts of $x_i$ by the
pre-merge distance bound, also allowing any old outer
pattern for $z_i^0$. Hence the distance between $y^*$ and
the group entry witness in entry counts is at most $2R$.
Their label difference lies in $2RC$. By the old witness
offset and \eqref{eq:z0}, $T(y^*)-T(z^0)$ is within $8DC$
of $V$. This last estimate is on the sum over blocks.

Use $J=t_{\rm new}\mathsf B_{\rm new}$.
Apply \eqref{eq:localrel} with $y_i^*,z_i^0$ and sum.
Use the common row $\nu\in V^\perp$ on the total difference
before taking its absolute value. We obtain
\[
      \tfrac34 F(y^*)+E_Y^{J}(y^*)\le
      \tfrac54 F(z^0)+E_Y^{J}(z^0)+s^{55000}+8Ds^{-80}\le 130B .
\]
A sum of absolute errors in label norm over the individual
blocks could be much larger.

We now transfer this estimate to the new witness by replacing
the exceptional ordinary factors. In one such factor let
$g=y_i^*-y'_i$ in pre-installation counts.
From the final anchor $z_i$ towards $y'_i$ in the new box
take the combined marked piece and enough further packets
to enable $g$ after projection to the pre-installation box. Each extra
packet reduces an interval violation, and none increases one
since $y'_i+g=y_i^*$ in projection. At most $\|g\|_1$ suffice.
The resulting projected point $v$ belongs to the pre-installation
factor, and $v+g$ has the permitted pattern of $y_i^*$.
Because $v-y'_i$ is raw in projection, the price difference
between $v,v+g$ is that between $y'_i,y_i^*$. Therefore
\[
      F_i(y'_i)-F_i(y_i^*)\le F_i(v)
             \le 1/32+u_*^4+(K+G\|g\|_1)/Z_* .
\]
We used \eqref{eq:payment} between the new anchor and the
new point above $v$, which has the final pattern of $y'_i$.
The right side summed over at most $s^{56000}$ exceptions is
less than $B$. This proves the claimed first-witness bound.

\smallhead{Earlier prices at a transfer}
Fix any earlier real step. Its first witness projects to its
entry with price at most $300B$. At any later stage take the
current witness or a transfer from $x$ to the current outer
product by the packet construction of
Lemma~\ref{core:le:transfer}, with changes only on selected
blocks and those affected by the pins. Its count distance to $x$
is at most
\[
           G\big(2D_*\,(|\{\text{selected blocks}\}|+s^5)+R+s^5\big)
                       \le P_*^{255} B
\]
by \eqref{eq:sumL}, the exceptional count and $F_0\le P_*$.
The witness itself meets the same bound. Project to the
first child of the earlier real step. Only currently selected
or pinned blocks can differ from that first witness. In these blocks
the sum of the allowances at that earlier step is at most
$F_0B+2s^{56000}$, using monotonicity and charging one for an
ordinary exception. Equation~\eqref{eq:payment} thus bounds
the earlier price now by
\[
           300B+u_*^4(F_0 B+2s^{56000})
                    +(P_*^{255}B+R)/Z_*\le u_*^6 B .
\]
In particular this gives the desired
$\mathcal R\le U/2$ for the current record. The displacement in labels is bounded
by $D$ by the transfer lemma. An affine split leaves these
bounds unchanged. This proves the induction and in particular
the existence of the contacts used at the next step.

\subsection{Controlling the upper price on the corrected product}
\label{sec:upper-exchange}
We prove the two bounds in \eqref{eq:theta} with right side
$u_*^8B$. Work immediately after a real installation and use
$F,\mathsf I,t,\mathsf B,\Theta$ for the \emph{new} data.
At this point the auxiliary product has the new patterns and
the earlier pins. It contains $x$. It suffices to prove the
bounds here, since subsequent restrictions containing $x$
preserve excess bounds.

\begin{lemma}\label{lem:upper-exchange}
For either $J=t\mathsf B$ or $J=\mathsf I+t\mathsf B$ there
is a tuple $v$ of the new auxiliary product for which
\[
 E_{\rm aux}^J(v)\le 10^8 B,\qquad
       \|x-v\|_1\le P_*^{270}B .
\]
The difference is zero off the selected blocks. In each
selected block it preserves the entire new pattern.
\end{lemma}
\begin{proof}
Let $\bar Y$ be the product just before the real installation.
Section~\ref{sec:birth} gave a point $y^*\in\bar Y$ whose
distance from $x$ in those counts is at most $2R$. Its
projection to the group entry product $Y$ satisfies
\[
            F(y^*)+tE_Y^{\mathsf B}(y^*)\le10^8 B .
\]
In particular $E_{\bar Y}^J(y^*)\le10^8B$, by nonnegativity
and $\mathsf I\le F$ there. This uses a comparison point before
the new marks were fixed. No upper-price estimate on the
first child witness is needed.

Take $v_i=x_i=y_i^*$ off the selected blocks, where the new
auxiliary factor projects into $\bar Y_i$. In a selected
block let $a_i$ minimize $J$ in the new auxiliary factor.
Extend $y_i^*$ through the newly added equations. For an
equality $d_I+\sigma=C_0$ use a temporary nonnegative
overflow $e$ with $d_I+\sigma-e=C_0$. For all these and the
actual new overflow equations use the canonical nonnegative
parts for the extension. All temporary counts are zero at
$x_i,a_i$. In the extended box the distance of $y^*$ from
$x$ is at most $2^{r_0}\cdot 2R$, by the Lipschitz bound for
the two nonnegative parts at each equation.

Partition from the extension toward $a_i$ and take all
packets hitting the new full marked set or any temporary
overflow. The marked values at $a_i$ are those of $x_i$.
Use further packets to respect the pins, taking one curing a
violated unit until the box tests hold. An interval tightened
by a pin is violated by at most the tightening. Thus at most
$s^5$ extra packets are needed in total. The result $v$ lies
in the new auxiliary product upon dropping temporary columns.
Its distance to $x$ is at most
\[
            2^{r_0+1}R+G(2^{r_0+1}R+s^5)\le P_*^{270}B .
\]
For the complementary point $y_i^*+a_i-v_i$, project to the
pre-installation counts. It belongs to $\bar Y_i$, since it
satisfies that box and has the pattern of $y_i^*$. The
difference $a_i-v_i$ is raw already on this projection.
Consequently its $J$-increment is the same in the two
products. We obtain
\[
 J_i(v_i)-J_i(a_i)=J_i(y_i^*)-J_i(y_i^*+a_i-v_i)
                         \le E_{\bar Y_i}^J(y_i^*) .
\]
This also explains the use of the pre-installation excess
in unselected blocks. Summation proves the lemma.
\end{proof}

\smallhead{Payment on actual patterns}
For a primitive reading charged in the bands at any earlier
installation, including the current one, the projection of
$x-v$ is raw at its first child, in the affected blocks.
A new marked pattern fixes every earlier marked count, and
the differences on all those counts are zero. In that earlier
box both projected assignments satisfy each band bound with
right side increased by the actual marked overflow $e_l(x)$.
Thus \eqref{eq:band} and the light coefficients bound the
absolute reading of a charged primitive on $x-v$ by
\[
  10^8p_*u_*\sum_{i\ {\rm selected}} L_i
       + 2u_*\sum_{i,l} e_{il}(x)
       + P_*^{270}B/Z_* \ \le\ u_*^5 B .
\]
In the first term use the earlier allowances. They are bounded
by the present ones plus one per ordinary exception. The middle
term only involves pre-merge exceptions at that installation.
In a tracked block use \eqref{eq:extra} and
\eqref{eq:large-bound} with $L_b<Z_*E_*$. In an untracked
block each such overflow is marked at zero, so their sum
in that block is bounded by its large distance after
Section~\ref{sec:hist-distance}, again within
\eqref{eq:large-bound}. The resulting sum over at most
$s^{56000}$ exceptions is below $B$, since
$2s^{56000}P_*^{170}Z_*E_*\ll B$. The same estimate for
any retained part $\mathsf I$ follows from its formula as a
sum of scaled, charged readings. All prices on this raw
difference have the same increments after projection to their
respective birth coordinates.

By the linear expansion in Section~\ref{sec:comparison}, the
absolute increment of $\Theta-J$ on $x-v$ is therefore at most
$u_*^7B$. Indeed the coefficients on the charged primitives
have total absolute sum bounded by a parameter constant below
$u_*$, and the label error costs at most $s^{-80}P_*^{270}B$
by the packet partition. Hence
\[
 E_{\rm aux}^J(x)\le E_{\rm aux}^J(v)
           +\Theta(x)-\Theta(v)+u_*^7B
       \le 10^8B+s^{55000}+u_*^7B\le u_*^8 B .
\]
This closes the induction on the auxiliary excesses.

\section{The search algorithm and its running time}\label{search:X}

\subsection{The search and its termination}\label{finish:algorithm}
Solve a threshold query after the box reduction in
Section~\ref{bits:box} and use the initialization of
Section~\ref{core:sec:model}. An elementary restriction is
a modular one or a real installation. A group includes
one price choice and any low batch or split it prescribes.
It ends with a real installation unless it is an aligned
choice from \eqref{eq:aligned}. Check the prefix budgets
throughout, including in provisional scans.

\begin{enumerate}
\item Discard an inconsistent affine target, a target
missing the label lattice or an empty $S_0$. If $h=0$,
run the special search below and end this branch. For thin
$S_0$ use only the corresponding direct choice.
Otherwise include the other direct choice whenever its
known tests pass, and continue to make the mixed lists.
\item Compute the grid centers and preliminary low data
of Section~\ref{sec:robust}. Run the ray searches, using
the prescribed family of fixed-price tests at each
queried price. At a high report used in recovery, search
every coset of $\Gamma$ in $\Lambda$. Stop on any verified
solution meeting the threshold.
\item Keep the minimum aligned report of each weak kind,
if present. Make the generic and weak lists of
Section~\ref{price:trial}, using the actual weak reports.
Group each of the lists by Sections~\ref{price:groups}
and~\ref{sec:endpoints}. For each representative or
direct choice prepare the paired prices at entry.
\item For a split try each value of its enlarged equation.
For an aligned low choice use the unmodified test. For a weak
low installation use the test prescribed for the chosen
representative, including its initial designations. If the
zero-weight or norm test prevented that prescription, discard
this choice. For either low choice follow the accepted scans
of its batch.
Follow the offset cover at each elementary restriction.
An empty family gives no child. In an aligned choice
recurse immediately after the batch or split.
\item In every other choice recover the integral contact
of Section~\ref{sec:late}, using entry coordinates even
when a split has been taken. Apply the real rules,
including one branch on the common interval for the
tracked blocks. The weak installation leaves the alphabet
as it stands. If any blocks remain untracked, use the
subset and grid choices of Section~\ref{sec:hist-data}
and apply the history test to all these blocks with the
same choices. Use each offset continuation and recurse,
retaining the status and value of each scalar and the
new record of Section~\ref{sec:record}.
\end{enumerate}

Report failure for the threshold if the search exhausts
all children. The zero-parameter tests, preliminary lists
and provisional scans are computations on the references
alone. No query to an unknown solution is needed.

When the label dimension is zero, $\Lambda=\{0\}$ and a nonempty $H$ is the singleton
zero. Minimize $c$ on $Y$ and run the signed objective table
of Section~\ref{rec:search} about the minimizing tuple.
If a solution is carried, transfer this tuple to $Y^p$
at cost $c$ by Lemma~\ref{core:le:transfer}. This gives
a minimizer in $Y^p$ at count distance at most $D$. Its
label must be zero, so it satisfies the linking equations.
It costs at most $cx$, and $D<s^{15}R$ places it in the
searched ball. This argument needs no phase test or slope.
If rank zero is reached inside an accepted low batch the
rank change ends that batch. One can also use the same
table as soon as the updated witness is available.

\begin{prop}\label{prop:coverage}
Suppose a search prefix at group entry carries a solution $x$
of cost at most the threshold. Assume that throughout the prefix
the witnesses are those constructed in Section~\ref{sec:birth},
starting with $x$ at the root, with the persistent flags and
exceptions of Section~\ref{sec:rules}, the corresponding distance
bounds, the price certificates of Section~\ref{sec:record} and
compatible scalar choices as in Section~\ref{sec:hist-data}.
Subject to the stated prefix budgets, the search either recovers
a solution meeting the threshold or extends this prefix by a
complete group carrying the same $x$ with all these properties.
\end{prop}
\begin{proof}
Fix $x$ for the entire extension. When equations are added, we
extend $x$ by the prescribed slack and overflow counts, keeping its
original coordinates unchanged. The reference witness can change.
At the root it equals $x$, the selected set is empty, the prices
are zero and the empty history is compatible. At each later group
entry, every selected ordinary block is an exception by the
construction in Section~\ref{sec:birth}. The first witness after
each earlier real installation has price at most $300B$ under
the record installed there. These bounds and
Section~\ref{sec:upper-exchange} give the transfer and auxiliary
hypotheses.

In the direct cases Section~\ref{sec:direct} suffices. Otherwise the
supply and recovery arguments, including the transfer of
a high report in Lemma~\ref{lem:robust}, give the ray
alternatives when recovery does not already suffice.
The selection and grouping lemmas then give the required
representative and its certificate. Use the value of the
carried label in a split. For a weak low installation the
norm bound of Section~\ref{sec:endpoints} and the passing
test at $t'$ in Lemma~\ref{lem:trim} ensure the prescription
exists, since the sum test is nondecreasing. Lemma~\ref{lem:low}
applies to the chosen batch by the price comparisons in
Sections~\ref{sec:selection} and~\ref{sec:trim}. For an aligned
choice the old price assertions persist by nesting, and
there is no history test or new positive upper term.

For the remaining groups, the relative comparison holds
on the whole entry product by Lemma~\ref{lem:compare}.
Section~\ref{sec:late} supplies the required new contact.
After the final rescaling, if there are tracked blocks,
choose a common interval of Lemma~\ref{load:groups} containing
the true parameter. Section~\ref{sec:real-action} then gives
the new patterns and the tracked bounds. The real restriction determines the
new alphabet and outer factors before any history test.
If there are still untracked blocks, the extension argument
of Section~\ref{sec:hist-data} gives one common choice of
a subset of pending records and grid values preserving compatibility.
All previously fixed scalars keep their values. Thus
\eqref{eq:hist-align} holds for the present test and
Sections~\ref{sec:hist-point}--\ref{sec:hist-distance}
give the required untracked bounds. If there is no test,
a new record with positive upper cost coefficient remains pending.
For the new witness use the small distance bound outside the
exceptions and in every merged block, and the large bound for
each pre-merge exception. Section~\ref{sec:birth} then gives the
witness and offset for this $x$ and bounds the first witness's
price. Section~\ref{sec:upper-exchange} proves the remaining
bounds of \eqref{eq:theta} on the new auxiliary product.
Inside the preceding low batch, Section~\ref{sec:birth} uses
only the witness length and the old record. No assertion about
a future installation enters that use.
\end{proof}

\smallhead{Bounds on search prefixes}
At a generic or direct step every surviving letter
satisfies $|pv|\le8s^{-207}$ on a preceding dual-unit row.
Take an old letter with reading one and $b=\lfloor\sqrt s\rfloor$.
Translate the physical sums of up to $s-b$ surviving letters
by zero through $b$ copies of that letter. A collision
would give a relation of length at most $2s$ in the old
alphabet. The two shorter words differ in reading by at
most $16s^{-206}$, so the translates are disjoint. By
Lemma~\ref{rec:delete} the number of short sums drops by
a factor of at least $s^{1/4}$. This gives at most $12d$
such choices.

Image codimensions sum to at most $8d$ and kernel
dimensions to at most $12d$ by Lemma~\ref{core:le:ranktotal}.
To count splits, track the rank of the equations introduced
by splits alone. It starts at zero, increases by one at each
split and drops by at most the image codimension at a pullback.
The final rank is at most $4d$, so there are at most
$4d+8d=12d$ splits on any prefix. Each accepted low batch
either uses a map with nonzero kernel or proper image, or
decreases the number of short sums by a factor at least
$s^{1/8}$. Hence there are at most $20d+24d$ such batches.
This gives fewer than $80d$ groups in total, including
the aligned choices. Each accepted modular step has
ratio at most $2/3$, giving at most
$\lceil\log_{3/2}(s^{3d})\rceil$ such steps, also allowing
a partial last batch. These estimates justify the depth
and row budgets. Together with Proposition~\ref{prop:coverage}
they prove correctness of the terminating threshold search.

\subsubsection{Following one weak low report through a group}
\label{sec:trace}
We detail the order of the implications in
Proposition~\ref{prop:coverage} when the chosen batch has
a low report and a new price is installed. This case uses
two different exchanges. The following notation distinguishes
the sets at which their minima are taken.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}l X X@{}}
\toprule
Time & Computable outer product & Auxiliary product containing $x$\\
\midrule
Entry & $Y$ with labels $T$ & $X$ after the chosen ray pins\\
After the low batch & $\bar Y$ with its own anchor
   & $\bar X$ with the updated corrections\\
After the real restriction & $Y'$ with the new marks
   & $X'$ with the actual marked counts on selected blocks\\
\bottomrule
\end{tabularx}
\end{center}
In this subsection $X$ denotes a pinned product, without
a residue constraint. The projections go up each column.
Label increments agree under pullback within a column by
\eqref{core:eq:nesting} and Section~\ref{core:sec:coverage}.
The two columns can have disjoint sets of marked patterns.

Before committing the batch, fix a carried $x$ and the rays used for it.
Section~\ref{sec:selection} gives an active price $P$.
The representatives determine known $A,\mathsf B',F$ and
a comparison with $\Theta'=r'(a_0P+\gamma\Theta_o)$.
The upper contribution is $J=t'\mathsf B'$. The value of $t'$
is existential. In contrast, the choice $T'$ of
Section~\ref{sec:trim} was available even in the preliminary
list. The prescribed batch runs at a scaled $A+T'\mathsf B'$.
Its nearby true price is a multiple of $P$. The local
argument for a low answer uses this true price, while
$\Theta'$ pays for the real installation. Both excess
bounds at $x$ are valid on $X$ and persist on $\bar X$.

\smallhead{First exchange on the reference products}
Transfer $x$ from $X$ to $Y$ at $\Theta'$, obtaining $u$.
There is no requirement that $u$ extend to $\bar Y$.
The earlier record and the comparison on $Y$ give
$F(u)+E_Y^J(u)\le2B$. For the first exchange of
Section~\ref{sec:late}, take the last modular anchor $a$
in each affected block. The exchanged point $v$ belongs
to $\bar Y$ and the complementary point $u+a-v$ belongs
to $Y$ in entry counts. Consequently, for $Q=A,J$,
\[
          Q_i(v_i)-Q_i(u_i)
           =Q_i(a_i)-Q_i(u_i+a_i-v_i)
           \le E_{Y_i}^Q(a_i).
\]
The trimmed gaps bound the sum. Equation~\eqref{eq:cancel}
and the preceding record give $F(v)+E_Y^J(v)\le30B$.
This proves existence for the contact calculation
on $\bar Y$. Neither $u$ nor $v$ has to be found.
The two weight reductions in Sections~\ref{sec:late}
and~\ref{sec:anchor} preserve $J$ by increasing its
unknown multiplier within $[0,1]$.

\smallhead{Second exchange at the actual pattern}
Use the resulting contact for the real restriction.
The distance calculations supply the new witness, the
offset and a comparison point $y^*\in\bar Y$.
Section~\ref{sec:birth} bounds the first witness's
$F$-reading and bounds $F(y^*)+E_Y^J(y^*)$.
The second exchange uses $y^*$ and, in each selected
block, a minimizer $a'$ on $X'$ at $Q=J$ or
$Q=\mathsf I_{\rm new}+J$. It produces $v'\in X'$,
with $y^*+a'-v'$ projecting into $\bar Y$. This time
the inequality is
\[
          Q_i(v'_i)-Q_i(a'_i)\le E_{\bar Y_i}^Q(y_i^*).
\]
It uses equality of the raw increments on the two
patterns. The remaining difference $x-v'$ is raw
at the actual marked counts. Section~\ref{sec:upper-exchange}
uses the linear expansion there to bound the increment
of $\Theta'-Q$. This gives both auxiliary upper bounds
for the next group. In particular no comparison of
$F_i$ on arbitrary pairs of corrected patterns has
entered the proof.

The other cases are simpler. An aligned low report requires only
the modular continuation.
For a split the product stays unchanged until the real
restriction, if any, so the integral contact at entry works.
In a direct choice one takes $\Theta'=\gamma\Theta_o$,
preserves $A+t'\mathsf B'=\gamma t_o\mathsf B_o$ and
omits the residual pairs. The second exchange still
applies. At dimension zero the original signed-cost table
terminates the search as explained above.

\subsection{Uniform bounds on bit lengths}\label{geo:sec:heights}
Use Sections~\ref{core:sec:add}, \ref{core:sec:cover} and \ref{core:sec:packing} for the encoding of the letter space, affine lattice
equations and changes of coordinates. We spell out what is needed from
these bounds because repeated polynomial dependence on the preceding
node length would change the exponent of $L$.

\smallhead{Total capacity on a search prefix}
Recall $m=\sum_i t_i$ and $H_2$ from Section~\ref{bits:box}.
After shortening and translation, the sum $\mathcal U_{\rm orig}$
of the original upper bounds is at most $2mH_2$. We first bound
each constant $C_0$ in \eqref{core:eq:permanent} by
\[
                  C_{\rm bd}=1+10^6F_0 BZ_* .
\]
For a band, \eqref{eq:overflow} gives this bound since
$b_l\ge 1/Z_*$ and $L_b\le F_0B$ by \eqref{eq:sumL} and the
unit allowance of ordinary blocks. A permanent row with
constant $C_+$ is added only before the merge. Then
$L_b<Z_*E_*$, so \eqref{eq:large-bound} gives
$\mathcal D_+\le 2P_*^{170}Z_*E_*$. By \eqref{load:scales}
and the rank factor bound of Section~\ref{sec:account-bounds},
$\widehat T\le 1+P_*^2(\mathcal D_++S_*)$ in this calculation.
Consequently
\[
 C_+\le101\bigl(1+P_*^2(2P_*^{170}Z_*E_*+S_*)\bigr)+2Gs^6
      \le B ,
\]
using $S_*\le P_*^6$ and Section~\ref{sec:scales}.
These estimates use only the numerical prefix budgets, checked
also in provisional scans before retaining an update.

Let $\mathcal U_{i,k}$ be the sum of the declared upper bounds
in block $i$ after $k$ insertions. The new slack has upper bound
at most $C_{\rm bd}$. The optional overflow has upper bound
at most $\mathcal U_{i,k}$, even when the row involves earlier
slacks. Thus
\[
 \mathcal U_{i,k+1}\le 2\mathcal U_{i,k}+C_{\rm bd},\qquad
 \mathcal U_{i,k}\le 2^k\mathcal U_{i,0}+(2^k-1)C_{\rm bd}.
\]
There are at most $r_0$ insertions in each block. Summing over
the $n$ blocks and using $n\le m$ gives the total augmented capacity
\[
 \mathcal U_{\rm aug}
   \le 2^{r_0}\mathcal U_{\rm orig}+(2^{r_0}-1)nC_{\rm bd}
   \le 2^{r_0}m(2H_2+C_{\rm bd}).
\]
Since $\log(2+H_2)=O_{d,r}(1+\log N)$, this yields
\[
 \log(2+\mathcal U_{\rm aug})
   \le f(d,r)\bigl(1+\log(2+m)+\log s\bigr).
\]
In particular, the factor $n$ in the additive term contributes
only logarithmically to the bit lengths.

\smallhead{Bit lengths within a group}
The presentation by short relations, normal forms and choice of axes
can be rebuilt from the alphabet in $s^{O(d)}$ operations up to
parameter and polynomial bit factors. Take a common denominator for
the letters in each label space. A reference label is a sum of at
most $\mathcal U_{\rm aug}$ letters from the anchor, by the piece
decomposition. For a corrected label use the reference bases on
the selected blocks and add the raw changes from their corrected
bases and the offset. This uses at most $2\mathcal U_{\rm aug}$
letters before the offset. The offset has the same common
denominator and bounded coordinates. The capacity estimate thus
bounds the additional bits for summing letters, for the count
bounds and for the diameter in Proposition~\ref{geo:ray}.
Costs are integral after a single clearing of input denominators.
In particular no historical price enters the height bound for a
vertex of the unrestricted mean graph.

Compose affine changes using homogeneous matrices. Their entries are
read on letter axes and bounded translations. The logarithm of a
common denominator of a product is bounded by the sum for the factors,
and the same bound for numerators incurs just a logarithmic dimension
term per factor. The price offsets on short representatives add exact
readings using the original rows. Recompute the rounded cost row from
those rows as in Sections~\ref{upper:sec:local} and~\ref{sec:real}. None of this iterates a local optimization
bit bound through the $O(d\log s)$ elementary steps.

For the geometric programs, it suffices to use the epigraph of the attainable
label--cost means. A finite minimum on it has nonnegative cost
coefficient. Every upper constraint on a mean price has nonnegative
cost coefficient as well. Replacing the epigraph height by the
actual minimum cost at its label therefore preserves feasibility of
those constraints. One can separate the dual with the single-price
oracle of Section~\ref{upper:sec:oracle}, checking the vertical ray
separately. For a bounded representation one may add an explicit
upper bound above all tuple costs. The width tests only optimize
label rows. No negative-cost-coefficient query on a factor with upper
tests is required.

\smallhead{Data passed between groups}
Let $H_f=f(d,r)s^{O(1)}(1+\ell_c+\log(2+m))$ bound the fresh lengths just
described, including one full path of elementary coordinate products.
Here $m$ denotes the number of original positions as in
Section~\ref{bits:box}. The absolute constant in $O(1)$ in
this display matters. In fact one may take as a common denominator for
letter coordinates the integer $[\Lambda:\Z^h]\le s^{3d}$,
whose \emph{bit length} is $O_d(1+\log s)$. Their magnitudes
are bounded by two. Recompute each raw map from the
fundamental vectors. The capacity estimate above and the box
shortening in Section~\ref{bits:box} give the stated bound
on fresh data. A product of at most $m_*$ coordinate changes
still fits in $H_f$. Temporary
tie rows in recovery can have much larger bit lengths
polynomial in the entire node size. None is retained in
the global geometry.
Use a height bound $H_j^*$ at the start of a group for the stored
target, historical prices and the existence of the rational true
records on a covering path. The following operations increase that
bound by at most a dimension factor times $H_j^*+H_f$.
\begin{itemize}
\item Linear programs in label and cost space, their dual rows and
their projections have this bound by determinants. In the primal
one needs at most $h+2$ tuples per mean. A basic dual row uses only
a dimension-bounded set of active inequalities. The number of old
caps is $O(d)$. The joint inball test uses $2h$ means. One may choose
vertices of the original polytopes at successive determinant
replacements, so their output heights do not depend on the number
of replacements.
\item The ray exponent range follows from the common denominator for
letters and integral costs. Sweep right sides have lengths bounded
by the same range and tuple bounds. A lattice row for a narrow split
uses the affine section height bound of Section~\ref{core:sec:cover},
in the projected dimension. The grid and list construction above,
including the true certificates and the passage to the geometric
coefficient mesh, uses only a bounded number of further scalar operations per
candidate and determinants in dimension depending on $d$. Taking a
maximum among candidates selects a single one. No common denominator
across the whole list is used. Forming a power of
$1+\kappa^3$ on this mesh uses at most a parameter
factor times the preceding bit bound, by the exponent
estimate of Section~\ref{price:trial}.
\item A stored historical normalization is the reading at one
minimizing tuple. Each basic mean and global minimum
has a common denominator bounded via the global data. In summing
individual normalizations over blocks, use one common denominator
from the rows and the current letter lattice, or use the value
at one product minimizer. All local
linear programs, interval endpoints and temporary prices used to
select counts may use a fixed polynomial in the current bit lengths.
For each pending record the history test uses a norm
in the current letter coordinates. Each grid value is
formed directly from the clipped endpoints, a power of
two of size at most $2s^{3035}$ and the subdivision
denominator $s^{3036}$. A fixed scalar is stored unchanged.
The upper weights in
Sections~\ref{sec:trim}, \ref{sec:late} and~\ref{sec:anchor}
are dyadic with cutoff obtained directly from the box and
the indicated global row. These weights likewise satisfy
the linear height bound. Apart from those scalars, only
bounded integer counts, fixed choices and charges need
to persist from the local tests. In particular the affine dual of a local load calculation
is never used as a new global price.
\end{itemize}
Consequently one can take $H_{j+1}^*\le f_0(d,r)(H_j^*+H_f)$ for
the next group, including the existence bound for its true records.
Section~\ref{finish:algorithm} gives $O(d)$ groups. Thus
the entire path has a uniform bound
\begin{equation}\label{eq:height}
            f_1(d,r)s^{O(1)}(1+\ell_c+\log(2+m))
\end{equation}
on the lengths of the persistent geometric data and the
exponent ranges for the dyadic trials. Split rows can be
stored in the coordinates at the split and pulled back by
compositions between groups.
This argument uses the dimension-dependent linear height estimates
for the inherited affine lattice routines. It is independent of the
polynomial time exponents of intermediate local optimizations.

\subsection{The cost of the representative choices}\label{sec:count}
We give the volume calculation for complete paths, including
ones with no solution. At a node with a nonempty region write
\[
                   \Psi=\frac{|\Lambda\cap S_1|}{\tau^h}.
\]
By \eqref{eq:tiles} this is between one half and twice
$\vol S_1/(\tau^h\det\Lambda)$. The estimate holds also with
thickening $\tau/2$ and the corresponding normalization.
At any such node
\begin{equation}\label{eq:psi}
 \frac{2^h}{2h!}\le\Psi
     \le 2(1+2W/\tau)^h\nu(C,\Lambda)\le f(d)s^{O(d)}
\end{equation}
by Section~\ref{core:sec:add} and the crosspolytope in the
chosen axes. This uses $S_1\supseteq e+\tau C$ for any
$e\in S_0$, even when $S_0$ has small affine dimension.

Use a whole group from Section~\ref{finish:algorithm},
including the maps of a low batch. Suppose the region is nonempty at the end of
this group. Let $\pi$ be the composite new-to-old label map,
$\xi$ the corresponding translation on offsets, and put
\[
               a=h-\rank\pi,\qquad b=h'-\rank\pi .
\]
Use $v$ for the index of the real representative, zero
in either direct case or for an aligned choice.

\begin{lemma}\label{lem:psi}
For this group one has
\[
       \Psi'\le f(d)\,(W/\tau)^b
                      u_*^{18h} s^{3-v}\Psi .
\]
\end{lemma}
\begin{proof}
Put $M_0=10^{10}U/B$. For $e'\in S'_0$ choose a mean witnessing
membership in \eqref{eq:region}. Project this mean to the entry
product $Y$ and denote its projection by $y$. The update formulas
give the entry box and target conditions for $e=\xi+\pi e'$ and
$y$. The anchor translations in the target update cancel those
in the label update by \eqref{core:eq:nesting} and \eqref{core:eq:offset}.

Suppose the group installs a new record. Its normalization is
preserved under projection, so $F_{\rm new}(y)\le U$. By
\eqref{eq:dominates} this same mean satisfies
\[
        E_Y^A(y)\le 2U,\qquad \mathcal R(y)\le 2U/\gamma .
\]
Take the joint contact $y_A$ with offset $e_A$ of Section~\ref{sec:pair}.
Mix $y$ with $y_A$, giving weight $1/M_0$ to $y$, and call
the resulting mean $\bar y$. Its offset
$\bar e=e_A+(e-e_A)/M_0$ satisfies the entry box and target
conditions by convexity. Since $\gamma M_0=100$, the two readings
at $\bar y$ satisfy
\[
 \begin{aligned}
 E_Y^A(\bar y)&\le 3\kappa^4 B+2U/M_0
                 =(3\kappa^4+2\cdot10^{-10})B<B/16384,\\
 \mathcal R(\bar y)&\le U/2+2U/(\gamma M_0)=0.52U<U .
 \end{aligned}
\]
Thus $\bar e\in S_0$ and $E_A(\bar e)\le E_Y^A(\bar y)$,
so $\bar e\in K_A$. This argument applies to every child
offset, independently of the existence of a carried solution.
For a grouped choice with $h>0$ we obtain
\[
  \xi+\pi S'_0\subseteq e_A+M_0(K_A-e_A),\qquad
  \vol(K_A+\tau C)\le 2\vol K_A .
\]
For the second inequality, $K_A$ contains a translate of
$\delta_0 C$ for $\delta_0=t_0/(65536h)$, by Section~\ref{price:groups}.
Dilating $K_A$ about the center of this translate by
$1+\tau/\delta_0$ covers $K_A+\tau C$,
and $(1+\tau/\delta_0)^h\le2$. Hence the projection thickened by
$\tau C$ lies in $e_A+M_0(K_A+\tau C-e_A)$, whose volume is
at most $2M_0^h s^{2-v}\vol S_1$ by the volume index bound.
For a direct choice use $e_A+M_0(S_1-e_A)$ instead. An aligned
choice retains the old record and the thickened projection
lies in $S_1$ by Section~\ref{geo:sec:region}. In both cases
$v=0$. Each containing body has the stated volume bound and
contains a translate of $\tau C$.

Now list in the proof the lattice points of $S'_0+(\tau/2)C'$.
They number at least $c_d\tau^{h'}\Psi'$ for a constant
$c_d>0$, by tiling and the half contraction about any point
of $S'_0$. Each has norm at most $3W$ in $C'$. Every image
has at most $s(15W/s)^b$ preimages by
Lemma~\ref{core:le:alias}. Its proof applies to the composite
since distinct new short sums retain distinct physical images.
The extra factor $s$ accounts for the kernel lattice in the
short ball. Choose $a$ old letters independent modulo the image.
Translate the distinct affine images by zero through
$\lfloor\tau/(2a)\rfloor$ copies of each of those letters.
For $a=0$ use a single translate. These are at least
$c'_d\tau^a$ disjoint translates in the preceding thickened
body, using $\pi C'\subseteq C$. Comparing their count with
\eqref{eq:tiles} gives
\[
       c''_d \tau^{a+h'}\Psi'(s/W)^b
                    \le 8 M_0^h s^{3-v}\tau^h\Psi .
\]
Use $a+h'=h+b$, $M_0\le u_*^{18}$ and drop $s^{-b}$.
\end{proof}

\smallhead{Cumulative loss along a path}
Fix a prefix of $g$ complete groups with nonempty regions.
For group $i$ write $v_i$ for its loss index, $b_i$ for the
kernel dimension of its composite map, and $h_i$ for its
entry dimension. Let $\Psi_i$ be the potential at its entry
and $\Psi_{g+1}$ the final potential. Rearranging
Lemma~\ref{lem:psi} and multiplying gives
\begin{equation}\label{eq:path-price}
  \prod_{i=1}^g s^{v_i}
  \le f(d)^g s^{3g}
       (W/\tau)^{\sum_i b_i}
       u_*^{18\sum_i h_i}\frac{\Psi_1}{\Psi_{g+1}} .
\end{equation}
The prefix bounds in Section~\ref{finish:algorithm} give
$g\le80d$. By subadditivity of kernel dimensions under
composition and Lemma~\ref{core:le:ranktotal},
$\sum_i b_i\le12d$. The entry dimensions may
sum to $4dg\le320d^2$. Only the smaller scale $u_*$ is
raised to a power involving this sum. Using $W/\tau=s^{2100}$,
\eqref{eq:psi} and Section~\ref{sec:scales} gives
\[
 \prod_{i=1}^g s^{v_i}
 \le f(d,r)s^{O(d)}u_*^{O(d^2)}
 \le f_1(d,r) N^{O(rd)} .
\]
Indeed $s=F_0^{10^8(d+1)}N^{2\cdot10^6r}$ and
$u_*\le2F_0^{2000}N^{1/(d+1)^2}$. The estimate is applied
once per group, including all of its modular steps.
A final group with an empty region or discarded work contributes
at most one more factor $s^{O(1+d)}$, since $v=O(1+d)$.

For a given loss index $v$ and kind, the refined volume
ranges, the common points and the residual subdivision
together give at most
\[
    f(d)s^{v+5}(1+\log(2+n_{\rm tr}))
\]
representatives, by Sections~\ref{price:groups}
and~\ref{sec:endpoints}. This counts all cost coefficients
together. There are $O(1+d)$ loss indices, three grouped
kinds and a constant number of direct or aligned choices.
Forming the lists costs at most
$f(d,r)s^{O(d)}(1+L)^{O(1)}$, including every coefficient,
grid point and preliminary pair. Indeed by \eqref{eq:height}
the numbers of candidate exponents are bounded by
$f(d,r)s^{O(1)}(1+L)^{O(1)}$. The grid count is
$s^{O(d)}$ and the preliminary pair tests raise this cost
only to a fixed power. Thus
$\log(2+n_{\rm tr})\le f(d,r)(1+\log s+\log(2+L))$.

Divide a unit of mass first among the fixed discrete indices
and then among representatives within them. Divide further
at each split and at every offset cover. The product of representative counts
with their indices over all groups is bounded by
\[
                    f(d,r)s^{O(d)}(1+L).
\]
Indeed each remaining power of $1+\log(2+L)$ can be
absorbed collectively using
$(\log z)^k\le(k/\mathrm e)^k z$ for $z\ge1$.
The common load intervals use $f(d,r)s^{O(1)}$
choices per group. At a history test divide mass first
among the eligible subsets of pending records and then
among the grid choices for the selected records. There
are at most $80d$ tests and at most $80d$ real records.
The ratio of the positive bounds before clipping in
Section~\ref{sec:hist-data} is $s^{3035}$, so there are
at most $M_{\rm hist}=1+s^{3036}\lceil3035\log_2 s\rceil$
grid points for any one record. Waiting costs no grid
factor, and each record is fixed at most once. Thus the
product of these branching factors on any path is at most
\[
             2^{(80d)^2} M_{\rm hist}^{80d}
                         \le f(d)s^{O(d)} .
\]
This estimate also applies to prefixes without a solution.
The extra split factor per split is at most $2+10W s^{22}R$ by
Proposition~\ref{geo:ray}. The product of all offset factors
is at most $f(d)s^{O(d)}$ by Section~\ref{core:sec:packing}.
The successful modular rows themselves are deterministic.
At any fixed depth the total mass of the surviving nodes
is at most one. Each receives at least the reciprocal of
$f(d,r)s^{O(d)}(1+L)$ by the preceding path estimates.
This bounds their number without assuming that any of them
contains a solution. We charge a failed final choice to its
parent, using $v=O(1+d)$ for that choice. Multiplication by
the depth bound of Section~\ref{finish:algorithm} preserves
$f(d,r)s^{O(d)}(1+L)$ as an upper bound on the node count.

Every local program, geometric query, and recovery search
uses $f(d,r)s^{O(d)}(1+L)^{O(1)}$ work. For the load programs
all optimizations over a fixed-pattern integer hull use a
mixed local matrix and arbitrary objectives. Further convex
constraints on means, including bounds on distances and
margins, are handled by linear programming. Squared covolumes
are rational determinants, so the ceilings in
\eqref{load:scales} are computable by exact comparisons.
The norm and lattice operations, determinant doublings and
greedy hitting calculations take polynomial work in the
respective lists and bit sizes. In particular the number of
doublings is bounded by the difference of the logarithms of
the determinant bounds for fixed vertex data.
Multiplying the path and node bounds and searching
the cost interval in binary gives
\[
                  f(d,r)N^{O(rd)}(1+L)^{O(1)} .
\]
The exponent on $L$ is absolute. It comes from the
polynomial-time computations within a node and the single
factor left after absorbing the logarithms.

\subsection{Completing the residual search proof}\label{finish:conclusion}

We first bound the size of each local integer program.
An augmented block $i$ has at most $t_i+2r_0$ positions.
Every bounded linear integer program used as an oracle has
at most $c_1(t_i+r_0+d+1)$ variables for one $i$, with an
absolute $c_1$, before any expansion in digits.
Here is the list of these calls.
\begin{enumerate}
\item In Sections~\ref{bits:box} and~\ref{sec:pair}
use one block fiber, or one vector of packet counts of
specified signs with a bound on the sum.
\item In Section~\ref{upper:sec:oracle} use two copies of
the counts with at most three interval segments per count,
the two residue quotients, and the few extra slacks for
distances and pool bounds. Old tests are checked by key
lookup and a common minimum. The number of tests does
not add variables.
\item In Section~\ref{search:IV} integer optimization on a hull uses a
single box fiber. Testing algebraic packets uses two
nonnegative counts per position with a bound on the sum
and prescribed physical image. All other preparations
optimize over real polyhedra by separation.
\item The table in Section~\ref{rec:search} uses two
displacement variables per original count, local and
linking equations, and one slack. Its combination across
blocks is explicit enumeration of keys.
\end{enumerate}
A price on a product is minimized by separate block calls,
including for the duals of distribution problems. Affine
lattice sections and the searches of Sections~\ref{core:sec:cover}
and~\ref{rec:sublevel-section} use their own algorithms
on the labels. None uses integer optimization on a tuple
of all blocks.

These systems use a constant number of copies of the original
local equations, unit rows for distances, sums and bands, and
$O(d)$ additional rows for linking increments or residues. The
bounds for these last rows in Sections~\ref{upper:sec:oracle}
and~\ref{rec:search} are $f(d,r)N^{O(r)}$. In particular no row
encodes the cost threshold. Proposition~\ref{tr:mixed} therefore
gives the cost assumed for the local calls throughout the proof.

\begin{proof}[Proof of Proposition~\ref{prop:search}]
By Lemma~\ref{bits:shortbox}, shortening the boxes preserves
an optimum whenever one exists. For any threshold admitting
such a tuple, start with its empty scalar history and apply
Proposition~\ref{prop:coverage} inductively. Compatibility
persists on the chosen prefix, so termination in
Section~\ref{finish:algorithm} gives a successful branch.
Checking the returned tuple against the original
constraints and threshold prevents false positive answers.
The estimates of Sections~\ref{geo:sec:heights} and~\ref{sec:count}
apply to all branches, whether or not the threshold is attainable.

Let $C_{\max}=\sum_{i,j}|c_{ij}|u_{ij}$ in the original boxes of
the search instance. Test $C_{\max}$ first to detect infeasibility.
Otherwise binary search in $[-C_{\max},C_{\max}]$, accounting
for the translation constant in each query. Keeping a tuple for
the least attainable threshold gives an optimum. The number of
queries is $O(1+\log(1+C_{\max}))=O(1+L)$, since each input
integer has at most $L$ bits and the variables are explicitly
listed. This gives~\eqref{search:bound}.

In the notation of Proposition~\ref{prop:search} the linking
dimension is $r$, the local row bound is $s$, and we take
$N=\Delta$. Both block bounds in Section~\ref{search:model}
hold because $\Delta\le\Delta^s$. Thus the coefficient factor
in~\eqref{search:bound} is $f(r,s)\Delta^{O(rs)}$, as required.
\end{proof}

\section{Conclusion}\label{sec:conclusion}

Returning to the notation of Section~\ref{intro:problem}, the
proposed algorithms for signed linear and separable discrete
convex objectives both use
\[
                       \mainbound
\]
bit operations. In the linear case, the exchange across distinct
bricks in Lemma~\ref{ip:exchange} leaves one residual instance.
The scaled row bounds in Section~\ref{tr:rank} and the product
bound in Proposition~\ref{tr:mixed} control the local equations
introduced by the search. The product in~\eqref{eq:path-price}
bounds the price choices along a path. Its two exponents depend
on different quantities. The sum of the kernel dimensions is
linear in the linking dimension, whereas the sum of the entry
dimensions can be quadratic. Only the smaller scale $u_*$ is
charged for the latter sum. For the reduced instance of
Proposition~\ref{ip:reduction}, substituting its length bound
into Proposition~\ref{prop:search} gives a search cost of
$f(r,s)\Delta^{O(rs)}b^{O(1)}$.

In the convex case, Lemma~\ref{cv:prox} bounds
the number of marginal costs needed for each signed column, and
Section~\ref{cv:finish} reduces optimization to one linear call.

The exponent $O(rs)$ is linear in either row count when the
other is fixed. The factor $f(r,s)$ can still be very large.
It remains open whether the factor $b^{O(1)}$ for explicit
linear costs can be replaced by a polylogarithmic factor in $L$
for arbitrary binary data. In the present analysis a single
long cost coefficient can make $b$ comparable to $L$.

\clearpage
\phantomsection

\clearpage
\appendix
\section{A convex reduction with a bounded number of bricks}\label{cv:compress}

Knop and Kouteck\'y~\cite[Theorem~4]{kkesa} give a polynomial kernel for
quadratic huge $n$-fold IP under a polynomial-time separation assumption.
Here we bound the residual length for explicitly listed bricks,
allowing the running time of the reduction to depend on $r,s,\Delta$.
The only integer programming subroutine needed for this
reduction is the linear few-row algorithm. Applying
Proposition~\ref{prop:search} to the output gives
Theorem~\ref{th:convex} because the polynomial degree in the residual
length is absolute.

\begin{prop}[Compression before linear optimization]\label{cv:small}
Under the assumptions of Theorem~\ref{th:convex}, in
$f(r,s)(L+n\Delta^{O(rs)})b^{O(1)}$ bit operations one can return
an optimum, report infeasibility, or construct one equivalent binary
generalized $n$-fold program with linear costs and length at most
$f(r,s)\Delta^{O(rs)}b^{O(1)}$. The row bounds remain $r,s$ and
the entry bound remains $\Delta$. The optimal values differ by a
known constant, and an optimum lifts within the reduction time.
\end{prop}
\begin{proof}
Construct $z$ and the lists of Section~\ref{cv:finish}. For each brick
$i$ and nonzero $w\in[-H_0,H_0]^r\cap\Z^r$ compute
\[
 \gamma_i(w)=
 \min\bigl\{\varphi_i(z_i+g)-\varphi_i(z_i):
   z_i+g\in X_i,\ A_i g=w,\ \normIP{g}_1\le G_0\bigr\},
\]
with value $+\infty$ for an empty set. In the retained lists of
brick $i$, prescribe column sum $(w,0)$ and allow at most $G_0$
selected units. Since $D_0\ge G_0$, the forward direction of
Lemma~\ref{cv:truncation} represents any eligible move at no higher
cost. Conversely, cancellation when lifting a selection can only
decrease its norm, and its true cost is at most the selected cost.
The binary minimum is therefore exactly $\gamma_i(w)$.

Only this auxiliary computation needs the extra cardinality row,
with one bounded slack. It has at most $r+s+1$ equations and
uses the already constructed lists. By Section~\ref{intro:tools}
it costs $f(r,s)\Delta^{O(rs)}b^{O(1)}$ per pair $(i,w)$.
Store the cost and brick index without expanding a move to the
original width. All $(2H_0+1)^r-1$ increments and the sorting
of the lists fit the stated bound.

We can now restrict the set of bricks by an exchange argument.
For each $w$, retain up to $P_0$ distinct bricks with the least
finite $\gamma_i(w)$, breaking ties by index. Let $S$ be their
union. Start with the optimum and moves from Lemma~\ref{cv:prox}.
For any move $g$ at a brick $i\notin S$, its increment $w$ is
nonzero. The list for $w$ is full, and at most $P_0-1$ other
bricks currently carry moves. Choose a listed brick $j$ with no
move, so $x_j=z_j$. By conformality and~\eqref{cv:conformal},
\[
 \varphi_i(x_i)-\varphi_i(x_i-g)
 \ \ge\ \varphi_i(z_i+g)-\varphi_i(z_i)
 \ \ge\ \gamma_i(w)\ \ge\ \gamma_j(w).
\]
Remove $g$ and insert a minimizing move at $j$. This preserves the
linking sum and cannot increase the cost. The remaining moves at
$i$ are still conformal, and the new move at $j$ is alone. Each
exchange removes one move outside $S$, so an optimum exists with
all bricks outside $S$ fixed at $z_i$ and total distance at most
$D_0$ whenever the original instance is feasible.

The residual instance uses only the retained units in bricks of $S$, with the same
right-hand sides as in Section~\ref{cv:finish}. The two directions
of Lemma~\ref{cv:truncation} again give feasibility equivalence
and~\eqref{cv:value}. The number of variables is bounded by
\[
       |S|(2\Delta+1)^{r+s}D_0
       \le P_0(2H_0+1)^r(2\Delta+1)^{r+s}D_0
       \le f(r,s)\Delta^{O(rs)} .
\]
The bit and lifting bounds follow as in Section~\ref{cv:finish}.
\end{proof}

\clearpage
\section{Notation}\label{finish:notation}

The first group of symbols is used in the main results and reductions.
The second applies only to the proof of Proposition~\ref{prop:search}.
\medskip

\begingroup
\renewcommand{\arraystretch}{1.24}
\noindent\begin{tabularx}{\linewidth}{@{}l >{\raggedright\arraybackslash}X r@{}}
\toprule
Symbol & Meaning & Section\\
\midrule
$n,t_i,N$ & Number of bricks, width of brick $i$, and total number of variables & \ref{intro:problem}\\
$r,s,\Delta,L$ & Linking rows, local row bound, entry bound, and binary input length & \ref{intro:problem}\\
$b$ & Maximum input or oracle answer bit length plus $\lceil\log_2(2+L)\rceil$ & \ref{intro:problem}\\
$\mathcal A,A_i,B_i,\mathbf A$ & Constraint matrix, linking and local blocks, and full linking matrix $\mathbf A$ & \ref{intro:problem}\\
$G_0,H_0,R_0,P_0$ & Bounds on move length, increment, rounding error, and number of moves & \ref{ip:rounding}\\
$D_0$ & Distance bound $P_0G_0$ from the rounded tuple & \ref{ip:truncate}, \ref{cv:near}\\
$q$ & Number of distinct general brick types for linear costs & \ref{ip:combine}\\
$\varphi,\varphi_i,\varphi_{ij}$ & Separable objective, brick cost and coordinate cost & \ref{intro:problem}\\
$\mu^\sigma_{j,q}$ & Cost of the $q$th unit step of sign $\sigma$ in coordinate $j$ & \ref{cv:units}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Local notation in Sections~\ref{search:I}--\ref{search:X}}}\\
$d,r,N$ & Linking dimension, local row bound, and coefficient scale & \ref{search:model}\\
$D_i,A_i,m$ & Linking block, local block, and total number of variables & \ref{search:I}\\
$r_0,G,J$ & Augmented row budget, packet length bound, and column type bound & \ref{tr:setting}, \ref{sec:scales}\\
$s,u_*,p_*$ & Large scale, reduced cost ratio, and band count bound & \ref{sec:scales}\\
$B,U,W$ & Cap height, bound on the most recent price, and region radius & \ref{sec:scales}\\
$K,R,D$ & Short change, witness distance, and transfer bounds & \ref{sec:scales}\\
$Y^-,Y,Y^p$ & Inner, outer, and corrected products & \ref{core:sec:model}\\
$T,L_p,H$ & Reference and corrected labels, and affine target & \ref{core:sec:model}\\
$\arc,u_w,F_{\rm ph}$ & Alphabet of increments, generator for $w$, and physical map & \ref{core:sec:model}\\
$\Lambda,C,h$ & Label lattice, convex hull of the generators, and dimension & \ref{core:sec:add}\\
$\Gamma,I,X$ & Sublattice, index, and restriction to a residue class & \ref{base:sec:cong}\\
$F,\mathsf B,\Theta$ & Price record, upper price, and price in the coverage proof & \ref{sec:map}, \ref{sec:record}\\
$S_0,S_1,\tau$ & Offset region, thickened region, and thickening radius & \ref{geo:sec:region}\\
$v,\Psi$ & Cap loss index and normalized lattice point count & \ref{sec:count}\\
\bottomrule
\end{tabularx}
\endgroup

\end{document}